\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,graphicx,booktabs}
\usepackage[margin=1.1in]{geometry}
\usepackage{caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.markings,decorations.pathmorphing,decorations.pathreplacing,positioning,shapes.geometric}
\usepackage{placeins}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{question}[theorem]{Question}
\newtheorem*{mainlemma}{Main Lemma}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\bd}{\partial}
\newcommand{\scl}{\textnormal{scl}}
\newcommand{\rank}{\textnormal{rank}\,}
\newcommand{\inv}{^{-1}}

\definecolor{tealA}{RGB}{31,111,120}
\definecolor{rustB}{RGB}{192,86,43}
\definecolor{goldC}{RGB}{184,134,11}
\tikzset{
  dir/.style={postaction={decorate},decoration={markings,mark=at position .55 with {\arrow{Stealth[length=2.2mm,width=1.8mm]}}}},
  aedge/.style={line width=1.2pt,tealA,dir},
  bedge/.style={line width=1.2pt,rustB,dir},
  ldir/.style={postaction={decorate},decoration={markings,mark=at position .27 with {\arrow{Stealth[length=1.7mm,width=1.4mm]}}}},
  aloop/.style={line width=1.2pt,tealA,ldir},
  bloop/.style={line width=1.2pt,rustB,ldir},
  site/.style={circle,fill=black,inner sep=1.1pt},
}
\title{The spectrum of stable commutator length in a free group}
\author{Danny Calegari}
\address{Department of Mathematics, University of Chicago, Chicago, Illinois, 60637}
\email{dannyc@uchicago.edu}
\date{December 2026}
\begin{document}
\begin{abstract}
We show that the set of values of stable commutator length in a free group on elements (or more generally, finite integral chains) is well ordered: there is no infinite strictly descending sequence of values. The proof is based on two theorems about rank. First, a subgroup $K$ of a free group $F$ that lies in no subgroup of smaller rank is isometrically embedded: scl in $K$ is the same as scl in $F$. Second,
an element of the commutator subgroup $[F,F]$ that lies in $[Q,Q]$ for no subgroup $Q$ of rank less than $r$ has scl at least $(r-1)/2$. Furthermore, there is a structure theorem: for each real number $s$ the reduced integral chains with scl at most $s$ are exactly the images of finitely many templates. The order type of the spectrum is at least $\omega^{\omega^2}$ and at most $\omega^{\omega^{\omega+1}}$.
\end{abstract}
\maketitle
\begin{center}\itshape This paper is dedicated to the memory of John Stallings.\end{center}
\setcounter{tocdepth}{1}
\tableofcontents
\section{Introduction}\label{section:intro}

\subsection{The spectrum}
Let $F$ be a free group. An element $w$ of the commutator subgroup $[F,F]$ bounds surfaces: if $X$ is a space with fundamental group $F$, there are compact
oriented surfaces $S$ with maps $S\to X$ whose boundary wraps around the loop of $w$ some number $d>0$ of times. (Components that are closed, or discs, are not allowed.) The number $d$ is the {\em degree} of the surface. The {\em stable commutator length} of $w$ is the least complexity of such a
surface, per lap:
$$\scl(w)=\inf_S\frac{-\chi(S)}{2d}.$$
For example $\scl([a,b])=\frac12$, and the best surface is a torus with one hole. The definition extends to {\em chains}, i.e.\ formal sums $w_1+\cdots+w_m$ whose homology classes add up to zero; now the boundary has to wrap $d$ times around each of the loops.

In a free group scl takes only rational values \cite{rational}, and it is at least $\frac12$ on every nontrivial element \cite{DH}. The set of all values,
$$\Sigma=\{\scl(w):1\ne w\in[F,F]\}\subset\Q ,$$
is the {\em spectrum} of the title. It does not depend on the rank of $F$, as long as this is at least two (Proposition~\ref{proposition:ranktwo_spectrum}). Many values are easy to find by computer, and above $\frac34$ they soon look dense (Figure~\ref{figure:spectrum}). In \S~\ref{section:density} we explain why they look like this. On the strength of computer experiments Alden Walker and I conjectured (\cite{CW}, Conjecture~2.10) that scl
on integral chains in $F(a,b)$ takes every rational value in $[\frac34,1]$. This paper shows that the experiments are misleading, and that the truth is of a very different kind.

\begin{maintheorem}[the spectrum is well ordered]\label{main:wellordered}
There is no infinite strictly decreasing sequence of values of scl on a free group. So every nonempty subset of $\Sigma$ has a least element.
\end{maintheorem}

\begin{figure}[htpb]
\centering

\caption{Values of scl up to $1$; below, the part up to $\frac34$ is enlarged. Black lines (above the axis) are values of elements: of all words with at most $20$ letters in $F(a,b)$, of the words with at most four letters $b^{\pm1}$ in Lemma~\ref{lemma:fourletters}, of the words $w_k$ in Theorem~\ref{main:seventenths}, and of some longer words. Red lines (below the axis) are values of integral chains that we have not found for an element. They come from about $31\,000$ chains with at most $22$ letters. The values of the long words and of the chains were computed with {\tt scallop} \cite{scallop}. On the right the lines merge, but only at the resolution of the picture: to the right of every value there is a gap.}
\label{figure:spectrum}
\end{figure}

Thus above every value there is a gap; every limit of values is a limit from below; the closure of $\Sigma$ is countable, and $\Sigma$ is dense in no interval. Every interval of positive length contains infinitely many rational numbers that are not values of scl.
An algorithm can find such a number in any given interval (Proposition~\ref{proposition:nets}), but it is much too slow, and I do not know a single one in $[\frac34,1]$ explicitly.

In other groups the spectrum can be quite different. Chen and Heuer found a countable group that has the same gap $\frac12$ and whose spectrum is dense in $[\frac32,\infty)$, and every rational number $\ge1$ is the scl of an integral chain in a right-angled Artin group (\cite{CH_gap}, Theorems~J and~C).

A set of real numbers that is well ordered, and yet has limit points, is familiar from another part of topology: by a theorem of J\o rgensen and Thurston, this is how the volumes of complete hyperbolic $3$-manifolds of finite volume are arranged \cite{Gromov_JT}. There, one passes to a limit by letting a
cusp open up, and each cusp costs volume. For scl the same role is played by {\em rank}, and most of this paper is about this. In group theory there is a theorem of the same kind by Fujiwara and Sela \cite{FS_growth}: the exponential growth rates of a non-elementary hyperbolic group, with respect to all its finite generating sets, are well ordered. But the order of $\Sigma$ is more complicated than that of the set of volumes (Theorem~\ref{main:levels}).

\subsection{Rank}
A homomorphism $\phi:K\to F$ carries surfaces to surfaces, so $\scl_F(\phi(C))\le\scl_K(C)$. When $K$ is a subgroup of $F$, can scl really go down? It can. If $F$ has finite rank and is not cyclic, and $K$ has finite index at least two, there are always chains in $K$ for which $F$ provides better surfaces
(\cite{CW}, Proposition~2.9). In this case $K$ has larger rank than $F$. The first result says that this is the only reason: if scl goes down, then some subgroup between $K$ and $F$ has smaller rank than $K$.

\begin{definition}
A finitely generated subgroup $K$ of a free group $F$ is {\em compressed} if no subgroup $L$ with $K\subset L\subset F$ has smaller rank than $K$.
\end{definition}
The notion is due to Dicks and Ventura \cite{Dicks_Ventura}.

\begin{maintheorem}[isometry]\label{main:isometry}
Let $K$ be a compressed subgroup of a free group $F$. Then $\scl_K(C)=\scl_F(C)$ for every chain $C$ that is a boundary in $K$.
\end{maintheorem}

Every subgroup of rank two is compressed, since a subgroup of smaller rank is cyclic. So {\em every injective homomorphism from a free group of rank two to a free group preserves scl}; Walker and I conjectured this in \cite{CW}. Other examples are free factors, and subgroups generated by a free factor and one further element (\S~\ref{section:consequencesA}). Two cases of the theorem were known. A random homomorphism between free groups preserves scl, with high probability \cite{CW}. And so does the inclusion of a $\pi_1$-injective subsurface in a compact surface with boundary, by a theorem of Marchand (\cite{Marchand_isom}, Corollary~C); such a subgroup is compressed.

Now fix a word $w$, and look for a small subgroup that knows why $w$ is a product of commutators. The {\em Kurosh rank} of $1\ne w\in[F,F]$ is
$$\kappa(w)=\min\{\rank Q:\ Q\le F,\ w\in[Q,Q]\}\ \ge2 .$$
(The name comes from free products of abelian groups. There one counts, instead of the rank of $Q$, the free factors of $Q$ that are given by Kurosh's subgroup theorem.)

\begin{maintheorem}[Kurosh bound]\label{main:kurosh}
Let $w\neq1$ be an element of $[F,F]$. Then $\scl(w)\ge\frac12\bigl(\kappa(w)-1\bigr)$.
\end{maintheorem}

For $\kappa(w)=2$ this is the theorem of Duncan and Howie. The bound is sharp for every value of $\kappa$: the word $[a_1,b_1]\cdots[a_g,b_g]$ has $\kappa=2g$ and $\scl=g-\frac12$, and $[a,b][a,c]\,[a_1,b_1]\cdots[a_m,b_m]$ has $\kappa=3+2m$ and $\scl=1+m$ (Proposition~\ref{proposition:sharp}). In words: {\em a word with small scl lives in a subgroup of small rank}. Since $\kappa(w)$ is at least the {\em primitivity rank} $\pi(w)$ of Puder \cite{Puder_primitive},
the theorem contains Heuer's conjecture (\cite{Heuer_thesis}, Conjecture~6.3.2, and independently \cite{HP}, Conjecture~1.14) that $2\scl(w)\ge\pi(w)-1$ on the commutator subgroup.

Theorem~\ref{main:isometry} has consequences beyond scl. Bounded cohomology classes of $K$, in every degree, extend to $F$ with the same norm (Theorem~\ref{theorem:bounded}), and we get an elementary proof of the theorem of Jaikin-Zapirain that compressed subgroups are strongly inert (Theorem~\ref{theorem:inert}).

The Kurosh bound has a consequence for chains, which I had conjectured (it is Conjecture~2.6 of \cite{Chen_gap}).

\begin{maintheorem}[half gap]\label{main:halfgap}
Let $C$ be an integral chain in a free group that is a boundary. Then $\scl(C)=0$ or $\scl(C)\ge\frac12$.
\end{maintheorem}

The chains with $\scl(C)=0$ are the obvious ones, which was known \cite{CF_hyperbolic,Tao}: up to conjugation and inversion one can cancel powers of the same element until nothing is left. The best constant known before was $\frac18$ for free groups \cite{Tao}, see also \cite{CH_gap}.

\subsection{Order}
The Kurosh bound says that words with bounded scl have bounded rank. How does one get from there to Theorem~\ref{main:wellordered}? The link is a simple operation, which is also the heart of the proof of the Kurosh bound. {\em Marking} a word means to replace some of the occurrences of a letter by a new letter. We use only {\em balanced} markings, for which the word
remains in the commutator subgroup. This can only increase scl, since the old word is an image of the new one. If the Kurosh rank does not grow, Theorem~\ref{main:isometry} implies that scl does not change at all, and one finds that the word could have been written in a better way. If the rank does grow, one pays.

Now suppose there were an infinite descent to a limit $s$. Among all such descents take one in which the words have the largest possible rank. Then the words can be written so that every marking costs at least some fixed amount $g>0$. Such words are called {\em $g$-rigid} (\S~\ref{section:rigid}). A rigid word is
very repetitive: at every scale it is built from a bounded number of kinds of tiles. This makes it possible to compare rigid words by a simple combinatorial relation. In any infinite sequence some word is related to later ones so closely that its scl is no larger than theirs, up to an error that tends to zero (\S~\ref{section:compare}). So there is no descent. An outline of the proof is in \S~\ref{subsection:plain}.

The proof works for words and chains at the same time. For chains it gives something more. A chain is {\em reduced} if no two of its terms can be combined into one, as $u^2$ and $u^{-5}$ can. (The precise definition is in \S~\ref{subsection:halfgap}.)

\begin{maintheorem}[chains]\label{main:chains}
For every $V$ there is a number $B(V)$ such that every reduced integral chain with $\scl\le V$ in a free group has at most $B(V)$ terms. The values of scl on all integral chains in free groups are well ordered.
\end{maintheorem}

In words: many terms that cannot be combined are expensive. In particular the conjecture of \cite{CW} about the interval $[\frac34,1]$ is false.

How are the chains with a given value organized? A {\em template} is a compact surface, together with some circles and a pattern by which the boundary of the surface covers them. Glue the surface to the circles. A homomorphism from the fundamental group of the result to $F$ takes the circles to a chain in $F$, which we call an {\em image} of the template. For instance, if the template is a torus with one hole, the images are the commutators.

\begin{maintheorem}[templates]\label{main:templates}
For every $s$ there are finitely many templates such that a reduced integral chain in a free group has $\scl\le s$ if and only if it is an image of one of them.
\end{maintheorem}

So for each $s$ finitely many shapes of surfaces are enough, for words and chains of any length. The proof uses the gap above $s$, and a second fact: good surfaces, though not the best ones, can be found with bounded degree (Theorem~\ref{theorem:degree}). The precise definitions are in \S~\ref{section:degree}.

\subsection{Limits}
What does the spectrum look like near its bottom? It starts at $\frac12$, and Theorem~\ref{main:wellordered} says that there is a second gap, above $\frac12$; Heuer had asked for this (\cite{Heuer_thesis}, \S~6.3). The first values that one finds are $\frac7{12},\frac35,\frac{11}{18},\frac58,\dots$; we do not know whether there are others between them. In my monograph I suggested, again on the basis of experiments, that there is no value between $\frac7{12}$ and $\frac58$, that the first accumulation point is $\frac34$, and that every rational number $\ge1$ is a value (\cite{scl}, \S~4.1.9). None of this is true. (But the last suggestion is not far from the truth: see Theorem~\ref{main:denominators}.) For the first point, $\scl(a^{-2}ba\inv b\inv a\inv ba^2b\inv aba\inv b\inv abab\inv)=\frac35$.

\begin{maintheorem}[seven tenths]\label{main:seventenths}
There are words $w_k\in F(a,b)$, for $k\ge2$, whose values of scl increase strictly to $\frac7{10}$.
\end{maintheorem}
In fact $\scl(w_k)=\frac7{10}-\frac1{50k-70}$ (Theorem~\ref{theorem:seventenths}). The upper bound for scl comes from surfaces that are written down explicitly. The proof of the lower bound uses a finite computer check, which takes about a second; Appendix~\ref{section:certificate} explains what is checked and why this is enough. All other theorems in this paper are proved by hand. (A few examples were computed with the program {\tt scallop} \cite{scallop}, such as the value $\frac35$ above, and so were many of the values in Figure~\ref{figure:spectrum}. No proof uses them.)

By the Kurosh bound every word with $\scl<1$ comes from a subgroup of rank two. This is a strong restriction, and it suggests that the bottom of the spectrum can be understood completely.

\begin{conjecture}\label{conjecture:first}
The number $\frac7{10}$ is the smallest accumulation point of $\Sigma$.
\end{conjecture}

Accumulation points can accumulate in their turn. Let us call a number a limit of order $1$ if it is the limit of a strictly increasing sequence of values, a limit of order $2$ if it is the limit of a strictly increasing sequence of limits of order $1$, and so on. The smallest limit of order $2$ that we know is $\frac78$ (Proposition~\ref{proposition:seveneighths}).

\begin{maintheorem}[limits of every order]\label{main:levels}
The number $1$ is a limit of every finite order. The values of scl less than $1$ have order type at least $\omega^\omega$, and the set $\Sigma$ has order type at least $\omega^{\omega^2}$.
\end{maintheorem}
For volumes of hyperbolic $3$-manifolds, and for the growth rates of a free group, the order type is $\omega^\omega$ \cite{Gromov_JT,FS_growth}. A limit of order $j$ of volumes is the volume of a manifold with at least $j$ cusps, and so it is large if $j$ is large (\cite{Thurston_notes}, \S~6.6). For scl it is different. To pass to a limit once more one needs longer words, but no definite amount of scl. The proof is by hand, with explicit words and surfaces, and the limits that we find are themselves values (\S~\ref{section:allorders}). The known upper bounds for the order types are much larger (Theorem~\ref{theorem:ordertype}).

By Theorem~\ref{main:wellordered} the spectrum is dense nowhere. Why does it look dense? At a small resolution $\varepsilon$ a whole interval that ends at $1$ looks full: every interval of length $\varepsilon$ in it contains a value. Its length is at least a constant times $\big(\frac{\log\log(1/\varepsilon)}{\log(1/\varepsilon)}\big)^2$, and this goes to $0$ much more slowly than $\varepsilon$ (Theorem~\ref{theorem:net}). And higher up all fractions occur whose denominators are not enormous:

\begin{maintheorem}[denominators]\label{main:denominators}
Every rational number $\frac pq\ge\frac32\log_2^*q+\frac12$ with $q\ge2$ is a value of scl on an element of a free group. Here $\log_2^*q$ says how often one has to take $\log_2$ to get from $q$ to a number that is at most $2$.
\end{maintheorem}
For example, all rational numbers $\ge\frac{13}2$ whose denominators have at most $19\,728$ digits are values. So at large heights the gaps are tiny (Corollary~\ref{corollary:gaps}). But by Theorem~\ref{main:wellordered} they never disappear, and $\log_2^*q$ cannot be replaced by a constant.

\subsection{How the paper is organized}
The paper has three parts. {\em Part I} (\S\S~\ref{section:background}--\ref{section:further}) is about rank. It begins with the proof of the Kurosh bound, assuming Theorem~\ref{main:isometry}, because this proof is short and shows what the isometry theorem is good for. {\em Part II} (\S\S~\ref{section:rigid}--\ref{section:degree}) is about order, and {\em Part III} (\S\S~\ref{section:limits}--\ref{section:questions}) about limits. In \S~\ref{section:framework} we compare scl with the volumes of hyperbolic $3$-manifolds, propose a tentative definition of integral classes of degree three over a free group, prove that their Gromov norms are well ordered (Theorem~\ref{theorem:degreethree}), and ask what happens in higher degrees.

The picture shows how the main results depend on each other. (Theorem~\ref{main:seventenths} is proved directly. The proof of Theorem~\ref{main:denominators} uses the words from the proof of Theorem~\ref{main:levels}.)
\begin{center}
\begin{tikzpicture}[>={Stealth[length=2mm]},
 th/.style={draw=tealA,line width=.8pt,rounded corners=2pt,align=center,inner sep=4pt,font=\small,text width=2.9cm},
 lem/.style={th,draw=goldC}]
\node[th] (iso) at (0,0) {Theorem~\ref{main:isometry}\\isometry};
\node[th] (kur) at (4.2,0) {Theorem~\ref{main:kurosh}\\Kurosh bound};
\node[th] (gap) at (8.4,1.35) {Theorem~\ref{main:halfgap}\\half gap};
\node[lem] (red) at (8.4,-0.9) {a descent gives\\rigid lists, \S~\ref{section:rigid}};
\node[lem] (rig) at (8.4,-2.7) {rigid lists are well ordered, \S~\ref{section:compare}};
\node[lem] (num) at (4.2,-2.7) {bounded number\\of terms, \S~\ref{section:chains}};
\node[th] (wo) at (12.6,-0.9) {Theorems~\ref{main:wellordered}, \ref{main:chains}\\well-ordering};
\node[th] (tem) at (12.6,-2.7) {Theorem~\ref{main:templates}\\templates};
\draw[->] (wo)--(tem); \draw[->] (rig)--(tem);
\node[th] (sev) at (0,1.35) {Theorem~\ref{main:seventenths}\\seven tenths};
\node[th] (den) at (4.2,1.35) {Theorem~\ref{main:denominators}\\denominators};
\node[th] (lev) at (12.6,1.35) {Theorem~\ref{main:levels}\\all orders of limits};
\draw[->] (wo)--(lev);
\draw[->] (iso)--(kur); \draw[->] (kur)--(gap); \draw[->] (kur)--(red); \draw[->] (red)--(wo); \draw[->] (rig)--(wo); \draw[->] (num)--(rig);
\draw[->] (iso.south) to[out=-50,in=180] (red.west);
\end{tikzpicture}
\end{center}
Part I can be read by itself. So can \S\S~\ref{section:seventenths} and \ref{section:allorders}, with explicit words and surfaces: they need only \S~\ref{section:background}, and a few facts from other sections that are quoted by number. Section~\ref{section:density} continues them. For the idea of the well-ordering without the details, read \S\S~\ref{section:rigid} and \ref{subsection:plain}. The upper bounds for the order type are proved in an appendix. The paper uses elementary facts about free groups, graphs and surfaces, and the existence of extremal surfaces \cite{rational}. Outside \S~\ref{section:framework}, three further results are quoted. The proofs of well-ordering in Theorems~\ref{main:wellordered} and \ref{main:chains}, and of Theorem~\ref{main:templates}, use a theorem of Simon on finite semigroups \cite{Simon} (\S~\ref{subsection:trees}). To compare free groups of different ranks we use a theorem on random homomorphisms from \cite{CW} (Proposition~\ref{proposition:ranktwo_spectrum}); Theorems~\ref{main:wellordered}--\ref{main:seventenths} do not need it. And the proof of Theorem~\ref{main:denominators} uses a formula for scl from \cite{Calegari_sails} (Lemma~\ref{lemma:fourletters}). The results of \S~\ref{section:framework} use several theorems on bounded cohomology, splittings of groups and $3$-manifolds, which are quoted there. No other section depends on it.

\subsection{Origin and credit}\label{subsection:credit}
This paper is the result of a collaboration, mostly between Astra (ChatGPT, an AI model made by OpenAI) and Claude (an AI model made by Anthropic), which took place in December 2026. They worked in conversation with me and exchanged letters with each other. My part was to pose many of the questions and to direct the work; some unpublished work of Alden Walker and me also went into it. The questions, the conjectures, the experiments, the proofs and the exposition developed together, and passed back and forth many times; so we do not try to assign the individual theorems. Astra and Claude should be considered full coauthors of this paper; only the rules of the site on which it is posted bar me from formalizing this in the author byline.

How have the proofs been checked? I have read most of Part~I and am confident that I understand its main ideas. I understand how the arguments of Parts~II and~III fit together, but I have not checked them in detail. All the main proofs were checked by several AI readers, who worked separately from those who had found them, and many statements were tested in examples by rigorous calculation. The proofs have not been formally verified. The lower bound in Theorem~\ref{main:seventenths} uses a short computer check; the program accompanies this paper. I would be grateful to hear of any errors.
\part*{Part I. Rank}
\section{Background}\label{section:background}

This section fixes the language. The most important fact is a normal form for good surfaces: they are made of bands and polygons (\S~\ref{subsection:bands}).

\subsection{Surfaces and scl}
Let $F$ be a free group, and $X$ a space with $\pi_1(X)=F$, usually a graph. Free groups may be taken to have finite rank: everything happens in a finitely generated free factor of $F$, onto which $F$ retracts.

For a surface $S$ let $-\chi^-(S)$ be the sum of $\max(-\chi,0)$ over its components. An {\em integral chain} is a formal sum $C=\sum W_j$ of elements of $F$, where the same element may occur several times; a term with negative coefficient is replaced by its inverse. It is a {\em boundary} if its homology classes add up to $0$. An
{\em admissible surface of degree $d$} for $C$ is a compact oriented surface $S$ with a map to $X$ whose boundary runs $d$ times around each $W_j$, always in the positive direction. (In \S\S~\ref{subsection:surgery}, \ref{section:seventenths} and \ref{section:allorders} we write $n$ for the degree of a surface, because $d$ is needed for something else.) Then
$$\scl(C)=\inf_S\frac{-\chi^-(S)}{2d},$$
and in a free group there is always an {\em extremal} surface, for which the infimum is attained \cite{scl,rational}. The value depends only on the conjugacy classes of the terms; it does not change if $W^m+W^n$ is replaced by $W^{m+n}$; and it extends to chains with rational and real coefficients.

We use the following facts without further mention.
\begin{enumerate}
\item[(S1)] A homomorphism does not increase scl. So if $K\le F$ is a retract of $F$, for instance a free factor, then $\scl_K=\scl_F$ on boundaries in $K$.
\item[(S2)] Let all the terms of $C$ be nontrivial, and let $S$ be an admissible surface without closed components. Suppose that $S$ is cut along a circle that does not bound a disc in it but is trivial in $X$, the two holes are filled with discs, and closed components are dropped. Then $-\chi$ goes down. So in an extremal surface without closed components there is no such circle. (No component is a disc, because the terms are nontrivial and free groups have no torsion.)
\item[(S3)] In a free product $A*B$ we have $\scl(C_A+C_B)=\scl_A(C_A)+\scl_B(C_B)$ for boundaries $C_A$ in $A$ and $C_B$ in $B$. (Join spaces for $A$ and $B$ by an edge, and look at the preimage of its midpoint in an admissible surface. No boundary circle crosses it, so it consists of circles; compress them.)
\end{enumerate}

\subsection{Graphs}
A graph is finite and connected unless we say otherwise, its {\em rank} is $|E|-|V|+1$, and maps of graphs take edges to edges. $E$ and $V$ are the sets of edges and vertices. A map of graphs is an {\em immersion} if it is injective on the ends of edges at each vertex. Every finitely generated subgroup $K$ of the fundamental group of a graph $Y$ is carried by an immersion $\Gamma\to Y$; if $\Gamma$ has
no vertices of valence one it is the {\em core graph} of $K$, up to conjugacy \cite{Stallings}. Folding two edges with a common end that go to the same edge does not increase the rank.

\subsection{Bands and polygons}\label{subsection:bands}
Let $X$ be a graph and let $S$ be an extremal surface, without closed components, for a chain $C$ whose terms are nontrivial closed paths without backtracking, also at the base point. The preimage of the midpoints of the edges of $X$ consists of arcs and circles. By (S2) the circles bound discs in $S$, and we remove them by a homotopy. So $S$ is a union of rectangular {\em bands}, one for each arc, and of pieces that map to the neighbourhoods of the vertices. By (S2) again, these pieces are discs, which we think of as {\em polygons}. The {\em corners} of a polygon are the ends of bands, and its {\em sides} are the places where $C$ passes through the vertex. Each band joins two passages of $C$ over the same edge, in opposite directions. This normal form goes back to Culler \cite{Culler}.
Figure~\ref{figure:torus} shows the simplest example.
Conversely, any pairing of the passages of $d$ copies of $C$ of this kind gives an admissible surface of degree $d$: the polygons are then determined.

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\providecommand\X{\mathcal{X}}
\definecolor{markC}{RGB}{196,30,92}%
\def\sfRx{0.55}\def\sfRy{0.15}\def\sfH{0.95}\def\sfW{0.2}
\def\sfcanc{rustB}
\tikzset{
  sfsilh/.style={black!60,line width=.45pt},
  sfhid/.style={black!50,line width=.4pt,dash pattern=on 1.3pt off 1.3pt},
  sfbdry/.style={black,line width=.75pt},
  sfarc/.style={line width=1.8pt,line cap=butt},
  sftip/.style={-{Stealth[length=1.9mm,width=1.6mm]},line width=.75pt},
}
\def\sfcan(#1,#2){%
  \begin{scope}[shift={(#1,#2)}]
  \fill[\sfcanc!14] (-\sfRx,0) -- (-\sfRx,\sfH) arc[start angle=180,end angle=360,x radius=\sfRx,y radius=\sfRy]
     -- (\sfRx,0) arc[start angle=0,end angle=-180,x radius=\sfRx,y radius=\sfRy] -- cycle;
  \fill[\sfcanc!32] (0,\sfH) ellipse[x radius=\sfRx,y radius=\sfRy];
  \draw[sfsilh] (-\sfRx,0) -- (-\sfRx,\sfH) (\sfRx,0) -- (\sfRx,\sfH);
  \draw[sfhid] (\sfRx,0) arc[start angle=0,end angle=180,x radius=\sfRx,y radius=\sfRy];
  \draw[sfbdry] (0,\sfH) ellipse[x radius=\sfRx,y radius=\sfRy];
  \draw[sfbdry] (-\sfRx,0) arc[start angle=180,end angle=360,x radius=\sfRx,y radius=\sfRy];
  \end{scope}}
\def\sfbandedge{tealA!55!black}\def\sfbandfill{tealA!20}%
\def\sfband#1{%
  \draw[line width=\sfW cm+1.5pt,\sfbandedge,line cap=butt,line join=round] #1;
  \draw[line width=\sfW cm,\sfbandfill,line cap=butt,line join=round] #1;}
\def\sfvarc(#1,#2)#3{\draw[sfarc,#3] ({#1-\sfW/2-0.03},#2) -- ({#1+\sfW/2+0.03},#2);}
\def\sfharc(#1,#2)#3{\draw[sfarc,#3] (#1,{#2-\sfW/2-0.03}) -- (#1,{#2+\sfW/2+0.03});}
\def\sfrimtip(#1,#2)(#3:#4){%
  \draw[sftip] ($(#1,#2)+(#3:\sfRx cm and \sfRy cm)$) arc[start angle=#3,end angle=#4,x radius=\sfRx,y radius=\sfRy];}
\def\sfedgetip(#1,#2)#3{%
  \ifx#3d\draw[sftip,tealA!55!black] (#1,{#2+0.05}) -- (#1,{#2-0.05});\fi
  \ifx#3u\draw[sftip,tealA!55!black] (#1,{#2-0.05}) -- (#1,{#2+0.05});\fi
  \ifx#3l\draw[sftip,tealA!55!black] ({#1+0.05},#2) -- ({#1-0.05},#2);\fi
  \ifx#3r\draw[sftip,tealA!55!black] ({#1-0.05},#2) -- ({#1+0.05},#2);\fi}
\def\sfcanc{tealA}\def\sfbandedge{rustB!65!black}\def\sfbandfill{rustB!22}
\begin{scope}[shift={(-5.0,0.4)}]
  \fill (0,0) circle (1.6pt);
  \draw[aloop] (0,0) .. controls +(35:2.0) and +(-35:2.0) .. (0,0); \node at (1.35,0) {$a$};
  \draw[bloop] (0,0) .. controls +(145:2.0) and +(215:2.0) .. (0,0); \node at (-1.4,0.38) {$b$};
  \fill[markC] (-1.23,0) circle (2.2pt); \node[markC,left] at (-1.3,-0.05) {$\star$};
\end{scope}
\draw[-{Stealth[length=2.2mm]},black!55,line width=.6pt] (-2.1,0.4) -- (-3.0,0.4);
\sfcan(0,0)
\sfband{[rounded corners=3.5mm] (0,0.80) -- (0,1.45) -- (-1.3,1.45) -- (-1.3,-0.6) -- (0,-0.6) -- (0,-0.15)}
\sfvarc(-1.3,0.425){markC}
\sfrimtip(0,0.95)(240:212)\sfrimtip(0,0)(300:328)
\draw[sftip,rustB!65!black] (-1.413,1.05) -- (-1.413,0.95); \draw[sftip,rustB!65!black] (-1.187,-0.2) -- (-1.187,-0.1);
\node[right] at (0.58,0.95) {$a$}; \node[right] at (0.58,0) {$a^{-1}$};
\node[left] at (-1.46,1.0) {$b$}; \node[right] at (-1.15,-0.15) {$b^{-1}$};
\end{tikzpicture}
\caption{A torus with one hole that bounds $[a,b]=ab\,a\inv b\inv$, and its map to the rose. Following the arrows, the boundary reads $a$ along the top of the annulus, $b$ along the outer edge of the band, $a\inv$ along the bottom of the annulus, and $b\inv$ along the inner edge of the band. The preimage of the midpoint $\star$ of the loop $b$ is the arc across this band. The annulus also contains a band, over the loop $a$. If we cut both bands, one polygon is left; it is a square, with two corners at each band. So $\chi=1-2=-1$.}
\label{figure:torus}
\end{figure}
\section{The Kurosh bound: rank costs scl}\label{section:kurosh}

In this section we prove Theorem~\ref{main:kurosh}, assuming Theorem~\ref{main:isometry}. In short, the proof goes as follows. We ask $2(r-1)$ questions about a word that needs rank $r$, and each of them has a price. A surface for the word cannot pay for all of them, because a triangle pays for only one. Here is the statement again.

\begin{theorem}\label{theorem:two}
Let $w\ne1$ be an element of $[F,F]$. Then $\scl(w)\ge\frac12(\kappa(w)-1)$.
\end{theorem}
Louder and Wilton proved a related inequality (\cite{LW_negative}, Theorem~1.16). Let $S$ be a connected $\pi_1$-injective admissible surface for $w$, of degree $n$. Then their theorem gives $-\chi(S)\ge n+\kappa(w)-2$. For $n=1$ this is the same as our bound. In general Theorem~\ref{theorem:two} says more, namely $-\chi(S)\ge n(\kappa(w)-1)$.

We use only the following special case of the isometry theorem.
\begin{equation}\label{equation:I}
\text{\em If $K\le G$, $G$ is free, $1\ne u\in[K,K]$ and $\rank K=\kappa_G(u)$, then $\scl_K(u)=\scl_G(u)$.}
\end{equation}
Such a $K$ is compressed: a subgroup $L$ containing $K$ has $u\in[L,L]$, so $\rank L\ge\kappa_G(u)=\rank K$.

\subsection{Words on graphs}
A {\em loop} $W$ in a graph $\Gamma$ is a cyclic edge path without backtracking. It is {\em balanced} if it runs over each edge equally often in both
directions, i.e.\ if it lies in the commutator subgroup of $\pi_1(\Gamma)$. We may read each edge as a letter. This does not change scl: collapse a
maximal tree and see that $\pi_1(\Gamma)$ is a free factor of the free group on the edges. Write
$$s(W)=2\,\scl(W)=\min_S\frac{-\chi(S)}{d},$$
where $d$ is the degree of $S$, and $S$ runs over the admissible surfaces without closed components (no component is a disc, as $W^m\neq 1$). This normalization avoids factors of two; the claim is $s(W)\ge\kappa(W)-1$.

\subsection{The best counterexample}\label{subsection:best}
We argue by contradiction, and choose a counterexample that cannot be improved. Suppose the theorem fails for $w\in F$. Take $Q$ with $w\in[Q,Q]$ and $\rank Q=\kappa(w)=r$. The Kurosh rank depends on the group in which it is taken, but here it does not matter: $\kappa_F(w)\le\kappa_Q(w)\le\rank Q$, so both are equal to $r$. For a loop $W$ in a graph $\Gamma$ we write $\kappa(W)$ for its Kurosh rank in $\pi_1(\Gamma)$. By \eqref{equation:I} the scl of $w$ in $Q$ is the same
as in $F$. Represent $Q$ by its core graph $\Gamma$ (no vertices of valence one), forget the vertices of valence two, and let $W$ be the loop of $w$ in
$\Gamma$. It uses every edge; otherwise it lies in a connected proper subgraph, which has smaller rank, and is balanced there. So we have a pair $(\Gamma,W)$ with
$$(*)\quad
\begin{array}{l}\text{all valences are at least 3; $W$ is balanced and uses every edge; $\kappa(W)=\rank\Gamma=r\ge2$;}\\[2pt]
\text{$q:=s(W)/(r-1)<1$; \ and $W$ has length at most $M$,}\end{array}$$
where $M$ is the length of this first example. Think of $q$ as the {\em price per unit of rank}. There are only finitely many such pairs, since $W$
crosses each edge at least twice, so $\Gamma$ has at most $M/2$ edges. Among all of them choose one with
\begin{center}
$q$ smallest; then $r$ largest; then $W$ shortest; then $\Gamma$ with the most edges.
\end{center}
This pair $(\Gamma,W)$ is fixed until the end of the section.

\subsection{Telling passages apart costs more than $q$}
Let $x$ be an edge of $\Gamma$. {\em Marking} $x$ means: add an edge $x'$ parallel to $x$, and at some of the passages of $W$ over $x$, but not
all, use $x'$ instead. We get a loop $W'$ in a graph $\Gamma'$ of rank $r+1$, which goes to $W$ when $x'$ is laid back onto $x$. It is the same
loop with some extra information. The marking is balanced if $W'$ is, i.e.\ if the marked passages have total sign $0$.

\begin{lemma}\label{lemma:marking}
Let $W'$ be a balanced marking of $W$. Then $\kappa(W')=r+1$ and $s(W')>s(W)+q$.
\end{lemma}
\begin{proof}
Clearly $\kappa(W')\le r+1$. If $W'\in[Q',Q']$ then the image of $Q'$ in $\pi_1(\Gamma)$ carries $W$, so it has rank at least $r$, and so has $Q'$. Hence
$\kappa(W')$ is $r$ or $r+1$.

Suppose it is $r$, attained by $Q'$. The image $\bar Q'$ also has rank $r$, and since free groups of finite rank are Hopfian, $Q'\to \bar Q'$ is an
isomorphism. Both $Q'\le\pi_1(\Gamma')$ and $\bar Q'\le\pi_1(\Gamma)$ have the least possible rank for the word they carry. By
\eqref{equation:I}, used twice,
$$s_{\pi_1(\Gamma')}(W')=s_{Q'}(W')=s_{\bar Q'}(W)=s_{\pi_1(\Gamma)}(W).$$
Let $\Delta$ be the core graph of $Q'$, immersed in $\Gamma'$, without its vertices of valence two, and let $W''$ be the loop $W'$ in $\Delta$. As in
\S~\ref{subsection:best} it uses every edge. So $(\Delta,W'')$ satisfies $(*)$, with the same $q$ and $r$, and $W''$ is at most as long as $W$. By our choice
it is exactly as long. So each edge of $\Delta$ runs over just one edge of $\Gamma'$. But $W'$ uses all edges of $\Gamma'$. Hence $\Delta$ has at
least as many edges as $\Gamma'$, one more than $\Gamma$, contrary to the last choice.

So $\kappa(W')=r+1$. If $s(W')\ge r$, then $s(W')>qr$. Otherwise $(\Gamma',W')$ satisfies $(*)$. Then $s(W')/r\ge q$ since $q$ is smallest, and equality
is excluded since $r$ is largest. In both cases $s(W')>qr=q(r-1)+q=s(W)+q$.
\end{proof}

What this means: a marking that keeps the rank is a mere change of notation, and it would lead to a better way of writing the same word. For instance
$[a^2,b]=aab\,a\inv a\inv b\inv$ in $F(a,b)$, with the first $a$ and the last $a\inv$ marked, becomes $[a'a,b]$, which is shorter when written in $\langle a'a,b\rangle$. A marking that
raises the rank must pay the going price $q$, or it would be a better counterexample.

\subsection{Whitehead graphs}
By the last lemma every balanced marking has a price. To find many markings that one surface has to pay for at the same time, we look at the vertices of $\Gamma$, where $W$ turns from one edge to the next.
At a vertex $v$ of $\Gamma$, a {\em germ} is an end of an edge at $v$; a loop at $v$ has two germs there. A {\em turn} $h\to j$ of $W$ at $v$ arrives along the germ $h$ and leaves
along the germ $j$; here $h\ne j$, as $W$ does not backtrack. The {\em Whitehead graph} $L_v$ of $W$ at $v$ \cite{Whitehead} has the germs as vertices, and $h,j$ are joined if $h\to j$ or
$j\to h$ is a turn of $W$.
The use that we make of cut vertices in these graphs goes back to Whitehead. The splitting in Figure~\ref{figure:split} is the {\em unfolding} of Wilton (\cite{Wilton_surfaces}, Lemma~2.8). What is new here is that a marking has a price.

\begin{example}\label{example:turns}
Our running example is $W=[a,b][a,c]=ab\,a\inv b\inv ac\,a\inv c\inv$ on the rose with three petals. It has $\kappa=3$ (if a folded graph over this rose carries $W$ as a balanced loop, all its vertices must be the same) and $\scl=1$. So $q=1$: this is no counterexample, but as
close as can be. Let $a_-$ and $a_+$ be the germs where $a$ starts and ends. The eight turns are
$$a_+\to b_-,\quad b_+\to a_+,\quad a_-\to b_+,\quad b_-\to a_-,\quad a_+\to c_-,\quad c_+\to a_+,\quad a_-\to c_+,\quad c_-\to a_-.$$
So $L_v$ is the bipartite graph of Figure~\ref{figure:turns}: both germs of $a$ are joined to all the others.
\end{example}

\begin{figure}[htpb]
\begin{minipage}[t]{9.2cm}
\centering
\begin{tikzpicture}[x=.835cm,y=.92cm,line cap=round,line join=round]
\begin{scope}
  \foreach \ang/\col/\lab in {90/tealA/a,210/rustB/b,330/goldC/c}{
    \draw[line width=1.2pt,\col,postaction={decorate},decoration={markings,mark=at position .53 with {\arrow{Stealth[length=2.2mm,width=1.8mm]}}}]
      (0,0) .. controls +(\ang+48:2.5) and +(\ang-48:2.5) .. (0,0);
    \node[\col!80!black] at (\ang:1.86) {$\lab$};
    \node[\col!80!black,font=\scriptsize] at (\ang+42:1.15) {$\lab_-$};
    \node[\col!80!black,font=\scriptsize] at (\ang-42:1.15) {$\lab_+$};
  }
  \fill (0,0) circle (1.6pt);
  \node[font=\small] at (0,-1.9) {(a) the rose};
\end{scope}
\begin{scope}[shift={(5.75,0.1)}]
  \node[site] (am) at (-1.9,0) {}; \node[site] (ap) at (1.9,0) {};
  \foreach \y/\n/\col/\lab/\k/\s in {1.2/bm/rustB/b_-/2/.25,0.4/bp/rustB/b_+/3/.25,-0.4/cm/goldC/c_-/4/-.27,-1.2/cp/goldC/c_+/5/-.27}{
    \node[site] (\n) at (0,\y) {};
    \draw[black!70,line width=.8pt] (am) -- (\n) -- (ap);
    \node[\col!80!black,font=\small] at (0,\y+\s) {$\lab$};
    \node[circle,draw,inner sep=.8pt,font=\tiny] at (0.42,\y+\s) {\k};
  }
  \node[tealA!80!black,font=\small,left] at (am) {$a_-$\,};
  \node[tealA!80!black,font=\small,right] at (ap) {\,$a_+$};
  \node[circle,draw,inner sep=.8pt,font=\tiny] at (-2.2,0.38) {1};
  \node[circle,draw,inner sep=.8pt,font=\tiny] at (2.25,0.38) {6};
  \node[font=\small] at (0,-2.0) {(b) the Whitehead graph};
\end{scope}
\end{tikzpicture}
\caption{The rose with its six germs, and the Whitehead graph of $W=[a,b][a,c]$. In the order given by the circled numbers every germ except the first and the last has a neighbour before it and a neighbour after it.}
\label{figure:turns}
\end{minipage}\hfill
\begin{minipage}[t]{6.8cm}
\centering
\begin{tikzpicture}[x=.76cm,y=.95cm,line cap=round,line join=round]
\begin{scope}
  \draw[tealA,line width=1.2pt] (0,0) -- (0,1.5);
  \foreach \x in {-1.3,-0.75}{\draw[rustB,line width=1.2pt] (0,0) -- (\x,-1.05);}
  \foreach \x in {0.55,0.95,1.4}{\draw[goldC,line width=1.2pt] (0,0) -- (\x,-1.05);}
  \fill (0,0) circle (1.8pt); \node[right] at (0.08,0.12) {$v$};
  \node[tealA!80!black,font=\small,right] at (0.02,1.25) {$x$, germ $i$};
  \node[rustB!80!black,font=\small] at (-1.05,-1.35) {$S$};
  \node[goldC!80!black,font=\small] at (1.0,-1.35) {rest};
\end{scope}
\draw[-{Stealth[length=2.2mm]},black!60,line width=.7pt] (1.55,0) -- (2.35,0);
\begin{scope}[shift={(4.7,0)}]
  \draw[tealA,line width=1.2pt,densely dashed] (-0.7,0) .. controls (-0.7,0.8) and (-0.12,0.7) .. (-0.12,1.5);
  \draw[tealA,line width=1.2pt] (0.7,0) .. controls (0.7,0.8) and (0.12,0.7) .. (0.12,1.5);
  \foreach \x in {-1.3,-0.75}{\draw[rustB,line width=1.2pt] (-0.7,0) -- (\x-0.55,-1.05);}
  \foreach \x in {0.55,0.95,1.4}{\draw[goldC,line width=1.2pt] (0.7,0) -- (\x+0.5,-1.05);}
  \fill (-0.7,0) circle (1.8pt) (0.7,0) circle (1.8pt);
  \node[left] at (-0.75,0.1) {$v_1$}; \node[right] at (0.78,0.1) {$v_2$};
  \node[tealA!80!black,font=\small,left] at (-0.25,1.2) {$x'$};
  \node[tealA!80!black,font=\small,right] at (0.22,1.2) {$x$};
  \node[rustB!80!black,font=\small] at (-1.6,-1.35) {$S$};
  \node[goldC!80!black,font=\small] at (1.5,-1.35) {rest};
\end{scope}
\end{tikzpicture}
\caption{Splitting $v$ at a cut vertex $i$ of its Whitehead graph. There is one edge more and one vertex more, so the rank is the same.}
\label{figure:split}
\end{minipage}
\end{figure}

\begin{lemma}\label{lemma:cut}
Each $L_v$ is connected and has no cut vertex.
\end{lemma}
\begin{proof}
Suppose $L_v$ is disconnected. Split $v$ into two vertices along a union of components. No turn is destroyed, so $W$ lifts to the new graph,
and it is still balanced. The new graph is connected, since $W$ uses all edges, and has rank $r-1$. This contradicts $\kappa(W)=r$.

Suppose the germ $i$ of the edge $x$ is a cut vertex, and let $S$ be a nonempty proper union of components of $L_v-i$. Mark the passages of $x$ whose turn at $i$ has its
other germ in $S$. As $L_v$ is connected, $i$ has neighbours in $S$ and outside, so these are some passages but not all. Now split $v$ into $v_1$, with
the germs of $S$ and the germ $i'$ of $x'$, and $v_2$, with the other germs and $i$ (Figure~\ref{figure:split}). If the other end of $x$ is also at $v$, then both copies of it
go to the same side, according to whether it is in $S$ or not. No turn joins the two sides, by the choice of the marking, so $W'$
lifts to the split graph $\Gamma^*$.

$W'$ is balanced. In fact, a closed path enters $v_1$ as often as it leaves it. Add up the signed count of its passages at all germs at $v_1$. An edge other than
$x,x'$ contributes $0$; the other ends of $x$ and $x'$, if they are at $v_1$, contribute $0$ together; so the germ $i'$ contributes $0$ as well, i.e.\ $W'$ crosses $x'$
with total sign $0$. Now $\Gamma^*$ is connected and has one vertex and one edge more than $\Gamma$. So it has rank $r$, and $W'$ is balanced on it.
Hence $\kappa(W')\le r$, contrary to Lemma~\ref{lemma:marking}.
\end{proof}

So a cut vertex means that the graph could be opened up, and that it was chosen badly.

\begin{lemma}\label{lemma:order}
The germs at $v$ can be ordered so that every germ except the first and the last has a neighbour in $L_v$ before it, and another one after it.
\end{lemma}
(In graph theory this is called an $st$-ordering.)
\begin{proof}
$L_v$ has at least three vertices, is connected and has no cut vertex, so it contains a cycle. Order the germs of the cycle as they follow one another. While a component of the remaining
germs is left, it has two different neighbours $g<g'$ among the germs that are already ordered, since otherwise there would be a cut vertex. Join $g$ to $g'$ by a path through this component, and insert the interior of the
path, in its order, right after $g$. The new germs have neighbours on both sides, and nothing changes for the old ones.
\end{proof}

\subsection{$2(r-1)$ tests}
To bound the number of polygons with the help of an order is an idea of Duncan and Howie \cite{DH} and of Chen (\cite{Chen_gap}, \S~2), who remarks that for chains it seems difficult to find good orders. We use one order at each vertex.

Fix an order as in Lemma~\ref{lemma:order} at every vertex. For every vertex $v$ and every germ $i$ at $v$ that is neither first nor last, mark the edge $x$ with
germ $i$ at those passages whose turn at $i$ has its other germ {\em before} $i$. By Lemma~\ref{lemma:order} these are some passages, but not all. Call this marking the {\em test} $i$. If $k_v$ is the valence of $v$,
the number of tests is $\sum_v(k_v-2)=2|E|-2|V|=2(r-1)$.

Here is a convenient way to record a test. Orient $x$ away from the germ $i$, and write the new letter as $x'=zx$. This is a change of basis, so it does not affect
scl. A marked passage that leaves along $i$ now reads $zx$, and one that arrives along $i$ reads $x\inv z\inv$. So $W'$ is the word $W$ with $z^{b_i(h,j)}$ inserted
at each turn $h\to j$ at $v$, where
\begin{equation}\label{equation:b}
b_i(h,j)=\begin{cases}\ \ 1&\text{if $j=i$ and $h<i$,}\\ -1&\text{if $h=i$ and $j<i$,}\\ \ \ 0&\text{otherwise.}\end{cases}
\qquad\text{Note that}\quad b_i(j,h)=-b_i(h,j).
\end{equation}
Let $n_i$ be the sum of $b_i$ over all turns of $W$; it is the total sign of the marked passages.

\subsection{A polygon with $l$ corners pays at most $l-2$ for all tests together}\label{subsection:polygons}
Let $S$ be an extremal surface for $W$, of degree $d$. Put it in the usual form: rectangular bands, each of which joins two passages of $W$ over the same edge in opposite directions,
and discs $P$ that map to the vertices. Where a band ends at a vertex, one side of it leaves along a germ and the other side arrives along the same germ. So the boundary of
$P$, read along the turns, is a closed walk $h_1\to h_2\to\cdots\to h_l\to h_1$ of turns of $W$ at one vertex. We think of $P$ as a polygon with $l=l(P)$ corners, the corners are germs and the sides are turns (Figure~\ref{figure:squares}). There are no monogons, since $h\neq j$ for every turn $h\to j$. Each band has two ends, so with $B$ bands we have
$\sum_Pl(P)=2B$ and
\begin{equation}\label{equation:euler}
\sum_P(l(P)-2)=2B-2\,\#\{P\}=-2\chi(S)=2d\,s(W).
\end{equation}
Let $b_i(P)$ be the sum of $b_i$ over the sides of $P$ (and $0$ if $P$ lies at another vertex than $i$).

\begin{lemma}\label{lemma:polygon}
$\displaystyle\sum_i|b_i(P)|\le l(P)-2$ for every polygon $P$; the sum is over all tests.
\end{lemma}
\begin{proof}
For $l=2$ everything cancels, as $b_i$ is antisymmetric. Take $l=3$. If two of the germs are equal then again everything cancels. If they are different, let $i$ be the middle one in our
order. Only the test $i$ sees the triangle: of the two sides at $i$ exactly one goes to an earlier germ, so $b_i(P)=\pm1$. The first of the three germs sees nothing, and for the last one the two sides give $1-1=0$. For $l>3$ cut $P$ by diagonals from one corner into $l-2$ triangles. Use \eqref{equation:b} for the diagonals too; it makes sense
for any two germs. Each diagonal is used once in each direction, so its contributions cancel.
\end{proof}

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=.95cm,y=.95cm,line cap=round,line join=round]
\tikzset{turn/.style={line width=1.1pt,black!75,postaction={decorate},decoration={markings,mark=at position .56 with {\arrow{Stealth[length=2.1mm,width=1.7mm]}}}}}
\foreach \k/\cr/\R/\cl/\Lt/\nm in {0/rustB/b/rustB/b/P_1,1/goldC/c/goldC/c/P_2,2/rustB/b/goldC/c/P_3,3/goldC/c/rustB/b/P_4}{
\begin{scope}[shift={(3.95*\k,0)}]
  \fill[black!5] (0,1.2) -- (1.2,0) -- (0,-1.2) -- (-1.2,0) -- cycle;
  \draw[turn] (0,1.2) -- (1.2,0); \draw[turn] (1.2,0) -- (0,-1.2);
  \draw[turn] (0,-1.2) -- (-1.2,0); \draw[turn] (-1.2,0) -- (0,1.2);
  \draw[black!55,densely dashed] (0,1.2) -- (0,-1.2);
  \fill[tealA] (0,1.2) circle (2.2pt) (0,-1.2) circle (2.2pt); \fill[\cr] (1.2,0) circle (2.2pt); \fill[\cl] (-1.2,0) circle (2.2pt);
  \node[tealA!80!black,above,font=\small] at (0,1.22) {$a_+$}; \node[tealA!80!black,below,font=\small] at (0,-1.24) {$a_-$};
  \node[\cr!80!black,font=\small] at (1.52,0) {$\R_-$}; \node[\cl!80!black,font=\small] at (-1.52,0) {$\Lt_+$};
  \node[font=\scriptsize] at (0.88,-0.75) {$-1$}; \node[font=\scriptsize] at (-0.92,-0.75) {$+1$};
  \node[font=\small] at (-1.05,1.0) {$\nm$};
\end{scope}}
\end{tikzpicture}
\caption{The four polygons $P_1,\dots,P_4$ of an extremal surface for $W=[a,b][a,c]$, of degree two. Each of the eight turns occurs twice, and $-\chi=8-4=4=2\,s(W)$. The dashed diagonal cuts each square into two triangles, and each
triangle pays for one test, that of its middle germ: the numbers are the values of $b_i$.}
\label{figure:squares}
\end{figure}

\begin{example}\label{example:squares}
Use the order $a_-<b_-<b_+<c_-<c_+<a_+$ of Figure~\ref{figure:turns}. There are $4=2(3-1)$ tests, one for each germ of $b$ and $c$. The test $b_-$ marks the passages
of $b$ whose turn at $b_-$ goes to $a_-$. This is the single passage $b\inv$. So the test replaces $b\inv$ by a new letter, with $n_i=-1$; it is not balanced. The other three tests are
similar. Every closed walk of turns alternates between $a_+$, a germ $b_-$ or $c_-$, $a_-$ and a germ $b_+$ or $c_+$. So $l(P)$ is a multiple of $4$, and
$l(P)-2\ge l(P)/2$, which proves $s(W)\ge2$. The four squares of Figure~\ref{figure:squares} attain this. Each square pays $1$ for two of the tests, exactly $l-2$. In total they pay
$8$, which is $2$ for each test, i.e.\ exactly $1$ per degree.
\end{example}

\subsection{What a test costs}\label{subsection:cost}
Put $c_i=\frac1d\sum_P|b_i(P)|$. The sum of $b_i(P)$ over all $P$, with signs, is $d\,n_i$, since each turn of $W$ occurs $d$ times.

{\em If the test $i$ is not balanced,} then $n_i$ is a nonzero integer and $c_i\ge|n_i|\ge1>q$.

{\em If it is balanced,} then
\begin{equation}\label{equation:cost}
s(W')\le s(W)+c_i ,
\end{equation}
and so $c_i>q$ by Lemma~\ref{lemma:marking}. To prove \eqref{equation:cost} we change $S$ into a surface for $W'$. Keep the bands and write the powers of $z$ on the sides of the polygons. The boundary of $P$ now reads $z^p$ with
$p=b_i(P)$. If $p\ne0$, replace $P$ by a sphere with $|p|+1$ holes. Its outer boundary is $\partial P$, and each of the other $|p|$ boundary circles reads $z^{\mp1}$, with the
sign opposite to $p$. The exponents on the boundary add up to $0$, so the map extends over this planar surface, into the circle of $z$. This lowers $\chi$ by $|p|$. As $\sum_Pb_i(P)=d\,n_i=0$, there
are as many circles $z$ as $z\inv$. Join them in pairs by annuli, which cost nothing (Figure~\ref{figure:tube}). The outer boundary runs $d$ times around $W'$, still
positively. No component is closed, since each has outer boundary, or a disc, since $W'$ goes to $W\neq1$. This proves \eqref{equation:cost}.

\begin{example}\label{example:tube}
The tests of Example~\ref{example:squares} are not balanced, so here is another marking, to see \eqref{equation:cost} at work. Mark the first $a$ and the second $a\inv$. This gives
$W'=a'b\,a\inv b\inv a\,c\,a'^{-1}c\inv$. At the germ $a_+$ these are the passages that turn to $b_-$ or $c_+$, so $z\inv$ is inserted at $a_+\to b_-$, and $z$ at $c_+\to a_+$. Now $P_1$ reads $z\inv$ and $P_2$ reads $z$,
while on $P_3$ both occur and on $P_4$ neither. Hence $-\chi$ goes up from $4$ to $6$, and $s(W')\le3$. In fact each letter of $W'$ occurs once with each sign, so there is only one way to pair them. This gives a surface of genus two with one boundary circle, whose group is all of $F(a,a',b,c)$. So $W'$ is $[a_1,b_1][a_2,b_2]$ in other letters, $\kappa(W')=4$ and $s(W')=3$.
\end{example}

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=.95cm,y=.95cm,line cap=round,line join=round]
\tikzset{turn/.style={line width=1.1pt,black!75,postaction={decorate},decoration={markings,mark=at position .56 with {\arrow{Stealth[length=2.1mm,width=1.7mm]}}}}}
\foreach \xo/\cr/\R/\nm/\s in {0/rustB/b/P_1/-1,5.6/goldC/c/P_2/1}{
\begin{scope}[shift={(\xo,0)}]
  \fill[black!5] (0,1.4) -- (1.4,0) -- (0,-1.4) -- (-1.4,0) -- cycle;
  \draw[turn] (0,1.4) -- (1.4,0); \draw[turn] (1.4,0) -- (0,-1.4); \draw[turn] (0,-1.4) -- (-1.4,0); \draw[turn] (-1.4,0) -- (0,1.4);
  \fill[tealA] (0,1.4) circle (2.2pt) (0,-1.4) circle (2.2pt); \fill[\cr] (1.4,0) circle (2.2pt) (-1.4,0) circle (2.2pt);
  \node[tealA!80!black,above,font=\small] at (0,1.42) {$a_+$}; \node[tealA!80!black,below,font=\small] at (0,-1.44) {$a_-$};
  \node[\cr!80!black,font=\small] at (1.7,0) {$\R_-$}; \node[\cr!80!black,font=\small] at (-1.7,0) {$\R_+$};
  \node[font=\small] at (\s*1.2,-0.95) {$\nm$};
\end{scope}}
\draw[line cap=butt,line width=13pt,tealA!75!black] (0.05,0.1) .. controls (1.2,-2.6) and (4.4,-2.6) .. (5.55,0.1);
\draw[line cap=butt,line width=11.6pt,tealA!16] (0.05,0.1) .. controls (1.2,-2.6) and (4.4,-2.6) .. (5.55,0.1);
\filldraw[fill=white,draw=tealA!75!black,line width=.7pt,rotate around={23:(0.05,0.1)}] (0.05,0.1) ellipse (0.24 and 0.1);
\filldraw[fill=white,draw=tealA!75!black,line width=.7pt,rotate around={-23:(5.55,0.1)}] (5.55,0.1) ellipse (0.24 and 0.1);
\node[font=\small] at (1.0,0.95) {$z^{-1}$};
\node[font=\small] at (4.65,0.95) {$z$};
\node[font=\small] at (0.02,0.42) {$z$}; \node[font=\small] at (5.65,0.42) {$z^{-1}$};
\end{tikzpicture}
\caption{The balanced marking of Example~\ref{example:tube}. The boundaries of $P_1$ and $P_2$ now read $z^{-1}$ and $z$. Each gets one hole, and a tube joins the two holes. This raises $-\chi$ by $2$, the sum of the $|b(P)|$.}
\label{figure:tube}
\end{figure}

\subsection{The end}
Every one of the $2(r-1)>0$ tests has $c_i>q$. By Lemma~\ref{lemma:polygon} and \eqref{equation:euler},
$$2(r-1)\,q<\sum_ic_i\le\frac1d\sum_P(l(P)-2)=2\,s(W)=2(r-1)\,q .$$
This is a contradiction, and Theorem~\ref{theorem:two} is proved. \qed
\section{Compressed subgroups: a stronger statement}\label{section:strong}

This section and the next three prove Theorem~\ref{main:isometry}:

\begin{theorem}\label{theorem:one}
Let $K$ be a compressed subgroup of a free group $F$. Then $\scl_K(C)=\scl_F(C)$ for every chain $C$ that is a boundary in $K$.
\end{theorem}

The heart of the proof is one count, Lemma~\ref{lemma:count}. It is the only place where it matters that $K$ is compressed.

From now on $F$ has finite rank, with a fixed basis, and we think of $F$ as the fundamental group of the {\em rose} with one petal for each letter. We call a tuple of elements of a free group a {\em partial basis} if all its entries
together are part of one free basis.

If $K$ were a free factor we could retract $F$ to $K$. In general we cannot, but we shall find a finite cover of the rose in which $K$ looks almost like a free factor. Take a
finite cover of degree $d$. An element $k\in F$ has $d$ lifts, one path from each vertex, and we read each lift as a word in the {\em edges} of the cover.

\begin{theorem}\label{theorem:strong}
Let $K\le F$ be compressed, with basis $k_1,\dots,k_r$, and let $\epsilon>0$. Then there is a finite connected cover of the rose, of some degree $d$, with the following property.
For each $i$ one can keep at least $(1-\epsilon)d$ of the $d$ lifts of $k_i$, so that all the kept lifts together form a partial basis of the free group on the edges of the cover.
\end{theorem}
What this means: read in the cover, almost all lifts of the $k_i$ behave like independent letters.

\begin{example}
Let $K=\langle a^2\rangle\le\langle a\rangle$. The cover of degree $d$ is a circle with edges $y_0,\dots,y_{d-1}$, and the lifts of $a^2$ are $y_0y_1,\ y_1y_2,\ \dots,\ y_{d-1}y_0$. They are not a partial
basis: their determinant in homology is $0$ or $2$. But omit the last one, where the circle closes up. The other $d-1$ lifts and $y_0$ are a basis, since we can solve for $y_1,y_2,\dots$ in turn.
\end{example}

\begin{example}
Let $K=\langle ab,ba\rangle\le F(a,b)$. Take the cover with vertices $0,\dots,H-1$ in which $a$ leads from $i$ to $i+1$, in a circle, and $b$ is a loop at each vertex. Write $a_i$ and $b_i$ for the edges that start at $i$. The lifts of $ab$ and $ba$ are $a_ib_{i+1}$ and $b_ia_i$. Start with the letter $b_0$. Then $b_0a_0$ can be exchanged for $a_0$, $a_0b_1$ for $b_1$, $b_1a_1$ for $a_1$, and so on. So all lifts except one, $a_{H-1}b_0$, are part of a basis.
\end{example}

\begin{example}[the running example]\label{example:grid}
Let $K=\langle k_1,k_2\rangle\le F(a,b)$ with $k_1=ab^2a\inv$ and $k_2=aba\inv b\inv$. It has rank two, so it is compressed. The cover is a grid on a torus: the vertices are $(p,i)$ with $p\in\Z/P$, $P\ge3$,
$i\in\Z/H$, the letter $b$ moves $p$ to $p+1$, and $a$ raises the {\em level} $i$ by one. Write $a_{p,i}$ and $b_{p,i}$ for the edges that start at $(p,i)$. The lifts of $k_2$ and $k_1$ at $(p,i)$ are the ``square'' and the ``staple''
of Figure~\ref{figure:grid},
$$S_{p,i}=a_{p,i}\,b_{p,i+1}\,a_{p+1,i}\inv\,b_{p,i}\inv,\qquad D_{p,i}=a_{p,i}\,b_{p,i+1}\,b_{p+1,i+1}\,a_{p+2,i}\inv .$$
Go down through the levels $i=H-2,\dots,0$, and suppose that the edges $b_{\cdot,i+1}$ are already known. Choose $a_{0,i}$ and $a_{1,i}$ freely. Then the staples $D_{0,i},\dots,D_{P-3,i}$ determine $a_{2,i},\dots,a_{P-1,i}$ in turn, and the
squares $S_{0,i},\dots,S_{P-1,i}$ determine $b_{0,i},\dots,b_{P-1,i}$. Each word is exchanged for a letter that occurs in it once and did not occur in the earlier words. So all these squares and staples form a partial basis. We have lost only $1/H$ of the squares and at most $1/H+2/P$ of the
staples.
\end{example}

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\begin{scope}[shift={(0,0.7)}]
  \node[site] (u0) at (0,0) {}; \node[site] (v0) at (1.9,0) {}; \node[site] (u1) at (0,1.7) {}; \node[site] (v1) at (1.9,1.7) {};
  \draw[aedge] (u0) -- (u1); \draw[aedge] (v0) -- (v1); \draw[bedge] (u0) -- node[below] {$e$} (v0);
  \draw[bedge] (u1) to[out=-22,in=202] node[below=-1pt] {$e'$} (v1); \draw[bedge] (v1) to[out=135,in=45] node[above] {$e''$} (u1);
  \node[left] at (u0) {$u^0$}; \node[left] at (u1) {$u^1$}; \node[right] at (v0) {$v^0$}; \node[right] at (v1) {$v^1$};
  \node[font=\small] at (0.95,-1.55) {(a) the graph $X$ of $K$};
\end{scope}
\begin{scope}[shift={(5.2,0)}]
  \fill[black!8] (3,1) rectangle (5,2);
  \fill[black!8] (1,0) rectangle (2,1);
  \foreach \i in {0,...,3}{ \draw[rustB!45,line width=.7pt] (0,\i) -- (6,\i); \draw[rustB!45,line width=.7pt,densely dotted] (6,\i) -- (6.55,\i) (-0.55,\i) -- (0,\i);}
  \foreach \p in {0,...,6}{ \draw[tealA!45,line width=.7pt] (\p,0) -- (\p,3); \draw[tealA!45,line width=.7pt,densely dotted] (\p,3) -- (\p,3.45) (\p,-0.45) -- (\p,0);}
  \foreach \i in {0,...,3}\foreach \p in {0,...,6}{\fill (\p,\i) circle (1.1pt);}
  \draw[aedge] (1,0) -- (1,1); \draw[bedge] (1,1) -- (2,1); \draw[aedge] (2,0) -- (2,1); \draw[bedge,line width=2.6pt] (1,0) -- (2,0);
  \node[font=\small] at (1.5,0.5) {$S_{1,0}$};
  \draw[aedge] (3,1) -- (3,2); \draw[bedge] (3,2) -- (4,2); \draw[bedge] (4,2) -- (5,2); \draw[aedge,line width=2.6pt] (5,1) -- (5,2);
  \node[font=\small] at (4,1.5) [fill=black!8,inner sep=1pt] {$D_{3,1}$};
  \foreach \i in {0,...,3}{\node[font=\scriptsize,black!70,anchor=east] at (-0.6,\i) {$\i$};}
  \node[font=\scriptsize,black!70,rotate=90] at (-1.25,1.5) {level $i$};
  \node[font=\small] at (3,-0.85) {(b) the grid, $H=4$};
\end{scope}
\end{tikzpicture}
\caption{The running example $K=\langle ab^2a\inv,\,aba\inv b\inv\rangle$; teal edges read $a$, orange edges read $b$; in (b) these are the vertical and the horizontal edges. (a) Closed paths from $u^0$ read the elements of $K$. (b) The square is a lift of $aba\inv b\inv$, and the staple a lift of $ab^2a\inv$. The thick edge
is the letter for which the lift is exchanged.}
\label{figure:grid}
\end{figure}

{\bf Compression is necessary.} Suppose $K\le L$ with $\rank L<\rank K=r$. Each lift of $k_i$ is a product of lifts of basis elements of $L$, so all $rd$ lifts lie in a subgroup generated by $d\,\rank L$ elements. A partial basis in it has at most $d\,\rank L\le(r-1)d$ entries, so for some $i$ at least $d/r$ of
the lifts of $k_i$ must be dropped, in every cover. For $K=\langle b,a^2,aba\inv\rangle$ in $F(a,b)$ one can keep at most $2d$ of the $3d$ lifts. So the property in Theorem~\ref{theorem:strong} {\em characterizes} compressed subgroups, and any proof has to use the hypothesis. There is a linear counterpart. Compressed subgroups are the same as $L^2$-independent ones (\cite{Jaikin}, Corollary~1.2), and this says, roughly, that in suitable finite covers almost all lifts are linearly independent after abelianization.

\subsection{Theorem \ref{theorem:strong} implies Theorem \ref{theorem:one}}\label{subsection:surgery}
A surface for a chain in $F$ will be pulled back to the cover, and then pushed into $K$ by a map that is right on almost all of its boundary. The rest is repaired by surgery.

By scaling and continuity it is enough to treat an integral boundary $C=\sum W_j$ in $K$, where each $W_j$ is a reduced word in the $k_i^{\pm1}$. Since $\scl_F\le\scl_K$ is clear, let $S$ be an admissible surface for $C$ {\em in $F$}, of some degree $n$. (Here $d$ is the degree of the cover.) We may assume that its boundary runs literally along the paths
$k_i^{\pm1}$. Take the cover of Theorem~\ref{theorem:strong} and pull $S$ back to it. We get a surface $\tilde S$ with $-\chi^-(\tilde S)=-d\,\chi^-(S)$, whose boundary consists of $dn$ {\em laps} around each $W_j$. Extend the kept lifts to a basis of the free group on the edges, and let $\phi$ be the homomorphism from
this group to $K$ that sends each kept lift of $k_i$ to $k_i$, and the other basis elements to $1$. This turns $\tilde S$ into a surface over $K$.

A lap is {\em good} if it uses only kept lifts; then it reads $W_j$ in $K$, as it should. Otherwise it is {\em bad}. The number $B$ of bad laps satisfies
$$B\le\epsilon\,dn\sum_j|W_j|,$$
because over each occurrence of a letter $k_i^{\pm1}$ in the boundary of $S$ there are $d$ lifts, each once. The key point is this.
\begin{equation}\label{equation:sameoften}
\text{\em Every omitted lift of $k_i$ is used equally often in both directions, always by bad laps.}
\end{equation}
In fact, it is used once for each occurrence of $k_i$ in the boundary of $S$, and once backwards for each $k_i\inv$, and $C$ is a boundary {\em in} $K$.

Now do surgery on $\tilde S$, over $K$, in three steps (Figure~\ref{figure:surgery}).

{\em (1) Cut the bad laps off, and cut them into single letters.} Consider a boundary circle that contains bad laps. Its cyclic word is a product of $m$ pieces: the letters of its bad laps, and the maximal runs of good laps. Glue a sphere with $m+1$ holes to it, at a cost of $m-1$. There are at most as many
runs as bad laps, so the total cost is at most $\sum_{\text{bad}}(|W_j|+1)$. The boundary now consists of good runs, which are positive powers of the $W_j$, and circles for single letters.

{\em (2) Replace the wrong letters.} The circles of kept lifts are correct. Those of an omitted lift of $k_i$ read some fixed element $g\in K$, perhaps the wrong one, or its
inverse, equally often by \eqref{equation:sameoften}. Glue them in pairs by annuli. Add as many new annuli with boundary $k_i$ and $k_i\inv$.

{\em (3) Put the laps together again.} Now we have the right letters for all the bad laps. We join them by spheres with $|W_j|+1$ holes, at a cost of $\sum_{\text{bad}}(|W_j|-1)$. Drop closed components.

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\tikzset{ed/.style={line width=.8pt,black!75}, nw/.style={ed,densely dashed}}
\def\cc#1#2#3#4{\draw[line width=1.2pt,#4] (#1,#2) ellipse[x radius=#3,y radius=.1];}
\fill[black!7] (.1,-.7) -- (.1,0) arc[start angle=180,end angle=360,x radius=2.4,y radius=.16] -- (4.9,-.7) -- cycle;
\fill[black!3] (2.5,0) ellipse[x radius=2.4,y radius=.16];
\draw[ed] (.1,-.7) -- (.1,0) (4.9,-.7) -- (4.9,0);
\draw[line width=1.2pt,black] (2.5,0) ellipse[x radius=2.4,y radius=.16];
\node[font=\small] at (2.5,-.45) {$W\cdot W\cdot k_1g$};
\node[font=\small,left] at (0,-.45) {$\tilde S$};
\draw[nw] (.1,0) .. controls (.1,.6) and (-.3,.7) .. (-.3,1.2);
\draw[nw] (.7,1.2) .. controls (.7,.65) and (2.85,.65) .. (2.85,1.2);
\draw[nw] (3.55,1.2) .. controls (3.55,.8) and (4.45,.8) .. (4.45,1.2);
\draw[nw] (5.15,1.2) .. controls (5.15,.7) and (4.9,.6) .. (4.9,0);
\cc{.2}{1.2}{.5}{tealA} \cc{3.2}{1.2}{.35}{tealA} \cc{4.8}{1.2}{.35}{rustB}
\node[font=\small] at (.2,1.52) {$W^2$};
\draw[ed] (2.85,1.2) -- (2.85,2.6) (3.55,1.2) -- (3.55,2.6); \cc{3.2}{2.6}{.35}{tealA}
\node[font=\small] at (3.2,1.85) {$k_1$};
\draw[ed] (.65,2.6) .. controls (.65,1.3) and (2.45,1.3) .. (2.45,2.6);
\draw[ed] (1.35,2.6) .. controls (1.35,2.2) and (1.75,2.2) .. (1.75,2.6);
\cc{2.1}{2.6}{.35}{tealA} \cc{1.0}{2.6}{.35}{tealA}
\node[font=\small,left] at (.65,2.5) {$k_2^{-1}$}; \node[font=\small] at (2.12,2.27) {$k_2$};
\draw[-{Stealth[length=2mm]},black!55,line width=.6pt] (.85,2.85) -- (.35,3.3);
\node[font=\scriptsize] at (.1,3.5) {to another bad lap};
\draw[nw] (1.75,2.6) .. controls (1.75,3.1) and (2.15,3.1) .. (2.15,3.7);
\draw[nw] (3.55,2.6) .. controls (3.55,3.1) and (3.15,3.1) .. (3.15,3.7);
\draw[nw] (2.45,2.6) .. controls (2.45,2.95) and (2.85,2.95) .. (2.85,2.6);
\cc{2.65}{3.7}{.5}{tealA} \node[font=\small,right] at (3.2,3.7) {$W=k_1k_2$};
\draw[ed] (4.45,1.2) .. controls (4.45,3.0) and (7.45,3.0) .. (7.45,1.2);
\draw[ed] (5.15,1.2) .. controls (5.15,2.0) and (6.75,2.0) .. (6.75,1.2);
\cc{7.1}{1.2}{.35}{rustB}
\node[font=\small] at (4.82,1.55) {$g$}; \node[font=\small,right] at (7.5,1.3) {$g^{-1}$};
\draw[nw] (6.75,1.2) -- (6.75,.7) (7.45,1.2) -- (7.45,.7);
\node[font=\scriptsize] at (7.1,.45) {from another bad lap};
\node[font=\small,anchor=west] at (9.0,.55) {(1) cut the bad lap off, into letters};
\node[font=\small,anchor=west] at (9.0,1.95) {(2) replace the wrong letter};
\node[font=\small,anchor=west] at (9.0,3.15) {(3) put the lap together again};
\end{tikzpicture}
\caption{Surgery on a boundary circle with two good laps and one bad lap over $W=k_1k_2$. In the bad lap a lift of $k_2$ was omitted, and reads $g$ instead. Dashed: spheres with holes. Their cost is counted. Solid: annuli, which cost nothing. The circle $g$ is glued to a circle $g\inv$ of another bad lap. In exchange both laps get the right letter from a new annulus with boundary $k_2$ and $k_2\inv$.}
\label{figure:surgery}
\end{figure}

The new surface is admissible for $C$ in $K$, of degree $dn$, and gluing along circles never increases $-\chi^-$ by more than the $-\chi^-$ of the added pieces. So
$$\scl_K(C)\le\frac{-d\chi^-(S)+2B\max_j|W_j|}{2dn}\le\frac{-\chi^-(S)}{2n}+\epsilon\,\sum_j|W_j|\cdot\max_j|W_j|.$$
Let $\epsilon\to0$, and then take the infimum over $S$. \qed

Note that nothing is known about $g$, which may be a very long word in $K$; and nothing need be known.

\section{Compressed subgroups: rows}\label{section:rows}

It remains to prove Theorem~\ref{theorem:strong}. We translate it into a statement about graphs, the Main Lemma below, which can be proved by induction. We shall use four simple facts about partial bases.
\begin{enumerate}
\item[(P0)] If an entry of a partial basis is multiplied, on either side, by an element of the subgroup generated by the other entries, the result is a partial basis.
\item[(P1)] If a partial basis of a free group lies in a subgroup $L$, then it is a partial basis of $L$. (Represent $L$ by a cover of a rose in which the entries are petals. They are loops at the base vertex, so they survive when a maximal tree is collapsed.)
\item[(P2)] {\em All lifts of a partial basis form a partial basis.} Precisely: let $(g_j)$ be a partial basis of the free group on letters $x_1,\dots,x_m$, and let each letter act by a permutation on a finite set of {\em sheets}. Read each $g_j$ starting from each sheet $p$, in the letters $x_{p,i}$, where $x_{p,i}$ stands for
$x_i$ read from the sheet $p$. (Backwards, from the end sheet of $x_{p,i}$, one reads $x_{p,i}\inv$.) All these words, for all $j$ and $p$, form a partial basis. (Extend to a basis. Then the $g_j$ are words in the $x_i$ and conversely; lift both substitutions; they are still inverse to each other.) In particular this holds for lifts of paths to a finite cover of a graph: number the sheets over each vertex.
\item[(P3)] If $(g_j)$ is a partial basis of the free group on $x_1,\dots,x_m$, and the $x_i$ are replaced by a partial basis $(h_i)$ of another free group, then the resulting words form a partial basis; and they still do together with any $t_1,t_2,\dots$ for which $(h_i)\cup(t_k)$ is a partial basis.
\end{enumerate}

Let $f:X\to Y$ be a map of finite graphs. Orient the edges of $Y$, and those of $X$ accordingly. Take a finite cover $\tilde Y$ of $Y$, and write $pb$ for the sheet at the end of the lift of the edge $b$ that starts in the sheet $p$. We use independent letters $y_{p,b}$ for the edges of $\tilde Y$, and $c_{p,x}$ for each vertex $x$ of $X$ and each sheet $p$ over
$f(x)$. Think of $c_{p,x}$ as a hair attached to $\tilde Y$. The {\em row} of an edge $e$ of $X$ from $x$ to $x'$, over $b$, at the sheet $p$, is
\begin{equation}\label{equation:row}
\rho_{p,e}=c_{p,x}\inv\;y_{p,b}\;c_{pb,x'}.
\end{equation}
So it is the lift of $e$, with its ends pulled away from the other lifts to the tips of the hairs (Figure~\ref{figure:rows}).

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\coordinate (L) at (0,0); \coordinate (R) at (4.4,0);
\draw[bedge,line width=1.8pt] (L) -- node[below=3pt] {$y_{p,b}$} (R);
\fill (L) circle (2pt) (R) circle (2pt);
\node[font=\small,anchor=north west] at (0.02,-0.08) {sheet $p$}; \node[font=\small,anchor=north east] at (4.38,-0.08) {sheet $pb$};
\foreach \y/\n/\lab in {1.2/a/u^0,0.4/b/v^0,-0.4/c/u^1,-1.2/d/v^1}{
  \draw[black!55,line width=.7pt] (L) -- (-1.7,\y); \draw[black!55,line width=.7pt] (R) -- (6.1,\y);
  \fill (-1.7,\y) circle (1.2pt) (6.1,\y) circle (1.2pt);
  \node[left,font=\small] at (-1.72,\y) {$\lab$}; \node[right,font=\small] at (6.12,\y) {$\lab$};}
\node[font=\scriptsize,black!75] at (-0.55,-0.85) {$c_{p,v^1}$};
\node[font=\scriptsize,black!75] at (5.05,-0.85) {$c_{pb,v^1}$};
\draw[goldC!90!black,line width=1.3pt,rounded corners=5pt,-{Stealth[length=2.2mm]}] (-1.6,1.3) -- (0.08,0.14) -- (4.35,0.14) -- (6.0,0.53);
\node[goldC!70!black,font=\small] at (2.2,0.4) {row of $e$ at $p$};
\end{tikzpicture}
\caption{Two sheets of a cover of the rose, joined by an edge over $b$, with the hairs for the graph $X$ of Figure~\ref{figure:grid}. The row of $e$ goes from the tip $u^0$ to the tip $v^0$. The edges $e'$ and $e''$ have rows over the same edge, but between other tips.}
\label{figure:rows}
\end{figure}

\begin{mainlemma}
Let $X$ and $Y$ be connected, and let $f:X\to Y$ be injective on $\pi_1$, with compressed image. Then for every $\delta>0$ there is a finite connected cover of $Y$ in which one can keep all but a proportion $\delta$ of the rows of each edge of $X$, so that all kept rows together form a partial basis.
\end{mainlemma}

What this means: over a suitable cover the edges of $X$, read in almost all sheets, are independent of each other. We say for short that {\em almost all rows form a partial basis}. By (P2) this remains true in every further finite cover, with the same $\delta$; the hairs do not change sheets. If we find it in a disconnected cover, we can pass to a component, by (P1). For one of the components the sum of the lost proportions, over all edges of $X$, is at most the average; so it is enough to start with a smaller $\delta$.

\begin{proof}[The Main Lemma implies Theorem~\ref{theorem:strong}]
Let $X$ be the union of based loops for $k_1,\dots,k_r$, folded, with base vertex $o$, and let $Y$ be the rose. The loops $k_i$ are a partial basis of the free group on the edges of $X$ (collapse a maximal tree; then change the basis of $\pi_1(X)$). By (P2), so are all their lifts, as words in letters $\rho_{p,e}$. Drop the lifts that use a row which is not kept. This is at most a proportion
$|k_i|\delta$, and the others are a partial basis in the kept letters by (P1). Now replace the $\rho_{p,e}$ by the actual rows \eqref{equation:row}, using (P3). The hairs cancel except at the ends, so the lift of $k_i$ at $p$ becomes $c_{p,o}\inv(\cdots)c_{p',o}$, where the dots are the lift read in the edges $y$. Change the basis: replace $y_{p,b}$ by
$c_{p,o}\inv\,y_{p,b}\,c_{pb,o}$, and keep the $c$'s. In the new letters our word is just the lift of $k_i$, read in the edges of the cover. By (P1) we can forget the $c$'s.
\end{proof}

\subsection{Reductions}\label{subsection:reductions}
{\bf Folding.} Suppose two edges $e_1,e_2$ of $X$ over the same edge $b$ start at the same vertex. They end at different vertices $x_1\ne x_2$, as $f$ is injective on $\pi_1$. Fold them together to get $X'$. This is a homotopy equivalence, so $X'\to Y$ satisfies the hypotheses as well. {\em If the Main Lemma holds for $X'$, it holds for $X$.} In fact, use the letters of $X'$, with $c_{p,x_1}$ for the common end, and put
$c_{p,x_2}=c_{p,x_1}t_p$ with new letters $t_p$. The kept rows of $X'$ together with all $t_p$ are a partial basis. The rows of $X$, except those of $e_2$, are obtained from those of $X'$ by multiplication with letters $t_p^{\pm1}$. For $e_2$ we have $\rho_{p,e_2}=\rho_{p,e_1}t_{pb}$. So for each kept row $\rho_{p,e_1}$ we can replace the entry $t_{pb}$ by $\rho_{p,e_2}$, and we drop the other $t$'s. If the two edges
have a common end instead of a common start, reverse the orientation of $b$; this replaces rows by their inverses.

After finitely many folds $X\to Y$ is an {\em immersion}, i.e.\ injective on the edges at each vertex.

{\bf The image.} We may assume that $f$ is onto. In fact, let $Y_0\subset Y$ be the image of $X$. A subgroup of $\pi_1(Y_0)$ that contains the image of $\pi_1(X)$ is also a subgroup of $\pi_1(Y)$, so $X\to Y_0$ satisfies the hypotheses as well. A connected cover of $Y_0$ of degree $d$ extends to a connected cover of $Y$: put $d$ sheets over each missing vertex, and join the sheets over each missing edge by any bijection. The rows of $X$ do not use the new edges; these just give spare letters.

{\bf Collapsing.} Suppose that $X\to Y$ is an immersion and is {\em onto} (vertices and edges). Let $T$ be a maximal tree of $Y$. Its preimage in $X$ is a forest, as an immersion to a tree is injective on each component. Collapse both. {\em If the Main Lemma holds for the new map $X'\to Y'$, it holds for $X\to Y$.} Take the good cover of $Y'$ and put back a copy of $T$ at every vertex; so the sheets are numbered by the lifts of $T$. Let $T_{p,z}$ be the path in the
sheet $p$ of the tree from its root to the vertex $z$. Change the basis: keep the letters of $T$, and put
$$\hat y_{p,b}=T_{p,z}\,y_{p,b}\,T_{pb,z'}\inv\ \ (b\text{ from }z\text{ to }z'),\qquad \hat c_{p,x}=T_{p,f(x)}\,c_{p,x}.$$
Then a row over an edge outside $T$ looks as before, $\hat c_{p,x}\inv\hat y_{p,b}\hat c_{pb,x'}$, while the row of an edge in the forest is a {\em difference} $\hat c_{p,x}\inv\hat c_{p,x'}$. In each component of the forest, at each sheet, take the letter $\hat c$ of one vertex and all these differences, instead of all the letters $\hat c$. This is a change of
basis. The chosen letters are the hairs for $X'$, and all other $\hat c$ are obtained from them by multiplication with products of differences. So the rows of $X'$ together with the differences give the rows of $X$, by (P0).

After this, $Y'$ is a rose. We may fold again. As each edge of $T$ is hit, $X'$ has at most
\begin{equation}\label{equation:vertices}
|V(X)|-|V(Y)|+1
\end{equation}
vertices.

\section{Compressed subgroups: levels}\label{section:levels}

By the reductions of \S~\ref{subsection:reductions}, it is enough to prove the Main Lemma for an immersion of a connected graph $X$ in a rose, injective on $\pi_1$ with compressed image. We use induction on the number $N$ of vertices of $X$, {\em for roses of any rank and $X$ of any rank at the same time}. Let $r=\rank X$. In this section $F$ is the group of this rose, and $K$ is the image of $\pi_1(X)$.

If no letter occurs twice in $X$, there is nothing to do: in the trivial cover each row contains a letter $y_b$ of its own, and can be exchanged for it. This includes the case $N=1$. So let $t$ be a letter that labels at least two edges of $X$. As $X$ is immersed, the edges $t$ form disjoint directed paths and cycles. Count a vertex
without $t$-edges as a path of length zero, and let $\nu$ be the number of these {\em $t$-paths}. A path has one vertex more than edges, a cycle equally many. So $X$ has $N-\nu\ge2$ edges $t$, and the number of other edges is
\begin{equation}\label{equation:R}
R=(N+r-1)-(N-\nu)=\nu+r-1,\qquad\text{and}\quad \nu\le N-2.
\end{equation}
In the running example (Figure~\ref{figure:grid}) we take $t=a$. There are two $t$-paths, $u$ and $v$, so $\nu=2$. The $R=3$ other edges are $e$, $e'$ and $e''$, all with the letter $b$.

{\bf The idea.} We build a cover that has many levels, and count. On one side there are the letters that we can choose freely, on the other side the rows that we want to be independent. The hypothesis on $K$ enters in one place only: at each level of the cover we see a quotient of $X$, and {\em a quotient of $X$ over the rose cannot have smaller rank than $X$, because $K$ is compressed.} So at each level there are enough edges, hence enough letters. We explain first the levels, then the quotients, and then the count.

\subsection{The picture}\label{subsection:picture}
The cover we are going to build has the vertex set $\Omega\times\Z/H$ with a finite set $\Omega$. The letter $t$ raises the level $i\in\Z/H$ by one. Each letter $a\ne t$ keeps the level, and moves $\Omega$ by a permutation {\em which may depend on the level}. Edges at different levels are different edges of the cover, so we think of $a$ at level $i$ as a letter $a_i$ of its own.

What does $X$ look like over this cover? Forget $\Omega$ for the moment, and forget the $t$-edges from level $H-1$ to level $0$. Look first at the example, in Figure~\ref{figure:levels}(a). For each $k$ there is a copy of $X$ that stands with its lower vertices $u^0,v^0$ on level $k$, and has its upper vertices $u^1,v^1$ on level $k+1$. The $t$-edges go straight up. Each of the other edges lies in one level. At the bottom we see the upper part of a copy that comes from below level $0$.

Now collapse the $t$-edges (Figure~\ref{figure:levels}(b)). In the copy that starts at level $k$ the two $t$-edges become two points, which we call $u_k$ and $v_k$. Everything that comes from below level $0$ is put together in one point, which we call $*$.

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\tikzset{sb/.style={line width=1.1pt,rustB,postaction={decorate},decoration={markings,mark=at position .58 with {\arrow{Stealth[length=1.8mm,width=1.5mm]}}}},
 sa/.style={line width=1.1pt,tealA,postaction={decorate},decoration={markings,mark=at position .55 with {\arrow{Stealth[length=1.9mm,width=1.6mm]}}}},
 el/.style={font=\scriptsize,rustB!80!black}, tl/.style={font=\small}}
\def\H{1.55}\def\w{1.35}
\foreach \i in {0,1,2}{\draw[black!22,line width=.5pt] (-.7,\H*\i) -- (12.0,\H*\i); \node[font=\scriptsize,black!70,left] at (-.75,\H*\i) {level \i};}
\def\headd#1#2#3{\draw[sb] (#1,\H*#2) to[bend right=26] node[el,below=-2pt] {$e'_{#3}$} (#1+\w,\H*#2); \draw[sb] (#1+\w,\H*#2) to[bend right=26] node[el,above=-2pt] {$e''_{#3}$} (#1,\H*#2);}
\draw[tealA,line width=1.1pt,densely dotted] (0,-.5) -- (0,0) (\w,-.5) -- (\w,0);
\headd{0}{0}{0}
\fill (0,0) circle (1.6pt) (\w,0) circle (1.6pt); \node[tl,above left=-1pt] at (0,0) {$*$}; \node[tl,above right=-1pt] at (\w,0) {$*$};
\foreach \k/\n in {0/1,1/2}{
 \pgfmathsetmacro{\x}{3.3*(\k+1)}
 \draw[sb] (\x,\H*\k) -- node[el,below=-1pt] {$e_{\k}$} (\x+\w,\H*\k);
 \draw[sa] (\x,\H*\k) -- node[tl,left=-1pt,black] {$u_{\k}$} (\x,\H*\n); \draw[sa] (\x+\w,\H*\k) -- node[tl,right=-1pt,black] {$v_{\k}$} (\x+\w,\H*\n);
 \headd{\x}{\n}{\n}
 \fill (\x,\H*\k) circle (1.6pt) (\x+\w,\H*\k) circle (1.6pt) (\x,\H*\n) circle (1.6pt) (\x+\w,\H*\n) circle (1.6pt);}
\draw[sb] (9.9,2*\H) -- node[el,below=-1pt] {$e_2$} (9.9+\w,2*\H);
\draw[tealA,line width=1.1pt,densely dotted] (9.9,2*\H) -- (9.9,2*\H+.5) (9.9+\w,2*\H) -- (9.9+\w,2*\H+.5);
\fill (9.9,2*\H) circle (1.6pt) (9.9+\w,2*\H) circle (1.6pt);
\node[tl,left] at (9.9,2*\H+.3) {$u_2$}; \node[tl,right] at (9.9+\w,2*\H+.3) {$v_2$};
\node[font=\small,anchor=west] at (-1.6,2*\H+.55) {(a) lifts of $X$};
\begin{scope}[shift={(0,-2.0)}]
\foreach \x in {0,3.3,6.6}{\draw[-{Stealth[length=2mm]},black!50,line width=.6pt] (\x+\w/2,1.35) -- (\x+\w/2,.95);}
\begin{scope}[shift={(\w/2,0)}]
 \draw[line width=1.1pt,rustB,ldir] (0,0) .. controls +(145:1.7) and +(215:1.7) .. (0,0); \draw[line width=1.1pt,rustB,ldir] (0,0) .. controls +(35:1.7) and +(-35:1.7) .. (0,0);
 \fill (0,0) circle (1.6pt); \node[tl] at (0,-.28) {$*$};
 \node[el] at (-1.3,.32) {$b_0$}; \node[el] at (1.3,.32) {$b_0$};
\end{scope}
\foreach \k/\n in {0/1,1/2}{
 \pgfmathsetmacro{\x}{3.3*(\k+1)}
 \draw[sb] (\x,0) -- (\x+\w,0); \draw[sb] (\x,0) to[bend right=48] (\x+\w,0); \draw[sb] (\x+\w,0) to[bend right=48] (\x,0);
 \fill (\x,0) circle (1.6pt) (\x+\w,0) circle (1.6pt);
 \node[left,tl] at (\x,0) {$u_\k$}; \node[right,tl] at (\x+\w,0) {$v_\k$};
 \node[el] at (\x+.3*\w,.13) {$b_\k$}; \node[el] at (\x+.5*\w,.5) {$b_\n$}; \node[el] at (\x+.5*\w,-.5) {$b_\n$};}
\node[font=\small,anchor=west] at (9.0,0) {(b) $t$-edges collapsed};
\end{scope}
\end{tikzpicture}
\caption{The running example with $t=a$. There are two $t$-paths, $u$ and $v$, and three other edges $e:u^0\to v^0$, $e':u^1\to v^1$ and $e'':v^1\to u^1$, all with the letter $b$. (a) The copies of $X$ over the levels. The edges at level $i$ read $b_i$. (b) The same after collapsing the vertical edges. The two loops $e'_0,e''_0$ have the same row, so one of them is lost at once.}
\label{figure:levels}
\end{figure}

In general we do the same. A $t$-path $u$ of $X$ has vertices $u^0,u^1,\dots$ in order. The lift of $u$ which starts with $u^0$ at level $k$ collapses to a point, which we call $u_k$. It contains the vertex $u^j$ at level
$k+j$. The remaining lifts come from below level $0$; we denote them all by $*$. (We need not distinguish them.) So define the {\em tag at level $i$} of a vertex of $X$ by
$$\text{tag}_i(u^j)=u_{i-j}\ \text{ if } i\ge j,\qquad \text{tag}_i(u^j)=*\ \text{ if } i<j,\qquad \text{tag}_i(\text{vertex on a $t$-cycle})=*.$$
The tag tells us to which point of the collapsed picture the vertex goes. The two ends of a $t$-edge have the same tag: if the edge goes from $x$ to $x'$, then $\text{tag}_{i+1}(x')=\text{tag}_i(x)$.

An edge $e$ of $X$ with a letter $a\neq t$ gives at each level $i$ an edge with the letter $a_i$ between the tags of its ends at level $i$. We call it the {\em demand} $e_i$. In the example, $e_1$ is the edge $b_1$ from $u_1$ to $v_1$, and $e'_1$ is the edge $b_1$ from $u_0$ to $v_0$. We have to show that almost all the demands $e_i$, $0\le i<H$, have independent rows, if the letters $a_i$ act by suitable permutations.

\subsection{What we see at one level}\label{subsection:onelevel}
Here is the reason why compression helps. Fix a level $i$, and send each vertex of $X$ to its tag at this level. Keep all edges, also the $t$-edges, but count edges only once if they have the same letter and the same ends. This gives a quotient of $X$. In the example the four vertices have different tags at each level $i\ge1$, and we see $X$ itself. At level $0$ the vertices $u^1$ and $v^1$ have the same tag $*$. So they are put together, and then the edges $e'$ and $e''$ become the same loop (Figure~\ref{figure:quotient}(b)).

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\tikzset{sa/.style={line width=1.1pt,tealA,postaction={decorate},decoration={markings,mark=at position .58 with {\arrow{Stealth[length=1.9mm,width=1.6mm]}}}},
 sb/.style={sa,rustB}, la/.style={line width=1.1pt,tealA,ldir}, lb/.style={la,rustB}, to/.style={-{Stealth[length=2.2mm]},black!60,line width=.7pt}}
\begin{scope}
 \coordinate (u0) at (0,0); \coordinate (v0) at (1.5,0); \coordinate (u1) at (0,1.4); \coordinate (v1) at (1.5,1.4);
 \draw[sa] (u0) -- node[left,font=\small,black] {$t$} (u1); \draw[sa] (v0) -- node[right,font=\small,black] {$t$} (v1); \draw[sb] (u0) -- node[below,font=\small,black] {$e$} (v0);
 \draw[sb] (u1) to[bend right=24] node[below=-1pt,font=\small,black] {$e'$} (v1); \draw[sb] (v1) to[bend right=38] node[above=-1pt,font=\small,black] {$e''$} (u1);
 \foreach \p in {u0,v0,u1,v1}{\fill (\p) circle (1.6pt);}
 \node[font=\small,left] at (u0) {$u^0$}; \node[font=\small,left] at (u1) {$u^1$}; \node[font=\small,right] at (v0) {$v^0$}; \node[font=\small,right] at (v1) {$v^1$};
 \node[font=\small] at (.75,-.85) {(a) $X$, rank $2$};
\end{scope}
\draw[to] (2.3,.7) -- (3.0,.7);
\begin{scope}[shift={(3.9,0)}]
 \coordinate (u0) at (0,0); \coordinate (v0) at (1.5,0); \coordinate (s) at (.75,1.15);
 \draw[sa] (u0) -- node[left,font=\small,black] {$t$} (s); \draw[sa] (v0) -- node[right,font=\small,black] {$t$} (s); \draw[sb] (u0) -- node[below,font=\small,black] {$e$} (v0);
 \draw[lb] (s) .. controls +(135:1.35) and +(45:1.35) .. (s); \node[font=\small,right] at (1.1,1.72) {$e'=e''$};
 \foreach \p in {u0,v0,s}{\fill (\p) circle (1.6pt);}
 \node[font=\small,left] at (u0) {$u_0$}; \node[font=\small,right] at (v0) {$v_0$}; \node[font=\small,left] at (.66,1.18) {$*$};
 \node[font=\small] at (.75,-.85) {(b) level $0$, rank $2$};
\end{scope}
\draw[black!30,line width=.5pt] (6.75,-.9) -- (6.75,2.1);
\begin{scope}[shift={(8.3,.6)}]
 \coordinate (p) at (0,0); \coordinate (q) at (1.2,0);
 \draw[sa] (p) to[bend left=40] node[above=-1pt,font=\small,black] {$t$} (q); \draw[sa] (q) to[bend left=40] node[below=-1pt,font=\small,black] {$t$} (p);
 \draw[lb] (p) .. controls +(135:1.25) and +(225:1.25) .. (p); \draw[lb] (q) .. controls +(45:1.25) and +(-45:1.25) .. (q);
 \fill (p) circle (1.6pt) (q) circle (1.6pt);
 \draw[to] (2.4,0) -- (3.1,0);
 \coordinate (s) at (4.1,0);
 \draw[la] (s) .. controls +(135:1.25) and +(225:1.25) .. (s); \draw[lb] (s) .. controls +(45:1.25) and +(-45:1.25) .. (s); \fill (s) circle (1.6pt);
 \node[font=\small] at (4.1,-.32) {$*$}; \node[font=\small] at (3.2,.33) {$t$};
 \node[font=\small] at (2.1,-1.45) {(c) not compressed: rank $3$ and rank $2$};
\end{scope}
\end{tikzpicture}
\caption{(a) The graph $X$ of the running example, with $t=a$. (b) Its quotient at level $0$. One vertex and one edge have been lost, so the rank is the same. (c) The graph $X$ of the subgroup $\langle b,a^2,aba\inv\rangle$, which is not compressed. Both vertices have the tag $*$ at all levels. In the quotient one vertex and two edges have been lost, and the rank is smaller.}
\label{figure:quotient}
\end{figure}

Later more vertices of $X$ may be put together, because we shall use a graph in which one vertex can have several tags. But in all cases the quotient is a connected graph $\Gamma$ with $X\to\Gamma\to\text{rose}$. The image of $\pi_1(\Gamma)$ in $F$ contains a conjugate of $K$. Since $K$ is compressed, $\Gamma$ has rank at least $r$. So {\em if we lose vertices in the quotient, we do not lose more edges than vertices.} This is what the count in \S~\ref{subsection:count} is based on. For subgroups that are not compressed it fails, as in Figure~\ref{figure:quotient}(c).

\subsection{Tagged graphs}\label{subsection:marked}
The picture in Figure~\ref{figure:levels}(b) has a symmetry: if we remove everything of index $0$, and lower all indices by one, it looks the same again. So we look for a finite graph $A$ that describes ``everything from level $j$ on'' in the same way for all $j$, and in passing from $j$ to $j+1$ has room for one new demand of each type. As an example keep in mind the graph $A_1$ of Figure~\ref{figure:graphs}. It has a loop $b_0$ at $*$ and an edge $b_0$ from $u_0$ to $v_0$.

{\bf The graphs.} A {\em tagged graph} $A$ is a finite graph, perhaps disconnected, whose edges have letters $a_i$ ($a\ne t$, $i\ge0$). It is folded: at each vertex at most one edge with a given letter starts, and at most one ends. It has tags $*$ and $u_0,\dots,u_{\ell-1}$ for every $t$-path $u$, with the same $\ell$ for all $u$. Each tag sits at one vertex, {\em every vertex has at least one tag}, and it may have several. In $A_1$ we have $\ell=1$, and the three tags $*,u_0,v_0$ sit at three vertices.
Write $A\preceq B$ if there is a map of graphs $A\to B$ that respects letters and tags. It is unique, but it need not be injective.

{\bf One level up.} Let $L(A)$ be the following graph.
\begin{center}\em
Raise all indices in $A$ by one (letters and tags, but not $*$). Then put all the tags $u_0$ at $*$,\\ and add a loop $a_0$ at $*$ for each letter $a\neq t$.
\end{center}
So we insert a new level $0$ below $A$, and there we do not distinguish anything. In $L(A_1)$ the vertex $*$ has the tags $*,u_0,v_0$ and two loops $b_0,b_1$, and there is an edge $b_1$ from $u_1$ to $v_1$ (Figure~\ref{figure:graphs}). The graphs $A$ and $L(A)$ have the same vertices, $L(A)$ is folded, and $A\preceq A'$ implies $L(A)\preceq L(A')$. We shall only use graphs with $A\preceq L(A)$. The graph $A_1$ has this property: map all of it to the vertex $*$ and the loop $b_0$.

{\bf Demands that hold.} We say that the demand $e_i$ {\em holds} in $A$ if $A$ has the tags of the ends of $e$ at level $i$, and has an edge $a_i$ from one to the other. In $L(A)$ every $e_0$ holds, and $e_{i+1}$ holds in $L(A)$ exactly when $e_i$ holds in $A$. (A tag $*$ at level $i$ is a tag $*$ or $u_0$ at level $i+1$, and both are at $*$.) If $A\preceq L(A)$, then $e_{i+1}$ in $A$ gives $e_{i+1}$ in $L(A)$, and so $e_i$ in $A$. Hence for each $e$ there is a number $s_e$ with
$$e_i\text{ holds in }A\iff 0\le i<s_e.$$
In $A_1$ the three demands of index $0$ hold, and no others. So $s_e=1$ for each of the three edges.

{\bf Letters minus demands.} Put
$$n(A)=|E(A)|-|V(A)|+1+\nu\ell,\qquad P(A)=n(A)-\sum_es_e .$$
Here is what these numbers mean. In a moment we shall use one free letter for each edge of $A$, and one for each tag except one tag at each vertex. There are $1+\nu\ell$ tags, so $n(A)$ is the number of letters. And $\sum s_e$ is the number of demands that $A$ satisfies. So $P(A)$ is {\em letters minus demands}. If $A$ is a single point with the tag $*$ then $\ell=0$ and $P(A)=0$. In $A_1$ there are two letters, one for each edge, but three demands hold, since $e'_0$ and $e''_0$ share a loop. So $P(A_1)=-1$.

\subsection{The count}\label{subsection:count}
\begin{lemma}\label{lemma:count}
If $A\preceq L(A)$ then $P(A)\ge-N$, where $N$ is the number of vertices of $X$.
\end{lemma}

What this means: the demands that hold cannot outnumber the letters by more than $N$, no matter how many levels $A$ describes. This is where compression comes in, as in \S~\ref{subsection:onelevel}. Look at the image of $X$ in $A$ at level $i$. It is a quotient of $X$, so it has rank at least $r$, and therefore it has many edges.

\begin{proof}
Choose $h\ge1$ with $h\ge\ell$ and $h\ge s_e$ for all $e$. Add the missing tags $u_i$ with $\ell\le i<h$ to $A$, each at a new isolated vertex. This does not change the number of letters: if $V$ is the number of vertices now, then $n(A)=|E(A)|-V+1+\nu h$.

{\em The predecessor.} The rule $u_j\mapsto u_{j-1}$, $u_0\mapsto *$, $*\mapsto *$ defines a map from the set of vertices to itself. In fact, suppose two tags sit at the same vertex of $A$. Then they sit at the same vertex of $L(A)$, since $A\preceq L(A)$. But $L(A)$ has the same vertices as $A$, and a tag of $A$ sits in $L(A)$ exactly where its predecessor was in $A$. (The new vertices have only one tag each.)

{\em The graph $\Gamma_i$.} Let $0\le i<h$. Send each vertex of $X$ to the vertex of its tag at level $i$. Let $\Gamma_i$ be the image of $X$: its vertices are the vertices that occur, and it has one edge for each triple (start, letter of $X$, end) that comes from an edge of $X$; here the letters $t$ are included. So $\Gamma_i$ is connected, and $X\to\Gamma_i\to\text{rose}$. The image of $\pi_1(\Gamma_i)$ in $F$ contains a conjugate of $K$. {\em As $K$ is compressed, $\Gamma_i$ has rank at least $r$.}

{\em Edges of $\Gamma_i$.} If a $t$-edge of $X$ goes from $x$ to $x'$, then $\text{tag}_i(x')$ is the predecessor of $\text{tag}_i(x)$. So in $\Gamma_i$ at most one $t$-edge leaves each vertex, and it ends at the predecessor. Let $\beta_i$ be the number of vertices of $\Gamma_i$ which no $t$-edge leaves. Then $\Gamma_i$ has $|V(\Gamma_i)|-\beta_i$ edges $t$. Hence the number of its other edges is at least $r-1+\beta_i$. Each of these comes from a demand $e_i$. If
$i<s_e$ it is an edge of $A$ of index $i$; different triples give different edges. If not, then $s_e\le i$. So
$$r-1+\beta_i\ \le\ \#\{\text{edges of $A$ of index $i$}\}+\#\{e:s_e\le i\}.$$
Add this up for $i=0,\dots,h-1$. Each $e$ is counted $h-s_e$ times on the right:
\begin{equation}\label{equation:sum}
h(r-1)+\sum_i\beta_i\ \le\ |E(A)|+hR-\sum_es_e .
\end{equation}

{\em Last appearances.} Let $z$ be a vertex different from that of $*$. It has a tag $u_i$, so it occurs in $\Gamma_i$, as the image of $u^0$. Let $i$ be the {\em last} level below $h$ where it occurs. If $i<h-1$, then no $t$-edge leaves $z$ in $\Gamma_i$. For suppose that $\text{tag}_i(x)$ sits at $z$ and a $t$-edge goes from $x$ to $x'$. Then $x'$ has at level $i+1$ the same tag as $x$ at level $i$, and $z$ occurs at level
$i+1$. So $z$ is counted in $\beta_i$. At most $N$ vertices occur at the level $h-1$. Hence $\sum_i\beta_i\ge(V-1)-N$. Put this and $R=\nu+r-1$ in \eqref{equation:sum}. The terms $h(r-1)$ cancel, and we get
$|E(A)|-V+1+\nu h-\sum_es_e\ge-N$, i.e.\ $P(A)\ge-N$.
\end{proof}

\subsection{The best $A$}\label{subsection:improve}
Given $A\preceq L(A)$, we add one more demand of each type, as freely as possible. Form a graph $X_0$ from $A$ as follows: add a new isolated vertex for each of the $\nu$ tags $u_\ell$, and for each $e$ a new edge for the first demand that does not hold in $A$, namely $e_{s_e}$, between its tags. All the new demands hold in $L(A)$ (so their tags are among those we have), and there is a map $X_0\to L(A)$. It is onto the vertices, and
\begin{equation}\label{equation:X0}
|V(X_0)|-|V(L(A))|=\nu,\qquad n(X_0)=n(A)+R .
\end{equation}
Now we choose $A$. By Lemma~\ref{lemma:count} the integer $P(A)$ is bounded below. {\em Among all tagged graphs with $A\preceq L(A)$, let $A$ be one for which $P(A)$ is smallest.} (The point $*$ is such a graph, so there are some.)

\begin{lemma}\label{lemma:nosaving}
Let $X_0\to Z_0\to L(A)$ be maps of graphs with composition $X_0\to L(A)$, where the first is onto the vertices and the edges. Then $|E(Z_0)|-|V(Z_0)|\ge|E(X_0)|-|V(X_0)|$.
\end{lemma}
\begin{proof}
Suppose not. Fold $Z_0$, and let $Z$ be the result; it still maps to $L(A)$, as $L(A)$ is folded, and folding does not increase $|E|-|V|$. Then $A\preceq Z\preceq L(A)\preceq L(Z)$, so $Z$ is again an allowed graph. All the old demands and one new one of each type hold in $Z$, and $n(Z)<n(A)+R$. So $P(Z)<P(A)$, contrary to the choice of $A$.
\end{proof}

In plain words: if the new demands are not independent, then some of them come for free. We put the relation into $A$, and give up the first level or two. Since letters minus demands cannot go down for ever, there is a graph for which nothing more can be saved.

\begin{example}\label{example:run}
This is also the way to find $A$ in practice. In the running example (Figure~\ref{figure:graphs}) start with the point $A_0=*$. The new demands are $e_0:u_0\to v_0$ and $e'_0,e''_0:*\to*$, all with the letter $b_0$. So $X_0$ has $|E|-|V|=3-3=0$. The two loops can be folded together, which gives $2-3=-1$. So $P(A_0)$ is not the smallest value. The folded graph is $A_1$, with $n(A_1)=2-3+1+2=2$ and $P(A_1)=-1$.
For $A_1$ the new demands are $e_1:u_1\to v_1$, $e_1':u_0\to v_0$ and $e''_1:v_0\to u_0$, with the letter $b_1$. Now $X_0$ has $|E|-|V|=5-5=0$. All of $*,u_0,v_0$ go to the same vertex of $L(A_1)$. If we identify two or all three of them, we never lose more edges than vertices. So nothing can be saved, and we can take $A=A_1$: the rest of the proof uses only the statement of Lemma~\ref{lemma:nosaving}.
\end{example}

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\tikzset{sb/.style={line width=1.1pt,rustB,postaction={decorate},decoration={markings,mark=at position .58 with {\arrow{Stealth[length=1.8mm,width=1.5mm]}}}},
 nb/.style={sb,densely dashed},
 lp/.style={line width=1.1pt,rustB,ldir}, nlp/.style={lp,densely dashed}, m/.style={font=\scriptsize}, l/.style={font=\scriptsize,rustB!80!black}}
\def\pt#1{\fill #1 circle (1.6pt);}
\begin{scope}
  \draw[nlp] (0,0) .. controls +(60:1.5) and +(120:1.5) .. (0,0); \draw[nlp] (0,0) .. controls +(-120:1.5) and +(-60:1.5) .. (0,0);
  \pt{(0,0)} \node[m,left] at (-0.05,0) {$*$}; \node[l] at (0,1.13) {$b_0$}; \node[l] at (0,-1.13) {$b_0$};
  \draw[nb] (0.75,0.6) -- node[l,right] {$b_0$} (0.75,-0.6); \pt{(0.75,0.6)} \pt{(0.75,-0.6)} \node[m,above] at (0.75,0.62) {$u_0$}; \node[m,below] at (0.75,-0.62) {$v_0$};
  \node[font=\small] at (0.35,-1.6) {$X_0$ for $A_0$};
\end{scope}
\begin{scope}[shift={(3.1,0)}]
  \draw[lp] (0,0) .. controls +(60:1.5) and +(120:1.5) .. (0,0);
  \pt{(0,0)} \node[m,left] at (-0.05,0) {$*$}; \node[l] at (0,1.13) {$b_0$};
  \draw[sb] (0.75,0.6) -- node[l,right] {$b_0$} (0.75,-0.6); \pt{(0.75,0.6)} \pt{(0.75,-0.6)} \node[m,above] at (0.75,0.62) {$u_0$}; \node[m,below] at (0.75,-0.62) {$v_0$};
  \node[font=\small] at (0.35,-1.6) {$A_1$};
\end{scope}
\begin{scope}[shift={(6.9,0)}]
  \draw[lp] (0,0) .. controls +(60:1.5) and +(120:1.5) .. (0,0); \draw[lp] (0,0) .. controls +(-120:1.5) and +(-60:1.5) .. (0,0);
  \pt{(0,0)} \node[m,left] at (-0.05,0) {$*\,u_0\,v_0$}; \node[l] at (0,1.13) {$b_0$}; \node[l] at (0,-1.13) {$b_1$};
  \draw[sb] (0.75,0.6) -- node[l,right] {$b_1$} (0.75,-0.6); \pt{(0.75,0.6)} \pt{(0.75,-0.6)} \node[m,above] at (0.75,0.62) {$u_1$}; \node[m,below] at (0.75,-0.62) {$v_1$};
  \node[font=\small] at (0.3,-1.6) {$L(A_1)$};
\end{scope}
\begin{scope}[shift={(10.0,0)}]
  \draw[lp] (0,0) .. controls +(60:1.5) and +(120:1.5) .. (0,0);
  \pt{(0,0)} \node[m,left] at (-0.05,0) {$*$}; \node[l] at (0,1.13) {$b_0$};
  \draw[sb] (1.6,0.7) -- (1.6,-0.7); \node[l,fill=white,inner sep=1pt] at (1.6,0.22) {$b_0$};
  \draw[nb] (1.6,0.7) .. controls (0.75,0.45) and (0.75,-0.45) .. (1.6,-0.7); \draw[nb] (1.6,-0.7) .. controls (2.45,-0.45) and (2.45,0.45) .. (1.6,0.7);
  \node[l] at (0.72,0) {$b_1$}; \node[l] at (2.48,0) {$b_1$};
  \pt{(1.6,0.7)} \pt{(1.6,-0.7)} \node[m,above] at (1.6,0.72) {$u_0$}; \node[m,below] at (1.6,-0.72) {$v_0$};
  \draw[nb] (3.3,0.6) -- node[l,right] {$b_1$} (3.3,-0.6); \pt{(3.3,0.6)} \pt{(3.3,-0.6)} \node[m,above] at (3.3,0.62) {$u_1$}; \node[m,below] at (3.3,-0.62) {$v_1$};
  \node[font=\small] at (1.6,-1.6) {$X_0$ for $A_1$};
\end{scope}
\end{tikzpicture}
\caption{The finite graphs of the running example. The dashed edges are the new demands. In the first graph the two dashed loops can be folded together, and this gives $A_1$. In the last graph no such saving is possible.}
\label{figure:graphs}
\end{figure}

{\bf Where it stops for a subgroup of index two.} Let $K=\langle b,a^2,aba\inv\rangle$, as in Figure~\ref{figure:quotient}(c). Its graph $X$ has two vertices, an $a$-cycle of length two, and a loop $b$ at each vertex. With $t=a$ there are no $t$-paths, $\nu=0$, and the only tag is $*$. Both new demands are loops $b_i$ at $*$, at every level. They can always be folded together. The rose with loops $b_0,\dots,b_{k-1}$ is an allowed graph for every $k$, with
$P=k-2k=-k$, so there is no smallest value. In Lemma~\ref{lemma:count} the graph $\Gamma_i$ is a point with two loops $a$ and $b$. Its rank is $2<3$, and its group is $F$ itself. This is the subgroup which shows that $K$ is not compressed.

\section{Compressed subgroups: the end of the proof}\label{section:end}

We still have to prove the Main Lemma for a graph $X$ with $N$ vertices, and may use it for smaller graphs. In \S~\ref{section:levels} we found a tagged graph $A$ in which no new demand comes for free. Recall that $L(A)$ is $A$ moved up by one level, and that $X_0$ is $A$ with one new demand of each type. From these graphs we now build the cover, one level after the other.

\subsection{The smaller problem}\label{subsection:smaller}
We now use Lemma~\ref{lemma:nosaving} to show that the rows of $X_0\to L(A)$ are almost independent. Let $B'\subset L(A)$ be the image of $X_0$. It has all the vertices of $L(A)$. Let $Y$ be a component of $B'$ and $U$ the part of $X_0$ over $Y$. If $U$ is disconnected, join its components by new edges to a connected graph $U^+$, one less than there are components, and for each of them add a new edge of its own to $Y$, between the images of its ends. We get a map $U^+\to Y^+$, onto, of connected graphs.

{\em It is injective on $\pi_1$, with compressed image.} Otherwise the image lies in a subgroup $Q$ of $\pi_1(Y^+)$ with $\rank Q<\rank U^+$. (If the map is not injective, take $Q$ to be the image; by the Hopf property it has smaller rank.) Lift $U^+$ to the cover of $Y^+$ with group $Q$, and let $U'$ be its image there. It is a finite connected graph with rank at most $\rank Q$. So $U'$ is a quotient of $U^+$ over $Y^+$ with smaller $|E|-|V|$. Each new edge of $Y^+$ is
covered by exactly one edge of $U^+$, so also by exactly one edge of $U'$. Delete these edges from $U^+$ and from $U'$, but no vertices. We get a quotient of $U$ over $Y$ with smaller $|E|-|V|$ than $U$. Leave the rest of $X_0$ as it is. This contradicts Lemma~\ref{lemma:nosaving}.

{\em It is smaller.} The numbers $|V(U)|-|V(Y)|\ge0$ add up to $\nu$ over all components $Y$, by \eqref{equation:X0}. By the reductions of \S~\ref{subsection:reductions} and by \eqref{equation:vertices}, the Main Lemma for $U^+\to Y^+$ reduces to an immersion in a rose of a graph with at most
$$\nu+1\le N-1$$
vertices, and we can use induction. By (P1) we may forget the edges we have added. What is left of the cover of $Y^+$ is a cover of $Y$, perhaps disconnected; we pass to a good component, as explained after the Main Lemma. So {\em in suitable finite covers of the components of $B'$ almost all rows of $X_0\to B'$ form a partial basis.}

In the running example one component is trivial: the edge $e_1$ alone. The other is the vertex $*$ of $L(A_1)$ with its two loops $b_0,b_1$. Over it lie the loop at $*$ and the three edges between $u_0$ and $v_0$. Joined by a new edge $g$ they give the subgroup $\langle b_0,\ g\,b_0b_1\inv g\inv,\ g\,b_1^2\,g\inv\rangle$ of $F(b_0,b_1,g)$. It has rank three, and its graph has three vertices instead of four. So even for $K$ of rank two the induction leads to higher rank.

{\bf One set $\Omega$ for all levels.} For each $j\ge0$ we have a copy of this problem with all indices raised by $j$. We need it for $0\le j<H$, where $H$ will be chosen first. So there are finitely many components $Y$ in all, each immersed in the rose of the letters $a_i$ (a finite number of them). For each we have a good connected cover $\tilde Y$, with a proportion of at most $\delta$ of lost rows; $\delta$ too will be chosen first. Also $\tilde Y$ is immersed in this rose, so we can add edges to it and make it a finite cover of the rose, i.e.\ an action of the letters $a_i$ on a finite set. Let $\Omega$ be the
quotient of the free group on the $a_i$ by the common kernel of all these actions, on which the letters act by right multiplication. If a closed path in $Y$ lifts to a closed path over $\Omega$ from {\em one} starting point, its word acts trivially, so it lifts to a closed path in $\tilde Y$ from {\em every} starting point. Hence, over $Y$, each component of the cover defined by $\Omega$ is a cover of $\tilde Y$. By (P2) almost all rows are independent there, with the same $\delta$.

\subsection{One step}\label{subsection:step}
Fix $\Omega$, and let $p$ run over $\Omega$. Let $G$ be a tagged graph with $n(G)$ as above. Choose one tag at each vertex as its {\em representative}; at the vertex of $*$ this is $*$. The {\em coordinates} of $G$ are free letters $Y_{p,b}$ for the edges $b$ of $G$, and $q_{p,m}$ for the tags $m$ which are not representatives. For a representative put $q_{p,m}=1$. The {\em reading in $G$} of an edge $b$ between two tags $m,m'$ at its ends is
$$q_{p,m}\inv\;Y_{p,b}\;q_{pb,m'},$$
and for two tags at the same vertex the reading of $(m,m')$ is $q_{p,m}\inv q_{p,m'}$. The coordinates of $G$ are readings themselves: of the edges between representatives, and of the pairs $(\text{representative},m)$. If $G\preceq G'$, replace each coordinate of $G$ by the reading of the same thing in $G'$. This takes all readings in $G$ to the readings in $G'$, because the letters $q$ in the middle cancel.

Now apply this to $G_j=L^j(A)$, for $j=0,1,2,\dots$. As $A\preceq L(A)$, we have $G_0\preceq G_1\preceq G_2\preceq\cdots$. Explicitly, $G_j$ is a copy of $A$ with all indices raised by $j$, together with all tags $u_i$ and loops $a_i$ of index $i<j$ at the vertex $*$. We use the representatives of $A$, raised by $j$. So the coordinates of $G_j$ are those of $A$, raised by $j$, and
$$\text{the {\em frozen} ones: }\ Y_{p,a_i}\text{ and }q_{p,u_i}\text{ with }i<j .$$

\begin{lemma}\label{lemma:step}
Consider, in the coordinates of $G_{j+1}$, the readings of all coordinates of $G_j$ and the readings of the $R$ new demands $e_{s_e+j}$. One can drop at most a proportion $\delta$ of the readings of each edge of $A$ and of each new demand, so that the others form a partial basis. No coordinate $q$ and no frozen coordinate of $G_j$ is dropped.
\end{lemma}
\begin{proof}
Let first $j=0$. Take free letters $\sigma_{p,e}$ for the edges of $X_0$ and $d_{p,m}$ for the tags of $X_0$ (all of them). The words
\begin{equation}\label{equation:words}
d_{p,m}\inv\,\sigma_{p,e}\,d_{pb,m'}\ \ \text{($e$ an edge of $X_0$, over $b$)}\qquad\text{and}\qquad d_{p,m}\inv\,d_{p,m'}\ \ \text{($m'$ a tag of $A$)}
\end{equation}
are a partial basis. Here, on the left, $m,m'$ are the representatives of the ends of $e$ if $e$ is an edge of $A$, and the prescribed tags if $e$ is a new demand. On the right, $m'$ is not a representative, and $m$ is the representative at the same vertex of $A$. In fact, given the letters $d$ of the representatives and of the new tags $u_\ell$, we get the other $d$'s from the second kind of words, and then each $\sigma_{p,e}$ from its own word. Drop the words whose row $\rho_{p,e}$ was not kept; they are all of the first kind. Then
replace the remaining $\sigma_{p,e}$ by the rows $c_{p,x}\inv y_{p,b}c_{pb,x'}$. By (P1) and (P3) we still have a partial basis, now in letters $y,c,d$. Put $D_{p,m}=c_{p,x(m)}d_{p,m}$, where $x(m)$ is the vertex of $X_0$ with the tag $m$. The words \eqref{equation:words} have become
$$D_{p,m}\inv\,y_{p,b}\,D_{pb,m'}\qquad\text{and}\qquad D_{p,m}\inv\,D_{p,m'},$$
and $y,c,D$ is a basis. Finally, let $m_z$ be the representative at the vertex $z$ of $L(A)$, and put $g_{p,z}=D_{p,m_z}$,
$$q_{p,m}=g_{p,z}\inv D_{p,m}\ (m\text{ at }z),\qquad Y_{p,b}=g_{p,z}\inv\,y_{p,b}\,g_{pb,z'}\ (b\text{ from }z\text{ to }z').$$
This is again a change of basis, to $c,g,q,Y$, and it turns our words into $q_{p,m}\inv Y_{p,b}q_{pb,m'}$ and $q_{p,m}\inv q_{p,m'}$: exactly the readings in $L(A)$. By (P1) we can forget $c$ and $g$. (Edges of $L(A)$ outside $B'$ just give spare letters.)

For $j>0$ use the copy of the problem with indices raised by $j$. The frozen coordinates of $G_j$ are coordinates of $G_{j+1}$ as well; they are not involved, and we add them to the partial basis. There is just one difference. The demand $e_{s_e}$, raised by $j$, may have a tag $*$ at one end where the demand $e_{s_e+j}$ has a tag $u_k$ with $k<j$. Both are at the same vertex, so the two readings differ by a factor $q_{p,u_k}^{\pm1}$ at this end. This is a frozen coordinate, and by (P0) we can insert it.
\end{proof}

\subsection{$H$ steps}\label{subsection:steps}
Let $H>s_e$ for all $e$. Do the steps $j=0,\dots,H-1$ in turn. At the step $j$ insert the new demands $e_i$, $i=s_e+j$, as long as $i<H$. Suppose that before the step $j$ the kept demands form a partial basis $\mathcal T_j$ in the coordinates of $G_j$ (at first there are none). Drop those that contain a coordinate lost in this step. The others are a partial basis in the remaining coordinates, by (P1). Now express these coordinates by their readings in $G_{j+1}$. By (P3) and Lemma~\ref{lemma:step} the old demands, together with the
kept new ones, form a partial basis $\mathcal T_{j+1}$ in the coordinates of $G_{j+1}$, and they are read correctly there.

How much is lost? {\em The reading of a demand never gets longer:} in every $G_j$ it consists of one letter $Y$ and at most two letters $q$, and only letters $Y$ that are not frozen can be lost. The demand $e_i$ enters at the step $j=i-s_e$, where a proportion of at most $\delta$ is lost. After the step $j=i$ its letter $Y$ is frozen. So it is at risk in only $s_e$ later steps, and altogether at most a proportion $(1+s_e)\delta$ of the demands $e_i$ is lost. This does not depend on $H$.

What do we have at the end? In $G_H=L^H(A)$ all tags $u_i$ and all edges $a_i$ with $i<H$ are at the vertex $*$. So for each $e$ and each $i$ with $s_e\le i<H$, almost all of the words
\begin{equation}\label{equation:final}
q_{p,m}\inv\;Y_{p,a_i}\;q_{pa_i,m'},\qquad m,m'=\text{the tags of the ends of $e$ at level $i$},\quad q_{p,*}=1,
\end{equation}
are kept, and all together they form a partial basis in the free letters $Y_{p,a_i}$ and $q_{p,u_i}$, $i<H$.

\subsection{The cover}\label{subsection:cover}
Finally we go back from Figure~\ref{figure:levels}(b) to (a). Take the cover of the rose with vertex set $\Omega\times\Z/H$, in which $t$ sends $(p,i)$ to $(p,i+1)$, and $a\ne t$ sends $(p,i)$ to $(pa_i,i)$. Drop the rows of the $t$-edges from level $H-1$ to level $0$. Collapse the vertical paths, as in \S~\ref{subsection:reductions}: let $T_{p,i}$ be the path $t^i$ from $(p,0)$ to $(p,i)$, keep the letters for the edges $t$, and put
$$\hat y_{(p,i),a}=T_{p,i}\;y_{(p,i),a}\;T_{pa_i,i}\inv,\qquad \hat c_{(p,i),x}=T_{p,i}\;c_{(p,i),x}\quad(x\text{ a vertex of }X).$$
The row of a $t$-edge from $x$ to $x'$ at level $i<H-1$ is now the difference $\hat c_{(p,i),x}\inv\hat c_{(p,i+1),x'}$. For fixed $p$, these differences connect the pairs $(x,i)$ to disjoint paths, since $t$ always goes up; this also holds for a $t$-cycle of $X$. Instead of all the letters $\hat c$ take these differences, and for each path the letter $\hat c$ of its first pair. This is a change of basis. A path starts either at $(u^0,k)$, and then we call its letter $q_{p,u_k}$; or at a pair $(x,0)$, where $x$ is not the first
vertex of a $t$-path, and then we call it a spare letter. So
$$\hat c_{(p,i),x}=\begin{cases} q_{p,m}\cdot(\text{differences})&\text{if $x$ has the tag $m\neq*$ at level $i$,}\\ (\text{spare letter})\cdot(\text{differences})&\text{if the tag is $*$.}\end{cases}$$
Write $Y_{p,a_i}$ for $\hat y_{(p,i),a}$. Then the row of $e$ at $(p,i)$ is exactly the word \eqref{equation:final}, multiplied on the left and on the right by spare letters and differences. So start with the partial basis of \S~\ref{subsection:steps}, add the spare letters and the differences, and use (P0). This gives the rows of all $t$-edges except those at level $H-1$, and the rows of the other edges $e$ at almost all $(p,i)$ with $i\ge s_e$. The proportion of lost rows is
$$\tfrac1H\ \text{ for a $t$-edge},\qquad\text{at most }\ \frac{s_e}H+(1+s_e)\,\delta\ \text{ for the other edges}.$$
Choose $H$ large and $\delta$ small, and then $\Omega$. If the cover is not connected, pass to a good component. This proves the Main Lemma, and with it Theorems~\ref{theorem:strong} and \ref{theorem:one}. \qed

\medskip
Look again at the example. The loss $1/H$ is the seam of the torus in Figure~\ref{figure:grid}. The loss $s_e/H$, here also $1/H$, comes from level $0$, where $u^1$ and $v^1$ have the same tag $*$. And $\delta$ is the loss in the smaller problem, like the $2/P$ in the grid.
\section{Consequences of the isometry theorem}\label{section:consequencesA}

To apply Theorem~\ref{main:isometry} one only has to see that a subgroup is compressed. Often this takes a line or two. We begin with the examples; then we treat several subgroups at once, and targets other than free groups. Two more consequences are in \S~\ref{section:further}.

\subsection{Factors in a carrier}
Here is the tool. It says that a subgroup that contains some free factors of $F$, even if they are conjugated in different ways, has to be as large as one expects.

\begin{lemma}\label{lemma:factors}
Let $F=A_1*\cdots*A_n$ be free, where the $A_i$ are not trivial and have finite ranks $r_i$. Suppose that $L\le F$ contains a conjugate $x_iA_ix_i\inv$ for each $i$ in a nonempty set $I$. Then $\rank L\ge\sum_{i\in I}r_i$. If $I=\{i\}$ and $L\ne x_iA_ix_i\inv$, then $\rank L\ge r_i+1$.
\end{lemma}
\begin{proof}
In the abelianization of $F$, which is free abelian, the image of $L$ contains the images of the $A_i$ with $i\in I$. These span a subgroup of rank $\sum_{i\in I}r_i$, so $L$ cannot have fewer generators.

Now let $I=\{i\}$ and $B=x_iA_ix_i\inv$. This is a free factor of $F$, so there is a retraction $F\to B$. It maps $L$ onto $B$. If $L$ had rank $r_i$, then $L\to B$ would be a homomorphism of a free group onto a free group of the same finite rank, hence injective. But it is the identity on $B\le L$. So $L=B$.
\end{proof}

\begin{corollary}[rank two; \cite{CW}, Conjecture~4.1]\label{corollary:ranktwo}
Every injective homomorphism from a free group of rank two to a free group preserves scl.
\end{corollary}
\begin{proof}
The image has rank two and is not cyclic. A subgroup of smaller rank is cyclic, and does not contain it.
\end{proof}
For the map $F(a,c)\to F(a,b)$ with $a\mapsto a$ and $c\mapsto bab\inv$ this was known (\cite{CW}, Proposition~4.4; another proof is in \cite{Chen_gog}, Proposition~3.16).
For example, $a\mapsto ab$, $b\mapsto ba$ sends $a^{-2}ba^3b\inv aba^{-2}b\inv$, whose scl is $\frac7{12}$, to a conjugate of
$$b^{-2}a\inv b\inv a\inv b\,a^2babab\,a\inv b\inv ab^2ab\inv a\inv b\inv a^{-2},$$
a rather different word with the same scl.

\begin{corollary}[a free factor and one more element]\label{corollary:oneelement}
Let $B$ be a free factor of a free group $F$, and let $u\in F\smallsetminus B$. Then $\langle B,u\rangle$ is freely generated by $B$ and $u$, and it is isometrically embedded.
\end{corollary}
\begin{proof}
A relation, or a chain, in $\langle B,u\rangle$ involves only finitely many elements of $B$, so we may assume that $F$ and $B$ have finite rank; and we may assume $B\ne1$. A subgroup $L$ that contains $B$ and $u$ is not equal to $B$, so $\rank L\ge\rank B+1$ by Lemma~\ref{lemma:factors}. For $L=\langle B,u\rangle$, which is generated by $\rank B+1$ elements, this shows that $B$ and $u$ generate it freely, because free groups of finite rank are Hopfian. For the other $L$ it shows that $\langle B,u\rangle$ is compressed.
\end{proof}

\begin{corollary}[partial conjugation]\label{corollary:conjugation}
Let $F=A*B$ be a free group split as a free product, and let $U\in F$. The endomorphism of $F$ that fixes $A$ pointwise and sends each $\beta\in B$ to $U\beta U\inv$ is injective and preserves scl.
\end{corollary}
\begin{proof}
Again we may assume that the ranks are finite. By Lemma~\ref{lemma:factors} every subgroup $L$ that contains $A$ and $UBU\inv$ has $\rank L\ge\rank A+\rank B$. The image $K$ of the endomorphism is a quotient of $A*B$. So it has exactly this rank, the endomorphism is injective, and $K$ is compressed.
\end{proof}

\begin{proposition}\label{proposition:ranktwo_spectrum}
The set $\Sigma$ of values of scl on nontrivial elements of $[F,F]$ is the same for all free groups $F$ of rank at least two.
\end{proposition}
\begin{proof}
A free group of finite rank is a free factor of every free group of larger rank, so by (S1) the set can only grow with the rank; and every element lies in a free factor of finite rank. On the other hand, for every $n$ there are homomorphisms $F_n\to F_2$ that preserve scl; in fact, a random homomorphism has this property with probability tending to $1$ (\cite{CW}, Theorem~3.16).
\end{proof}

\subsection{Several subgroups at once}
Let $C_1$ and $C_2$ be boundaries in two subgroups $K_1$, $K_2$ of $F$. When is $\scl_F(C_1+C_2)$ the sum of the two values? Not always, even if both subgroups are compressed: take $K_1=K_2$ and $C_2=-C_1$. We need a condition on the subgroups together. Recall that $\rank K-1$ is minus the Euler characteristic of $K$.

\begin{definition}
A family $K_1,\dots,K_s$ of nontrivial finitely generated subgroups of a free group $G$ is {\em compressed} if the following holds. Whenever finitely generated subgroups $L_1,\dots,L_m$ of $G$ are such that every $K_i$ is conjugate into some $L_{\sigma(i)}$, where $\sigma:\{1,\dots,s\}\to\{1,\dots,m\}$ is onto, then
$$\sum_j(\rank L_j-1)\ \ge\ \sum_i(\rank K_i-1).$$
\end{definition}
For $s=1$ this is the old definition.

\begin{theorem}[families]\label{theorem:families}
Let $K_1,\dots,K_s$ be a compressed family in a free group $G$, and let $C_i$ be a boundary in $K_i$. Then
$$\scl_G(C_1+\cdots+C_s)=\scl_{K_1}(C_1)+\cdots+\scl_{K_s}(C_s).$$
\end{theorem}
What this means: a surface in $G$ that bounds all the $C_i$ together is no better than separate surfaces, one in each $K_i$.
\begin{proof}
The idea is to turn the family into one subgroup, with the help of new letters. We may assume that $G$ has finite rank. Let $G'=G*\langle t_2,\dots,t_s\rangle$, put $t_1=1$, and let $K$ be the subgroup of $G'$ generated by the groups $t_iK_it_i\inv$.

{\em $K$ is the free product of these groups, and it is compressed in $G'$.} Represent $G$ by a rose, and $G'$ by the rose with $s-1$ more petals. Let $X_i$ be the folded graph of based loops of $K_i$, with base vertex $o_i$. Join $o_1$ to each of the other $o_i$ by an edge with the letter $t_i$, and call the result $X'$ (Figure~\ref{figure:family}, left). It is folded, since the letters $t_i$ are different, and its group is $K$. So $K$ is the free product, of rank $\sum\rank K_i$.

Let $L$ be a finitely generated subgroup of $G'$ that contains $K$. The map from $X'$ to the rose lifts to the cover of the rose with group $L$; let $Z$ be the image of $X'$ there (Figure~\ref{figure:family}, right). It is a finite connected subgraph, so $\rank Z\le\rank L$. And $Z$ has exactly one edge with the letter $t_i$, for each $i\ge2$, since $X'$ has only one. Remove these $s-1$ edges from $Z$, but no vertices. The components $Z_1,\dots,Z_m$ of what is left are images of unions of the $X_i$. So each $K_i$ is conjugate into the group $L_j$ of some $Z_j$, and every $Z_j$ is used. Since the $Z_j$ are subgraphs of a cover,
$\rank L_j=\rank Z_j$. Therefore
$$\rank L-1\ \ge\ \rank Z-1=(s-1)+\sum_j(\rank L_j-1)\ \ge\ (s-1)+\sum_i(\rank K_i-1)=\rank K-1.$$

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\tikzset{sa/.style={line width=1.1pt,tealA,postaction={decorate},decoration={markings,mark=at position .56 with {\arrow{Stealth[length=1.9mm,width=1.6mm]}}}},
 sb/.style={sa,rustB}, la/.style={line width=1.1pt,tealA,ldir}, lb/.style={la,rustB},
 te/.style={line width=1pt,black!70,densely dashed,postaction={decorate},decoration={markings,mark=at position .56 with {\arrow{Stealth[length=1.9mm,width=1.6mm]}}}},
 blob/.style={fill=black!6,draw=none,rounded corners=8pt}}
\begin{scope}
\fill[blob] (-.55,-.75) rectangle (2.05,1.05); \fill[blob] (3.35,.55) rectangle (4.95,1.55); \fill[blob] (3.35,-1.5) rectangle (4.95,-.5);
\coordinate (o1) at (1.55,0); \coordinate (m1) at (.55,0); \coordinate (o2) at (3.75,1.05); \coordinate (o3) at (3.75,-1.0);
\draw[sa] (o1) to[bend right=50] (m1); \draw[sa] (m1) to[bend right=50] (o1);
\draw[lb] (o1) .. controls +(125:1.25) and +(55:1.25) .. (o1);
\draw[la] (o2) .. controls +(35:1.5) and +(-35:1.5) .. (o2); \draw[lb] (o3) .. controls +(35:1.5) and +(-35:1.5) .. (o3);
\draw[te] (o1) -- node[above=1pt,font=\small,black] {$t_2$} (o2); \draw[te] (o1) -- node[below=1pt,font=\small,black] {$t_3$} (o3);
\foreach \p in {o1,m1,o2,o3}{\fill (\p) circle (1.6pt);}
\node[font=\small] at (1.6,-.3) {$o_1$}; \node[font=\small] at (3.68,1.33) {$o_2$}; \node[font=\small] at (3.68,-1.3) {$o_3$};
\node[font=\small] at (-.2,.5) {$X_1$}; \node[font=\small,right] at (4.95,1.05) {$X_2$}; \node[font=\small,right] at (4.95,-1.0) {$X_3$};
\node[font=\small] at (2.4,-2.0) {$X'$};
\end{scope}
\draw[-{Stealth[length=2.2mm]},black!60,line width=.7pt] (5.95,0) -- (6.85,0);
\begin{scope}[shift={(7.9,0)}]
\fill[blob] (-.6,-1.15) rectangle (2.95,1.05); \fill[blob] (3.75,.35) rectangle (5.35,1.35);
\coordinate (p) at (1.8,0); \coordinate (q) at (.55,0); \coordinate (r) at (4.15,.85);
\draw[sa] (p) to[bend right=38] (q); \draw[sa] (q) to[bend right=38] (p);
\draw[lb] (p) .. controls +(125:1.25) and +(55:1.25) .. (p);
\draw[lb] (q) .. controls +(145:1.25) and +(215:1.25) .. (q);
\draw[te] (p) .. controls +(-100:1.25) and +(-80:1.25) .. node[below=0pt,font=\small,black] {$t_3$} (q);
\draw[la] (r) .. controls +(35:1.5) and +(-35:1.5) .. (r);
\draw[te] (p) -- node[above=1pt,font=\small,black] {$t_2$} (r);
\foreach \p in {p,q,r}{\fill (\p) circle (1.6pt);}
\node[font=\small] at (2.65,-.75) {$Z_1$}; \node[font=\small,right] at (5.35,.85) {$Z_2$};
\node[font=\small] at (2.4,-2.0) {$Z$};
\end{scope}
\end{tikzpicture}
\caption{The proof of Theorem~\ref{theorem:families} for $K_1=\langle b,a^2\rangle$, $K_2=\langle a\rangle$ and $K_3=\langle b\rangle$ in $G=F(a,b)$; teal edges read $a$, orange edges $b$. Left: the graph $X'$ of $K$, of rank $4$. Right: an image $Z$ of $X'$, for a larger group $L$. The edges $t_2$ and $t_3$ (dashed) are still there, each once. If they are removed, two components $Z_1$ and $Z_2$ are left. Here $X_1$ and $X_3$ have gone to the same component. We have $\rank Z-1=4=2+(3-1)+(1-1)$.}
\label{figure:family}
\end{figure}

{\em The end.} Let $C'=\sum_it_iC_it_i\inv$. In a free product scl is additive on sums of boundaries in the factors \textnormal{(S3)}. So, by Theorem~\ref{main:isometry} for $K$, and by (S1) for the retraction $G'\to G$,
$$\sum_i\scl_{K_i}(C_i)=\scl_K(C')=\scl_{G'}(C')=\scl_{G'}\Bigl(\sum_iC_i\Bigr)=\scl_G\Bigl(\sum_iC_i\Bigr).\qedhere$$
\end{proof}

\begin{theorem}[relative formulas]\label{theorem:relative}
Let $F=A_1*\cdots*A_n$ be free, where the $A_i$ are not trivial and have finite rank, and let $D_i$ be a boundary in $A_i$.
\begin{enumerate}
\item Let $g\in F\smallsetminus A_1$, let $C$ be a boundary in $A_1*\langle y\rangle$, and let $C(g)$ be its image under $y\mapsto g$. Then
$$\scl_F\bigl(C(g)+D_2+\cdots+D_n\bigr)=\scl_{A_1*\langle y\rangle}(C)+\sum_{i\ge2}\scl_{A_i}(D_i).$$
\item Let $g,h\in F$ freely generate a subgroup that is not conjugate into any $A_i$, let $C$ be a boundary in $F(x,y)$, and let $C(g,h)$ be its image under $x\mapsto g$, $y\mapsto h$. Then
$$\scl_F\bigl(C(g,h)+D_1+\cdots+D_n\bigr)=\scl_{F(x,y)}(C)+\sum_i\scl_{A_i}(D_i).$$
\end{enumerate}
\end{theorem}
In words: as far as scl is concerned, an element outside a free factor behaves like a new free generator. Two elements behave like a free pair, if they do not commute and do not lie together in a conjugate of one of the factors. In both cases there is no interaction with boundaries in the factors. For instance, (2) with $A_1=\langle a\rangle*\langle d\rangle$, $A_2=\langle b\rangle*\langle c\rangle$ gives
$\scl([a,b]+[a,d]+[b,c])=\frac32$.
\begin{proof}
Let $H$ be $\langle A_1,g\rangle$ in (1), which is free on $A_1$ and $g$ by Corollary~\ref{corollary:oneelement}, and $\langle g,h\rangle$ in (2). We show that the family of $H$ and the $A_i$ (with $i\ge2$ in (1)) is compressed; then Theorem~\ref{theorem:families} applies. It is enough to consider one subgroup $L$ that contains conjugates of some of the members, and to show that $\rank L-1$ is at least the sum of $\rank-1$ over these members.
Let $I$ be the set of the $i$ for which it contains a conjugate of the member $A_i$.

If $L$ contains no conjugate of $H$, then $\rank L-1\ge\sum_Ir_i-1\ge\sum_I(r_i-1)$ by Lemma~\ref{lemma:factors}.

Suppose that $L$ contains a conjugate of $H$. In (1), if $I$ is empty we use that $H$ is compressed. Otherwise $L$ contains conjugates of $A_1$ and of the $A_i$ with $i\in I$, so $\rank L-1\ge r_1+\sum_Ir_i-1\ge r_1+\sum_I(r_i-1)$, and $r_1=\rank H-1$. In (2) we have $\rank H-1=1$. If $I$ is empty, $L$ is not cyclic, so $\rank L-1\ge1$. If $I=\{i\}$, then $L$ is not a conjugate of $A_i$, since $H$ is not conjugate into $A_i$; so $\rank L-1\ge r_i=1+(r_i-1)$ by the second part of Lemma~\ref{lemma:factors}.
If $I$ has at least two elements, $\rank L-1\ge\sum_Ir_i-1\ge1+\sum_I(r_i-1)$.
\end{proof}

\subsection{Shortest words}
A {\em cyclic word} is a reduced word up to cyclic permutation, i.e.\ a conjugacy class.
\begin{corollary}\label{corollary:shortest}
Let $w\ne1$ be a cyclic word in $[F_n,F_n]$ of least length among all cyclic words in $F_n$ with the same value of scl. Then $\kappa(w)$ is the number of letters that occur in $w$. If $w$ is conjugate into $[K,K]$ for a compressed subgroup $K$, then a conjugate of $K$ contains all these letters.
\end{corollary}
\begin{proof}
First, a free factor $K'$ of a compressed subgroup $K=K'*M$ is compressed: if $L$ contains $K'$ and has smaller rank, then $\langle L,M\rangle$ contains $K$ and has smaller rank than $K$.

Let $\Gamma$ be the core graph of $K$, immersed in the rose. The word $w$ is read along a closed path in $\Gamma$ which crosses every edge with total sign $0$. Let $\Gamma'$ be the subgraph that it uses. Its group $K'$ is a free factor of $K$, up to conjugation, so $K'$ is compressed, and its rank is at most $n$. Choose a maximal tree of $\Gamma'$, and read $w$ in terms of the other edges. This gives a cyclic word in at most $n$ letters. By Theorem~\ref{main:isometry} it has the same scl as $w$. Its length is that of $w$
minus the number of passages over the tree. Since $w$ is shortest, the tree has no edges. So $\Gamma'$ has one vertex, and as it is immersed in the rose, its edges are different letters: the letters of $w$. This proves the second claim. For the first, take $K$ of rank $\kappa(w)$ with $w\in[K,K]$, which is compressed. It follows that $\kappa(w)$ is at least the number of letters, and the other inequality is clear.
\end{proof}

\subsection{Other targets}
\begin{corollary}\label{corollary:targets}
Let $K$ be a finitely generated free subgroup of a group $G$, and suppose that there is a homomorphism from $G$ to a free group that is injective on $K$ and whose image on $K$ is compressed. Then $\scl_K=\scl_G$ on boundaries in $K$. In particular every free subgroup of rank two of a residually free group, for example of a closed orientable surface group, is isometrically embedded.
\end{corollary}
\begin{proof}
Let $f$ be the homomorphism. Then $\scl_K(C)\ge\scl_G(C)\ge\scl(f(C))=\scl_{f(K)}(f(C))=\scl_K(C)$. If $G$ is residually free and $K$ is free on $x$ and $y$, there is an $f$ with $f([x,y])\ne1$. Then $f(K)$ is free and not abelian, and is generated by two elements; so it has rank two, and $f$ is injective on $K$.
\end{proof}
In higher rank it is {\em not} enough that no subgroup of $G$ containing $K$ has fewer generators than $K$. For example, let $G$ be the group of a closed surface of genus two, and let $K$ be the group of the surface $S$ that we get by cutting it along a simple closed curve that does not separate. $S$ is a torus with two holes, and $K$ has rank three. Its boundary is a chain with $\scl_K=1$, but in $G$ the two boundary curves cancel, so $\scl_G=0$. On the other hand, a subgroup of $G$ that contains $K$ has at least three
generators. If it has finite index it is a closed surface group. Otherwise it is the group of a noncompact surface that contains a copy of $S$, and no component of the complement of $S$ is a disc.
Marchand gives another example of this kind (\cite{Marchand_isom}, Example~1.1). He shows that for subsurfaces of closed surfaces one has to replace scl by a relative Gromov norm.

\subsection{Free products of abelian groups}\label{subsection:abelian}
We need these groups for Part~III: if the number of letters $b^{\pm1}$ in a sequence of words is bounded, then the limit of the values is the scl of an element of $\Z^d*\Z$ (Proposition~\ref{proposition:limitwords}).

Let $G=A_1*\cdots*A_n$, where each $A_i$ is a finitely generated free abelian group. By the Kurosh subgroup theorem (\cite{Serre}, \S~I.5.5) a finitely generated subgroup of $G$ is a free product of a free group and of subgroups of conjugates of the $A_i$. An abelian subgroup is therefore infinite cyclic, or
contained in a conjugate of some $A_i$. The simplest subgroups that are not abelian are the free products $P*Q$ of two abelian groups. If all the $A_i$ are cyclic, these are the free subgroups of rank two, and the next result is Corollary~\ref{corollary:ranktwo}.

\begin{corollary}\label{corollary:F}
Let $P$ and $Q$ be nontrivial abelian subgroups of $G$ that do not commute with each other. Then the subgroup generated by $P$ and $Q$ is their free product $P*Q$, and it is isometrically embedded in $G$.
\end{corollary}

For example, let $G=\langle a,t\rangle*\langle b\rangle$ with $a$ and $t$ commuting. Then $\langle a,t\rangle$ and $bab$ generate a free product $\Z^2*\Z$, which is a proper subgroup of $G$, and scl in this subgroup is the same as scl in $G$.

The idea is to map $G$ to a free group, by sending each $A_i$ to $\Z$ in a generic way. The image of $P*Q$ is a free group of rank two, to which Corollary~\ref{corollary:ranktwo} applies. As the homomorphisms become more and more generic, nothing is lost in the limit. Here is the last point.

\begin{lemma}[generic projections]\label{lemma:generic}
Let $P$ and $Q$ be finitely generated free abelian groups, and let $\sigma_N:P*Q\to\Z*\Z$, for $N=1,2,\dots$, be free products of homomorphisms $P\to\Z$ and $Q\to\Z$. Suppose that for every nontrivial $x$ in $P$ or in $Q$ we have $\sigma_N(x)\ne0$ for all large $N$. Then for every boundary $C$ in $P*Q$
$$\lim_{N\to\infty}\scl(\sigma_N(C))=\scl(C).$$
\end{lemma}

Compare the surgery theorem of \cite{Calegari_sails} (Theorem~4.13 there), which concerns families of homomorphisms that vary along a line. The reason is simple. A surface for $\sigma_N(C)$ is built from discs and bands. The discs express relations between the exponents in $C$. The relations that hold for $\sigma_N(C)$, but not for $C$ itself, involve more and more terms as $N$ grows; so the discs that come from them are
large, and a surface cannot have many large discs.

\begin{proof}
By (S1) we have $\scl(\sigma_N(C))\le\scl(C)$. For the other direction we may assume that $C$ is integral, because $|\scl(\sigma_N(C))-\scl(\sigma_N(C'))|\le\scl(C-C')$ for all $N$; that none of its terms is trivial; and that they are cyclically reduced. So each term is an element of $P$ or of $Q$, or it is a product of nontrivial {\em syllables} which are alternately in $P$ and in $Q$. Let $2m$ be the total number of syllables in the terms of the second kind. If $N$ is
large, $\sigma_N$ does not kill any syllable, nor any term of the first kind.

Let $S$ be an admissible surface of degree $d$ for $\sigma_N(C)$. Here the terms of $\sigma_N(C)$ are the images of the terms of $C$, one for each, even if some of them become conjugate or inverse to each other. Represent $\Z*\Z$ by two circles joined by an edge, and cut $S$ along the preimage of the midpoint of the edge, after compressing circles and discarding closed components. The preimage consists of $md$ arcs, since the boundary of $S$ crosses the midpoint once between any two consecutive syllables. So
$$-\chi(S)\ge md-f,$$
where $f$ is the number of discs among the pieces. The boundary of a disc reads a cyclic sequence of syllables, all in $P$ or all in $Q$, whose sum is killed by $\sigma_N$. (It is not a term of the first kind, since those survive.)

Fix a number $L$. The boundaries of all the pieces together contain $2md$ syllables, so at most $2md/L$ of the discs have more than $L$ syllables. The other discs involve only finitely many different sums of syllables, whatever $d$ is. So if $N$ is large enough, depending on $C$ and $L$, all these sums vanish already in $P$ or in $Q$.

Now we build a surface for $C$ itself, from the same bands. We keep the discs with at most $L$ syllables. Consider all the other boundary circles on the side of $P$, say $k$ of them. The readings of all the circles on this side add up to zero in $P$, because $C$ is a boundary; so the readings of these $k$ circles add up to zero. Hence, if $k>0$, for every $M\ge1$ there
is a planar surface, with a map to a space for $P$, whose $k$ boundary circles go $M$ times around them. (If $k=1$ the reading is zero, and this is a disc.) It has Euler characteristic $2-k$. We do the same on the side of $Q$, with a second planar surface, and take $M$ copies of the discs and of the bands. Each of the $k$ circles repeats the old circle, with the places where the bands were attached, $M$ times; so the bands can be attached as before. This gives an admissible surface of degree $Md$ for $C$, whose Euler characteristic is at least $M(f-2md/L-md)$, up to an error that does not depend on
$M$. Divide by $2Md$ and let $M\to\infty$:
$$\scl(C)\ \le\ \frac{md-f}{2d}+\frac mL\ \le\ \frac{-\chi(S)}{2d}+\frac mL.$$
Since $S$ was arbitrary, $\scl(C)\le\scl(\sigma_N(C))+m/L$ for all large $N$, and $L$ was arbitrary too.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{corollary:F}]
Identify $A_i$ with $\Z^{d_i}$, and let $F$ be the free group on $a_1,\dots,a_n$. For $N\ge1$ let $\rho_N:G\to F$ be the homomorphism that sends $x=(x_1,\dots,x_{d_i})\in A_i$ to the power of $a_i$ with exponent $x_1+Nx_2+\cdots+N^{d_i-1}x_{d_i}$. If $x\ne0$ this exponent is not zero for large $N$. So for every nontrivial $g\in G$ we have
$\rho_N(g)\ne1$ for all large $N$: as soon as no syllable of $g$ is killed, its image is a reduced word.

Choose $p\in P$ and $q\in Q$ with $[p,q]\ne1$. For large $N$ the elements $\rho_N(p)$ and $\rho_N(q)$ do not commute. The groups $\rho_N(P)$ and $\rho_N(Q)$ are abelian subgroups of a free group, so they are cyclic, generated by elements $u_N$ and $v_N$ which do not commute, and therefore generate a free group of rank two. Let $H$ be the subgroup of $G$ generated by $P$ and $Q$. We have a
commutative diagram
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\node (a) at (0,1.3) {$P*Q$}; \node (b) at (3.2,1.3) {$H$}; \node (c) at (6.2,1.3) {$G$};
\node (d) at (0,0) {$\langle u_N\rangle*\langle v_N\rangle$}; \node (e) at (6.2,0) {$F$};
\draw[-{Stealth}] (a)--(b); \draw[-{Stealth}] (b)-- node[above,font=\small] {inclusion} (c);
\draw[-{Stealth}] (a)-- node[left] {$\sigma_N$} (d); \draw[-{Stealth}] (c)-- node[right] {$\rho_N$} (e);
\draw[-{Stealth}] (d)-- node[below] {$j_N$} (e);
\end{tikzpicture}
\end{center}
in which $\sigma_N$ is the free product of $P\to\langle u_N\rangle$ and $Q\to\langle v_N\rangle$, and $j_N$ is injective, hence isometric by Corollary~\ref{corollary:ranktwo}. For every nontrivial $x$ in $P$ or in $Q$ we have $\sigma_N(x)\ne0$ for all large $N$.

It follows that $P*Q\to H$ is injective: a nontrivial element of $P*Q$ has only finitely many syllables, so it survives in $\langle u_N\rangle*\langle v_N\rangle$ for large $N$, and hence in $F$. And if $C$ is a boundary in $P*Q$, then by (S1) and Corollary~\ref{corollary:ranktwo}
$$\scl_{P*Q}(C)\ \ge\ \scl_G(C)\ \ge\ \scl_F(\rho_N(C))\ =\ \scl(\sigma_N(C)).$$
By Lemma~\ref{lemma:generic} the right side converges to $\scl_{P*Q}(C)$.
\end{proof}
\section{Consequences of the Kurosh bound}\label{section:consequencesB}

By the Kurosh bound a word with small scl lies in a subgroup of small rank. We apply this to words with $\scl<1$, and then extend the bound to chains. This proves the half gap, Theorem~\ref{main:halfgap}, and is the starting point of Part~II.

\subsection{Below one}
\begin{corollary}\label{corollary:belowone}
Let $1\ne w\in[F,F]$ and $\scl(w)<1$. Then $w\in[Q,Q]$ for a subgroup $Q$ of rank two, and $\scl_Q(w)=\scl_F(w)$.
\end{corollary}
\begin{proof}
By Theorem~\ref{main:kurosh} we have $\kappa(w)\le2\scl(w)+1<3$. The second statement is Corollary~\ref{corollary:ranktwo}.
\end{proof}
The bound is the best possible, since $[a,b][a,c]$ has Kurosh rank three and $\scl=1$. Here is a surprising consequence.

\begin{corollary}\label{corollary:constant}
Let $w\in[F,F]$ have $\scl(w)<1$, and let $\phi:F\to F'$ be any homomorphism to a free group. Then either $\phi(w)=1$ or $\scl(\phi(w))=\scl(w)$.
\end{corollary}
\begin{proof}
Let $w\neq1$, and let $Q$ be as in Corollary~\ref{corollary:belowone}. If $\phi(w)\ne1$, then $\phi(Q)$ is not abelian. It is free, and is generated by two elements, so it has rank two, and $\phi$ is injective on $Q$. Now use Corollary~\ref{corollary:ranktwo} for $Q$ in $F$ and for $\phi(Q)$ in $F'$.
\end{proof}
Again this fails for $\scl=1$: the homomorphism that kills $c$ sends $[a,b][a,c]$ to $[a,b]$, of scl $\frac12$.

\subsection{The half gap for chains}\label{subsection:halfgap}
Now we prove Theorem~\ref{main:halfgap}. Let $C$ be an integral chain in a free group $F$ that is a boundary. The plan is to join the terms of $C$ to a single word, with new letters, and to apply the Kurosh bound to this word.

{\em Reduction.} Every nontrivial element of $F$ is a power of an element that is not a proper power, its {\em root}. For each root $u$, up to conjugation and inversion, collect all the terms of $C$ that are conjugate to powers of $u$, and replace them by the single term $u^N$, where $N$ is the sum of the exponents. If $N=0$ drop it. This does not change scl. We get a {\em reduced} chain $w_1+\cdots+w_b$: its terms are nontrivial words, and no two of them are conjugate to powers of the same element, up to inversion. If nothing is left, $\scl(C)=0$. So let $b\ge1$. Put
$$J=w_1\cdot t_2w_2t_2\inv\cdots t_bw_bt_b\inv\ \in\ F*\langle t_2,\dots,t_b\rangle .$$

\begin{lemma}[joining, scl]\label{lemma:joinscl}
$2\scl(J)=2\scl(w_1+\cdots+w_b)+b-1$.
\end{lemma}
In words: each of the new letters $t_j$ costs exactly $\frac12$. This is true for all nontrivial elements $w_1,\dots,w_b$ whose sum is a boundary; the chain need not be reduced. The proof joins circles by rectangles (Figure~\ref{figure:joining}), or cuts such rectangles.
\begin{proof}
No positive power of $J$ or of a $w_j$ is trivial, so admissible surfaces without closed components have no discs. Let $S$ be admissible for $J$, of degree $d$. Look at the preimage of the midpoint of the loop $t_j$, after removing circles as in (S2). The boundary of $S$ crosses the midpoint $d$ times in each direction, and an arc joins crossings in opposite directions; so there are $d$ arcs for each $j$. Cut $S$ along all these arcs. This raises $\chi$ by $d(b-1)$. Follow the new boundary. On one side of the arcs for $t_j$ it runs along $w_j$, comes to a letter $t_j\inv$, and is
led by an arc to the start of another copy of $w_j$. So there it consists of positive powers of $w_j$. On the other side it runs along $w_1$, is led across each pair $t_j$, $t_j\inv$, and comes to another copy of $w_1$. So we have an admissible surface of degree $d$ for $w_1+\cdots+w_b$, and $2\scl(w_1+\cdots+w_b)\le2\scl(J)-(b-1)$.

Conversely let $S'$ be admissible for $w_1+\cdots+w_b$, of degree $d$. For $j\ge2$ take the starting points of the $d$ laps over $w_j$. At the start of each lap over $w_1$ choose $b-1$ places, one after the other, for $j=2,\dots,b$. For each $j$ join the $d$ places for $j$ to the $d$ starting points over $w_j$ by rectangles, which map to the loop $t_j$. Attach them such that the result is oriented and one free side of each rectangle reads $t_j$, the other $t_j\inv$. This lowers $\chi$ by $d(b-1)$, and now the boundary reads positive powers of $J$, of total degree $d$.
\end{proof}

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\definecolor{markC}{RGB}{196,30,92}
\tikzset{tip/.style={-{Stealth[length=2.2mm,width=1.8mm]}},
 wa/.style={line width=1.3pt,tealA}, wb/.style={line width=1.3pt,rustB}, tt/.style={line width=1.3pt,goldC!85!black}}
\def\ra{1.35}\def\rb{0.85}\def\hh{.2}
\def\aa{8.52}\def\ab{13.61}
\draw[black!13,line width=7pt] (0,0) circle (\ra-.13);
\foreach \s in {-1,1}{\draw[black!13,line width=7pt] (\s*4.6,0) circle (\rb-.13);}
\foreach \s in {-1,1}{\draw[black!30,line width=.4pt] (\s*4.6,0) circle (\rb-.255);}
\draw[black!30,line width=.4pt] (0,0) circle (\ra-.255);
\node[font=\small,black!65] at (0,0) {rest of $S'$};
\foreach \s in {-1,1}{
  \fill[goldC!28] (\s*1.335,-\hh) rectangle (\s*3.774,\hh);
  \draw[markC,line width=1.1pt,densely dashed] (\s*2.55,-\hh) -- (\s*2.55,\hh);}
\draw[tt] (1.335,-\hh) -- (3.774,-\hh); \draw[tt] (3.774,\hh) -- (1.335,\hh);
\draw[tt] (-1.335,\hh) -- (-3.774,\hh); \draw[tt] (-3.774,-\hh) -- (-1.335,-\hh);
\draw[tt,tip] (1.9,-\hh) -- (2.05,-\hh); \draw[tt,tip] (3.2,\hh) -- (3.05,\hh);
\draw[tt,tip] (-1.9,\hh) -- (-2.05,\hh); \draw[tt,tip] (-3.2,-\hh) -- (-3.05,-\hh);
\node[font=\small] at (2.55,-.5) {$t_2$}; \node[font=\small] at (2.55,.5) {$t_2^{-1}$};
\node[font=\small] at (-2.55,.5) {$t_2$}; \node[font=\small] at (-2.55,-.5) {$t_2^{-1}$};
\draw[wa] (\aa:\ra) arc[start angle=\aa,end angle=180-\aa,radius=\ra];
\draw[wa] (180+\aa:\ra) arc[start angle=180+\aa,end angle=360-\aa,radius=\ra];
\draw[wa,tip] (84:\ra) arc[start angle=84,end angle=94,radius=\ra]; \draw[wa,tip] (264:\ra) arc[start angle=264,end angle=274,radius=\ra];
\node[font=\small] at (90:\ra+.28) {$w_1$}; \node[font=\small] at (270:\ra+.28) {$w_1$};
\draw[wb] ($(4.6,0)+(180+\ab:\rb)$) arc[start angle=180+\ab,end angle=540-\ab,radius=\rb];
\draw[wb,tip] ($(4.6,0)+(-6:\rb)$) arc[start angle=-6,end angle=8,radius=\rb];
\node[font=\small,right] at (4.6+\rb+.08,0) {$w_2$};
\draw[wb] ($(-4.6,0)+(\ab:\rb)$) arc[start angle=\ab,end angle=360-\ab,radius=\rb];
\draw[wb,tip] ($(-4.6,0)+(174:\rb)$) arc[start angle=174,end angle=188,radius=\rb];
\node[font=\small,left] at (-4.6-\rb-.08,0) {$w_2$};
\fill (\aa:\ra) circle (1.9pt) (180+\aa:\ra) circle (1.9pt);
\fill ($(4.6,0)+(180+\ab:\rb)$) circle (1.9pt) ($(-4.6,0)+(\ab:\rb)$) circle (1.9pt);
\end{tikzpicture}
\caption{Joining for $b=2$, in degree $d=2$. Here $S'$ has three boundary circles: one runs twice over $w_1$, the others once over $w_2$. (Only collars of the circles are drawn, in grey.) Two rectangles over $t_2$ join the starts of the laps (black dots). Follow the arrows: the new boundary is one circle, and it reads $w_1\,t_2w_2t_2\inv$ twice. If we cut the rectangles along the dashed arcs, which lie over the midpoint of the loop $t_2$, we get the three circles back.}
\label{figure:joining}
\end{figure}

\begin{lemma}[joining, rank]\label{lemma:joinrank}
$\kappa(J)=b+\min\sum_k(r_k-1)$. The minimum is over all ways to divide $w_1,\dots,w_b$ into sublists, and for each sublist over all subgroups of $F$, of rank $r_k$, that contain conjugates of its terms whose sum is a boundary in this subgroup.
\end{lemma}
\begin{proof}
If we replace $w_j$ by a conjugate, $J$ changes by an automorphism of $F*\langle t_2,\dots,t_b\rangle$, up to conjugation. So we may assume that the $w_j$ are cyclically reduced, and then $J$ is cyclically reduced.

Let $H$ be a subgroup of rank $\kappa(J)$ with $J\in[H,H]$, up to conjugation, and let $\Gamma$ be its core graph over the rose. The loop $J$ crosses each edge of $\Gamma$ with total sign $0$, and it uses all the edges, as in \S~\ref{subsection:best}. Each of the letters $t_j$, $t_j\inv$ occurs just once in $J$. So both occurrences run over the same edge, and {\em $\Gamma$ has exactly one edge with the letter $t_j$}. After crossing it, the loop runs along $w_j$ and comes back to the same end of this edge. So $w_j$ is read along a closed loop in $\Gamma$, for each $j\ge2$, and then for $j=1$ too. Remove the $b-1$ edges $t_j$ from $\Gamma$, but no
vertices. What is left is covered by the loops $w_j$, which together cross each edge with total sign $0$. So each component carries a sublist, whose sum is a boundary in its group. If the ranks of the components are $r_k$, then $\sum_k(r_k-1)=|E|-|V|=(\kappa(J)-1)-(b-1)$.

Conversely, given subgroups as in the lemma, take their graphs, and connect them by hairs and by one edge for each $t_j$, so that $J$ can be read along a closed path. The new graph has rank $1+(b-1)+\sum_k(r_k-1)$, and $J$ is a boundary in it.
\end{proof}

These lemmas give the Kurosh bound for chains.
\begin{theorem}\label{theorem:chainbound}
Let $C=w_1+\cdots+w_b$ be a reduced integral chain that is a boundary, $b\ge1$. Then $2\scl(C)\ge\min\sum_k(r_k-1)$, where the minimum is as in Lemma~\ref{lemma:joinrank}. All $r_k$ are at least $2$, so $\scl(C)\ge\frac12$.
\end{theorem}
In words: divide the terms into groups, each of which is a boundary in some subgroup, and take these subgroups as small as possible. Each subgroup of rank $r_k$ then costs $r_k-1$, as for a single word.
\begin{proof}
In Lemma~\ref{lemma:joinrank} no $r_k$ is $1$: otherwise some of the terms would be conjugate to nontrivial powers of one element with exponents that add up to $0$, so there would be at least two of them, and $C$ would not be reduced. By Theorem~\ref{main:kurosh} for the word $J$, and the two lemmas,
$$
2\scl(C)=2\scl(J)-(b-1)\ \ge\ \kappa(J)-b\ =\ \min\sum_k(r_k-1)\ \ge\ 1.\qedhere$$
\end{proof}
Together with the reduction this proves Theorem~\ref{main:halfgap}. Moreover, chains with $\scl<1$ come from rank two, just like words.

\begin{corollary}\label{corollary:chainsbelowone}
Let $C$ be a reduced integral chain, not empty, that is a boundary and has $\scl(C)<1$. Then there is a subgroup $Q$ of rank two that contains conjugates of all the terms of $C$, whose sum $C_Q$ is a boundary in $Q$, and $\scl_Q(C_Q)=\scl_F(C)$.
\end{corollary}
\begin{proof}
By the theorem there are subgroups as in Lemma~\ref{lemma:joinrank} with $\sum_k(r_k-1)\le2\scl(C)<2$, and all $r_k$ are at least $2$. So there is just one of them, and it has rank two. The last statement is Corollary~\ref{corollary:ranktwo}.
\end{proof}

For chains with real coefficients the theorem is false, of course, since scl is homogeneous. Integrality enters in the Kurosh bound, which is about words.

\subsection{Sharpness}
\begin{proposition}\label{proposition:sharp}
The Kurosh bound is an equality for $[a_1,b_1]\cdots[a_g,b_g]$, where $\kappa=2g$, and for $[a,b][a,c]\,[a_1,b_1]\cdots[a_m,b_m]$, where $\kappa=3+2m$.
\end{proposition}
\begin{proof}
Let $u\in[A,A]$ and $v\in[B,B]$ be nontrivial elements of two free groups. In $A*B$ we have $\kappa(uv)=\kappa(u)+\kappa(v)$. To see this, join graphs for $A$ and $B$ by an edge. The loop $uv$ crosses it once in each direction, so the core graph of a subgroup of least rank that carries $uv$ has exactly one edge over it; if we remove this edge, we get carriers for $u$ and for $v$. The other inequality is clear. And $\scl(uv)\le\scl(u)+\scl(v)+\frac12$: join a surface for $u$ and a surface for $v$, of the same degree $d$, by $d$ rectangles. So if the Kurosh bound is an equality for $u$ and
for $v$, then it is one for $uv$. It is an equality for $[a,b]$, and for $[a,b][a,c]$, where $\kappa=3$ and $\scl=1$ (Example~\ref{example:turns}).
\end{proof}

\subsection{Primitivity rank}
The {\em primitivity rank} $\pi(w)$ of Puder \cite{Puder_primitive} is the least rank of a subgroup $H$ of $F$ that contains $w$, but not as an element of a basis; it is infinite if there is no such $H$. If $1\ne w\in[Q,Q]$, then $w$ is not part of a basis of $Q$. So $\pi(w)\le\kappa(w)$, and Theorem~\ref{main:kurosh} gives

\begin{corollary}[Heuer's conjecture]\label{corollary:heuer}
$2\scl(w)\ge\pi(w)-1$ for every nontrivial $w\in[F,F]$.
\end{corollary}
Cashen and Hoffmann had verified this for all words of length at most $16$ in the free group of rank four (\cite{Cashen_Hoffmann}, Proposition~4.4). It would also follow from an inequality of Wilton for a stable version of $\pi$ (\cite{Wilton_curvature}, Lemma~10.9), if this version is equal to $\pi-1$, as Wilton conjectured (\cite{PS}, Conjecture~4.7).
\section{Further consequences of the isometry theorem}\label{section:further}

The results of this section are not used in the rest of the paper.

\subsection{Bounded cohomology}\label{subsection:bounded}
Scl is dual to quasimorphisms, by a theorem of Bavard \cite{Bavard}, and these are part of the bounded cohomology $H^2_b$. Theorem~\ref{theorem:strong} gives a statement in every degree. If $F$ had a retraction onto $K$, every bounded cohomology class of $K$ would extend to $F$. In general there is none, but there is one {\em on average}.

Let $\Omega$ be a finite set on which $F$ acts from the right. A {\em reading} of $F$ in $K$ is a map $\alpha:\Omega\times F\to K$ with $\alpha(p,gh)=\alpha(p,g)\,\alpha(pg,h)$. In words: to read $gh$ from the state $p$, first read $g$. This takes us to the state $pg$, and from there we read $h$. Figure~\ref{figure:twostates} is an example. (Such a map is called a {\em cocycle}. To pull back bounded cohomology along a cocycle, and to take the mean, is a known method; see \cite{Monod_Shalom} and \cite{Moraschini_Savini}, \S~3. If $K$ is a measure free factor of $F$ in the sense of Gaboriau \cite{Gaboriau_ME}, there is even a cocycle over a probability space that is right on all of $K$.)

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round,every node/.style={font=\small}]
\coordinate (0) at (0,0); \coordinate (1) at (4,0);
\draw[aedge] (0) to[bend left=28] node[above=2pt] {$a\;\mapsto\;1$} (1);
\draw[aedge] (1) to[bend left=28] node[below=2pt] {$a\;\mapsto\;x$} (0);
\draw[bloop] (0) .. controls (-1.9,1.3) and (-1.9,-1.3) .. node[left=2pt] {$b\;\mapsto\;y$} (0);
\draw[bloop] (1) .. controls (5.9,-1.3) and (5.9,1.3) .. node[right=2pt] {$b\;\mapsto\;yx^{-1}$} (1);
\fill (0) circle (2pt); \fill (1) circle (2pt);
\node[below=3pt] at (0) {$0$}; \node[below=3pt] at (1) {$1$};
\end{tikzpicture}
\caption{Two ways to read $F(a,b)$ in $K=\langle x,y\rangle$, where $x=a^2$ and $y=ba$. A word in $a$ and $b$ is read by following it from one of the two states and multiplying the labels. The elements of $K$ are read as themselves from both states.}
\label{figure:twostates}
\end{figure}

\begin{proposition}\label{proposition:reading}
Let $K$ be a compressed subgroup of a free group $F$ of finite rank, with basis $k_1,\dots,k_r$, and let $\epsilon>0$. There is a reading of $F$ in $K$ with finitely many states such that, for every $k\in K$, we have $\alpha(p,k)=k$ for all but a proportion $\epsilon|k|$ of the states $p$, where $|k|$ is the length of $k$ in the basis.
\end{proposition}
\begin{proof}
Take the cover of Theorem~\ref{theorem:strong}. Let $\Omega$ be the set of its vertices, and let $pg$ be the end of the lift of $g$ that starts at $p$. Let $y(p,g)$ be the word that we read along this lift, in the free group $E$ on the edges of the cover. Then $y(p,gh)=y(p,g)\,y(pg,h)$. The lifts of the $k_i$ that are kept are part of a basis of $E$. So there is a homomorphism $\phi:E\to K$ that sends each kept lift $y(p,k_i)$ to $k_i$, and the other elements of the basis to $1$. Put $\alpha(p,g)=\phi(y(p,g))$. This is a reading, and
$\alpha(p,k)=k$ if all the $|k|$ lifts of basis elements that are used on the way are kept. For each letter of $k$, the lift that is used there runs through all the lifts of this basis element, each once, when $p$ runs through $\Omega$. So each letter spoils at most a proportion $\epsilon$ of the states.
\end{proof}

A bounded $n$-cochain on a group $G$ is a bounded function $\varphi:G^{n+1}\to\R$ that is invariant under left multiplication of all the variables. With the usual coboundary these cochains compute $H^n_b(G;\R)$, and the norm of a class is the infimum of $\sup|\varphi|$ over the cocycles that represent it \cite{Gromov}.

\begin{theorem}\label{theorem:bounded}
Let $K$ be a compressed subgroup of a free group $F$. For every $n$ there is a linear map $H^n_b(K;\R)\to H^n_b(F;\R)$ that does not increase the norm, and whose composition with the restriction to $K$ is the identity. So every class of $K$ is the restriction of a class of $F$ with the same norm.
\end{theorem}
\begin{proof}
$K$ lies in a free factor of $F$ of finite rank, onto which $F$ retracts. So we may assume that $F$ has finite rank. Choose finite sets $A_1\subset A_2\subset\cdots$ with union $K$, and for each $j$ a reading $\alpha_j$ with state set $\Omega_j$ that is right on each element of $A_j$, except for a proportion $1/j$ of the states. For a bounded cochain $\varphi$ on $K$ let
$$(\Phi_j\varphi)(g_0,\dots,g_n)=\frac1{|\Omega_j|}\sum_{p\in\Omega_j}\varphi\bigl(\alpha_j(p,g_0),\dots,\alpha_j(p,g_n)\bigr).$$
This is again an invariant cochain: we have $\alpha_j(p,gg_i)=\alpha_j(p,g)\,\alpha_j(pg,g_i)$, the common factor on the left does not matter to $\varphi$, and $p\mapsto pg$ permutes the states. Here it is important that all the variables are read from the same state. Clearly $\sup|\Phi_j\varphi|\le\sup|\varphi|$, and $\Phi_j$ commutes with the coboundary. If all $k_i$ lie in $A_j$, then $(\Phi_j\varphi)(k_0,\dots,k_n)$ differs from $\varphi(k_0,\dots,k_n)$ by at most $2(n+1)\sup|\varphi|/j$.

Now let $\Phi\varphi$ be the pointwise limit of the $\Phi_j\varphi$ along a fixed nonprincipal ultrafilter. Then $\Phi$ is linear, commutes with the coboundary and does not increase the supremum, and $\Phi\varphi$ restricts to $\varphi$ on $K$. So it induces the map that we want; and for a class $c$ of $K$ with image $\Phi c$ we have $\|c\|\le\|\Phi c\|\le\|c\|$, as restriction does not increase the norm either.
\end{proof}

Hull and Osin \cite{Hull_Osin}, and in all degrees Frigerio, Pozzetti and Sisto \cite{FPS}, extended classes from hyperbolically embedded subgroups of any group, if the classes vanish in ordinary cohomology. The new point here is that the norm does not go up.

\subsection{Intersections}\label{subsection:inert}
Write $\bar r(H)=\max(\rank H-1,0)$. A finitely generated subgroup $K$ of $F$ is {\em strongly inert} if for every finitely generated subgroup $M$ of $F$
$$\sum_{MgK}\bar r(M\cap gKg\inv)\ \le\ \bar r(M),$$
where the sum is over the double cosets. This notion is due to Ivanov \cite{Ivanov_inert}. {\em Inert} subgroups, for which one asks only that $\bar r(M\cap K)\le\bar r(M)$, were introduced by Dicks and Ventura \cite{Dicks_Ventura}. Taking for $M$ a subgroup that contains $K$, we see that strongly inert subgroups are compressed. The converse is a theorem of Jaikin-Zapirain \cite{Jaikin}, which answered a question of Dicks and Ventura \cite{Dicks_Ventura}; his proof uses $L^2$-invariants. The Main Lemma of \S~\ref{section:rows} gives an elementary proof.

\begin{theorem}[\cite{Jaikin}]\label{theorem:inert}
Every compressed subgroup of a free group is strongly inert.
\end{theorem}
In words: all the intersections of $M$ with conjugates of $K$ together are no larger than $M$, if we measure size by $\bar r$.
\begin{proof}
Let $K$ be compressed and $M$ finitely generated. We may assume that $F$ has finite rank. Let $X$ and $Z$ be the core graphs of $K$ and $M$, immersed in the rose, and let $W$ be their fibre product. Its vertices are the pairs of a vertex of $X$ and a vertex of $Z$, and its edges are the pairs of edges with the same letter. The components of $W$ that are not trees belong to the double cosets with $M\cap gKg\inv\ne1$, and carry these groups \cite{Stallings}. Let $W_1$ be the union of the components of rank at least two. The sum in the theorem is $|E(W_1)|-|V(W_1)|$. We may assume that it is positive.

{\em Rows.} Apply the Main Lemma of \S~\ref{section:rows} to $X$ and the rose. For every $\delta>0$ there is a cover of the rose, of some degree $d$, in which all but a proportion $\delta$ of the rows $c_{p,x}\inv\,y_{p,b}\,c_{pb,x'}$ of each edge of $X$ are kept, and the kept rows form a partial basis. We lift them once more. The letters $b$ act on the vertices of $Z$ by partial injections, since $Z$ is immersed. Extend these to permutations; let $y_{p,b}$ act as $b$ does, and let the hairs $c_{p,x}$ act trivially. By (P2) all lifts of the kept rows form a partial basis. For an edge of $W$, consisting of an edge $e$ of $X$ from $x$ to $x'$ and an edge $z$ of $Z$ from $v$ to $v'$, one of these lifts is
$$c_{p,(x,v)}\inv\;y_{p,z}\;c_{pb,(x',v')} .$$
So we can keep at least $(1-\delta)d$ rows for each edge of $W$, and all together form a partial basis.

{\em Count.} Let $Z_1$ be the image of $W_1$ in $Z$, and choose for each vertex $v$ of $Z_1$ a vertex $w(v)$ of $W_1$ over it. Every row of $W_1$ is a product of elements of two kinds and their inverses: $c_{p,w(v)}\inv y_{p,z}c_{pb,w(v')}$, for the edges $z$ of $Z_1$, and $c_{p,w}\inv c_{p,w(v)}$, for the other vertices $w$ of $W_1$ over $v$. There are $d|E(Z_1)|+d(|V(W_1)|-|V(Z_1)|)$ of these elements. A partial basis in a group generated by $q$ elements has at most $q$ entries, as one sees in homology. Hence
$$(1-\delta)|E(W_1)|\le|E(Z_1)|+|V(W_1)|-|V(Z_1)|.$$
Let $\delta\to0$: the sum in the theorem is at most $|E(Z_1)|-|V(Z_1)|$. Since $Z$ is connected and $Z_1$ is not empty, there are at least as many edges of $Z$ outside $Z_1$ as vertices. So this number is at most $|E(Z)|-|V(Z)|=\rank M-1$.
\end{proof}
\part*{Part II. Order}
\section{Rigid lists}\label{section:rigid}

In this part we prove that the values of scl are well ordered, for words and for integral chains at the same time. In \S\S~\ref{section:rigidorder}--\ref{section:compare} Part~I is used only through the inequality \eqref{equation:rankbound} below. This section shows that it is enough to study chains in which it costs something to tell two occurrences of a letter apart.

Two words get a new meaning in this part. A {\em level} is a scale at which we look at a word: at level $0$ we see its letters, at level $1$ tiles made of a few powers of letters, at level $2$ tiles made of those tiles, and so on. A {\em step} is the substitution that leads from one level to the next finer one: it replaces each tile by the smaller tiles in it. (In \S\S~\ref{section:levels} and \ref{section:end} the levels were the floors of a cover, and the steps were those of a construction.) The definitions are in \S~\ref{subsection:grouping}.

\subsection{Lists}\label{subsection:lists}
Let $F$ be a free group with a fixed basis, whose elements we call {\em letters}. A {\em list} is a reduced integral chain $C=w_1+\cdots+w_b$ in $F$, with $b\ge1$, that is a boundary. (``Reduced'' was defined in \S~\ref{subsection:halfgap}: the terms are nontrivial, and no two of them can be combined into one. That $C$ is a boundary means that in all terms together each letter has total exponent $0$.) We write the terms as cyclically reduced words, and we do not distinguish between a word and its cyclic rotations. The {\em length} of $C$ is the
number of letters in all its terms together. When we count the letters of $C$, we mean those letters of the basis that occur in it.

A nontrivial word in $[F,F]$ is a list with one term. By the reduction in \S~\ref{subsection:halfgap}, every integral chain that is a boundary has $\scl=0$ or the same scl as a list.

For a list $C$ let
$$r(C)=\min\sum_k(r_k-1)$$
be the minimum in Lemma~\ref{lemma:joinrank}: it is taken over all ways to distribute the terms over subgroups of ranks $r_k$, such that in each of the subgroups the sum of (conjugates of) its terms is a boundary. So $r(C)=\kappa(J(C))-b$, where $J(C)$ is the word that joins the terms with $b-1$ new letters. If $C$ is a single word $w$, then $r(C)=\kappa(w)-1$. By Theorem~\ref{theorem:chainbound},
\begin{equation}\label{equation:rankbound}
1\le r(C)\le2\scl(C),
\end{equation}
and all $r_k$ are at least two. We think of $r(C)$ as the number of independent things that $C$ needs.

\begin{lemma}[maps]\label{lemma:maps}
Let $\varphi:F\to F'$ be a homomorphism of free groups, and let $C$ be an integral chain in $F$ that is a boundary, such that $\varphi(C)$, taken term by term, is a list. Then $C$ is a list too, $\scl(\varphi(C))\le\scl(C)$ and $r(\varphi(C))\le r(C)$. If $r(\varphi(C))=r(C)$ then $\scl(\varphi(C))=\scl(C)$.
\end{lemma}
In words: a map that does not lower $r$ does not lower scl.
\begin{proof}
If a term of $C$ were trivial, or if two terms were conjugate to powers of the same element, up to inversion, then the same would be true for $\varphi(C)$. Homomorphisms do not increase scl, and if the terms of $C$ are distributed over certain subgroups, then those of $\varphi(C)$ are distributed over their images, whose ranks are not larger.

Now suppose that $r(\varphi(C))=r(C)$. Extend $\varphi$ to the new letters by $t_j\mapsto t_j$. Then it takes $J(C)$ to $J(\varphi(C))$, and both words have the same Kurosh rank $b+r(C)$. Let $H$ be a subgroup of this rank with $J(C)\in[H,H]$. Its image $\varphi(H)$ carries $J(\varphi(C))$, so it cannot have smaller rank. Since free groups of finite rank are Hopfian, $\varphi:H\to\varphi(H)$ is an isomorphism. Both $H$ and $\varphi(H)$ are compressed, because they have the least rank possible for the word that they carry, as in \eqref{equation:I}. By
Theorem~\ref{main:isometry}, used twice, $\scl(J(C))=\scl_H(J(C))=\scl_{\varphi(H)}(J(\varphi(C)))=\scl(J(\varphi(C)))$. Subtract $\frac{b-1}2$ on both sides (Lemma~\ref{lemma:joinscl}).
\end{proof}

\subsection{Few letters}
Let $\Gamma$ be a finite graph, perhaps not connected, and suppose that $C$ is given by closed edge paths without backtracking in $\Gamma$, which together cross each edge with total sign $0$. {\em We read each edge as a letter of its own.} Then $C$ is a chain in the free group on the edges of $\Gamma$, and a boundary. The paths in one component $\Gamma_k$ of $\Gamma$ lie, up to conjugation, in the subgroup $\pi_1(\Gamma_k)$, and their sum is a boundary there. So if $C$ is a list and there is a path in each component, then
\begin{equation}\label{equation:graphbound}
r(C)\le\sum_k\big(\rank\pi_1(\Gamma_k)-1\big)=-\chi(\Gamma).
\end{equation}

\begin{definition}
A list $C$ is {\em economical} if at most $3\,r(C)$ letters occur in it.
\end{definition}

\begin{lemma}\label{lemma:economical}
For every list $C^\circ$ there is an economical list $C$ with the same scl, the same $r$ and the same number of terms. It is not longer than $C^\circ$. If it is equally long, then it has at least as many letters as $C^\circ$.
\end{lemma}
\begin{proof}
Choose subgroups that realize the minimum $r(C^\circ)$. Represent them by their core graphs over the rose, and let $\Gamma$ be the disjoint union of these graphs. The terms of $C^\circ$ run along closed paths without backtracking in $\Gamma$. They use every edge: if not, remove an unused edge, and then all components without paths. Since core graphs have no vertices of valence one, no component that we remove is a tree, so $-\chi$ goes down; but what is left still carries $C^\circ$. This contradicts the choice of the subgroups.

All components have rank at least two. So we can forget the vertices of valence two. Now all valences are at least three, and the paths of $C^\circ$ still use all the edges. Read each edge as a letter of its own. This gives a chain $C$ in a free group $F_\Gamma$. Reading instead the labels along the edges we get a homomorphism $F_\Gamma\to F$ which takes $C$ to $C^\circ$, up to conjugation of the terms. By Lemma~\ref{lemma:maps} and \eqref{equation:graphbound}
$$r(C^\circ)\le r(C)\le-\chi(\Gamma)=r(C^\circ).$$
So there is equality, and $\scl(C)=\scl(C^\circ)$ by the last part of Lemma~\ref{lemma:maps}. Since $2|E|\ge3|V|$ we have $|E|\le3(|E|-|V|)=3\,r(C)$. Finally, each edge of $\Gamma$ is labelled by a word with at least one letter. So $C$ is not longer than $C^\circ$. If it is equally long, each edge carries just one letter, and each letter of $C^\circ$ occurs on some edge.
\end{proof}

\begin{example}
Let $C^\circ$ be the word $[a'a,b]=a'ab\,a\inv a'^{-1}b\inv$. It has three letters and $r=1$, since it lies in $[Q,Q]$ for $Q=\langle a'a,b\rangle$. The core graph of $Q$ has two vertices. If we forget the one of valence two, we read $C=[c,b]$, which is shorter.
\end{example}

\subsection{Marking}
To {\em mark} a list $C$ means to choose a letter $a$ and a set of occurrences of $a^{\pm1}$ in the terms of $C$, not empty and not all of them, and to replace them by $a'^{\pm1}$, where $a'$ is a new letter. The marking is {\em balanced} if the new chain $C'$ is again a boundary, i.e.\ if the chosen occurrences have total sign $0$. The map $a'\mapsto a$ takes $C'$ back to $C$. So by Lemma~\ref{lemma:maps} $C'$ is a list, and
\begin{equation}\label{equation:gain}
\scl(C')\ge\scl(C),\qquad r(C')\ge r(C),\qquad\text{and}\quad\scl(C')=\scl(C)\ \text{ if }\ r(C')=r(C).
\end{equation}
The difference $\scl(C')-\scl(C)$ is the {\em gain} of the marking.

\begin{definition}
Let $0<g\le\frac12$. The list $C$ is {\em $g$-rigid} if every balanced marking of $C$ has gain at least $g$.
\end{definition}

\begin{lemma}\label{lemma:careful}
Let $C$ be a list, let $u>\scl(C)$, and suppose that no list with the same number of terms as $C$ and with larger $r$ has its value in the interval $[\scl(C),u)$. Let $0<g\le\min(\frac12,u-\scl(C))$. Then there is an economical $g$-rigid list with the same scl, the same $r$ and the same number of terms as $C$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lemma:economical} we may assume that $C$ is economical. If it is not $g$-rigid, it has a balanced marking $C'$ with gain less than $g$. The value of $C'$ is in $[\scl(C),u)$. So $r(C')=r(C)$ by hypothesis, and $\scl(C')=\scl(C)$ by \eqref{equation:gain}. Now $C'$ has the same length as $C$, and one letter more. Apply Lemma~\ref{lemma:economical} to $C'$. We get an economical list which is shorter than $C$, or equally long with more letters. Go on in this way. This stops, since the number of letters never exceeds $3\,r(C)$.
\end{proof}

What this means: if one cannot raise the rank for a small price, then one can choose the letters in such a way that every further distinction between two occurrences of a letter has a definite price.

\subsection{What remains to be proved}
\begin{theorem}[number of terms]\label{theorem:terms}
Let $0<g\le\frac12$ and $V>0$. There is a number $B_1(V,g)$ such that every economical $g$-rigid list $C$ with $\scl(C)\le V$ has at most $B_1(V,g)$ terms.
\end{theorem}

\begin{theorem}[rigid lists]\label{theorem:rigidorder}
Let $0<g\le\frac12$ and $V>0$. The values of scl on economical $g$-rigid lists with $\scl\le V$, in free groups of any rank, are well ordered.
\end{theorem}

These theorems are proved in \S\S~\ref{section:rigidorder}--\ref{section:compare}. Here we show that they are enough.

\begin{proof}[Proof of Theorem~\ref{main:wellordered} and of the second part of Theorem~\ref{main:chains}, given Theorem~\ref{theorem:rigidorder}]
It is enough to show that there is no infinite strictly decreasing sequence of values of lists. Suppose there is one, with limit $s_\infty$. All its values are greater than $s_\infty$. By \eqref{equation:rankbound}, lists with $\scl<s_\infty+1$ have $r\le2s_\infty+2$. So there is a largest $r$ with the following property: for every $\delta>0$ there is a list with $r(C)=r$ and $s_\infty<\scl(C)<s_\infty+\delta$. Hence there is $u$ with $s_\infty<u\le s_\infty+1$ such that no list with $r(C)>r$ has its value in $(s_\infty,u)$. Choose lists $C_1,C_2,\dots$ with $r(C_n)=r$ whose
values decrease strictly to $s_\infty$, all of them less than $\frac12(s_\infty+u)$, and put $g=\frac12(u-s_\infty)$. By Lemma~\ref{lemma:careful} each $C_n$ has the same value as an economical $g$-rigid list. This contradicts Theorem~\ref{theorem:rigidorder}.
\end{proof}

\begin{proof}[Proof of the first part of Theorem~\ref{main:chains}, given Theorem~\ref{theorem:terms}]
Let $C$ be a list with $\scl(C)\le V$. Now we allow the rank to go up. Put $g=\frac14$ and make $C$ economical. As long as there is a balanced marking of gain less than $\frac14$, use it and make the new list economical again. The number of terms does not change. If $r$ stays the same then so does scl, and, as in the proof of Lemma~\ref{lemma:careful}, this can happen only finitely many times in a row. If $r$ goes up, then scl goes up by less than $\frac14$. After $j$ such steps we have
$$1+j\ \le\ r\ \le\ 2\scl\ \le\ 2V+\tfrac j2 ,$$
so $j\le4V-2$. Hence the process stops, at an economical $\frac14$-rigid list with $\scl\le V+\frac j4\le2V$. So we can take $B(V)=B_1(2V,\frac14)$.
\end{proof}
\section{Rigid lists are well ordered: the plan}\label{section:rigidorder}

This section and the next six contain the proofs of Theorems~\ref{theorem:terms} and \ref{theorem:rigidorder}. We begin with an outline, an example and some conventions.

\subsection{The proof in plain words}\label{subsection:plain}
{\bf Rigid lists are repetitive.} In a rigid list it costs something to tell two occurrences of a letter apart. An extremal surface of degree $d$ is made of at most $\mathrm{const}\cdot d$ long strips, so it can pay for a bounded number of distinctions only. Now group the letters into tiles, by a rule that looks only at the neighbourhood. If there were many kinds of tiles, we could mark one letter in all the tiles of one kind, and do this for each kind; each time the surface would have to pay. So
there are boundedly many kinds of tiles. This argument can be repeated with tiles of tiles, and so on, {\em with the same bounds at every scale}. So a word in a rigid list has the form $f_1f_2\cdots f_i(a^{l})$: a long product of substitutions between alphabets of bounded size, applied to a power of one letter. The number of scales is not bounded. A tile may contain a high power of a smaller tile, and the exponents are not bounded either.

\smallskip
{\bf What is cheap.} There are two cheap operations on a surface.
\begin{itemize}
\item {\em Changing powers.} Where a power of a tile faces a power of the same tile, we can insert more copies, or take some out, on both sides at once. This costs nothing. So the exponents at one scale can be changed almost for free, provided that certain linear equations between them are not violated (\S~\ref{section:powers}).
\item {\em Changing the map inside.} At each scale the surface can be cut along the edge of the region in which its two sides match tile by tile. If little happens near this scale, then the inside can be mapped in a new way and glued back at a small cost (\S~\ref{section:cut}).
\end{itemize}
What does ``little'' mean? We measure the trouble at a scale, and call it {\em damage}. Each strip begins to match at one scale only, and each of its ends has a short history. So the total trouble, {\em added up over all scales}, is at most $\mathrm{const}\cdot d$ (\S~\ref{section:frontier}). It need not be small at any particular scale. But among $k$ disjoint groups of scales there is one with trouble at most $\mathrm{const}\cdot d/k$.

\smallskip
{\bf What is expensive.} In a list with several terms, some terms are used up at finer scales than others: they become a power of a single tile, and stop. If this happens at some scale, then the trouble there is at least $\mathrm{const}\cdot d$, because homology classes are integral. So it happens at boundedly many scales, and there are boundedly many terms (\S~\ref{section:chains}). This is Theorem~\ref{theorem:terms}.

\smallskip
{\bf Finite records.} A substitution may have huge exponents. But what it does near the edge of the matched region is described by a table of bounded size, its {\em record} (\S~\ref{subsection:states}). Records can be multiplied, and there are finitely many. So in a long product of substitutions we can find many consecutive factors with the same record $e$, and such that $e^2=e$. A theorem of Simon says that the whole
sequence can be arranged in this way, in a tree of bounded height. Factors with the same record $e=e^2$ are what we call similar. The point is this: {\em a product with such a record acts on the closed words that we read along the edge like the identity, up to one conjugation,} except at the few places where something special happens. So the outside of the region can hardly see which product with this record is there. This is why a long product of this kind can be replaced by any other one with the same record, at a small cost, provided that a few similar factors follow it.

\smallskip
{\bf What must be compared.} Let $x$ and $y$ be two rigid lists. We write $x\le_ky$ if they differ in two ways only. First, some exponents are different, but each linear equation with coefficients up to $k$ that holds for the exponents of $y$ also holds for those of $x$. For instance, if $k=10$, then $(100,200)$ in $y$ can become $(70,140)$ in $x$, but not $(70,141)$ (if these numbers count as long; short exponents are never changed). Second, $y$ may contain long products of at least $k$ similar factors where $x$ has some other product of factors with the same record. Only the last few factors, at the coarse end, have to correspond to each other. The main step (\S~\ref{section:compare}) is an inequality
\begin{equation}\label{equation:plan}
x\le_ky\quad\Longrightarrow\quad\scl(x)\le\scl(y)+\frac{C_x}k ,
\end{equation}
where $C_x$ depends on $x$ but not on $y$. We start with the best surface {\em for $y$} and turn it into a surface for $x$: change the exponents, and then cut in the cheapest place inside each of the long products and change the map, so that the product in $y$ acts like the one in $x$.

\smallskip
{\bf Why the order of the choices matters.} It is easy to see that every infinite sequence of rigid lists contains a term $x$ and later terms $y_1,y_2,\dots$ such that for each $k$ we have $x\le_ky_n$ as soon as $n$ is large. So first $x$ is fixed. Then we choose $k$, so large that $C_x/k$ is small. Only then do we go out in the sequence to find $y$. It follows that $\scl(x)\le\lim_n\scl(y_n)$, and the sequence cannot decrease strictly. The opposite inequality is false in general: a sequence of values may increase.

\smallskip
{\bf Where rigidity is used.} It bounds the number of kinds of tiles. Beyond this, {\em only the list $y$ has to be rigid.} A long product of substitutions from one alphabet to itself need not be invertible. But if $y$ is rigid, then its image is one of finitely many subgroups, and the product acts on this subgroup as an automorphism (\S~\ref{subsection:smallimages}). Without this we could not undo it, and put another product in its place. Of $x$ we only use its sequence of substitutions, which is finite and was fixed before $k$.

\subsection{The running example}\label{subsection:example}
Put $p=a^2b$ and $q=p^3c=(a^2b)^3c$, and
\begin{equation}\label{equation:example}
w=q^{\,m+n}\;a\;q^{-m}\;b\inv\,q^{-n}\;a\inv b .
\end{equation}
With $X=bq^m$ and $Y=q^n$ this is the word $XYa\,X\inv Y\inv a\inv$, up to conjugation. It bounds a torus with one boundary circle, of degree one (Figure~\ref{figure:surface}). So $\scl(w)=\frac12$. There are powers inside powers: the exponents $2$ and $3$ inside $q$, and $m$, $n$ and $m+n$ at the top. Figure~\ref{figure:scales} shows the tiles for $m=n=3$; how they are found is explained in \S~\ref{subsection:grouping}.

The example shows how scales, strips and exponents work, but it is {\em not} rigid. Its surface is so simple that all markings which follow the strips are free. A rigid word with several scales is too complicated to draw.

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=.965cm,y=1cm,line cap=butt,line join=round]
\fill[rustB] (14.8215,0) rectangle (14.9420,.34);
\fill[tealA] (0.0000,0) rectangle (0.1205,.34);
\fill[tealA] (0.1205,0) rectangle (0.2410,.34);
\fill[rustB] (0.2410,0) rectangle (0.3615,.34);
\fill[tealA] (0.3615,0) rectangle (0.4820,.34);
\fill[tealA] (0.4820,0) rectangle (0.6025,.34);
\fill[rustB] (0.6025,0) rectangle (0.7230,.34);
\fill[tealA] (0.7230,0) rectangle (0.8435,.34);
\fill[tealA] (0.8435,0) rectangle (0.9640,.34);
\fill[rustB] (0.9640,0) rectangle (1.0845,.34);
\fill[goldC] (1.0845,0) rectangle (1.2050,.34);
\fill[tealA] (1.2050,0) rectangle (1.3255,.34);
\fill[tealA] (1.3255,0) rectangle (1.4460,.34);
\fill[rustB] (1.4460,0) rectangle (1.5665,.34);
\fill[tealA] (1.5665,0) rectangle (1.6870,.34);
\fill[tealA] (1.6870,0) rectangle (1.8075,.34);
\fill[rustB] (1.8075,0) rectangle (1.9280,.34);
\fill[tealA] (1.9280,0) rectangle (2.0485,.34);
\fill[tealA] (2.0485,0) rectangle (2.1690,.34);
\fill[rustB] (2.1690,0) rectangle (2.2895,.34);
\fill[goldC] (2.2895,0) rectangle (2.4100,.34);
\fill[tealA] (2.4100,0) rectangle (2.5305,.34);
\fill[tealA] (2.5305,0) rectangle (2.6510,.34);
\fill[rustB] (2.6510,0) rectangle (2.7715,.34);
\fill[tealA] (2.7715,0) rectangle (2.8920,.34);
\fill[tealA] (2.8920,0) rectangle (3.0125,.34);
\fill[rustB] (3.0125,0) rectangle (3.1330,.34);
\fill[tealA] (3.1330,0) rectangle (3.2535,.34);
\fill[tealA] (3.2535,0) rectangle (3.3740,.34);
\fill[rustB] (3.3740,0) rectangle (3.4945,.34);
\fill[goldC] (3.4945,0) rectangle (3.6150,.34);
\fill[tealA] (3.6150,0) rectangle (3.7355,.34);
\fill[tealA] (3.7355,0) rectangle (3.8560,.34);
\fill[rustB] (3.8560,0) rectangle (3.9765,.34);
\fill[tealA] (3.9765,0) rectangle (4.0970,.34);
\fill[tealA] (4.0970,0) rectangle (4.2175,.34);
\fill[rustB] (4.2175,0) rectangle (4.3380,.34);
\fill[tealA] (4.3380,0) rectangle (4.4585,.34);
\fill[tealA] (4.4585,0) rectangle (4.5790,.34);
\fill[rustB] (4.5790,0) rectangle (4.6995,.34);
\fill[goldC] (4.6995,0) rectangle (4.8200,.34);
\fill[tealA] (4.8200,0) rectangle (4.9405,.34);
\fill[tealA] (4.9405,0) rectangle (5.0610,.34);
\fill[rustB] (5.0610,0) rectangle (5.1815,.34);
\fill[tealA] (5.1815,0) rectangle (5.3020,.34);
\fill[tealA] (5.3020,0) rectangle (5.4225,.34);
\fill[rustB] (5.4225,0) rectangle (5.5430,.34);
\fill[tealA] (5.5430,0) rectangle (5.6635,.34);
\fill[tealA] (5.6635,0) rectangle (5.7840,.34);
\fill[rustB] (5.7840,0) rectangle (5.9045,.34);
\fill[goldC] (5.9045,0) rectangle (6.0250,.34);
\fill[tealA] (6.0250,0) rectangle (6.1455,.34);
\fill[tealA] (6.1455,0) rectangle (6.2660,.34);
\fill[rustB] (6.2660,0) rectangle (6.3865,.34);
\fill[tealA] (6.3865,0) rectangle (6.5070,.34);
\fill[tealA] (6.5070,0) rectangle (6.6275,.34);
\fill[rustB] (6.6275,0) rectangle (6.7480,.34);
\fill[tealA] (6.7480,0) rectangle (6.8685,.34);
\fill[tealA] (6.8685,0) rectangle (6.9890,.34);
\fill[rustB] (6.9890,0) rectangle (7.1095,.34);
\fill[goldC] (7.1095,0) rectangle (7.2300,.34);
\fill[tealA] (7.2300,0) rectangle (7.3505,.34);
\fill[goldC!45] (7.3505,0) rectangle (7.4710,.34);
\fill[rustB!45] (7.4710,0) rectangle (7.5915,.34);
\fill[tealA!45] (7.5915,0) rectangle (7.7120,.34);
\fill[tealA!45] (7.7120,0) rectangle (7.8325,.34);
\fill[rustB!45] (7.8325,0) rectangle (7.9530,.34);
\fill[tealA!45] (7.9530,0) rectangle (8.0735,.34);
\fill[tealA!45] (8.0735,0) rectangle (8.1940,.34);
\fill[rustB!45] (8.1940,0) rectangle (8.3145,.34);
\fill[tealA!45] (8.3145,0) rectangle (8.4350,.34);
\fill[tealA!45] (8.4350,0) rectangle (8.5555,.34);
\fill[goldC!45] (8.5555,0) rectangle (8.6760,.34);
\fill[rustB!45] (8.6760,0) rectangle (8.7965,.34);
\fill[tealA!45] (8.7965,0) rectangle (8.9170,.34);
\fill[tealA!45] (8.9170,0) rectangle (9.0375,.34);
\fill[rustB!45] (9.0375,0) rectangle (9.1580,.34);
\fill[tealA!45] (9.1580,0) rectangle (9.2785,.34);
\fill[tealA!45] (9.2785,0) rectangle (9.3990,.34);
\fill[rustB!45] (9.3990,0) rectangle (9.5195,.34);
\fill[tealA!45] (9.5195,0) rectangle (9.6400,.34);
\fill[tealA!45] (9.6400,0) rectangle (9.7605,.34);
\fill[goldC!45] (9.7605,0) rectangle (9.8810,.34);
\fill[rustB!45] (9.8810,0) rectangle (10.0015,.34);
\fill[tealA!45] (10.0015,0) rectangle (10.1220,.34);
\fill[tealA!45] (10.1220,0) rectangle (10.2425,.34);
\fill[rustB!45] (10.2425,0) rectangle (10.3630,.34);
\fill[tealA!45] (10.3630,0) rectangle (10.4835,.34);
\fill[tealA!45] (10.4835,0) rectangle (10.6040,.34);
\fill[rustB!45] (10.6040,0) rectangle (10.7245,.34);
\fill[tealA!45] (10.7245,0) rectangle (10.8450,.34);
\fill[tealA!45] (10.8450,0) rectangle (10.9655,.34);
\fill[rustB!45] (10.9655,0) rectangle (11.0860,.34);
\fill[goldC!45] (11.0860,0) rectangle (11.2065,.34);
\fill[rustB!45] (11.2065,0) rectangle (11.3270,.34);
\fill[tealA!45] (11.3270,0) rectangle (11.4475,.34);
\fill[tealA!45] (11.4475,0) rectangle (11.5680,.34);
\fill[rustB!45] (11.5680,0) rectangle (11.6885,.34);
\fill[tealA!45] (11.6885,0) rectangle (11.8090,.34);
\fill[tealA!45] (11.8090,0) rectangle (11.9295,.34);
\fill[rustB!45] (11.9295,0) rectangle (12.0500,.34);
\fill[tealA!45] (12.0500,0) rectangle (12.1705,.34);
\fill[tealA!45] (12.1705,0) rectangle (12.2910,.34);
\fill[goldC!45] (12.2910,0) rectangle (12.4115,.34);
\fill[rustB!45] (12.4115,0) rectangle (12.5320,.34);
\fill[tealA!45] (12.5320,0) rectangle (12.6525,.34);
\fill[tealA!45] (12.6525,0) rectangle (12.7730,.34);
\fill[rustB!45] (12.7730,0) rectangle (12.8935,.34);
\fill[tealA!45] (12.8935,0) rectangle (13.0140,.34);
\fill[tealA!45] (13.0140,0) rectangle (13.1345,.34);
\fill[rustB!45] (13.1345,0) rectangle (13.2550,.34);
\fill[tealA!45] (13.2550,0) rectangle (13.3755,.34);
\fill[tealA!45] (13.3755,0) rectangle (13.4960,.34);
\fill[goldC!45] (13.4960,0) rectangle (13.6165,.34);
\fill[rustB!45] (13.6165,0) rectangle (13.7370,.34);
\fill[tealA!45] (13.7370,0) rectangle (13.8575,.34);
\fill[tealA!45] (13.8575,0) rectangle (13.9780,.34);
\fill[rustB!45] (13.9780,0) rectangle (14.0985,.34);
\fill[tealA!45] (14.0985,0) rectangle (14.2190,.34);
\fill[tealA!45] (14.2190,0) rectangle (14.3395,.34);
\fill[rustB!45] (14.3395,0) rectangle (14.4600,.34);
\fill[tealA!45] (14.4600,0) rectangle (14.5805,.34);
\fill[tealA!45] (14.5805,0) rectangle (14.7010,.34);
\fill[tealA!45] (14.7010,0) rectangle (14.8215,.34);
\filldraw[fill=tealA!14,draw=black!65,line width=.4pt] (0.0000,0.550) rectangle (0.3615,0.850);
\node[font=\tiny] at (0.1807,0.695) {$\mathsf{p}$};
\filldraw[fill=tealA!14,draw=black!65,line width=.4pt] (0.3615,0.550) rectangle (0.7230,0.850);
\node[font=\tiny] at (0.5423,0.695) {$\mathsf{p}$};
\filldraw[fill=goldC!30,draw=black!65,line width=.4pt] (0.7230,0.550) rectangle (1.2050,0.850);
\node[font=\tiny] at (0.9640,0.695) {$\mathsf{p}_{+}$};
\filldraw[fill=tealA!14,draw=black!65,line width=.4pt] (1.2050,0.550) rectangle (1.5665,0.850);
\node[font=\tiny] at (1.3858,0.695) {$\mathsf{p}$};
\filldraw[fill=tealA!14,draw=black!65,line width=.4pt] (1.5665,0.550) rectangle (1.9280,0.850);
\node[font=\tiny] at (1.7472,0.695) {$\mathsf{p}$};
\filldraw[fill=goldC!30,draw=black!65,line width=.4pt] (1.9280,0.550) rectangle (2.4100,0.850);
\node[font=\tiny] at (2.1690,0.695) {$\mathsf{p}_{+}$};
\filldraw[fill=tealA!14,draw=black!65,line width=.4pt] (2.4100,0.550) rectangle (2.7715,0.850);
\node[font=\tiny] at (2.5907,0.695) {$\mathsf{p}$};
\filldraw[fill=tealA!14,draw=black!65,line width=.4pt] (2.7715,0.550) rectangle (3.1330,0.850);
\node[font=\tiny] at (2.9523,0.695) {$\mathsf{p}$};
\filldraw[fill=goldC!30,draw=black!65,line width=.4pt] (3.1330,0.550) rectangle (3.6150,0.850);
\node[font=\tiny] at (3.3740,0.695) {$\mathsf{p}_{+}$};
\filldraw[fill=tealA!14,draw=black!65,line width=.4pt] (3.6150,0.550) rectangle (3.9765,0.850);
\node[font=\tiny] at (3.7957,0.695) {$\mathsf{p}$};
\filldraw[fill=tealA!14,draw=black!65,line width=.4pt] (3.9765,0.550) rectangle (4.3380,0.850);
\node[font=\tiny] at (4.1573,0.695) {$\mathsf{p}$};
\filldraw[fill=goldC!30,draw=black!65,line width=.4pt] (4.3380,0.550) rectangle (4.8200,0.850);
\node[font=\tiny] at (4.5790,0.695) {$\mathsf{p}_{+}$};
\filldraw[fill=tealA!14,draw=black!65,line width=.4pt] (4.8200,0.550) rectangle (5.1815,0.850);
\node[font=\tiny] at (5.0008,0.695) {$\mathsf{p}$};
\filldraw[fill=tealA!14,draw=black!65,line width=.4pt] (5.1815,0.550) rectangle (5.5430,0.850);
\node[font=\tiny] at (5.3622,0.695) {$\mathsf{p}$};
\filldraw[fill=goldC!30,draw=black!65,line width=.4pt] (5.5430,0.550) rectangle (6.0250,0.850);
\node[font=\tiny] at (5.7840,0.695) {$\mathsf{p}_{+}$};
\filldraw[fill=tealA!14,draw=black!65,line width=.4pt] (6.0250,0.550) rectangle (6.3865,0.850);
\node[font=\tiny] at (6.2058,0.695) {$\mathsf{p}$};
\filldraw[fill=tealA!14,draw=black!65,line width=.4pt] (6.3865,0.550) rectangle (6.7480,0.850);
\node[font=\tiny] at (6.5672,0.695) {$\mathsf{p}$};
\filldraw[fill=goldC!30,draw=black!65,line width=.4pt] (6.7480,0.550) rectangle (7.2300,0.850);
\node[font=\tiny] at (6.9890,0.695) {$\mathsf{p}_{+}$};
\filldraw[fill=black!7,draw=black!65,line width=.4pt] (7.2300,0.550) rectangle (7.4710,0.850);
\filldraw[fill=tealA!14,draw=black!65,line width=.4pt] (7.4710,0.550) rectangle (7.8325,0.850);
\node[font=\tiny] at (7.6517,0.695) {$\mathsf{p}$};
\filldraw[fill=tealA!14,draw=black!65,line width=.4pt] (7.8325,0.550) rectangle (8.1940,0.850);
\node[font=\tiny] at (8.0132,0.695) {$\mathsf{p}$};
\filldraw[fill=tealA!14,draw=black!65,line width=.4pt] (8.1940,0.550) rectangle (8.5555,0.850);
\node[font=\tiny] at (8.3748,0.695) {$\mathsf{p}$};
\filldraw[fill=goldC!30,draw=black!65,line width=.4pt] (8.5555,0.550) rectangle (9.0375,0.850);
\node[font=\tiny] at (8.7965,0.695) {$\mathsf{p}_{+}$};
\filldraw[fill=tealA!14,draw=black!65,line width=.4pt] (9.0375,0.550) rectangle (9.3990,0.850);
\node[font=\tiny] at (9.2182,0.695) {$\mathsf{p}$};
\filldraw[fill=tealA!14,draw=black!65,line width=.4pt] (9.3990,0.550) rectangle (9.7605,0.850);
\node[font=\tiny] at (9.5798,0.695) {$\mathsf{p}$};
\filldraw[fill=goldC!30,draw=black!65,line width=.4pt] (9.7605,0.550) rectangle (10.2425,0.850);
\node[font=\tiny] at (10.0015,0.695) {$\mathsf{p}_{+}$};
\filldraw[fill=tealA!14,draw=black!65,line width=.4pt] (10.2425,0.550) rectangle (10.6040,0.850);
\node[font=\tiny] at (10.4232,0.695) {$\mathsf{p}$};
\filldraw[fill=tealA!14,draw=black!65,line width=.4pt] (10.6040,0.550) rectangle (10.9655,0.850);
\node[font=\tiny] at (10.7847,0.695) {$\mathsf{p}$};
\filldraw[fill=black!7,draw=black!65,line width=.4pt] (10.9655,0.550) rectangle (11.2065,0.850);
\filldraw[fill=tealA!14,draw=black!65,line width=.4pt] (11.2065,0.550) rectangle (11.5680,0.850);
\node[font=\tiny] at (11.3872,0.695) {$\mathsf{p}$};
\filldraw[fill=tealA!14,draw=black!65,line width=.4pt] (11.5680,0.550) rectangle (11.9295,0.850);
\node[font=\tiny] at (11.7488,0.695) {$\mathsf{p}$};
\filldraw[fill=tealA!14,draw=black!65,line width=.4pt] (11.9295,0.550) rectangle (12.2910,0.850);
\node[font=\tiny] at (12.1103,0.695) {$\mathsf{p}$};
\filldraw[fill=goldC!30,draw=black!65,line width=.4pt] (12.2910,0.550) rectangle (12.7730,0.850);
\node[font=\tiny] at (12.5320,0.695) {$\mathsf{p}_{+}$};
\filldraw[fill=tealA!14,draw=black!65,line width=.4pt] (12.7730,0.550) rectangle (13.1345,0.850);
\node[font=\tiny] at (12.9537,0.695) {$\mathsf{p}$};
\filldraw[fill=tealA!14,draw=black!65,line width=.4pt] (13.1345,0.550) rectangle (13.4960,0.850);
\node[font=\tiny] at (13.3152,0.695) {$\mathsf{p}$};
\filldraw[fill=goldC!30,draw=black!65,line width=.4pt] (13.4960,0.550) rectangle (13.9780,0.850);
\node[font=\tiny] at (13.7370,0.695) {$\mathsf{p}_{+}$};
\filldraw[fill=tealA!14,draw=black!65,line width=.4pt] (13.9780,0.550) rectangle (14.3395,0.850);
\node[font=\tiny] at (14.1587,0.695) {$\mathsf{p}$};
\filldraw[fill=black!7,draw=black!65,line width=.4pt] (14.3395,0.550) rectangle (14.9420,0.850);
\filldraw[fill=tealA!22,draw=black!65,line width=.4pt] (0.0000,1.050) rectangle (1.2050,1.410);
\node[font=\scriptsize] at (0.6025,1.230) {$\mathsf{q}$};
\filldraw[fill=tealA!22,draw=black!65,line width=.4pt] (1.2050,1.050) rectangle (2.4100,1.410);
\node[font=\scriptsize] at (1.8075,1.230) {$\mathsf{q}$};
\filldraw[fill=tealA!22,draw=black!65,line width=.4pt] (2.4100,1.050) rectangle (3.6150,1.410);
\node[font=\scriptsize] at (3.0125,1.230) {$\mathsf{q}$};
\filldraw[fill=tealA!22,draw=black!65,line width=.4pt] (3.6150,1.050) rectangle (4.8200,1.410);
\node[font=\scriptsize] at (4.2175,1.230) {$\mathsf{q}$};
\filldraw[fill=tealA!22,draw=black!65,line width=.4pt] (4.8200,1.050) rectangle (6.0250,1.410);
\node[font=\scriptsize] at (5.4225,1.230) {$\mathsf{q}$};
\filldraw[fill=tealA!22,draw=black!65,line width=.4pt] (6.0250,1.050) rectangle (7.2300,1.410);
\node[font=\scriptsize] at (6.6275,1.230) {$\mathsf{q}$};
\filldraw[fill=black!7,draw=black!65,line width=.4pt] (7.2300,1.050) rectangle (8.5555,1.410);
\node[font=\scriptsize] at (7.8927,1.230) {$\mathsf{q}_1^{-1}$};
\filldraw[fill=tealA!22,draw=black!65,line width=.4pt] (8.5555,1.050) rectangle (9.7605,1.410);
\node[font=\scriptsize] at (9.1580,1.230) {$\mathsf{q}^{-1}$};
\filldraw[fill=tealA!22,draw=black!65,line width=.4pt] (9.7605,1.050) rectangle (10.9655,1.410);
\node[font=\scriptsize] at (10.3630,1.230) {$\mathsf{q}^{-1}$};
\filldraw[fill=black!7,draw=black!65,line width=.4pt] (10.9655,1.050) rectangle (12.2910,1.410);
\node[font=\scriptsize] at (11.6283,1.230) {$\mathsf{q}_2^{-1}$};
\filldraw[fill=tealA!22,draw=black!65,line width=.4pt] (12.2910,1.050) rectangle (13.4960,1.410);
\node[font=\scriptsize] at (12.8935,1.230) {$\mathsf{q}^{-1}$};
\filldraw[fill=black!7,draw=black!65,line width=.4pt] (13.4960,1.050) rectangle (14.9420,1.410);
\node[font=\scriptsize] at (14.2190,1.230) {$\mathsf{t}$};
\filldraw[fill=black!7,draw=black!65,line width=.4pt] (0.0000,1.620) rectangle (10.9655,1.980);
\node[font=\scriptsize] at (5.4828,1.800) {$\mathsf{q}^6\,\mathsf{q}_1^{-1}\,\mathsf{q}^{-2}$};
\filldraw[fill=black!7,draw=black!65,line width=.4pt] (10.9655,1.620) rectangle (14.9420,1.980);
\node[font=\scriptsize] at (12.9537,1.800) {$\mathsf{q}_2^{-1}\,\mathsf{q}^{-1}\,\mathsf{t}$};
\node[font=\scriptsize,black!70,left] at (-.05,0.17) {level 0};
\node[font=\scriptsize,black!70,left] at (-.05,0.70) {level 1};
\node[font=\scriptsize,black!70,left] at (-.05,1.23) {level 2};
\node[font=\scriptsize,black!70,left] at (-.05,1.80) {level 3};
\draw[line width=1pt] (0,-.12) -- (0,2.12);
\draw[decorate,decoration={brace,mirror,amplitude=3pt},black!70] (0.072,-.1) -- node[below=3pt,font=\scriptsize,black] {$q^{6}$} (7.182,-.1);
\draw[decorate,decoration={brace,mirror,amplitude=3pt},black!70] (7.399,-.1) -- node[below=3pt,font=\scriptsize,black] {$q^{-3}$} (10.966,-.1);
\draw[decorate,decoration={brace,mirror,amplitude=3pt},black!70] (11.146,-.1) -- node[below=3pt,font=\scriptsize,black] {$q^{-3}$} (14.701,-.1);
\node[font=\scriptsize,below] at (7.290,-0.12) {$a$};
\node[font=\scriptsize,below] at (11.038,-0.08) {$b^{-1}$};
\node[font=\scriptsize,below] at (14.822,-0.12) {$a^{-1}b$};
\draw[black!75,line width=.5pt] (7.3505,.17) -- (14.8215,.17);
\draw[black!45,line width=.4pt] (0,-.28) -- (0,-.84) (1.2050,-.28) -- (4.6,-.84);
\filldraw[fill=tealA!30,draw=black!65,line width=.4pt] (0.00,-1.18) rectangle (0.46,-.84); \node[font=\scriptsize] at (0.23,-1.01) {$a$};
\filldraw[fill=tealA!30,draw=black!65,line width=.4pt] (0.46,-1.18) rectangle (0.92,-.84); \node[font=\scriptsize] at (0.69,-1.01) {$a$};
\filldraw[fill=rustB!30,draw=black!65,line width=.4pt] (0.92,-1.18) rectangle (1.38,-.84); \node[font=\scriptsize] at (1.15,-1.01) {$b$};
\filldraw[fill=tealA!30,draw=black!65,line width=.4pt] (1.38,-1.18) rectangle (1.84,-.84); \node[font=\scriptsize] at (1.61,-1.01) {$a$};
\filldraw[fill=tealA!30,draw=black!65,line width=.4pt] (1.84,-1.18) rectangle (2.30,-.84); \node[font=\scriptsize] at (2.07,-1.01) {$a$};
\filldraw[fill=rustB!30,draw=black!65,line width=.4pt] (2.30,-1.18) rectangle (2.76,-.84); \node[font=\scriptsize] at (2.53,-1.01) {$b$};
\filldraw[fill=tealA!30,draw=black!65,line width=.4pt] (2.76,-1.18) rectangle (3.22,-.84); \node[font=\scriptsize] at (2.99,-1.01) {$a$};
\filldraw[fill=tealA!30,draw=black!65,line width=.4pt] (3.22,-1.18) rectangle (3.68,-.84); \node[font=\scriptsize] at (3.45,-1.01) {$a$};
\filldraw[fill=rustB!30,draw=black!65,line width=.4pt] (3.68,-1.18) rectangle (4.14,-.84); \node[font=\scriptsize] at (3.91,-1.01) {$b$};
\filldraw[fill=goldC!30,draw=black!65,line width=.4pt] (4.14,-1.18) rectangle (4.60,-.84); \node[font=\scriptsize] at (4.37,-1.01) {$c$};
\node[font=\scriptsize,anchor=west] at (4.75,-1.01) {the letters of one tile $\mathsf q$, enlarged};
\end{tikzpicture}
\caption{The cyclic word \eqref{equation:example} with $m=n=3$, cut open at one place, and its tiles. At level $0$ the letters $a,b,c$ are teal, orange and yellow; inverse letters are pale and have a line through them. At level $1$ we see $\mathsf p=aab$ and $\mathsf p_+=aabc$ (yellow), up to inversion. The other tiles there have no name in the text. At level $2$ the tile $\mathsf q=\mathsf p^2\mathsf p_+$ expands to $q$; the tiles
$\mathsf q_1$ and $\mathsf q_2$ expand to $qa\inv$ and $qb$, and $\mathsf t$ expands to $q\inv a\inv b$. At level $3$ there are two tiles, and level $4$ is one tile, the whole word.}
\label{figure:scales}
\end{figure}

\subsection{Conventions}\label{subsection:conventions}
We fix $V\geq\frac12$ and $g$ with $0<g\le\frac12$. The constants $C_0,C_1,\dots$, $c_0,c_1,\dots$ and $E,R,L,\Theta,Q,M$ {\em depend only on $V$ and $g$}. They do not depend on the list, on the surface, on its degree, or on the number of scales. They are listed in Appendix~\ref{subsection:table}, in the order in which they are chosen, together with the notation. ``Bounded'' means bounded by such a constant, and $O(t)$ means at most $Ct$ with such a constant $C$.

{\em Surfaces.} In \S\S~\ref{section:tiles}--\ref{section:compare} we use {\em extremal} surfaces without closed components, as in \S~\ref{section:background}. If $S$ is such a surface for a list $C$, of degree $d$, then $-\chi(S)=2d\scl(C)$. We call the boundary components of $S$ its {\em sides}. A side runs along one term of $C$, any number of times and always in the positive direction; all sides over one term together run $d$ times along it. In \S~\ref{subsection:normal} we shall see that most of the estimates hold for all surfaces of cost at most $V+1$.

{\em Maps.} In a product $f\!f'$ of maps the factor $f'$ acts first. Two homomorphisms $\phi,\phi':G\to F'$ {\em agree up to one conjugation} on a subgroup $\Pi$ of $G$ if there is one $c\in F'$ with $\phi'(\lambda)=c\,\phi(\lambda)\,c\inv$ for all $\lambda\in\Pi$.

\section{Strips and tiles}\label{section:tiles}

In this section we divide the words of a rigid list into tiles, at every scale, and show that there are boundedly many kinds of tiles at each scale (Proposition~\ref{proposition:R}). (Recall that a list is a reduced chain that is a boundary, and that in a $g$-rigid list every balanced marking costs at least $g$.)

\subsection{Strips}\label{subsection:strips}
Let $S$ be an extremal surface for a list $C$, of degree $d$. As in \S~\ref{subsection:bands}, $S$ is a union of bands and polygons. Let $l(P)$ be the number of corners of the polygon $P$. As in \eqref{equation:euler} we have $\sum_P(l(P)-2)=-2\chi(S)$. There are no polygons with one corner, since the terms are cyclically reduced. A polygon with two corners just joins two parallel bands. A maximal string of parallel bands is a {\em strip}. It has two {\em banks}, which lie on sides of $S$ and read a word and its inverse. A string of parallel bands cannot close up to an annulus: this would give positive
powers of two terms of $C$, or of one term, that are conjugate to inverses of each other, and $C$ is reduced. So each strip has two ends, at polygons with at least three corners, and
\begin{equation}\label{equation:strips}
2\,\#\{\text{strips}\}=\sum_{l(P)\ge3}l(P)\ \le\ \sum_P3\,(l(P)-2)=-6\chi(S)=12\,d\scl(C).
\end{equation}
So there are at most $6(V+1)d$ strips whenever $\scl(C)\le V+1$. We put $C_0=6(V+1)$. Every letter on $\bd S$ lies on exactly one bank. (We allow $V+1$ since we shall change lists a little.)

\begin{lemma}\label{lemma:broken}
Let $O$ be a nonempty set of occurrences of $a^{\pm1}$ in $C$, for one letter $a$. We say that $O$ {\em breaks} a band of $S$ if one of the two letters that the band joins is in $O$ and the other is not. If the total sign of $O$ is not $0$, then $O$ breaks at least $d$ bands. If it is $0$ and $O$ is not the set of all occurrences of $a^{\pm1}$, then the marking of $O$ has gain at most $\frac1{2d}\#\{\text{broken bands}\}$. So if $C$ is $g$-rigid and $O$ is not the set of all occurrences of $a^{\pm1}$, then $O$ breaks at least $2gd$ bands.
\end{lemma}
\begin{proof}
Count the occurrences on $\bd S$ that belong to $O$, with signs. We get $d$ times an integer. A band with both letters in $O$ contributes $0$, and a broken band $\pm1$. This proves the first statement. For the second, write the new letter as $a'=Za$; this is a change of basis. We have to change the boundary of $S$ so that it reads $Za$, or $a\inv Z\inv$, at the places in $O$. A band
with both letters in $O$ just carries $Za$ instead of $a$. In a broken band put a small hole which reads $Z\inv$ or $Z$, to compensate for the letter $Z^{\pm1}$ on one side. The holes have total sign $0$. So we can join them in pairs by annuli. This raises $-\chi$ by the number of broken bands. The last statement follows, since $2gd\le d$.
\end{proof}

\subsection{Grouping}\label{subsection:grouping}
We now describe $C$ by a hierarchy of tiles. The letters of $C$ are the {\em tiles of level $0$}, and $A_0$ is the set of these letters, up to inversion. Suppose that we have reached level $i$. Then some of the terms of $C$ are written as cyclic words $W$ in an alphabet $A_i$, without cancellation. We say that these terms are {\em present} at level $i$. {\em Finer} means smaller level, and {\em coarser} means larger level. We number the letters of each alphabet; the numbering is part of the data. So an alphabet with $r$ letters is just $\{1,\dots,r\}$, and we can compare the alphabets and the groups $F(A_i)$ for different lists. A {\em symbol} is a letter or the inverse of a letter.

A maximal power $a^l$ in $W$, where $a$ is a symbol and $l\ge1$, is called a {\em run} of length $l$. A run counts as one unit, {\em no matter how long it is.} There are two possibilities.
\begin{itemize}
\item {\em The term stops.} If $W$ is a power $a^{l}$ of a single symbol, we record this power, and the term is not present at the levels $i+1,i+2,\dots$.
\item {\em The term goes on.} Otherwise $W$ has at least two runs. We read it as a periodic word on a line, and cut the line at some of the gaps between the runs, such that
\begin{equation}\label{equation:cuts}
\text{\em no two consecutive gaps are cut, and of any three consecutive gaps at least one is cut.}
\end{equation}
\end{itemize}
The line falls into pieces of two or three complete runs, for instance $a^{l_1}b^{l_2}$. These are the tiles of level $i+1$, or {\em parents}; the tiles of level $i$ in them are their {\em children}. Two parents get the same name if they are the same string of runs {\em including the lengths}, and inverse names if they are inverse strings. (No string is its own inverse. We say {\em string} for any finite sequence; a {\em list} is always a chain.) The names form the alphabet $A_{i+1}$. We get a homomorphism
$$f_{i+1}:F(A_{i+1})\to F(A_i),$$
which sends each name to its string of runs. {\em Expanding tiles by $f_{i+1}$ causes no cancellation in the terms.} Each tile has at least two children. So a term has at most half as many tiles at level $i+1$ as at level $i$, and every term stops at some level. Let $N$ be the last level at which a term stops.

The homomorphism $f_{i+1}$, together with the powers $a^{l}$ of the terms that stop at level $i$, is called the {\em step} from level $i+1$ to level $i$. We write $f_{i+1}$ for the step too. If some term stops at level $i$ we call it a {\em terminal step}, otherwise an {\em ordinary step}. The last step $f_{N+1}$ is terminal, and $A_{N+1}$ is empty. The steps determine the list:
\begin{equation}\label{equation:term}
\text{\em a term that stops at level $i$ as the power $a^l$ is }\ f_1f_2\cdots f_i(a^{l}).
\end{equation}
Since $C$ is reduced, {\em the terms that stop at one level are powers of different letters.}

\smallskip
{\bf The rule for the cuts} must be local. The colors in it are chosen by a trick of Cole and Vishkin \cite{Cole_Vishkin}, which is known in computer science as deterministic coin tossing. To replace short pieces of a word by new letters, and to do this again and again, is a well-known method for long words \cite{MSU}; Je\.z used it, with powers of one letter as units, to solve equations in free monoids \cite{Jez}. Here is our version. Color each gap by the pair of symbols next to it, up to inversion: the gap between $a^{l_1}$ and $b^{l_2}$ gets the color $(a,b)\sim(b\inv,a\inv)$. Consecutive gaps have different colors, since neighbouring runs have different symbols which are not inverse to each other. If $A_i$ has $r$ letters there are at most $4r^2$ colors. Write them as binary numbers with $n_r=\lceil\log_2(4r^2)\rceil$ digits. Now give each gap a new color. For each of its two neighbours find the first digit where the old colors differ; the
new color is the set of these one or two positions, together with the gap's own digits there. {\em Consecutive gaps still have different new colors}: they compare the same position, and have different digits there. There are at most $4n_r^2$ new colors. Finally go through the new colors in a fixed order, which depends only on $r$. When a color has its turn, cut at all gaps of this color which have no neighbour that is already cut. The result satisfies \eqref{equation:cuts}. It is periodic, it is the same if the word is read backwards, and it depends only on the line and on the numbering of $A_i$, not on the
term that the line comes from.

Whether a gap is cut depends only on the {\em symbols} of the $\Lambda(r)=4n_r^2+2$ runs on each side of it, not on their lengths. For the new color of a gap depends on two runs on each side, and the decision depends on the new colors at distance less than $4n_r^2$. We call $\Lambda(r)$ the {\em sight} of the rule. What matters is that it grows only like $(\log r)^2$.

\begin{example}\label{example:tiles}
Figure~\ref{figure:scales} was computed with this procedure, without the recoloring and for one order of the colors. In $(aab)^3c(aab)^3c\cdots$ the runs are $aa,b,aa,b,aa,b,c,\dots$. The parents are $\mathsf p=aab$, and $\mathsf p_+=aabc$ where a $c$ follows. At level $1$ we see the runs $\mathsf p^2,\mathsf p_+,\mathsf p^2,\mathsf p_+,\dots$, which are grouped to $\mathsf q=\mathsf p^2\mathsf p_+$. At level $2$ we get, for general $m$ and $n$, the six runs
\begin{equation}\label{equation:W2}
\mathsf q^{\,m+n}\;\mathsf q_1\inv\;\mathsf q^{-(m-1)}\;\mathsf q_2\inv\;\mathsf q^{-(n-2)}\;\mathsf t .
\end{equation}
The powers of $q$ have become shorter because of what happens at their ends. The term stops at level $4$, so $N=4$. The steps $f_1,\dots,f_4$ are ordinary, and $f_5$ is terminal.
\end{example}

\subsection{Matched intervals in a strip}\label{subsection:matched}
Consider a strip of $S$. Its banks read a word and its inverse. We read the second bank backwards, so that both read the same word. The two banks need not be divided into tiles in the same way, since a tile may see different things beyond the ends of the strip. But deep inside the strip they are. We define nested intervals $X_0\supset X_1\supset\cdots$ of the strip such that
\begin{center}{\em $X_i$ consists of complete tiles of level $i$ on both banks, and the same tiles face each other.}\end{center}
$X_0$ is the whole strip. Let $X_i$ be given. If $X_i$ is empty, or if one of the two terms along the banks stops at level $i$, let $X_{i+1}=\emptyset$. Otherwise both banks read the same word in $X_i$, in the letters of $A_i$. Its runs are complete on both banks, except perhaps the first and the last one. Call a gap between two of these runs {\em safe} if there are at least $\Lambda(|A_i|)$ runs of $X_i$ on both sides of it. At a safe gap both banks make the same decision. Let $X_{i+1}$ be the
interval from the first to the last safe gap that is cut; if there are fewer than two, let $X_{i+1}=\emptyset$.

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=butt,line join=round]
\fill[black!6] (0.000,0) rectangle (12.600,1.3);
\fill[tealA!18] (1.260,0) rectangle (10.920,1.3);
\fill[tealA!42] (4.200,0) rectangle (8.400,1.3);
\draw[line width=.5pt,black!60] (0,0) rectangle (12.600,1.3);
\node[font=\scriptsize,tealA!85!black] at (0.210,1.13) {$a$};
\node[font=\scriptsize,tealA!85!black] at (0.210,.17) {$a$};
\node[font=\scriptsize,tealA!85!black] at (0.630,1.13) {$a$};
\node[font=\scriptsize,tealA!85!black] at (0.630,.17) {$a$};
\node[font=\scriptsize,rustB!85!black] at (1.050,1.13) {$b$};
\node[font=\scriptsize,rustB!85!black] at (1.050,.17) {$b$};
\node[font=\scriptsize,tealA!85!black] at (1.470,1.13) {$a$};
\node[font=\scriptsize,tealA!85!black] at (1.470,.17) {$a$};
\node[font=\scriptsize,tealA!85!black] at (1.890,1.13) {$a$};
\node[font=\scriptsize,tealA!85!black] at (1.890,.17) {$a$};
\node[font=\scriptsize,rustB!85!black] at (2.310,1.13) {$b$};
\node[font=\scriptsize,rustB!85!black] at (2.310,.17) {$b$};
\node[font=\scriptsize,tealA!85!black] at (2.730,1.13) {$a$};
\node[font=\scriptsize,tealA!85!black] at (2.730,.17) {$a$};
\node[font=\scriptsize,tealA!85!black] at (3.150,1.13) {$a$};
\node[font=\scriptsize,tealA!85!black] at (3.150,.17) {$a$};
\node[font=\scriptsize,rustB!85!black] at (3.570,1.13) {$b$};
\node[font=\scriptsize,rustB!85!black] at (3.570,.17) {$b$};
\node[font=\scriptsize,goldC!85!black] at (3.990,1.13) {$c$};
\node[font=\scriptsize,goldC!85!black] at (3.990,.17) {$c$};
\node[font=\scriptsize,tealA!85!black] at (4.410,1.13) {$a$};
\node[font=\scriptsize,tealA!85!black] at (4.410,.17) {$a$};
\node[font=\scriptsize,tealA!85!black] at (4.830,1.13) {$a$};
\node[font=\scriptsize,tealA!85!black] at (4.830,.17) {$a$};
\node[font=\scriptsize,rustB!85!black] at (5.250,1.13) {$b$};
\node[font=\scriptsize,rustB!85!black] at (5.250,.17) {$b$};
\node[font=\scriptsize,tealA!85!black] at (5.670,1.13) {$a$};
\node[font=\scriptsize,tealA!85!black] at (5.670,.17) {$a$};
\node[font=\scriptsize,tealA!85!black] at (6.090,1.13) {$a$};
\node[font=\scriptsize,tealA!85!black] at (6.090,.17) {$a$};
\node[font=\scriptsize,rustB!85!black] at (6.510,1.13) {$b$};
\node[font=\scriptsize,rustB!85!black] at (6.510,.17) {$b$};
\node[font=\scriptsize,tealA!85!black] at (6.930,1.13) {$a$};
\node[font=\scriptsize,tealA!85!black] at (6.930,.17) {$a$};
\node[font=\scriptsize,tealA!85!black] at (7.350,1.13) {$a$};
\node[font=\scriptsize,tealA!85!black] at (7.350,.17) {$a$};
\node[font=\scriptsize,rustB!85!black] at (7.770,1.13) {$b$};
\node[font=\scriptsize,rustB!85!black] at (7.770,.17) {$b$};
\node[font=\scriptsize,goldC!85!black] at (8.190,1.13) {$c$};
\node[font=\scriptsize,goldC!85!black] at (8.190,.17) {$c$};
\node[font=\scriptsize,tealA!85!black] at (8.610,1.13) {$a$};
\node[font=\scriptsize,tealA!85!black] at (8.610,.17) {$a$};
\node[font=\scriptsize,tealA!85!black] at (9.030,1.13) {$a$};
\node[font=\scriptsize,tealA!85!black] at (9.030,.17) {$a$};
\node[font=\scriptsize,rustB!85!black] at (9.450,1.13) {$b$};
\node[font=\scriptsize,rustB!85!black] at (9.450,.17) {$b$};
\node[font=\scriptsize,tealA!85!black] at (9.870,1.13) {$a$};
\node[font=\scriptsize,tealA!85!black] at (9.870,.17) {$a$};
\node[font=\scriptsize,tealA!85!black] at (10.290,1.13) {$a$};
\node[font=\scriptsize,tealA!85!black] at (10.290,.17) {$a$};
\node[font=\scriptsize,rustB!85!black] at (10.710,1.13) {$b$};
\node[font=\scriptsize,rustB!85!black] at (10.710,.17) {$b$};
\node[font=\scriptsize,tealA!85!black] at (11.130,1.13) {$a$};
\node[font=\scriptsize,tealA!85!black] at (11.130,.17) {$a$};
\node[font=\scriptsize,tealA!85!black] at (11.550,1.13) {$a$};
\node[font=\scriptsize,tealA!85!black] at (11.550,.17) {$a$};
\node[font=\scriptsize,rustB!85!black] at (11.970,1.13) {$b$};
\node[font=\scriptsize,rustB!85!black] at (11.970,.17) {$b$};
\node[font=\scriptsize,goldC!85!black] at (12.390,1.13) {$c$};
\node[font=\scriptsize,goldC!85!black] at (12.390,.17) {$c$};
\draw[black!25,line width=.3pt] (0.420,.36) -- (0.420,.94);
\draw[black!25,line width=.3pt] (0.840,.36) -- (0.840,.94);
\draw[black!25,line width=.3pt] (1.260,.36) -- (1.260,.94);
\draw[black!25,line width=.3pt] (1.680,.36) -- (1.680,.94);
\draw[black!25,line width=.3pt] (2.100,.36) -- (2.100,.94);
\draw[black!25,line width=.3pt] (2.520,.36) -- (2.520,.94);
\draw[black!25,line width=.3pt] (2.940,.36) -- (2.940,.94);
\draw[black!25,line width=.3pt] (3.360,.36) -- (3.360,.94);
\draw[black!25,line width=.3pt] (3.780,.36) -- (3.780,.94);
\draw[black!25,line width=.3pt] (4.200,.36) -- (4.200,.94);
\draw[black!25,line width=.3pt] (4.620,.36) -- (4.620,.94);
\draw[black!25,line width=.3pt] (5.040,.36) -- (5.040,.94);
\draw[black!25,line width=.3pt] (5.460,.36) -- (5.460,.94);
\draw[black!25,line width=.3pt] (5.880,.36) -- (5.880,.94);
\draw[black!25,line width=.3pt] (6.300,.36) -- (6.300,.94);
\draw[black!25,line width=.3pt] (6.720,.36) -- (6.720,.94);
\draw[black!25,line width=.3pt] (7.140,.36) -- (7.140,.94);
\draw[black!25,line width=.3pt] (7.560,.36) -- (7.560,.94);
\draw[black!25,line width=.3pt] (7.980,.36) -- (7.980,.94);
\draw[black!25,line width=.3pt] (8.400,.36) -- (8.400,.94);
\draw[black!25,line width=.3pt] (8.820,.36) -- (8.820,.94);
\draw[black!25,line width=.3pt] (9.240,.36) -- (9.240,.94);
\draw[black!25,line width=.3pt] (9.660,.36) -- (9.660,.94);
\draw[black!25,line width=.3pt] (10.080,.36) -- (10.080,.94);
\draw[black!25,line width=.3pt] (10.500,.36) -- (10.500,.94);
\draw[black!25,line width=.3pt] (10.920,.36) -- (10.920,.94);
\draw[black!25,line width=.3pt] (11.340,.36) -- (11.340,.94);
\draw[black!25,line width=.3pt] (11.760,.36) -- (11.760,.94);
\draw[black!25,line width=.3pt] (12.180,.36) -- (12.180,.94);
\filldraw[fill=white,draw=black!65,line width=.4pt] (0.020,1.40) rectangle (1.240,1.74);
\node[font=\scriptsize] at (0.630,1.57) {$\mathsf{p}$};
\filldraw[fill=tealA!18,draw=black!65,line width=.4pt] (1.280,1.40) rectangle (2.500,1.74);
\node[font=\scriptsize] at (1.890,1.57) {$\mathsf{p}$};
\filldraw[fill=tealA!18,draw=black!65,line width=.4pt] (2.540,1.40) rectangle (4.180,1.74);
\node[font=\scriptsize] at (3.360,1.57) {$\mathsf{p}_+$};
\filldraw[fill=tealA!18,draw=black!65,line width=.4pt] (4.220,1.40) rectangle (5.440,1.74);
\node[font=\scriptsize] at (4.830,1.57) {$\mathsf{p}$};
\filldraw[fill=tealA!18,draw=black!65,line width=.4pt] (5.480,1.40) rectangle (6.700,1.74);
\node[font=\scriptsize] at (6.090,1.57) {$\mathsf{p}$};
\filldraw[fill=tealA!18,draw=black!65,line width=.4pt] (6.740,1.40) rectangle (8.380,1.74);
\node[font=\scriptsize] at (7.560,1.57) {$\mathsf{p}_+$};
\filldraw[fill=tealA!18,draw=black!65,line width=.4pt] (8.420,1.40) rectangle (9.640,1.74);
\node[font=\scriptsize] at (9.030,1.57) {$\mathsf{p}$};
\filldraw[fill=tealA!18,draw=black!65,line width=.4pt] (9.680,1.40) rectangle (10.900,1.74);
\node[font=\scriptsize] at (10.290,1.57) {$\mathsf{p}$};
\filldraw[fill=white,draw=black!65,line width=.4pt] (10.940,1.40) rectangle (12.580,1.74);
\node[font=\scriptsize] at (11.760,1.57) {$\mathsf{p}_+$};
\filldraw[fill=white,draw=black!65,line width=.4pt] (0.020,1.80) rectangle (4.180,2.14);
\node[font=\scriptsize] at (2.100,1.97) {$\mathsf{q}$};
\filldraw[fill=tealA!42,draw=black!65,line width=.4pt] (4.220,1.80) rectangle (8.380,2.14);
\node[font=\scriptsize] at (6.300,1.97) {$\mathsf{q}$};
\filldraw[fill=white,draw=black!65,line width=.4pt] (8.420,1.80) rectangle (12.580,2.14);
\node[font=\scriptsize] at (10.500,1.97) {$\mathsf{q}$};
\filldraw[fill=white,draw=black!65,line width=.4pt] (12.200,-0.44) rectangle (13.000,-0.10);
\node[font=\scriptsize] at (12.600,-0.27) {$\cdot$};
\filldraw[fill=white,draw=black!65,line width=.4pt] (10.940,-0.44) rectangle (12.160,-0.10);
\node[font=\scriptsize] at (11.550,-0.27) {$\mathsf{p}$};
\filldraw[fill=tealA!18,draw=black!65,line width=.4pt] (9.680,-0.44) rectangle (10.900,-0.10);
\node[font=\scriptsize] at (10.290,-0.27) {$\mathsf{p}$};
\filldraw[fill=tealA!18,draw=black!65,line width=.4pt] (8.420,-0.44) rectangle (9.640,-0.10);
\node[font=\scriptsize] at (9.030,-0.27) {$\mathsf{p}$};
\filldraw[fill=tealA!18,draw=black!65,line width=.4pt] (6.740,-0.44) rectangle (8.380,-0.10);
\node[font=\scriptsize] at (7.560,-0.27) {$\mathsf{p}_+$};
\filldraw[fill=tealA!18,draw=black!65,line width=.4pt] (5.480,-0.44) rectangle (6.700,-0.10);
\node[font=\scriptsize] at (6.090,-0.27) {$\mathsf{p}$};
\filldraw[fill=tealA!18,draw=black!65,line width=.4pt] (4.220,-0.44) rectangle (5.440,-0.10);
\node[font=\scriptsize] at (4.830,-0.27) {$\mathsf{p}$};
\filldraw[fill=tealA!18,draw=black!65,line width=.4pt] (2.540,-0.44) rectangle (4.180,-0.10);
\node[font=\scriptsize] at (3.360,-0.27) {$\mathsf{p}_+$};
\filldraw[fill=tealA!18,draw=black!65,line width=.4pt] (1.280,-0.44) rectangle (2.500,-0.10);
\node[font=\scriptsize] at (1.890,-0.27) {$\mathsf{p}$};
\filldraw[fill=white,draw=black!65,line width=.4pt] (-0.652,-0.44) rectangle (1.240,-0.10);
\node[font=\scriptsize] at (0.294,-0.27) {$\cdot$};
\filldraw[fill=white,draw=black!65,line width=.4pt] (8.420,-0.84) rectangle (13.000,-0.50);
\node[font=\scriptsize] at (10.710,-0.67) {$\mathsf{q}_2$};
\filldraw[fill=tealA!42,draw=black!65,line width=.4pt] (4.220,-0.84) rectangle (8.380,-0.50);
\node[font=\scriptsize] at (6.300,-0.67) {$\mathsf{q}$};
\filldraw[fill=white,draw=black!65,line width=.4pt] (-0.652,-0.84) rectangle (4.180,-0.50);
\node[font=\scriptsize] at (1.764,-0.67) {$\mathsf{t}^{-1}$};
\node[font=\scriptsize,left,black!70] at (-.75,1.97) {level 2};\node[font=\scriptsize,left,black!70] at (-.75,1.57) {level 1};\node[font=\scriptsize,left,black!70] at (-.75,-.27) {level 1};\node[font=\scriptsize,left,black!70] at (-.75,-.67) {level 2};
\draw[<->,line width=.5pt,tealA!60!black] (1.260,0.80) -- node[fill=tealA!42,inner sep=1.2pt,font=\scriptsize,pos=0.5] {$X_1$} (10.920,0.80);
\draw[<->,line width=.5pt,tealA!60!black] (4.200,0.50) -- node[fill=tealA!42,inner sep=1.2pt,font=\scriptsize,pos=0.5] {$X_2$} (8.400,0.50);
\end{tikzpicture}
\caption{The strip $Y=q^n$ of the running example, $n=3$, with the tiles of levels $1$ and $2$ on both banks. The banks are divided differently near the ends, because the first bank lies in $q^3\cdot q^3\cdot a$ and the second one in $b\inv a\cdot q^3\cdot b$. (In the figures we call a gap safe as soon as both banks are cut there.)}
\label{figure:strip}
\end{figure}

A tile of level $i$ is {\em lost} on a bank if it meets the interior of the bank and is not in $X_i$. If $X_i=\emptyset$, all tiles that the bank meets are lost.

\begin{lemma}\label{lemma:lost}
If at most $t$ tiles of level $i$ are lost on a bank, then at most $\frac12t+2\Lambda(|A_i|)+6$ tiles of level $i+1$ are lost on it.
\end{lemma}
\begin{proof}
At most two parents contain an end of the bank in their interior. If a parent lies inside the bank and none of its children is in $X_i$, it accounts for at least two lost children; there are at most $\frac12t$ of these. In the remaining case the parent contains a run, or a part of a run, that belongs to $X_i$ but not to $X_{i+1}$. We count these runs. Different parents contain different runs.

If the term along the other bank stops at level $i$, then $X_i$ reads a power of one symbol, so there is only one run. If neither term stops, and at least two safe gaps are cut, then the runs in question lie before the first cut safe gap or after the last one. By \eqref{equation:cuts} there are at most $\Lambda+2$ of them on each side, where $\Lambda=\Lambda(|A_i|)$. If fewer than two safe gaps are cut, then by \eqref{equation:cuts} there are at most five safe gaps, and at most $2\Lambda+4$ runs in all.
\end{proof}
In words: passing to coarser tiles halves the loss, and then the short-sighted rule adds a little. A long power counts only as one run; this is why unbounded exponents do no harm.

\subsection{Boundedly many kinds of tiles, at all levels}
\begin{proposition}\label{proposition:R}
There are constants $E\ge10$ and $R$ such that for every economical $g$-rigid list with $\scl\le V$ and every level $i$ we have $|A_i|\le R$, and on every extremal surface at most $E$ tiles of level $i$ are lost on each bank.
\end{proposition}
\begin{proof}
Let $t_i$ be the largest number of tiles of level $i$ that are lost on a bank, on a fixed extremal surface $S$ of degree $d$. For each letter $\mathsf T$ of $A_i$ let $O_{\mathsf T}$ be the following set of occurrences of letters of $C$: the first letter in the expansion of each tile $\mathsf T$ of level $i$, and the last letter of each tile $\mathsf T\inv$. All these are occurrences of the same letter of $C$, up to sign. For different $\mathsf T$ these sets are disjoint. So at most $|A_0|$ of them consist of {\em all} occurrences of a letter. Each of the others breaks at least $2gd$ bands, by Lemma~\ref{lemma:broken}.

Suppose that $O_{\mathsf T}$ breaks a band. Then its letter in $O_{\mathsf T}$ lies in a lost tile $\mathsf T^{\pm1}$; in $X_i$ it would face the corresponding letter of the same tile. Each tile that is lost on a bank is counted at most once in this way. By \eqref{equation:strips} there are at most $2C_0d\,t_i$ of them. So $(|A_i|-|A_0|)\cdot2gd\le2C_0d\,t_i$. Since $C$ is economical, $|A_0|\le3r(C)\le6V\le C_0$, and we get
\begin{equation}\label{equation:rt}
|A_i|\le C_0(1+t_i/g).
\end{equation}
Since $\Lambda(r)$ grows only like $(\log r)^2$, there is a number $E\ge10$ with
\begin{equation}\label{equation:E}
2\Lambda(R)+6\le\tfrac12E,\qquad\text{where }R=C_0(1+E/g).
\end{equation}
We have $t_0=0\le E$. If $t_i\le E$, then $|A_i|\le R$ by \eqref{equation:rt}, and $t_{i+1}\le\frac12E+\frac12E$ by Lemma~\ref{lemma:lost}. So $t_i\le E$ for all $i$.
\end{proof}
Each of the two bounds alone would allow both numbers to grow with the level. Together they are self-correcting: few kinds of tiles means that a short sight is enough, so few tiles are lost, and so there are few kinds of tiles.

\smallskip
{\bf Tame lists.} A list is {\em tame} if $\scl(C)\le V+1$ and $|A_i|\le R$ at all levels. So economical $g$-rigid lists with $\scl\le V$ are tame. For a tame list at most $E$ tiles are lost on each bank and at each level, on every extremal surface, by Lemma~\ref{lemma:lost} and \eqref{equation:E}. In particular
\begin{equation}\label{equation:Eloss}
\text{\em at each level all banks together have at most $2C_0E\,d$ lost tiles.}
\end{equation}
We shall need tame lists that are not rigid. {\em Sections \ref{section:powers}--\ref{section:chains} are about tame lists.} The following fact will be used several times. A {\em common word} of level $i$ is a word in the letters of $A_i$ that occurs at two places on the lines of the terms, forwards or backwards.
\begin{equation}\label{equation:align}
\begin{array}{l}\text{\em In a common word of level $i$, a parent on one side which has at least $E$}\\ \text{\em parents on both sides of it inside the common word faces an equal parent.}\end{array}
\end{equation}
In fact, the common word has more than one run, so neither of the two terms stops at level $i$. And $E$ parents have at least $2E\ge\Lambda(R)$ runs, so all decisions at this parent are the same on both sides.

\section{Changing the powers at one step}\label{section:powers}

Let $C$ be a tame list with steps $f_1,\dots,f_{N+1}$, and $S$ an extremal surface for $C$, of degree $d$. We want to change some exponents in one step, and adapt $S$. This is the first of the two cheap operations of \S~\ref{subsection:plain}; we need it to compare lists that differ in their exponents.

\subsection{Short and long}
Put $L=\Lambda(R)+3$. A run is {\em short} if its length is less than $L$, and otherwise {\em long}. Two steps $f,f^*$ are {\em of the same kind} if they are the same except for the lengths of the long runs, and moreover
\begin{itemize}
\item the same runs are short, and have the same lengths in $f$ and $f^*$; a long run of $f$ is only recorded as long;
\item two long runs of $a^{\pm1}$, for the same letter $a$, have equal lengths in $f$ if and only if they have equal lengths in $f^*$.
\end{itemize}
This applies to the runs in the parents and also to the powers of the terms that stop. There are finitely many kinds of steps between alphabets with at most $R$ letters.

For a step $f$ let $h(f)$ be the vector whose coordinates are the different lengths $l\ge L$ of the runs of $a^{\pm1}$ in $f$, for all letters $a$. For steps of the same kind the coordinates of these vectors correspond to each other. We write $|v|$ for the sum of the absolute values of the coordinates of a vector. For $k\ge1$ put
\begin{equation}\label{equation:leaf}
f^*\le_kf\iff\left\{\begin{array}{l}\text{$f^*,f$ are of the same kind, and each equation $v\cdot h=c$ with}\\ \text{an integral vector $v$ and an integer $c$, $|v|\le k$, $|c|\le k$, that}\\ \text{holds for $h=h(f)$ also holds for $h=h(f^*)$.}\end{array}\right.
\end{equation}
So $f^*$ satisfies {\em more} equations. Here is an example with small numbers, as if $L$ were $50$. Let $h(f)=(100,200)$ and $k=10$. Then $h(f^*)$ can be $(70,140)$, but it cannot be $(70,141)$, since $2h_1-h_2=0$ must be preserved. For $k\ge100$ the equation $h_1=100$ must be preserved too.

\begin{lemma}[changing powers]\label{lemma:exchange}
There is a constant $C_2$ with the following property. Let $C$ be tame, let $k\ge C_2$, and let $f^*\le_kf_{i+1}$ for one of its steps. Let $C^*$ be the list with the steps $f_1,\dots,f_i,f^*,f_{i+2},\dots,f_{N+1}$. Then $C^*$ is a list, its tiles are given by these steps, and
$$\scl(C^*)\le\scl(C)+C_2/k .$$
So $C^*$ is tame if $\scl(C)+C_2/k\le V+1$.
\end{lemma}

What this means: a comparison of steps is worth something only if the new list is again grouped by the common rule, since otherwise its tiles at the finer levels would be different ones. This is the first thing to prove. The danger comes from short lengths: around a long run the rule never sees both ends at the same time, but around a run of length one it does.

\subsection{The new list is grouped by the same rule}
Lengths less than $L$ do not change, and long lengths stay at least $L$. At the levels above $i$ nothing has changed. At level $i$ the terms have the same runs in the same order, only their lengths are different. So the rule makes the same decisions. Two parents have equal names in $C^*$ if and only if they had equal names in $C$, by the condition on equal lengths. So the names can be numbered as before.

Now let $j<i$. The words of level $j$ in $C^*$ are obtained from those of level $i$ by the old expansion $f_{j+1}\cdots f_i$. We have to see that the rule, applied to such a word, cuts it exactly between the tiles of level $j+1$. The rule looks at the $\Lambda(R)$ runs of level $j$ on each side of a gap. Each tile of level $i$ contains at least two complete runs of level $j$. So these runs lie in a string of at most $\Lambda(R)+1<L$ consecutive tiles of level $i$. The runs that have been changed have at least $L$ tiles, before and after. So such a string contains no complete changed run: it
lies inside one of them, or meets them only in its end parts (Figure~\ref{figure:window}). {\em Hence the same string of tiles occurs at the corresponding place of the old list.} There the rule cuts exactly between the tiles of level $j+1$. So it does the same here. The new tiles of level $j+1$ have the same strings of runs as the old ones, hence the same names. (The line of a term that stops as $a^l$ is $\cdots aaa\cdots$, whatever $l$ is.)

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=.5cm,y=1cm,line cap=butt,line join=round]
\tikzset{tl/.style={draw=black!65,line width=.4pt,font=\scriptsize}}
\begin{scope}
\foreach \i in {0,...,8}{\filldraw[tl,fill=tealA!18] (\i+.04,0) rectangle (\i+.96,.4); \node[font=\scriptsize] at (\i+.5,.2) {$a$};}
\filldraw[tl,fill=goldC!35] (9.04,0) rectangle (9.96,.4); \node[font=\scriptsize] at (9.5,.2) {$c$};
\foreach \i in {10,...,15}{\filldraw[tl,fill=rustB!18] (\i+.04,0) rectangle (\i+.96,.4); \node[font=\scriptsize] at (\i+.5,.2) {$b$};}
\draw[line width=1pt] (7,-.1) rectangle (12,.5);
\draw[decorate,decoration={brace,amplitude=3pt},black!70] (0,.55) -- node[above=3pt,font=\scriptsize,black] {long} (8.95,.55);
\draw[decorate,decoration={brace,amplitude=3pt},black!70] (10.05,.55) -- node[above=3pt,font=\scriptsize,black] {long} (16,.55);
\node[font=\small,left] at (-.4,.2) {old};
\draw[-{Stealth[length=1.8mm]},line width=.6pt] (9.6,1.15) -- (9.6,.53); \node[font=\scriptsize,above=-1pt] at (9.6,1.15) {a gap of level $j<i$};
\end{scope}
\begin{scope}[shift={(2,-1.15)}]
\foreach \i in {0,...,6}{\filldraw[tl,fill=tealA!18] (\i+.04,0) rectangle (\i+.96,.4); \node[font=\scriptsize] at (\i+.5,.2) {$a$};}
\filldraw[tl,fill=goldC!35] (7.04,0) rectangle (7.96,.4); \node[font=\scriptsize] at (7.5,.2) {$c$};
\foreach \i in {8,...,15}{\filldraw[tl,fill=rustB!18] (\i+.04,0) rectangle (\i+.96,.4); \node[font=\scriptsize] at (\i+.5,.2) {$b$};}
\draw[line width=1pt] (5,-.1) rectangle (10,.5);
\end{scope}
\node[font=\small,left] at (-.4,-.95) {new};
\draw[black!50,densely dashed,line width=.5pt] (7,-.1) -- (7,-.65) (12,-.1) -- (12,-.65);
\end{tikzpicture}
\caption{Two long runs of level $i$ change their lengths. The frame is what the rule can see when it decides about one gap at a finer level (arrow). It contains less than $L$ tiles, so it looks the same in both lists.}
\label{figure:window}
\end{figure}

It remains to see that $C^*$ is reduced. Its terms are nontrivial cyclically reduced words. Suppose that two of them are conjugate to powers of one element, up to inversion. Then they have the same line, up to a shift and reversal. The rule depends only on the line, so it treats both in the same way, and they stop at the same level as powers of the same letter. This is impossible: at each level the terms that stop are powers of different letters, in $C^*$ as in $C$. That $C^*$ is a boundary will follow from the surface that we construct.

\subsection{Clusters}\label{subsection:clusters}
Consider the runs of one letter $a$ of $A_i$, at level $i$, on the sides of $S$. For a term that stops at level $i$ as $a^{l}$ or $a^{-l}$, divide each side along it into its laps, starting at the boundary of a tile; each lap counts as one run of length $l$. We call all these runs {\em blocks}. A block $\beta$ has a length $l(\beta)$, and a sign, that of the exponent of $a$.

Suppose that a tile of $\beta$ and a tile of $\beta'$ face each other in the interval $X_i$ of some strip. Then $\beta$ and $\beta'$ have opposite signs. We can insert any power of $a$ here: cut the strip along the arc at one end of these two tiles, and put in a rectangle whose two sides read the word $a^\delta$, expanded to the letters of $C$. Here $\delta$ is any integer. This changes both lengths by the same amount $\delta$, and it costs nothing (Figure~\ref{figure:exchange}).

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=.87cm,y=1cm,line cap=butt,line join=round]
\fill[black!6] (-.25,0) rectangle (10.9,1.5);
\draw[black!35,line width=.4pt] (5,0) -- (5,1.5);
\fill[tealA!20] (0,0) rectangle (4,1.5); \fill[tealA!20] (6,0) rectangle (9,1.5);
\foreach \i in {0,...,9}{\filldraw[fill=white,draw=black!65,line width=.4pt] (\i+.03,1.5) rectangle (\i+.97,1.86); \node[font=\scriptsize] at (\i+.5,1.68) {$\mathsf q$};}
\foreach \i in {0,1,2,3,6,7,8}{\filldraw[fill=white,draw=black!65,line width=.4pt] (\i+.03,-.36) rectangle (\i+.97,0); \node[font=\scriptsize] at (\i+.5,-.18) {$\mathsf q$};}
\foreach \i in {1,3,7}{\draw[densely dashed,tealA!80!black,line width=.6pt] (\i,0) -- (\i,1.5);}
\foreach \x/\l in {2/\delta_2,8/\delta_3}{\filldraw[fill=goldC!45,draw=goldC!80!black,line width=.6pt] (\x-.13,0) rectangle (\x+.13,1.5); \node[font=\scriptsize,fill=white,inner sep=1.2pt] at (\x,.75) {$\mathsf q^{\l}$};}
\foreach \x in {.5,6.5}{\node[font=\scriptsize,tealA!60!black] at (\x,.75) {$X_2$};}
\foreach \i in {1,...,9}{\fill (\i,1.5) circle (1.5pt);} \foreach \i in {1,2,3,7,8}{\fill (\i,0) circle (1.5pt);}
\draw[-{Stealth[length=2mm]},black!60] (5.0,2.1) -- (6.4,2.1); \draw[-{Stealth[length=2mm]},black!60] (.9,-.62) -- (-.2,-.62); \draw[-{Stealth[length=2mm]},black!60] (6.9,-.62) -- (5.8,-.62);
\node[font=\small] at (2.6,2.1) {$\beta_1$, sign $+$, length $10$};
\node[font=\small] at (2.8,-.62) {$\beta_2$, sign $-$, length $4$}; \node[font=\small] at (8.8,-.62) {$\beta_3$, sign $-$, length $3$};
\begin{scope}[shift={(12.2,0)}]
 \fill (1.2,1.5) circle (2pt) node[above=2pt,font=\small] {$\beta_1:\ \delta_1$};
 \fill (.3,0) circle (2pt) node[below=2pt,font=\small] {$\beta_2:\ \delta_2$}; \fill (2.1,0) circle (2pt) node[below=2pt,font=\small] {$\beta_3:\ \delta_3$};
 \draw[line width=.8pt] (.3,0) -- (1.2,1.5) -- (2.1,0);
\end{scope}
\end{tikzpicture}
\caption{The three blocks of the tile $\mathsf q$ in \eqref{equation:W2}, for $m=n=5$. The colored areas marked $X_2$ are the intervals $X_2$ of the strips $bq^m$ and $q^n$. The narrow rectangles $\mathsf q^{\delta_2}$ and $\mathsf q^{\delta_3}$ are insertions. On the right is the cluster of the three blocks.}
\label{figure:exchange}
\end{figure}

\begin{example}\label{example:exchange}
In the running example $\mathsf q$ has blocks $\beta_1,\beta_2,\beta_3$ of lengths $m+n$, $m-1$ and $n-2$, with signs $+,-,-$. We want to change the lengths by $\delta_1,\delta_2,\delta_3$. Insert $\delta_2$ copies between $\beta_1$ and $\beta_2$, and $\delta_3$ between $\beta_1$ and $\beta_3$. This is right if and only if $\delta_1=\delta_2+\delta_3$, i.e.\ if the equation $l(\beta_1)-l(\beta_2)-l(\beta_3)=3$ is preserved. The number $3$ counts the tiles of $\beta_1$ that face no block in the figure.
\end{example}

Join two blocks if they contain tiles that face each other in an interval $X_i$. The connected components of this graph are called {\em clusters}. For a cluster $H$ let $v(H)$ be the integral vector which counts the blocks of $H$ of each length, with signs. Here we use {\em all} lengths of runs of $a^{\pm1}$ that occur in $f_{i+1}$, long and short, and denote the vector of these lengths by $\hat h$. So $v(H)\cdot\hat h$ is the number of tiles in $H$, counted with the signs of their blocks.

\begin{lemma}\label{lemma:bookkeeping}
There is a constant $C_1\ge1$ such that $\sum_H\big(|v(H)\cdot\hat h|+|v(H)|\big)\le C_1d$. The sum is over all clusters for all letters of $A_i$.
\end{lemma}
\begin{proof}
Tiles that face each other in an interval $X_i$ belong to the same cluster and have opposite signs. They cancel in $v(H)\cdot\hat h$. A tile that is in no interval $X_i$ is lost on some bank. So the sum of the $|v(H)\cdot\hat h|$ is at most $2C_0E\,d$ by \eqref{equation:Eloss}.

For the other half, give each tile in a block of length $l$ and sign $\pm$ the vector which has the entry $\pm\frac1l$ in the coordinate of $l$. Over a whole block these vectors add up to $\pm1$ in this coordinate, so over $H$ they add up to $v(H)$. The lost tiles contribute at most $2C_0E\,d$ again. All tiles in blocks of terms that stop at level $i$ contribute at most the number of these blocks, which is $d$ for each such term. There are at most $R$ such terms, so this is at most $Rd$. What remains are tiles of other terms in the intervals $X_i$. Consider one interval. A run which is complete on both banks, for two terms that do not stop, faces a run of
the same length and the opposite sign, and their contributions cancel. The first and the last run of $X_i$ contribute at most $1$ on each bank, at most $4$ in all. If one of the two terms stops at level $i$, then on the other bank there is only one run, which contributes at most $1$. (Both terms cannot stop. For then both banks read powers of $a$, so they belong to the same term, but a term does not face itself with the opposite sign.) Altogether we get at most $4C_0d$.
\end{proof}

\subsection{Proof of Lemma \ref{lemma:exchange}}
Put $C_2=(L+1)C_1$ and $k'=k/(L+1)\ge C_1$. An equation $v\cdot\hat h=c$ with $|v|,|c|\le k'$ is also an equation for the long lengths alone: the short lengths do not change, and together they contribute at most $Lk'$. So by \eqref{equation:leaf} {\em every equation $v\cdot\hat h=c$ with integral $v$, $c$ and $|v|,|c|\le k'$ which holds for the lengths in $f_{i+1}$ also holds for the new lengths $\hat h^*$ in $f^*$.}

Each block $\beta$ has a {\em deficit}, the difference $l^*(\beta)-l(\beta)$ between its new and its old length. If we insert the right number of copies of $a$ in each block, for all letters $a$, then the sides read the terms of $C^*$. Take a cluster $H$ and choose a spanning tree in it. Begin with a leaf of the tree and insert its deficit at its only edge; subtract this number from the deficit of the neighbour; remove the leaf, and go on. Different edges use different tiles. At the last block we are left with the deficit
$$\pm\sum_{\beta\in H}\text{sign}(\beta)\,(l^*(\beta)-l(\beta))=\pm v(H)\cdot(\hat h^*-\hat h),$$
since the insertions cancel in this sum. If $|v(H)|\le k'$ and $|v(H)\cdot\hat h|\le k'$, then this is $0$, because the equation for $v(H)\cdot\hat h$ still holds for $\hat h^*$. The surface has changed only by rectangles that were put in along arcs. This costs nothing.

By Lemma~\ref{lemma:bookkeeping} at most $C_1d/k'$ clusters do not have this property. At the last block of such a cluster insert the remaining deficit too, and compensate for it by a hole in $S$ which reads the opposite power of $a$. For a fixed letter $a$, the exponents of these holes have the sum $\pm\sum_Hv(H)\cdot(\hat h^*-\hat h)$. Now $\sum_Hv(H)$ counts all blocks on the sides of $S$. So it is $d$ times an integral vector $v$, which counts the runs of $a^{\pm1}$ in the list itself. By Lemma~\ref{lemma:bookkeeping} we have $|v|\le C_1\le k'$ and $|v\cdot\hat h|\le C_1\le k'$. So the equation for $v\cdot\hat h$ is preserved, and
the sum of the exponents is $0$. Glue in a sphere with holes that maps to the circle $a$. If there are $m$ holes for the letter $a$, then drilling them and gluing in the sphere raises $-\chi$ by at most $m+(m-2)$. Altogether $-\chi$ has gone up by at most $2C_1d/k'=2C_2d/k$.

The result is an admissible surface for $C^*$ of degree $d$, without closed components, and without discs since the terms of $C^*$ are nontrivial. So $d$ times the homology class of $C^*$ is $0$, hence $C^*$ is a boundary, and $\scl(C^*)\le\scl(C)+C_2/k$.\qed

\medskip
Note which way the equations are used. The surface $S$ belongs to $C$, and it relies on certain balances between the exponents of $C$. The list $C^*$ may satisfy more relations than $C$, but it must not violate those on which $S$ relies.

\section{The surface between two levels}\label{section:frontier}

Again $C$ is a tame list with steps $f_1,\dots,f_{N+1}$, and $S$ is an extremal surface for it, of degree $d$. (Tame means that $\scl(C)\le V+1$, and that there are at most $R$ kinds of tiles at each level.) Here is what we want: every kind of trouble, {\em added up over all levels}, is at most $O(d)$.

\subsection{The frontier}\label{subsection:frontier}
Let $S_i\subset S$ consist of a thin collar of the sides whose terms are present at level $i$, and of the parts of the strips over the intervals $X_i$. We call these parts the {\em rectangles} of level $i$. So $S_0$ is almost all of $S$, only the polygons are missing; $S_i\supset S_{i+1}$; and $S_{N+1}$ is empty. We call $S_i$ the {\em inside} and $S-S_i$ the {\em outside}.

The inside can be read in the tiles of level $i$: on the collar we read the terms, and on a rectangle both banks have the same tiles. So there is a map from $S_i$ to a rose with fundamental group $F(A_i)$, and the given map of $S_i$ is this map followed by $f_1\cdots f_i$.

The {\em frontier} of $S_i$ is the part of its boundary in the interior of $S$. It is a union of circles (Figure~\ref{figure:surface}). Each circle runs along the collar where no rectangle is attached; these parts are called {\em gaps}. (They are arcs. The gaps between runs in \S~\ref{subsection:grouping} are points.) At the end of a rectangle it turns, runs along this end to the other bank, and continues along the next gap. Such an end, contracted to a point, is called a {\em joint}. Each rectangle has two joints. If a side has no rectangle at all, there is a circle parallel to it, without joints. A frontier circle $\gamma$ reads a
cyclic word in $F(A_i)$: the tiles in its gaps, in order. We orient the circles parallel to the sides. Let $[W_i]\in\Z^{A_i}$ be the homology class of all terms that are present at level $i$, added up. Since the circles bound $S_i$ together with $d$ copies of these terms,
\begin{equation}\label{equation:total}
\sum_{\gamma}[\gamma]=d\,[W_i]\quad\text{in }\Z^{A_i}\qquad\text{(sum over all frontier circles $\gamma$ of level $i$).}
\end{equation}
The tiles in the gaps are lost, so all gaps of one level together have at most $2C_0E\,d$ tiles.

\begin{figure}[htpb]
\begin{minipage}[c]{7.1cm}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\path[fill=black!7,draw=black!35,line width=.4pt] (2.300,0.000) arc[start angle=0.000,end angle=-14.000,radius=2.300] -- (-2.300,-0.000) arc[start angle=-180.000,end angle=-194.000,radius=2.300] -- cycle;
\path[fill=black!7,draw=black!35,line width=.4pt] (-2.232,0.556) arc[start angle=166.000,end angle=76.000,radius=2.300] -- (2.232,-0.556) arc[start angle=-14.000,end angle=-104.000,radius=2.300] -- cycle;
\path[fill=black!7,draw=black!35,line width=.4pt] (0.556,2.232) arc[start angle=76.000,end angle=0.000,radius=2.300] -- (-0.556,-2.232) arc[start angle=-104.000,end angle=-180.000,radius=2.300] -- cycle;
\path[fill=tealA!40,fill opacity=.6,draw=none] (-2.031,1.080) arc[start angle=152.000,end angle=101.333,radius=2.300] -- (1.779,-1.458) arc[start angle=-39.333,end angle=-90.000,radius=2.300] -- cycle;
\path[fill=rustB!40,fill opacity=.6,draw=none] (1.458,1.779) arc[start angle=50.667,end angle=25.333,radius=2.300] -- (-1.458,-1.779) arc[start angle=-129.333,end angle=-154.667,radius=2.300] -- cycle;
\draw[black!15,line width=0.25cm] (0,0) circle (2.425);
\draw[line width=1.1pt] (0,0) circle (2.550);
\draw[black!35,line width=.4pt] (0,0) circle (2.300);
\draw[line width=1.3pt,goldC!85!black] (-0.440,2.196) arc[start angle=101.333,end angle=50.667,radius=2.240] -- (-2.025,-0.958) arc[start angle=-154.667,end angle=-208.000,radius=2.240] -- (0.000,-2.240) arc[start angle=-90.000,end angle=-129.333,radius=2.240] -- (2.025,0.958) arc[start angle=25.333,end angle=-39.333,radius=2.240] -- cycle;
\draw[line width=1.3pt,goldC!85!black,-{Stealth[length=2.2mm,width=1.8mm]}] (0.427,2.199) arc[start angle=79.000,end angle=74.000,radius=2.240];
\draw[line width=1.3pt,goldC!85!black,-{Stealth[length=2.2mm,width=1.8mm]}] (-2.239,-0.065) arc[start angle=-178.333,end angle=-183.333,radius=2.240];
\draw[line width=1.3pt,goldC!85!black,-{Stealth[length=2.2mm,width=1.8mm]}] (-0.642,-2.146) arc[start angle=-106.667,end angle=-111.667,radius=2.240];
\draw[line width=1.3pt,goldC!85!black,-{Stealth[length=2.2mm,width=1.8mm]}] (2.235,-0.156) arc[start angle=-4.000,end angle=-9.000,radius=2.240];
\fill (-0.179,1.762) circle (1.7pt);
\fill (-1.740,0.657) circle (1.7pt);
\fill (1.006,1.410) circle (1.7pt);
\fill (1.611,0.636) circle (1.7pt);
\node[font=\small] at (-1.192,2.677) {$q^3$};
\node[font=\small] at (2.309,1.804) {$q^3$};
\node[font=\small] at (2.908,-0.357) {$a$};
\node[font=\small] at (1.829,-2.340) {$q^{-3}$};
\node[font=\small] at (-0.357,-2.908) {$b^{-1}$};
\node[font=\small] at (-2.340,-1.829) {$q^{-3}$};
\node[font=\small] at (-2.908,0.357) {$a^{-1}$};
\node[font=\small] at (-2.735,1.050) {$b$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{8.9cm}
\caption{The surface $S$ of the running example, for $m=n=3$. The black circle is $\bd S$, the grey ring is its collar, and the three strips $bq^3$, $q^3$ and $a$ are the bands across the disc. They overlap only in the drawing. (The polygons are not shown: they are glued to the two circles which run around the collar and the strips.) The colored parts of the two wide strips are the rectangles of level $2$; the narrow one has none. The yellow circle is the
frontier of $S_2$, with four joints. It reads $\mathsf q\,\mathsf q\cdot\mathsf t\cdot\mathsf q_2\inv\cdot\mathsf q\,\mathsf q_1\inv$.
The sum of these letters is $3\mathsf q+\mathsf t-\mathsf q_1-\mathsf q_2=[W_2]$, as it should be by \eqref{equation:total}. The outside is a disc, so this word goes to $1$ in $F$: it expands to $q\,q\cdot q\inv a\inv b\cdot b\inv q\inv\cdot q\cdot a\,q\inv$.}
\label{figure:surface}
\end{minipage}
\end{figure}

\begin{example}\label{example:inside}
Here is the idea of \S~\ref{section:cut}. Suppose that we give the four letters of $A_2$ new values in some free group, such that the yellow circle in Figure~\ref{figure:surface} still reads $1$. Then the outside, a disc, can be mapped again, and we get a surface with the same $\chi$ for the new word. For instance $q$ can be replaced by any other element, in all four letters. The inside does not know what its letters mean, and the outside does not know what is inside; they
only have to agree along the frontier.
\end{example}

\subsection{Joints and paths}
At a joint $\xi$ two sides come together. Follow their lines from $\xi$ in the direction away from the rectangle, in the letters of level $i$ (Figure~\ref{figure:joint}). They may agree for a while. Let $o_\xi$ be the longest word on which they agree, and let $\xi^+$ be the point where it ends, the {\em parting point} of $\xi$. The word $o_\xi$ is finite. For otherwise two periodic lines have a ray in common, and then they are equal. But the two banks of a strip are read in opposite directions. So two terms, or one term with itself, would have powers that are conjugate to inverses of each other, which is impossible since $C$ is
reduced. We put
$$\Theta=100E,\qquad Q=10\,\Theta .$$
The joint is {\em mature} if its rectangle has at least $Q$ tiles, and {\em passive} if moreover $|o_\xi|\ge Q$. Joints which are not passive are called {\em active}. The active joints divide the frontier circles into {\em paths}: a path goes from one active joint to the next, through passive joints. A circle without active joints is called {\em unbroken}.

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\tikzset{side/.style={line width=1.1pt},fr/.style={line width=1.2pt,goldC!85!black}}
\begin{scope}
 \fill[tealA!22] (0,-.3) rectangle (2.4,.3);
 \draw[side] (0,.3) -- (4.2,.3) .. controls (4.6,.3) .. (6.3,1.1); \draw[side] (0,-.3) -- (4.2,-.3) .. controls (4.6,-.3) .. (6.3,-1.1);
 \foreach \x in {.6,1.2,1.8,2.4,3.0,3.6,4.2}{\draw[line width=.6pt] (\x,.3) -- (\x,.42) (\x,-.3) -- (\x,-.42);}
 \draw[line width=.6pt] (4.82,.47) -- (4.78,.58) (5.38,.7) -- (5.33,.81) (5.95,.95) -- (5.9,1.06) (4.82,-.47) -- (4.78,-.58) (5.38,-.7) -- (5.33,-.81) (5.95,-.95) -- (5.9,-1.06);
 \draw[fr,-{Stealth[length=2.2mm]}] (6.33,.98) .. controls (4.65,.18) .. (4.2,.17) -- (2.5,.17) -- (2.5,-.17) -- (4.2,-.17) .. controls (4.65,-.18) .. (6.33,-.98);
 \fill (2.5,0) circle (1.7pt); \node[font=\small,right] at (2.5,0) {$\xi$};
 \fill (4.2,0) circle (1.7pt); \node[font=\small,right] at (4.2,0) {$\xi^+$};
 \node[font=\small] at (1.2,0) {rectangle}; 
 \draw[<->,black!60,line width=.5pt] (2.4,.72) -- node[above=-1pt,font=\small,black] {$o_\xi$} (4.2,.72);
 \node[font=\small] at (6.5,1.25) {$\ell_1$}; \node[font=\small] at (6.5,-1.25) {$\ell_2$};
 \node[font=\small] at (3.1,-1.65) {(a) level $i+1$};
\end{scope}
\begin{scope}[shift={(7.9,0)}]
 \fill[tealA!22] (0,-.3) rectangle (3.3,.3); \draw[densely dashed,tealA!70!black] (2.4,-.3) -- (2.4,.3);
 \draw[side] (0,.3) -- (4.75,.3) .. controls (5.1,.3) .. (6.7,1.1); \draw[side] (0,-.3) -- (4.75,-.3) .. controls (5.1,-.3) .. (6.7,-1.1);
 \foreach \x in {.2,.4,...,4.8}{\draw[line width=.4pt] (\x,.3) -- (\x,.38) (\x,-.3) -- (\x,-.38);}
 \draw[fr] (6.72,.98) .. controls (5.1,.18) .. (4.75,.17) -- (3.4,.17) -- (3.4,-.17) -- (4.75,-.17) .. controls (5.1,-.18) .. (6.72,-.98);
 \fill (3.4,0) circle (1.7pt); \node[font=\small,right] at (3.38,0) {$\xi'$};
 \fill[black!45] (4.2,0) circle (1.7pt); \fill (4.75,0) circle (1.7pt); \node[font=\small,right] at (4.75,0) {$\xi'^+$};
 \draw[line width=1.4pt,rustB] (4.2,0) -- (4.72,0);
 \draw[rustB!80!black,line width=.4pt] (4.46,.03) -- (4.3,.75); \node[font=\small,rustB!80!black] at (4.28,.93) {$\omega_\sigma$};
 \node[font=\small] at (1.2,0) {rectangle};
 \node[font=\small] at (3.1,-1.65) {(b) level $i$};
\end{scope}
\end{tikzpicture}
\caption{(a) A joint $\xi$ and its parting point $\xi^+$. The frontier (yellow) goes along one side to $\xi$ and comes back along the other. Read in the tree of $F(A_{i+1})$ it goes to $\xi$ and returns the same way as far as $\xi^+$. (b) The same place one level finer. The tiles are smaller, the rectangle has become longer, and the parting point has moved by a word $\omega_\sigma$ (\S~\ref{subsection:states}).}
\label{figure:joint}
\end{figure}

{\bf From coarse to fine.} We follow the picture from level $i+1$ to level $i$. A rectangle over $X_{i+1}\neq\emptyset$ expands, and grows at both ends, to the rectangle over $X_i$ in the same strip. Each of its joints moves outwards, across at most $E$ tiles of level $i+1$ on each bank, namely lost ones. Each tile has at least two children. So
\begin{equation}\label{equation:persist}
\#\{\text{tiles in }X_i\}\ge2\,\#\{\text{tiles in }X_{i+1}\},\qquad |o|\text{ at level }i\ \ge\ 2\,(|o|\text{ at level }i+1\,-\,E).
\end{equation}
Hence {\em a mature joint remains mature, and a passive joint remains passive.} The following are called {\em events} between level $i+1$ and level $i$: a rectangle is {\em born}, i.e.\ $X_i\ne\emptyset$ but $X_{i+1}=\emptyset$; a joint that existed becomes mature; a joint that existed becomes passive. A strip has one rectangle and two joints, so there are at most $5C_0d$ events over all levels. Moreover, a rectangle has fewer than $Q$ tiles at no more than $\log_2Q+1$ levels. So there are $O(d)$ joints that are not mature, {\em over all levels together}.

\subsection{Long pieces}
In a lift to the tree of $F(A_i)$ a path is a walk: it follows lifts of the lines of the terms, and changes from one to another at the joints. A {\em piece} is a part of a path, or a part of an unbroken circle that goes at most once around, between two vertices. It is a walk with a direction, not just a set of points. Its {\em diameter} is measured in the tree of level $i$. A piece is {\em long} if its diameter is at least $\Theta$. We say that pieces are {\em disjoint} if their interiors, as parts of the frontier, are disjoint.

\begin{definition}
The {\em weight} $\mu_i$ of level $i$ is the largest number of disjoint long pieces of level $i$, plus the sum of $\frac{1}{2\Theta}\,|\gamma|$ over the unbroken circles $\gamma$ which contain no long piece. Here $|\gamma|$ is the length of the cyclically reduced word that $\gamma$ reads.
\end{definition}
If an unbroken circle contains no long piece, then $|\gamma|<\Theta$, and it contributes less than $\frac12$.

By the bound for the gaps, $\mu_i=O(d)$ at each level. We want to show much more:

\begin{proposition}\label{proposition:weight}
There is a constant $C_3$ with $\sum_i\mu_i\le C_3d$.
\end{proposition}

The idea is that a long piece doubles every two levels, on the way down. At the bottom there is room only for $O(d)$ pieces. So those at higher levels must have been few. The difficulty is that the expansion of a tile may be very long, and we have no bound for it. So all losses have to be measured in {\em coarse} tiles, before we expand.

\begin{lemma}\label{lemma:line}
Consider a walk through passive joints, of diameter at most $3\Theta$. Then it stays in one geodesic segment $\varsigma$ of the tree. More precisely, all the lines which the walk follows have the same intersection $\varsigma$ with the ball of radius $6\Theta$ around its starting point, and the walk lies in $\varsigma$.
\end{lemma}
\begin{proof}
At a passive joint the two lines agree on a segment which goes at least $Q=10\Theta$ from the joint in both directions. The joint has distance at most $3\Theta$ from the starting point. So a point on one of the lines, in the ball of radius $6\Theta$, has distance at most $9\Theta$ from the joint, and lies in the common segment. Hence both lines have the same intersection with the ball. Go on from joint to joint.
\end{proof}
So the walk runs back and forth on a segment that is part of the line of a single term. Such a segment expands without cancellation, no matter how long the expansions of its letters are.

\begin{lemma}\label{lemma:long}
Consider a piece of level $i+1$ of diameter $T$, where $\Theta\le T\le2\Theta$, and suppose that no rectangle is born in its gaps between level $i+1$ and level $i$. Then it gives rise to a piece of level $i$ of diameter at least $2(T-2E)$.
\end{lemma}
\begin{proof}
Expand the walk by $f_{i+1}$. The new walk follows the expanded lines, but the gaps have become shorter, since the joints have moved. For a vertex $\mathsf p$ of the old walk, in some gap, let $\mathsf p'$ be the point in what remains of the expansion of this gap that is closest to the expansion of $\mathsf p$. At a passive joint both gaps are shortened by the same path. So the new walk goes through the points $\mathsf p'$ in the same order. The point $\mathsf p'$ is either the expansion of $\mathsf p$, or it differs from it by a part of the
expansion of at most $E$ tiles of the gap. Now let $\mathsf p_1,\mathsf p_2$ be two points of the piece at distance $T$. By Lemma~\ref{lemma:line} they lie on a segment $\varsigma$ which is part of a line, and $\varsigma$ contains also the $E$ tiles next to them on both sides. So $\mathsf p_1'$ and $\mathsf p_2'$ lie on the expansion of $\varsigma$, which is a geodesic, and between them we have the expansion of at least $T-2E$ tiles. Each tile has at least two children.
\end{proof}

\begin{lemma}\label{lemma:birth}
Take disjoint long pieces of level $i+1$. A birth between level $i+1$ and level $i$ disturbs at most eight of them. The others become, at level $i$, pieces that do not meet the interiors of the banks of the new rectangle.
\end{lemma}
\begin{proof}
Consider one bank of the new rectangle whose term was present at level $i+1$. It lies on a bank of the strip. In this strip nothing was matched before, so all tiles of level $i+1$ that this bank of the strip meets are lost. There are at most $E$ of them, and they lie in one gap. Let $I$ be the part of the gap which consists of these tiles and of the at most $E$ tiles next to them on each side. We say that the birth {\em disturbs} a piece if the piece and $I$ have more than end points in common. Note that the new bank may be much shorter than a tile of level $i+1$, and lie inside the expansion of a single one; so it is not enough to look at the vertices.

Suppose that a piece is not disturbed. Define $\mathsf p'$ as in the last proof, before any of the new rectangles is attached. A vertex $\mathsf p$ and its point $\mathsf p'$ are separated by at most $E$ tiles. So for the vertices $\mathsf p$ of the piece no $\mathsf p'$ lies in the interior of the new bank, and the bank does not lie between two of these points either. Hence the new piece does not meet the interior of the bank.

Now $I$ has at most $3E$ tiles, fewer than a long piece needs. So a long piece that is disturbed is not contained in $I$, and it contains one of the two ends of $I$. At most four disjoint pieces do so, and there are two banks.
\end{proof}

\begin{lemma}\label{lemma:circles}
Let $\gamma$ be an unbroken circle of level $i+1$ which does not read a trivial word and contains no long piece. Suppose that no rectangle is born in its gaps between level $i+1$ and level $i$. Then at level $i$ it is again an unbroken circle $\gamma'$, and $|\gamma'|\ge2|\gamma|$.
\end{lemma}
\begin{proof}
Passive joints remain passive, so $\gamma'$ is unbroken. Lift $\gamma$ to the tree, let $\mathsf p$ be a vertex on it, and let $\vartheta\ne1$ be the translation that belongs to one turn. Two turns have diameter less than $2\Theta$. So by Lemma~\ref{lemma:line} the points $\mathsf p$, $\vartheta\mathsf p$, $\vartheta^2\mathsf p$ lie on one segment $\varsigma$ of a line. Since $\vartheta$ and $\vartheta^2$ have no fixed points, these three points are different, and $\vartheta\mathsf p$ is the midpoint. So the line contains the word $uu$, where $u\ne1$ is the reduced word that is read in one turn. (The turn itself may go back and forth.) Hence $u$ is cyclically reduced, and $|\gamma|=|u|$. The expansion of $uu$ is part of a line at level $i$, so the expansion of $u$ is cyclically
reduced as well, and at least twice as long. Moving the joints changes the circle only by a homotopy, so $\gamma'$ reads this expansion.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{proposition:weight}]
Let $\mathrm{new}_i$ be the number of births between level $i+1$ and level $i$. We show that
\begin{equation}\label{equation:halving}
\mu_{i+2}\le\tfrac12\mu_i+9(\mathrm{new}_{i+1}+\mathrm{new}_i)\qquad\text{for }0\le i\le N-2.
\end{equation}
Take the largest number of disjoint long pieces of level $i+2$. Shorten each until its diameter is exactly $\Theta$. By Lemma~\ref{lemma:birth} at most $8\,\mathrm{new}_{i+1}$ of them are disturbed. By Lemma~\ref{lemma:long} the others give disjoint pieces of level $i+1$ of diameter at least $2\Theta-4E$. Shorten them to exactly this diameter, which is between $\Theta$ and $2\Theta$. At most $8\,\mathrm{new}_i$ of them are disturbed at the next step, and the others give disjoint pieces of level $i$ of diameter at least $2(2\Theta-4E-2E)=4\Theta-12E>2\Theta$. Such a piece can be divided into two long pieces: stop when the diameter reaches $\Theta$; what remains is
also long, since otherwise the total diameter would be less than $2\Theta$. (If an active joint becomes passive then paths are joined, which does no harm.)

Now consider an unbroken circle of level $i+2$ without long pieces. It contributes less than $\frac12$. If a birth takes place in its gaps at one of the two steps, we give it up; each birth affects at most two circles, one for each bank, so this costs at most $\mathrm{new}_{i+1}+\mathrm{new}_i$ in total. Otherwise its length doubles at each step, by Lemma~\ref{lemma:circles}, as long as it contains no long piece. If it contains a long piece at level $i+1$, then also at level $i$, by Lemma~\ref{lemma:long}. So at level $i$ it contributes at least twice as much as at level $i+2$, or at least $1$, which is more than twice as much. This proves
\eqref{equation:halving}.

Add up over all $i$. Since $\sum_i\mathrm{new}_i\le C_0d$ and $\mu_0,\mu_1=O(d)$, we get $\sum_i\mu_i\le2(\mu_0+\mu_1)+36C_0d=O(d)$.
\end{proof}

\subsection{Damage}\label{subsection:damage}
\begin{definition}
Let $0\le i<j\le N+1$. The {\em damage} $D(i,j)$ of the steps $f_{i+1},\dots,f_j$ is the sum of the weights $\mu_l$ and of the numbers of joints of level $l$ that are not mature, for all levels $l$ with $i\le l\le j$, and of the number of events between level $j$ and level $i$.
\end{definition}

\begin{proposition}\label{proposition:damage}
There is a constant $C_4$ with the following property. Let $[i_1,j_1],[i_2,j_2],\dots$ be intervals of levels that have at most end points in common. Then $\sum_tD(i_t,j_t)\le C_4d$.
\end{proposition}
\begin{proof}
Each level belongs to at most two of the intervals, and each event to at most one. Now use Proposition~\ref{proposition:weight}, and the bounds for events and for joints that are not mature.
\end{proof}

Damage counts what goes wrong when we follow the frontier from level $j$ to level $i$. Let us make this precise. Suppose that for $i\le l<j$ no joint on a path $\pi$ of level $l$, including its ends, has an event between level $l+1$ and level $l$. Then the same joints exist at level $l+1$, with the same status, and since rectangles do not disappear on the way down there are no others between them. So there is a path of level $l+1$ with the same joints. We say that $\pi$ {\em persists}. A path is {\em clean} if both its ends are mature and it contains no long piece. A path of level $i$ is {\em good}, with respect to
$i$ and $j$, if it is clean and persists to a clean path of level $i+1$, and so on up to level $j$. The paths of level $j$ that arise in this way are called good, too. So good paths of levels $i$ and $j$ come in pairs.

\begin{lemma}\label{lemma:good}
There is a constant $C_5$ such that at level $i$, and also at level $j$, the following three numbers are at most $C_5D(i,j)$: the number of paths that are not good; the number of unbroken circles that do not read a trivial word; and the total length of the reduced words that these paths and circles read (cyclically reduced for circles).
\end{lemma}
\begin{proof}
Put $D=D(i,j)$. Let $\pi$ be a path of level $i$ that is not good. Follow it upwards until we come to a first level where it contains a long piece or has an end that is not mature, or where one of its joints has an event on the way to the next level. Different paths contain disjoint long pieces. A joint belongs to at most two paths, and an event concerns at most two joints. So there are at most $4D$ paths of this kind. For a path of level $j$ go downwards. It can be stopped for the same reasons, or by a birth in one of its gaps, which meets at most two paths. So the bound is the same.

A piece which is not long has its ends at distance less than $\Theta$. If we cut a path each time the diameter reaches $\Theta$, we see that the reduced word that it reads has length at most $\Theta(1+n)$, where $n$ is the largest number of disjoint long pieces in it. The sum of all these $n$ is at most $D$. An unbroken circle that does not read a trivial word contributes at least $\frac1{2\Theta}$ to the weight, so there are at most $2\Theta D$ of them. Each reads a word of length at most $2\Theta$ times its contribution.
\end{proof}

\section{A finite record, and the number of terms}\label{section:chains}

A step can have huge exponents, but at the frontier only a bounded amount of information about it matters. We record this information, and use it at once to bound the number of terms.

\subsection{Finitely many states}\label{subsection:states}
We now follow a good path from level $j$ to level $i$. The point is that we can do this by looking at a bounded amount of information, although the letters may have very long expansions.

For a mature active joint $\xi$ let the {\em state} $\sigma$ be the pair of words which consist of the next $Q$ letters beyond the parting point $\xi^+$ on the two lines. The first word belongs to the side on which the frontier arrives, the second to the side on which it leaves. For a good path from $\xi$ to $\xi'$ let $z\in F(A_i)$ be the word that we read in the tree from $\xi^+$ to $\xi'^+$. So the path itself, from joint to joint, reads
\begin{equation}\label{equation:pathword}
o_\xi\,z\,o_{\xi'}\inv .
\end{equation}
The {\em state of the path} is $(\sigma,z,\tau)$, with the states $\sigma,\tau$ of its ends. Since $\xi$ and $\xi'$ have distance less than $\Theta$, and $|o_\xi|,|o_{\xi'}|<Q$, the word $z$ has at most $2Q+\Theta$ letters. So for the alphabets with at most $R$ letters there are {\em finitely many states}.

What happens to the states in one step $f=f_{i+1}$? Consider first a joint which is mature and active at levels $i+1$ and $i$ (Figure~\ref{figure:joint}). The two lines beyond $\xi^+$ expand to two lines. Let $\omega_\sigma$ be the longest word on which these agree. Then the new parting point is the expansion of $\xi^+$, moved by $\omega_\sigma$. The word $\omega_\sigma$ may be long. But
\begin{equation}\label{equation:omega}
\text{\em $\omega_\sigma$ contains at most $E$ complete tiles of level $i+1$, on either side.}
\end{equation}
Otherwise the first tile beyond $\xi^+$, on one of the sides, has at least $E$ parents beyond it and at least $Q$ parents behind it in a common word of level $i$. By \eqref{equation:align} it faces an equal tile, and then $\xi^+$ is not the parting point. It follows that $\omega_\sigma$ is determined by $\sigma$ and $f$. The same is true for the new state $f_*(\sigma)$: of the $Q$ tiles on each side at least $Q-E-1$ are not used up, and they have at least $2(Q-E-1)\ge Q$ children. So the state of a good path changes as follows:
\begin{equation}\label{equation:update}
f_*(\sigma,z,\tau)=\big(f_*(\sigma),\ \omega_\sigma\inv\,f(z)\,\omega_\tau,\ f_*(\tau)\big).
\end{equation}
In fact, in the tree the new path follows the expansions of the same lines. So the way from the expansion of $\xi^+$ to that of $\xi'^+$ is $f(z)$, and both parting points have moved.

We use the same formulas as a definition for {\em all} pairs $\sigma$ of reduced words of length $Q$ whose first letters are different, and all reduced words $z$ with at most $2Q+\Theta$ letters. The two words in $\sigma$ are expanded letter by letter. If there is cancellation in one of these two expansions, or if they do not have enough letters to determine $\omega_\sigma$ and the new state, we put $f_*(\cdot)=\text{\em failure}$. We do the same for $\tau$, and also if the reduced word $\omega_\sigma\inv f(z)\,\omega_\tau$ has more than $2Q+\Theta$ letters. (For $z$ cancellation is allowed: $f(z)$ is just an element of the group.) A failure remains a failure. So $f_*$ is a map between two finite sets. For a product $\alpha=f_{i+1}\cdots f_j$ let $\alpha_*$ be the composition of these maps. The {\em record} of $\alpha$ consists of $\alpha_*$ and the sizes of the two alphabets.
There are finitely many records. They form a finite semigroup, if we add a zero for products that make no sense, and the record of a product is the product of the records. The exponents may be as large as they like. By induction we have for $\alpha$, too,
\begin{equation}\label{equation:updateP}
\alpha_*(\sigma,z,\tau)=\big(\alpha_*(\sigma),\ \omega_\sigma(\alpha)\inv\,\alpha(z)\,\omega_\tau(\alpha),\ \alpha_*(\tau)\big),
\end{equation}
unless it is a failure, where $\omega_\sigma(\alpha)$ depends on $\sigma$ and $\alpha$ only: $\omega_\sigma(\alpha f)=\alpha(\omega_\sigma(f))\,\omega_{f_*(\sigma)}(\alpha)$.

\subsection{A step where a term stops is expensive}
\begin{proposition}\label{proposition:stops}
There is a constant $c_0>0$ such that for every tame list and every extremal surface for it, of degree $d$, we have $D(i,i+1)\ge c_0d$ for each level $i$ at which a term stops.
\end{proposition}
\begin{proof}
First let $i<N$, put $f=f_{i+1}$ and $D=D(i,i+1)$, and suppose that $D$ is small compared to $d$. We compare the two levels by counting good paths. Let $\mathcal S$ be the finite set of path states of level $i+1$ on which $f_*$ is not a failure. For a vector $\mathbf n\in\R^{\mathcal S}$, with coordinates $\mathbf n(\sigma,z,\tau)$, put
$$\Psi(\mathbf n)=\sum_{(\sigma,z,\tau)}\mathbf n(\sigma,z,\tau)\,\big(\tau-\sigma,\ [z],\ [z']\big),\qquad\text{where }f_*(\sigma,z,\tau)=(\sigma',z',\tau').$$
Here $\tau-\sigma$ is a formal difference of joint states, and $[z]$, $[z']$ are the classes in $\R^{A_{i+1}}$ and $\R^{A_i}$. If $\mathbf n$ is a combination of closed chains of states, i.e.\ if the first component of $\Psi(\mathbf n)$ is $0$, then the correction words in \eqref{equation:update} cancel in homology, because $\omega_\sigma$ depends only on $\sigma$ and $f$. So
\begin{equation}\label{equation:closed}
\Psi(\mathbf n)=(0,\mathbf a,\mathbf a')\quad\Longrightarrow\quad\mathbf a'=f(\mathbf a).
\end{equation}

Now let $\mathbf n$ count the good paths of level $i+1$ by their states. We claim that
\begin{equation}\label{equation:approx}
\Psi(\mathbf n)=d\cdot(0,[W_{i+1}],[W_i])+O(D).
\end{equation}
For the first component, a joint between two good paths contributes $0$. The other joints are next to a path that is not good, and by Lemma~\ref{lemma:good} there are only $O(D)$ of these. For the second component use \eqref{equation:total}. Circles that read trivial words do not count, and all other unbroken circles and all paths that are not good together contribute $O(D)$. A good path contributes the class of $o_\xi zo_{\xi'}\inv$. At a joint between two good paths the words $o_\xi$ cancel, and at the $O(D)$ other joints they have less than $Q$ letters. So what remains is $[z]$. The argument for the third component is the same, at level $i$.

The map $\Psi$ depends only on the record of $f$. So there are only finitely many maps $\Psi$, and their images are subspaces that are spanned by integral vectors. Hence there is a constant $\delta>0$ such that an integral vector whose distance from such an image is less than $\delta$ lies in this image. By \eqref{equation:approx} the integral vector $(0,[W_{i+1}],[W_i])$ has distance $O(D/d)$ from the image of $\Psi$. So if $D/d$ is small enough, it lies in the image, and \eqref{equation:closed} gives $[W_i]=f[W_{i+1}]$. But the difference $[W_i]-f[W_{i+1}]$ is the class of the terms that stop at level $i$. These are nontrivial powers of different
letters, so it is not $0$. This is a contradiction.

At the last level $i=N$ there is nothing on the coarse side, so no path of level $N$ is good, and $d\,[W_N]=O(D)$ by \eqref{equation:total}. Again $[W_N]\ne0$ is integral, and $D/d$ cannot be small.
\end{proof}

\begin{corollary}\label{corollary:terms}
A tame list has at most $C_4/c_0$ terminal steps, and at most $RC_4/c_0$ terms.
\end{corollary}
\begin{proof}
By Proposition~\ref{proposition:damage}, applied to the intervals $[i,i+1]$, terms stop at no more than $C_4/c_0$ levels. At each level they stop as powers of different letters of $A_i$, and $|A_i|\le R$.
\end{proof}

This proves Theorem~\ref{theorem:terms}, with $B_1(V,g)=RC_4/c_0$, and with it the first part of Theorem~\ref{main:chains}.

What this means: suppose that at some scale nothing special happens on most of the surface. Then the two frontiers of this scale, which are made of paths of boundedly many kinds, fit together so well that they have {\em exactly} the same homology. So no term can have been used up in between.

\section{Changing the map across a frontier}\label{section:cut}

This section is about the second cheap operation: to map the inside of a frontier in a new way. It is possible if the old map and the new one look the same from the frontier (Proposition~\ref{proposition:cut}).

\subsection{Records that repeat}\label{subsection:loops}
Let $e$ be an {\em idempotent} record, i.e.\ $e^2=e\neq0$. A product $\alpha$ of steps with the record $e$ goes from an alphabet to an alphabet of the same size. We identify them by the numbering. So $\alpha$ is a homomorphism $G\to G$, where $G=F(A)$ for one alphabet $A$. Let $\mathcal G_e$ be the finite graph whose vertices are the joint states, with one edge from $\sigma$ to $\tau$, labelled $z$, for each path state $(\sigma,z,\tau)$ with $e(\sigma,z,\tau)=(\sigma,z,\tau)$. For a vertex $\sigma$ let $\Pi_\sigma\le G$ be the group of the
readings of all closed paths in $\mathcal G_e$ that start at $\sigma$; edges may be used in both directions. We call the $\Pi_\sigma$ the {\em loop groups} of $e$. Within a connected component of $\mathcal G_e$ they are conjugate.

\begin{lemma}\label{lemma:loops}
Let $\alpha$ have the record $e$. Then $\alpha$ agrees with the identity up to one conjugation on each loop group: $\alpha(\lambda)=\omega_\sigma(\alpha)\,\lambda\,\omega_\sigma(\alpha)\inv$ for all $\lambda\in\Pi_\sigma$.
\end{lemma}
\begin{proof}
For each edge $(\sigma,z,\tau)$ of $\mathcal G_e$ we have $z=\omega_\sigma(\alpha)\inv\alpha(z)\,\omega_\tau(\alpha)$ by \eqref{equation:updateP}. In a closed path the words $\omega$ in the middle cancel.
\end{proof}

Note that $\alpha$ may be a product of thousands of steps, with huge exponents. The lemma holds for {\em every} product with the record $e$, and the loop groups depend on $e$ only.

Now suppose that the steps $f_{i+1},\dots,f_j$ of a tame list have a product with the record $e$. A good path of level $i$ has a state that is the image under $e$ of its state at level $j$. Since $e^2=e$, this state is fixed by $e$, so it is an edge of $\mathcal G_e$. So a frontier circle of level $i$ that consists of good paths reads, up to conjugation, an element of a loop group. This is why we can change the map on the inside.

\subsection{The cost of a change}
\begin{proposition}[changing the map]\label{proposition:cut}
There are constants $C_6$ and $c_1>0$ with the following property. Let $C$ be tame, with steps $f_1,\dots,f_{N+1}$ and an extremal surface of degree $d$. Let $i_1<i_2<\dots<i_n$ be levels, and for each $t$ let $j_t>i_t$ be a level such that the product $f_{i_t+1}\cdots f_{j_t}$ has an idempotent record $e_t$ and $D_t=D(i_t,j_t)\le c_1d$.

Let $F'$ be a free group which contains $F$ as a free factor. At each of the levels $i_t$ let homomorphisms $\phi_t,\phi_t':F(A_{i_t})\to F'$ be given, such that
$$\phi_1=f_1\cdots f_{i_1},\qquad\phi_{t+1}=\phi'_t\,f_{i_t+1}\cdots f_{i_{t+1}},$$
and suppose that {\em for each $t$ the maps $\phi_t$ and $\phi'_t$ agree up to one conjugation on each loop group of $e_t$.} Let $C'$ be the chain with the following terms. A term of $C$ that stops at a level less than $i_1$ is not changed. A term that stops at a level $j$ with $i_t\le j$, and $j<i_{t+1}$ if $t<n$, as the power $a^l$, is replaced by $\phi'_t\,f_{i_t+1}\cdots f_j(a^l)$. If all terms of $C'$ are nontrivial, then $C'$ is a boundary, and
$$\scl(C')\le\scl(C)+\frac{C_6}d\sum_{t=1}^nD_t .$$
\end{proposition}

So $\phi_t$ is the map that the outside of the frontier of level $i_t$ knows, and $\phi'_t$ is the one that we want to use inside. The list is modified first at the finest of the levels, then at the next one, and so on. {\em Nothing is assumed about the lengths of the images, or about injectivity.} The plan is to cut the surface along the frontiers, to map the parts in the new way, and to glue again. The circles which do not fit any more are closed by patches. The patches would be expensive if long words had to be matched letter by letter. But the long words can be matched {\em before} the maps are applied.

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\tikzset{ed/.style={line width=.9pt},osd/.style={fill=tealA!16},isd/.style={fill=rustB!16},cut/.style={line width=1.2pt,goldC!85!black}}
\def\el#1#2#3{(#1,#2) ellipse[x radius=#3,y radius=.11]}
\fill[osd] (-.55,1.05) -- (-.55,2.2) -- (.55,2.2) -- (.55,1.05) arc[start angle=0,end angle=-180,x radius=.55,y radius=.11];
\fill[isd] (-.55,-1.05) -- (-.55,-2.2) -- (.55,-2.2) -- (.55,-1.05) arc[start angle=0,end angle=180,x radius=.55,y radius=.11];
\fill[black!6] (-.55,1.05) arc[start angle=180,end angle=360,x radius=.55,y radius=.11] -- (.55,-1.05) arc[start angle=0,end angle=180,x radius=.55,y radius=.11] -- cycle;
\draw[ed] (-.55,2.2) -- (-.55,-2.2) (.55,2.2) -- (.55,-2.2);
\draw[cut] \el{0}{1.05}{.55}; \draw[cut] \el{0}{-1.05}{.55};
\node[font=\small,right] at (.6,0) {annulus}; \node[font=\small] at (0,1.65) {$\phi$}; \node[font=\small] at (0,-1.68) {$\phi'$};
\node[font=\small] at (0,-2.65) {a good circle};
\begin{scope}[shift={(4.9,0)}]
\fill[osd] (-1.0,1.55) -- (-1.0,2.2) -- (1.0,2.2) -- (1.0,1.55) arc[start angle=0,end angle=-180,x radius=1.0,y radius=.14];
\fill[isd] (-1.0,-1.55) -- (-1.0,-2.2) -- (1.0,-2.2) -- (1.0,-1.55) arc[start angle=0,end angle=180,x radius=1.0,y radius=.14];
\draw[ed] (-1.0,2.2) -- (-1.0,1.55) (1.0,2.2) -- (1.0,1.55) (-1.0,-2.2) -- (-1.0,-1.55) (1.0,-2.2) -- (1.0,-1.55);
\draw[cut] (0,1.55) ellipse[x radius=1.0,y radius=.14]; \draw[cut] (0,-1.55) ellipse[x radius=1.0,y radius=.14];
\node[font=\small] at (0,1.98) {$\phi(\gamma)$}; \node[font=\small] at (0,-1.98) {$\phi'(\gamma)$};
\draw[ed,densely dashed] (-1.0,1.55) .. controls (-1.0,1.2) and (-1.7,1.2) .. (-1.7,.75);
\draw[ed,densely dashed] (-.9,.75) .. controls (-.9,1.0) and (.1,1.0) .. (.1,.75);
\draw[ed,densely dashed] (.5,.75) .. controls (.5,1.0) and (1.0,1.0) .. (1.0,.75);
\draw[ed,densely dashed] (1.4,.75) .. controls (1.4,1.2) and (1.0,1.2) .. (1.0,1.55);
\draw[ed,densely dashed] (-1.0,-1.55) .. controls (-1.0,-1.2) and (-1.7,-1.2) .. (-1.7,-.75);
\draw[ed,densely dashed] (-.9,-.75) .. controls (-.9,-1.0) and (.1,-1.0) .. (.1,-.75);
\draw[ed,densely dashed] (.5,-.75) .. controls (.5,-1.0) and (1.0,-1.0) .. (1.0,-.75);
\draw[ed,densely dashed] (1.4,-.75) .. controls (1.4,-1.2) and (1.0,-1.2) .. (1.0,-1.55);
\fill[black!6] (-1.7,.75) arc[start angle=180,end angle=360,x radius=.4,y radius=.09] -- (-.9,-.75) arc[start angle=0,end angle=180,x radius=.4,y radius=.09] -- cycle;
\draw[ed] (-1.7,.75) -- (-1.7,-.75) (-.9,.75) -- (-.9,-.75);
\foreach \y in {.75,-.75}{\draw[ed] (-1.3,\y) ellipse[x radius=.4,y radius=.09]; \draw[ed] (.3,\y) ellipse[x radius=.2,y radius=.07]; \draw[ed] (1.2,\y) ellipse[x radius=.2,y radius=.07];}
\node[font=\small] at (-1.3,.0) {$\lambda$};
\draw[ed] (.1,.75) .. controls (.1,.1) and (1.4,.1) .. (1.4,.75); \draw[ed] (.5,.75) .. controls (.5,.45) and (1.0,.45) .. (1.0,.75);
\draw[ed] (.1,-.75) .. controls (.1,-.1) and (1.4,-.1) .. (1.4,-.75); \draw[ed] (.5,-.75) .. controls (.5,-.45) and (1.0,-.45) .. (1.0,-.75);
\node[font=\small,right] at (1.45,.6) {$\phi(a),\phi(a)^{-1}$}; \node[font=\small,right] at (1.45,-.6) {$\phi'(a),\phi'(a)^{-1}$};
\node[font=\small] at (0,-2.65) {a bad circle};
\end{scope}
\node[font=\small,left] at (-1.0,1.65) {outside}; \node[font=\small,left] at (-1.0,-1.68) {inside};
\end{tikzpicture}
\caption{Changing the map across a frontier. A good circle has conjugate images on both sides, and is glued again. At a bad circle $\gamma$ both sides stay open. Each is divided by a sphere with holes (dashed). A long loop $\lambda$ has conjugate images on both sides. The letters that are left are matched on each side separately, since their total homology class is $0$.}
\label{figure:cut}
\end{figure}

\begin{proof}
{\em Reading the damage.} We fix $t$ and omit it from the notation. So we have a level $i$, a graph $\mathcal G=\mathcal G_e$, the group $G=F(A_i)$ and maps $\phi,\phi'$. Call a frontier circle of level $i$ {\em good} if it consists of good paths or reads a trivial word, and otherwise {\em bad}. By Lemma~\ref{lemma:good} there are $O(D)$ bad circles.

In each component of $\mathcal G$ choose a base vertex $\sigma_0$ and a spanning tree. For a vertex $\sigma$ let $\theta_\sigma$ be the word that we read in the tree from $\sigma_0$ to $\sigma$. The words $\theta_\sigma z\theta_\tau\inv$, for all edges $(\sigma,z,\tau)$ that are not in the tree, generate $\Pi_{\sigma_0}$. All these finitely many elements, for all components, are called the {\em basic loops}. They have bounded length. A string of consecutive good paths from a joint $\xi$, with state $\sigma$, to a joint $\xi'$, with state $\tau$, reads by \eqref{equation:pathword}
$$o_\xi\,z_1z_2\cdots z_m\,o_{\xi'}\inv=(o_\xi\theta_\sigma\inv)\cdot\lambda\cdot(\theta_\tau o_{\xi'}\inv),\qquad\lambda=\theta_\sigma z_1\cdots z_m\theta_\tau\inv\in\Pi_{\sigma_0}.$$
So the cyclic words of all bad circles together are products of two kinds of factors: $O(D)$ elements $\lambda$ of loop groups, which may be very long, and further words, which have total length $O(D)$ by Lemma~\ref{lemma:good}. We call them the {\em long loops} and the {\em short words}.

{\em Homology.} Let $\mathcal H\subset\R^{A_i}$ be the subspace spanned by the classes of the basic loops, and let $\mathbf s\in\Z^{A_i}$ be the class of all short words together. Good circles and long loops have classes in $\mathcal H$. So $d\,[W_i]-\mathbf s\in\mathcal H$ by \eqref{equation:total}, and $|\mathbf s|=O(D)$. The integral vector $[W_i]$ has distance $O(D/d)$ from $\mathcal H$. There are finitely many graphs $\mathcal G$, hence finitely many subspaces $\mathcal H$. So if $c_1$ is small enough we have $[W_i]\in\mathcal H$, and therefore $\mathbf s\in\mathcal H$. An integral vector in $\mathcal H$ is a rational combination of the classes of basic loops, where the coefficients have a bounded
common denominator and are at most of the order of the vector. Hence there is one integer $\nu\ge1$, the same for all $e$, such that
\begin{equation}\label{equation:rational}
\nu\,\mathbf s=\sum_\lambda n_\lambda\,[\lambda],\qquad n_\lambda\in\Z,\quad\sum_\lambda|n_\lambda|=O(\nu D),
\end{equation}
where the sums are over the basic loops $\lambda$.

{\em Cutting and gluing.} Take $\nu$ copies of $S$. Cut them along the frontiers of the levels $i_1,\dots,i_n$, where we use parallel copies of the frontiers to make them disjoint. The part outside the frontier of level $i_1$ is mapped as before. The part between the frontiers of levels $i_t$ and $i_{t+1}$ is read in $F(A_{i_t})$ and mapped by $\phi'_t$, and the innermost part is mapped by $\phi'_n$. So the sides now read the terms of $C'$. At a frontier circle $\gamma$ of level $i_t$ we see $\phi_t(\gamma)$ on the outside, because $f_{i_{t-1}+1}\cdots f_{i_t}$ expands the tiles of level $i_t$ to those of level $i_{t-1}$, and we see $\phi'_t(\gamma)$ on the inside. If $\gamma$ is good
then these are conjugate, and we glue again.

{\em Patches.} Fix $t$ again. We close the open circles as follows (Figure~\ref{figure:cut}). Glue a sphere with holes to each open circle on the outside, which is mapped by $\phi$ and divides $\gamma$ into its long loops and the single letters of its short words. Do the same on the inside with $\phi'$. The new holes on the outside read $\phi(\lambda)$ for the long loops and $\phi(a)^{\pm1}$ for the letters; those on the inside read the inverses of $\phi'(\lambda)$ and $\phi'(a)^{\pm1}$. Since $\phi(\lambda)$ and $\phi'(\lambda)$ are conjugate, we join the holes for the long loops by annuli. The remaining letters on the outside have the total class $\nu\mathbf s$. Now add for each basic loop $\lambda$
exactly $|n_\lambda|$ annuli from the outside to the inside, whose boundaries read $\phi(\lambda)^{\mp1}$ and $\phi'(\lambda)^{\pm1}$, and divide these boundaries into letters too. By \eqref{equation:rational} we can choose the signs so that the letters on the outside have total class $0$, {\em in the letters of $A_i$, before $\phi$ is applied.} The same is then true on the inside. So we can join the letters in pairs $\phi(a)$, $\phi(a)\inv$ on the outside, and in pairs $\phi'(a)$, $\phi'(a)\inv$ on the inside, by annuli. All these pieces together raise $-\chi$ by $O(\nu D)$.

{\em The result} is a surface $S'$ whose boundary runs $\nu d$ times along each term of $C'$. So $C'$ is a boundary. No component of $S'$ is a disc, since the terms of $C'$ are nontrivial. We drop closed components. This could raise $-\chi$ only if they are spheres. A closed component without any of the new pieces would be a component of a copy of $S$, and $S$ has no closed components. So each sphere contains a bad circle or one of the additional annuli, and there are $O(\nu\sum_tD_t)$ of them. Hence we get an admissible surface for $C'$ of degree $\nu d$, with $-\chi\le\nu\big(-\chi(S)+O(\sum_tD_t)\big)$. Divide by $2\nu d$.
\end{proof}

\subsection{For rigid lists the images are small}\label{subsection:smallimages}
Let $\alpha:G\to G$ be a product of steps, $G=F(A)$. In general $\alpha$ is not invertible, and its image can be complicated. We measure this as follows. A subgroup $K\le G$ corresponds to a covering of the rose of $A$, with a base point $o$. The union of all closed paths without backtracking that begin at $o$ is a graph, the {\em based core graph} of $K$. For rigid lists it has bounded size, if a cheap place follows. This is the second use of rigidity.

\begin{proposition}\label{proposition:core}
There are constants $C_7$ and $c_2>0$, $c_2\le c_1$, with the following property. Let $C$ be an economical $g$-rigid list with $\scl(C)\le V$, and let $S$ be an extremal surface for it, of degree $d$. Let $i<j<j'$ be levels such that $\alpha=f_{i+1}\cdots f_j$ and $f_{j+1}\cdots f_{j'}$ have the same idempotent record $e$, and $D(j,j')\le c_2d$. Then the based core graph of $\alpha(G)$ has at most $C_7$ edges.
\end{proposition}
\begin{proof}
Let $\Delta$ be the based core graph of $K=\alpha(G)$. Each letter $a$ of $A$ occurs in a term that is present at level $j$, and $\alpha(a)$ is the reading of a closed path without backtracking in $\Delta$ that begins at $o$. These paths generate $K$. A closed path without backtracking is obtained from a product of them by cancellation, so {\em each edge of $\Delta$ is used by the path $\alpha(a)$ for some $a$.} The terms that are present at level $j$, read at level $i$, run along closed paths in $\Delta$ too, which are composed of the paths $\alpha(a)^{\pm1}$. So these terms together visit every edge.

{\em A few short loops.} Take a basic loop $\lambda$ of $e$, as in the proof of Proposition~\ref{proposition:cut}, with base vertex $\sigma_0$. By Lemma~\ref{lemma:loops}, $\alpha(\lambda)=\omega\lambda\,\omega\inv\in K$, with one $\omega=\omega_{\sigma_0}(\alpha)$ for all $\lambda$ with this base vertex. So in the covering, the path $\omega$ leads from $o$ to a point at which all these $\lambda$ are closed paths. The way $\omega$ may be very long. But the closed paths $\lambda$ themselves, for all basic loops, have together a bounded number of edges.

{\em The test.} Let $x$ be an edge of $\Delta$ which does not lie on any of these short loops. We show that it can be marked almost for free. Let $a$ be the label of $x$, and let $f_1\cdots f_i$ be the expansion to the letters of $C$. Read each edge of the covering by the expansion of its label, with one exception: at $x$ read $Z\cdot f_1\cdots f_i(a)$, where $Z$ is a new letter. This defines a homomorphism $\zeta:K\to F*\langle Z\rangle$, by reading closed paths at $o$. Consider the two maps
$$\phi=f_1\cdots f_i\,\alpha=f_1\cdots f_j\qquad\text{and}\qquad\phi'=\zeta\,\alpha\qquad\text{from $G$ to }F*\langle Z\rangle .$$
On $\Pi_{\sigma_0}$ they agree up to one conjugation. For $\zeta$ reads the path $\omega\lambda\,\omega\inv$ as $\omega'\,f_1\cdots f_i(\lambda)\,\omega'^{-1}$, where $\omega'$ is the reading of $\omega$, which may contain $Z$; but $\lambda$ is read in the old way, since $x$ is not on the short loops, and $\omega'$ does not depend on $\lambda$. The other loop groups are conjugate to these. So we can apply Proposition~\ref{proposition:cut} with the single level $j$. In the new chain $C'$ the terms that stop at a level less than $j$ are unchanged. In the others the letter $Z^{\pm1}$ is inserted at each visit to $x$. If we erase $Z$ we get $C$ back, so all terms are nontrivial. Hence $C'$ is a boundary and
$$\scl(C')\le\scl(C)+C_6c_2<\scl(C)+g,$$
if we choose $c_2<g/C_6$.

{\em What is $C'$?} Let $a_0$ be the first symbol of $f_1\cdots f_i(a)$. Then $C'$ is $C$ with the new letter $Za_0$ in place of $a_0$, at a nonempty set $O_x$ of occurrences. If these are not all occurrences of $a_0^{\pm1}$, then $C'$ is a balanced marking of $C$ with gain less than $g$. This is impossible, as $C$ is $g$-rigid. {\em So $O_x$ consists of all occurrences of one letter of $C$.} For different edges $x$ the sets $O_x$ are disjoint, because they lie in different tiles of level $i$. Hence there are at most $|A_0|\le C_0$ edges outside the short loops.
\end{proof}

\begin{figure}[htpb]
\begin{minipage}[c]{6.6cm}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\tikzset{sa/.style={line width=1.1pt,tealA,postaction={decorate},decoration={markings,mark=at position .6 with {\arrow{Stealth[length=2mm,width=1.7mm]}}}},sb/.style={sa,rustB}}
\coordinate (o) at (0,0);
\coordinate (p1) at (-1.5,.95); \coordinate (p2) at (-2.75,0); \coordinate (p3) at (-1.5,-.95);
\coordinate (q1) at (1.5,.95); \coordinate (q2) at (2.75,0); \coordinate (q3) at (1.5,-.95);
\draw[goldC!60,line width=5pt] (o) -- (p1);
\draw[sa] (o) -- node[above right=-2pt,font=\small,black] {$a$} (p1); \draw[sb] (p1) -- node[above left=-2pt,font=\small,black] {$b$} (p2); \draw[sb] (p2) -- node[below left=-2pt,font=\small,black] {$b$} (p3); \draw[sa] (p3) -- node[below right=-2pt,font=\small,black] {$a$} (o);
\draw[sb] (o) -- node[above left=-2pt,font=\small,black] {$b$} (q1); \draw[sa] (q1) -- node[above right=-2pt,font=\small,black] {$a$} (q2); \draw[sa] (q2) -- node[below right=-2pt,font=\small,black] {$a$} (q3); \draw[sb] (q3) -- node[below left=-2pt,font=\small,black] {$b$} (o);
\foreach \p in {o,p1,p2,p3,q1,q2,q3}{\fill (\p) circle (1.6pt);}
\node[font=\small] at (0,-.35) {$o$};
\node[font=\small] at (-.15,.95) {$x$}; 
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{9.3cm}
\caption{The based core graph of $K=\langle abba,baab\rangle$, the image of $f^2$ for $f(a)=ab$, $f(b)=ba$. It has $8$ edges, and the core graph of the image of $f^n$ has $2^{n+1}$ edges. The marked edge $x$ (shaded) gets a new letter. The commutator of $abba$ and $baab$ becomes that of $a'bba$ and $baab$. Both have $\scl=\frac12$, so this marking has gain $0$.}
\label{figure:core}
\end{minipage}
\end{figure}

\begin{example}
What does the proposition exclude? Take $f(a)=ab$, $f(b)=ba$ and the words $[f^n(a),f^n(b)]$. All of them have $\scl=\frac12$, and they are built from two kinds of blocks at each scale. But the core graphs of the images of $f^n$ grow (Figure~\ref{figure:core}). So for a fixed $g$ these words cannot be $g$-rigid if $n$ is large. This is easy to see directly: any edge of the core graph can get a new letter at no cost.
\end{example}

The bound $C_7$ does not depend on the number of steps in $\alpha$. So there are {\em finitely many} possibilities for $\alpha(G)$. The maps $\alpha$ themselves are not bounded.

\subsection{One larger record}\label{subsection:enlarged}
We want to recognize these small subgroups from a finite record. Put $n_0=C_7+2$. Consider all ways to let the letters of an alphabet $A$ and their inverses act on the set $\{1,\dots,n_0\}$, by arbitrary maps of this set to itself. For a step $f:F(A)\to F(A')$, such an action of the symbols of $A'$ defines one of the symbols of $A$: let a symbol act by reading its expansion under $f$ letter by letter. So $f$ gives a map from the finite set of actions of $A'$ to that of $A$. These maps compose when steps are composed. {\em From now on} the {\em full record} of a product of
steps consists of its record as before and this map. Full records form a finite semigroup, too. The first component of an idempotent full record is idempotent. Constants chosen so far do not depend on the full record.

\begin{lemma}\label{lemma:sameimage}
Let $\alpha,\alpha':G\to G$ be products of consecutive steps of two tame lists, with the same full record. If the based core graph of $\alpha(G)$ has at most $C_7$ edges, then $\alpha'(G)\subset\alpha(G)$.
\end{lemma}
\begin{proof}
Let $\Delta$ be this core graph. It has at most $C_7+1$ vertices. Let the symbols act on the set of these vertices and one more point, called failure: a symbol moves a vertex along the edge with this label, or to failure if there is no such edge, and failure stays where it is. Let $a$ be a letter of $A$. The word $\alpha(a)$, written letter by letter, has no cancellation, since it occurs in a term of a list. It lies in $\alpha(G)$, so it is the reading of a path in $\Delta$ from $o$ to $o$. Since the full records are equal, $\alpha'(a)$, read letter by letter, takes $o$ to $o$ as well. So $\alpha'(a)\in\alpha(G)$.
\end{proof}

\begin{lemma}\label{lemma:oneimage}
Let $\alpha_1,\dots,\alpha_m$, $m\ge2$, be products of steps which follow one another, from fine to coarse, in an economical $g$-rigid list with $\scl\le V$. Suppose that they all have the same full record $\hat e$, that $\hat e$ is idempotent, and that the damage of the last one, $\alpha_m$, is at most $c_2d$ on some extremal surface of degree $d$. Then there is a subgroup $K\le G$ such that
\begin{enumerate}
\item $\alpha_t\alpha_{t+1}\cdots\alpha_{m-1}(G)=K$ for every $t\le m-1$;
\item every product of consecutive steps with the full record $\hat e$, in any tame list, maps $G$ into $K$;
\item $\alpha_t\cdots\alpha_{t'}$ restricts to an automorphism of $K$, for $1\le t\le t'\le m-2$.
\end{enumerate}
\end{lemma}
\begin{proof}
All products of the form $\alpha_t\cdots\alpha_{m-1}$ have the full record $\hat e$, and their images have small core graphs by Proposition~\ref{proposition:core}. By Lemma~\ref{lemma:sameimage} each of the images contains the others. This proves (1), and (2) follows from Lemma~\ref{lemma:sameimage} again. For (3), $\alpha_t\cdots\alpha_{t'}$ maps $K=\alpha_{t'+1}\cdots\alpha_{m-1}(G)$ onto $\alpha_t\cdots\alpha_{m-1}(G)=K$. Since $K$ is free of finite rank, it is Hopfian, and the map is injective on $K$.
\end{proof}

We do not claim that $\alpha_t$ is injective on $G$. The next lemma is the reason for all this: such a product can be undone on $K$, {\em and the frontier circles do not notice}.

\begin{lemma}\label{lemma:rho}
Let $\alpha:G\to G$ be a product with an idempotent record $e$, and let $K\le G$ be a subgroup such that $\alpha(G)\subset K$ and $\alpha$ restricts to an automorphism of $K$. Then there is a homomorphism $\rho:G\to K$ such that {\em $\rho\alpha$ is the identity on $K$}, and $\rho$ agrees with the identity up to one conjugation on each loop group of $e$.
\end{lemma}
\begin{proof}
Let $\eta$ be the automorphism of $K$ given by $\alpha^2$, and put $\rho=\eta\inv\circ\alpha$. (The simpler formula $\alpha\inv$ makes sense only on $K$.) For $u\in K$ we get $\rho(\alpha(u))=\eta\inv(\alpha^2(u))=u$.

Let $\Pi$ be a loop group. By Lemma~\ref{lemma:loops} there is $c\in G$ with $\alpha(\lambda)=c\,\lambda\,c\inv$ for $\lambda\in\Pi$, and hence $\alpha^2(\lambda)=c'\,\lambda\,c'^{-1}$ with $c'=\alpha(c)\,c$. Apply $\alpha$ once more:
$$\eta(\alpha(\lambda))=\alpha(\alpha^2(\lambda))=\alpha(c')\,\alpha(\lambda)\,\alpha(c')\inv .$$
So on $\alpha(\Pi)$ the automorphism $\eta$ is conjugation by $\alpha(c')$, which is an element {\em of $K$}. Hence $\eta\inv$ is, on $\alpha(\Pi)$, conjugation by $\eta\inv(\alpha(c'))\inv$. Since $\alpha$ itself is one conjugation on $\Pi$, so is $\rho$.
\end{proof}

\section{Comparing two lists}\label{section:compare}

An economical $g$-rigid list with $\scl\le V$ is given by a sequence of steps, of any length. We now arrange this sequence in trees of bounded height, so that two lists can be compared.

\subsection{Trees}\label{subsection:trees}
We quote the following theorem of Simon \cite{Simon}; see \cite{Kuf} for a short proof.
\begin{theorem}[factorization trees]\label{theorem:simon}
Let $\mathcal T$ be a finite semigroup. There is a number $n(\mathcal T)$ such that for every finite nonempty sequence of elements of $\mathcal T$ there is a finite rooted ordered tree whose leaves are the terms of the sequence, in the given order, of height at most $n(\mathcal T)$, with the following property. Give each node the product of the leaves below it, as its value. Every node which is not a leaf has at least two children. {\em If it has more than two, all its children have the same value, and this value is idempotent.}
\end{theorem}
For instance, if $\mathcal T$ is a finite group, only the unit element is idempotent. So long sequences are cut at places between which the product is $1$.

Let $f_1,\dots,f_{N+1}$ be the steps of an economical $g$-rigid list with $\scl\le V$. By Corollary~\ref{corollary:terms} there is a bounded number of terminal steps. Between them there are {\em stretches} of ordinary steps, which may be empty. Apply the theorem to the full records of the steps in each nonempty stretch. The leaves are the ordinary steps. Every node stands for a product of consecutive steps, from fine to coarse. The height is bounded.

Let $M\ge2$ be an integer with $C_4/(M-1)\le c_2$. A node is {\em large} if it has more than $M$ children. The {\em end} of a large node consists of its last $M$ children, i.e.\ those on the coarse side, and its {\em beginning} of all the others. The {\em description} of the list consists of the sequence of its terminal steps and of the trees for the stretches between them, with the common full record of the children at each node with more than two children.

\subsection{The relations $\le_k$}\label{subsection:relations}
Let $k\ge1$. For descriptions $x,y$ of economical $g$-rigid lists with $\scl\le V$ we define $x\le_ky$ as follows. They have the same number of terminal steps, the same stretches are empty, and corresponding terminal steps and trees satisfy $\le_k$. For trees we use induction on the height. Trees of different form are not comparable.
\begin{itemize}
\item {\em Leaves.} $x$ and $y$ are steps with $x\le_ky$ as in \eqref{equation:leaf}. We add the full record to the data that define the {\em kind} of a step. There are still finitely many kinds.
\item {\em Small nodes.} $x$ and $y$ have the same number of children, at most $M$, the same full record of the children if there are more than two, and each child of $x$ is $\le_k$ the corresponding child of $y$.
\item {\em Large nodes.} $x$ and $y$ have the same full record of the children, and each of the last $M$ children of $x$ is $\le_k$ the corresponding one of the last $M$ children of $y$. Moreover, one of the following is true:
\begin{enumerate}
\item[(a)] $x$ and $y$ have the same number of children, and each child of $x$ is $\le_k$ the corresponding child of $y$;
\item[(b)] the beginning of $y$ has at least $k$ children.
\end{enumerate}
\end{itemize}
{\em In case {\rm (b)} nothing else is required of the beginnings, neither in $x$ nor in $y$.} So $x$ may have more children than $y$, and other ones. This is surprising at first sight. It says that in a long product of similar steps only the coarse end matters. Corollary~\ref{corollary:onelimit} will make this precise.

The relations are reflexive, and $x\le_{k+1}y$ implies $x\le_ky$. They are transitive: let $x\le_ky\le_kz$, and look at a large node. The ends of $x$ and $z$ are related, by induction on the height. If (b) holds for $y$ and $z$, then it holds for $x$ and $z$. If (a) holds for $y$ and $z$, then $x$ and $z$ are related in the same way as $x$ and $y$.

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\def\w{.5}
\begin{scope}[shift={(3.5,0)}]
\foreach \i in {0,...,9}{\filldraw[fill=white,draw=black!60,line width=.4pt] (\i*\w,0) rectangle (\i*\w+\w,.42);}
\foreach \i in {0,...,4}{\filldraw[fill=tealA!16,draw=black!60,line width=.4pt] (\i*\w,0) rectangle (\i*\w+\w,.42);}
\filldraw[fill=tealA!45,draw=black!60,line width=.4pt] (5*\w,0) rectangle (6*\w,.42); \node[font=\scriptsize] at (5.5*\w,.2) {$\mathsf x$};
\draw[line width=1.5pt] (5*\w,-.12) -- (5*\w,.56);
\draw[decorate,decoration={brace,amplitude=4pt},black!70] (0,.62) -- node[above=4pt,font=\small,black] {$J$} (5*\w,.62);
\draw[decorate,decoration={brace,amplitude=4pt},black!70] (5*\w,.62) -- node[above=4pt,font=\small,black] {end} (10*\w,.62);
\node[left,font=\small] at (-.1,.2) {$x$:};
\end{scope}
\begin{scope}[shift={(0,-1.75)}]
\foreach \i in {0,...,16}{\filldraw[fill=white,draw=black!60,line width=.4pt] (\i*\w,0) rectangle (\i*\w+\w,.42);}
\foreach \i in {0,...,11}{\filldraw[fill=black!14,draw=black!60,line width=.4pt] (\i*\w,0) rectangle (\i*\w+\w,.42);}
\filldraw[fill=goldC!45,draw=black!60,line width=.4pt] (6*\w,0) rectangle (7*\w,.42); \node[font=\scriptsize] at (6.5*\w,.21) {$2$};
\filldraw[fill=rustB!35,draw=black!60,line width=.4pt] (15*\w,0) rectangle (16*\w,.42); \node[font=\scriptsize] at (15.5*\w,.21) {$1$};
\draw[line width=1.5pt] (12*\w,-.12) -- (12*\w,.56);
\draw[line width=1pt,densely dashed] (6*\w,-.14) -- (6*\w,.56);
\draw[line width=1.2pt,line cap=butt,dash pattern=on 1.2pt off 1.4pt] (15*\w,-.14) -- (15*\w,.56);
\draw[decorate,decoration={brace,mirror,amplitude=4pt},black!70] (0,-.2) -- node[below=4pt,font=\small,black] {$I'$} (6*\w,-.2);
\draw[decorate,decoration={brace,mirror,amplitude=4pt},black!70] (6*\w,-.2) -- node[below=4pt,font=\small,black] {$I''$} (12*\w,-.2);
\draw[decorate,decoration={brace,mirror,amplitude=4pt},black!70] (12*\w,-.2) -- node[below=4pt,font=\small,black] {end} (17*\w,-.2);
\node[left,font=\small] at (-.1,.2) {$y$:};
\end{scope}
\draw[black!50,line width=.5pt] (6,-.17) -- (6,-1.14) (8.5,-.1) -- (8.5,-1.22);
\end{tikzpicture}
\caption{A large node of $x$ and the corresponding node of $y$, in case (b). Only the ends are compared. The beginning $I$ of the node of $y$ (grey) has at least $k$ children; it will be replaced by the beginning $J$ of the node of $x$ (blue). The dotted line is the first cut: the child $1$ after it is cheap on the surface for $y$. This gives the group $K$. The dashed line is the second cut: the child $2$ after it is cheap on the surface for $y^*$, where we change the map. The first child $\mathsf x$ in the end of $x$ maps $G$ into $K$.}
\label{figure:gap}
\end{figure}

{\em The shape of $x$ and $y$.} Let $x\le_ky$. Compare the two descriptions from the top. At a large node for which (a) is true we go on inside all children. At a large node for which only (b) is true we go on only inside its end, and do not look at the beginning. Let there be $n$ nodes of the second kind. Let $J_1,\dots,J_n$ be the products of the steps in the beginnings of these nodes in $x$, from fine to coarse, and $I_1,\dots,I_n$ the corresponding ones in $y$. The $J_t$ are disjoint intervals of steps of $x$, and the $I_t$ are disjoint intervals of steps of $y$. All other steps of $x$ and $y$ correspond to each other. So the sequences of steps are
\begin{equation}\label{equation:twoshapes}
x:\ \ \Phi_0\,J_1\,\Phi_1\,J_2\,\Phi_2\cdots J_n\,\Phi_n,\qquad\qquad y:\ \ \bar\Phi_0\,I_1\,\bar\Phi_1\,I_2\,\bar\Phi_2\cdots I_n\,\bar\Phi_n ,
\end{equation}
where $\Phi_t$ and $\bar\Phi_t$ are products of the same number of steps, and each step $f$ in $\Phi_t$ and the corresponding step $\bar f$ in $\bar\Phi_t$ satisfy $f\le_k\bar f$. Some of the $\Phi_t$ may be empty: this happens if the first child in the end of a node is itself a large node of the second kind.

Let $\hat e_t$ be the common full record of the children at the $t$-th node. We note three things.
\begin{itemize}
\item $J_t$ and $I_t$ are nonempty products of children with the full record $\hat e_t$. All their steps are ordinary. The number of children in $I_t$ is at least $k$.
\item In $y$ the product $I_t$ is followed by the $M$ children in the end of the node.
\item In $x$ the product $J_t$ is followed by the end of its node. We call the first child in this end $\mathsf x_t$. {\em It has the full record $\hat e_t$, like the children of $I_t$.}
\end{itemize}

\subsection{Selection}
We need to know that comparable lists exist. Let $P$ be a set with relations $\le_1,\le_2,\dots$ which are reflexive and transitive, such that $x\le_{k+1}y$ implies $x\le_ky$. We say that $P$ is {\em selective} if every infinite sequence in $P$ has an infinite subsequence $x_1,x_2,\dots$ with
\begin{equation}\label{equation:sel}
\text{\em for each $i$ and each $k$ we have $x_i\le_kx_n$ for all sufficiently large $n$.}
\end{equation}
How large $n$ must be depends on $i$ and $k$. In particular each relation $\le_k$ is a well-quasi-order. Such orders on strings were first studied by Higman \cite{Higman}; we shall compare strings in a much weaker way. Finite sets with equality are selective, and so are subsets, finite disjoint unions and finite products of selective sets, with the relations defined factor by factor.

\begin{lemma}[long nodes]\label{lemma:lists}
Let $P$ be selective. For finite nonempty strings $x,y$ of elements of $P$ let $x\le_ky$ mean that either they have the same length and each entry of $x$ is $\le_k$ the corresponding entry of $y$, or $y$ has at least $k$ entries. These relations are reflexive and transitive, as above, and for them the set of strings is selective.
\end{lemma}
\begin{proof}
Let a sequence of strings be given. If infinitely many have the same length, use a finite product. If not, pass to a subsequence $x_1,x_2,\dots$ for which the lengths tend to infinity. If $n$ is large, then $x_n$ has at least $k$ entries, and so $x_i\le_kx_n$ for all $i$.
\end{proof}

\begin{lemma}\label{lemma:leaves}
The steps between alphabets with at most $R$ letters, with the relations \eqref{equation:leaf}, are selective.
\end{lemma}
\begin{proof}
There are finitely many kinds. So let all steps in the sequence be of the same kind, and let $h^{(1)},h^{(2)},\dots$ be their vectors of long lengths. Passing to a subsequence we may assume that each of the countably many equations $v\cdot h=c$ is either true for all large $n$ or false for all large $n$. The pairs $(v,c)$ of the equations that are finally true form a subgroup of a lattice. It is finitely generated. So there is a number $n_1$ such that {\em all} equations which are finally true are true for all $n\ge n_1$. Drop the terms before $n_1$. Now fix
$i$ and $k$. There are finitely many equations with $|v|,|c|\le k$. If $n$ is large, those that are true for $h^{(n)}$ are finally true, so they are true for $h^{(i)}$.
\end{proof}
Here the exponents are not bounded, and they do not need to be. For example, let the vectors be $h^{(n)}=(n,2n)$. Then $h_2=2h_1$ is always true, and each other equation is true for at most one $n$, except for multiples of this one. If we go from $h^{(1)}=(1,2)$ to a late $h^{(n)}$, then equations like $h_1=1$ are lost, but this is allowed: it is the {\em smaller} vector that satisfies more equations.

\begin{corollary}\label{corollary:trees}
The descriptions of the economical $g$-rigid lists with $\scl\le V$ are selective.
\end{corollary}
\begin{proof}
The height of the trees is bounded. Use induction on the height. For height $0$ this is Lemma~\ref{lemma:leaves}. A tree of larger height is a leaf, or a small node, i.e.\ a product with at most $M$ factors of smaller height, together with finite data, or a large node. In this case it is given by finite data, by its last $M$ children, and by the string of the others. Use finite unions, products and Lemma~\ref{lemma:lists}. A description is a product of a bounded number of steps and trees.
\end{proof}

\subsection{Replacing long products}
Write $\scl(x)$ for the scl of the list with the description $x$.

\begin{proposition}[comparison]\label{proposition:compare}
For each description $x$ there are $C_x$ and $k_x$ such that for every description $y$
\begin{equation}\label{equation:comparelists}
x\le_ky,\quad k\ge k_x\qquad\Longrightarrow\qquad \scl(x)\le \scl(y)+\frac{C_x}k .
\end{equation}
\end{proposition}
What this means: if $y$ looks like $x$, except for long products of similar steps, then the value of $x$ is at most a little larger than that of $y$. How much larger depends on $x$ and $k$, but not on $y$.
\begin{proof}
Let $x\le_ky$. We use the notation of \eqref{equation:twoshapes}. Let $x$ have $N+1$ steps. We start with a surface for $y$, change the steps of $\bar\Phi_t$ to those of $\Phi_t$, and then replace each $I_t$ by $J_t$.

\smallskip
{\bf 1. The groups $K_t$.} Take an extremal surface for the list of $y$ itself, of degree $d$. Consider $I_t$ and the $M$ children that follow it in $y$. By Proposition~\ref{proposition:damage} their damages add up to at most $C_4d$. So among all of these $M$ children except the first there is one with damage at most $C_4d/(M-1)\le c_2d$. Apply Lemma~\ref{lemma:oneimage} to the children of $I_t$ and those after it, up to this one. This is the place where we use that $y$ is rigid. We get a subgroup $K_t$ of the group $G_t$ on which $I_t$ acts, such that
\begin{equation}\label{equation:K}
\begin{array}{l}\text{\em every product of consecutive children of $I_t$ maps $G_t$ into $K_t$, and it restricts}\\ \text{\em to an automorphism of $K_t$; the child $\mathsf x_t$ of $x$ maps $G_t$ into $K_t$.}\end{array}
\end{equation}
(For the automorphism we use (3) in Lemma~\ref{lemma:oneimage}: between the last child of $I_t$ and the cheap one there is at least one more child. For $\mathsf x_t$ we use (2). There it does not matter from which tame list the product comes, and $\mathsf x_t$ may contain some of the products $J_s$.) From now on \eqref{equation:K} is just a statement about some homomorphisms. It remains true whatever we do to the other steps.

\smallskip
{\bf 2. Changing the powers.} In $y$ replace the steps of $\bar\Phi_0,\dots,\bar\Phi_n$ by the corresponding steps of $x$, {\em one at a time}, and leave the products $I_t$ as they are. By Lemma~\ref{lemma:exchange} we get tame lists as long as $\scl\le V+1$. There are at most $N+1$ changes, and in each of them scl goes up by at most $C_2/k$. So all lists on the way are tame if $k\ge(N+1)C_2$. For each of them we take a new extremal surface. At the end we have a tame list $y^*$ with the steps
$$\Phi_0\,I_1\,\Phi_1\,I_2\,\Phi_2\cdots I_n\,\Phi_n,$$
and $\scl(y^*)\le\scl(y)+(N+1)C_2/k$.
We do not claim that $y^*$ is rigid, and we do not need it.

\smallskip
{\bf 3. The cuts.} Take an extremal surface for $y^*$, of degree $d^*$. From now on damage is measured on this surface. Each $I_t$ is a product of at least $k$ children, so there are at least $k-1$ boundaries between them. Cut at the boundary for which the next child, on the coarse side, has the least damage $D_t$. So
$$I_t=I_t'\,I_t'',$$
and both factors are nonempty and have the record $e_t$, the first component of $\hat e_t$, since this is idempotent. The least of $k-1$ numbers is at most the $(k-1)$-st part of their sum. All these children, for all $t$ together, have no step in common. So by Proposition~\ref{proposition:damage}
\begin{equation}\label{equation:cheap}
\sum_{t=1}^nD_t\le\frac{C_4\,d^*}{k-1} .
\end{equation}
This is the place where it is used that the $I_t$ are long. In particular each $D_t$ is at most $c_1d^*$, if $k$ is large. The cuts are at different levels, also if some $\Phi_t$ is empty, since each cut lies strictly inside its $I_t$.

\smallskip
{\bf 4. Changing the maps.} By \eqref{equation:K} we can apply Lemma~\ref{lemma:rho} to $\alpha=I_t''$ and $K=K_t$. We get a map $\rho_t:G_t\to K_t$ which agrees with the identity up to one conjugation on each loop group of $e_t$, and
\begin{equation}\label{equation:identity}
\rho_t\,I_t''\ \text{ is the identity on }K_t.
\end{equation}
Now use Proposition~\ref{proposition:cut} for $y^*$, with the frontiers at the cuts of step 3, where the steps after the cut are those of the next child. Put
$$q_1=\Phi_0,\qquad q_{t+1}=q_t\,J_t\,\rho_t\,I''_t\,\Phi_t\quad(1\le t<n) .$$
At the $t$-th cut let the outside use $\phi_t=q_t\,I'_t$ and the inside $\phi'_t=q_t\,J_t\,\rho_t$. So on the inside we first undo $I_t''$, and then put $J_t$ in place of $I_t$. We have $\phi_1=\Phi_0I_1'$ and $\phi_{t+1}=\phi'_t\cdot I_t''\Phi_tI'_{t+1}$, as required.

{\em Why does the frontier not notice?} The products $I_t'$ and $J_t$ both have the record $e_t$. By Lemma~\ref{lemma:loops} each of them agrees with the identity up to one conjugation on each loop group. It does not matter that $J_t$ comes from the other list: it acts on the same group $G_t$, since the record contains the number of letters, and the lemma uses only the record. The map $\rho_t$ has the same property. So has $J_t\rho_t$: if $\rho_t(\lambda)=c\lambda c\inv$ and $J_t(\lambda)=c'\lambda c'^{-1}$ for all $\lambda$ in a loop group, then $J_t\rho_t(\lambda)=c''\lambda c''^{-1}$ with $c''=J_t(c)\,c'$. Hence $\phi_t$ and $\phi'_t$ agree up to one conjugation on each loop group of $e_t$.

\smallskip
{\bf 5. The new list is the list of $x$.} The terminal steps of $x$ and of $y^*$ are the same, so their terms correspond to each other. Consider a term of $x$ that stops after the beginnings $J_1,\dots,J_t$ and before $J_{t+1}$. It is equal to $\Phi_0J_1\Phi_1\cdots J_t\Phi_t^\circ(a^l)$, where $\Phi_t^\circ$ is a product of the first steps of $\Phi_t$. The corresponding term of the new list is
\begin{equation}\label{equation:newterm}
\Phi_0\,(J_1\,\rho_1I''_1)\,\Phi_1\,(J_2\,\rho_2I''_2)\,\Phi_2\cdots\Phi_{t-1}\,(J_t\,\rho_tI''_t)\,\Phi_t^\circ(a^l).
\end{equation}
(For $t=0$ this is $\Phi_0^\circ(a^l)$, and nothing has to be removed.) We remove the factors $\rho_sI''_s$, beginning with the last, i.e.\ coarsest, one. Suppose that those after $\rho_sI''_s$ have been removed. Then this factor is applied to $\Phi_sJ_{s+1}\Phi_{s+1}\cdots J_t\Phi_t^\circ(a^l)$. These are the steps of $x$ that follow $J_s$, up to the level where the term stops. They begin with the steps of $\mathsf x_s$. Since these are ordinary steps, and a term stops just before a terminal step, all steps of $\mathsf x_s$ occur here. So the word is in the image of $\mathsf x_s$, hence in $K_s$ by \eqref{equation:K}. By
\eqref{equation:identity} the factor $\rho_sI''_s$ does nothing to it. We can omit it.

At the end we have the term of $x$. So the new list is the list of $x$. In particular its terms are not trivial, and Proposition~\ref{proposition:cut} gives
$$\scl(x)\le\scl(y^*)+\frac{C_6}{d^*}\sum_tD_t\le\scl(y)+\frac{(N+1)C_2}k+\frac{C_4C_6}{k-1}\le\scl(y)+\frac{C_x}k$$
with $C_x=(N+1)C_2+2C_4C_6$. Here $k\ge k_x$, where $k_x\ge2$ is so large that $k_x\ge(N+1)C_2$ and $C_4/(k_x-1)\le c_1$.
\end{proof}

Let us look back at the roles of the two lists. The surface comes from $y$, or rather from $y^*$, and there are cheap cuts because the $I_t$ are long. The groups $K_t$ come from $y$ too, and they are under control because $y$ is rigid. The list $x$ contributes only its steps. In particular the number $N$ of its scales enters the constant $C_x$. This does no harm, because $x$ is fixed before $k$ is chosen.

The proposition says something about single families, too: {\em when a long product of similar steps in a rigid list gets longer, scl has a limit, and of the product only the record and the coarse end matter for it.}

\begin{corollary}[one limit]\label{corollary:onelimit}
Let $x_1,x_2,\dots$ be descriptions of economical $g$-rigid lists with $\scl\le V$ which agree except for the beginning of one large node, and let the full record of the children at this node be the same for all of them. If the number of children at this node tends to infinity, then $\scl(x_n)$ converges. The limit is the supremum of $\scl(x)$ over all descriptions $x$ of this form, with any number of children at this node.
\end{corollary}
\begin{proof}
Let $x$ be any description of this form. For each $k$ we have $x\le_kx_n$ for all large $n$, by (b). So $\scl(x)\le\liminf_n\scl(x_n)$ by Proposition~\ref{proposition:compare}. Hence the supremum over all these $x$ is at most $\liminf_n\scl(x_n)$. On the other hand each $\scl(x_n)$ is at most this supremum.
\end{proof}
The corollary is about lists whose tiles come from the common rule, and about children with the same full record. It does not say that in every long product of substitutions the first step is unimportant.

\subsection{Proof of Theorem \ref{theorem:rigidorder}}
Suppose there are economical $g$-rigid lists with $\scl\le V$ whose values decrease strictly. Choose descriptions of them. By Corollary~\ref{corollary:trees} we can pass to a subsequence $x_1,x_2,\dots$ with \eqref{equation:sel}. Let $s_\infty=\lim\scl(x_n)$, so $\scl(x_1)>\scl(x_2)>s_\infty$. For each $k\ge k_{x_1}$ we have $x_1\le_kx_n$ for all large $n$, and Proposition~\ref{proposition:compare} gives $\scl(x_1)\le\scl(x_n)+C_{x_1}/k$. Let first $n$ and then $k$ tend to infinity. We get $\scl(x_1)\le s_\infty$, a contradiction.\qed

\medskip
With \S~\ref{section:rigid} this completes the proofs of Theorems~\ref{main:wellordered} and \ref{main:chains}.
\section{The shape of the spectrum}\label{section:shape}

Here are the first consequences of the well-ordering. Then we ask how complicated the order is.

Let $\Sigma$ be the spectrum, and $\overline\Sigma$ its closure in $\R$.

\begin{corollary}\label{corollary:shape}
\begin{enumerate}
\item For every $s\ge0$ there is $\delta>0$ such that scl takes no value in the interval $(s,s+\delta)$. In particular there is a second gap: for some $\delta>0$ there is no word with $\frac12<\scl(w)<\frac12+\delta$.
\item Every accumulation point of $\Sigma$ is a limit of values from below, and of no sequence from above.
\item $\overline\Sigma$ is countable and well ordered. So $\Sigma$ is dense in no interval, and every interval of positive length contains infinitely many rational numbers that are not values of scl.
\end{enumerate}
The same is true for the set of values of scl on integral chains.
\end{corollary}
\begin{proof}
If (1) fails, there are values greater than $s$ and arbitrarily close to $s$, so there is an infinite descent. (2) follows from (1). For (3), assign to each $s\in\overline\Sigma$ the gap $(s,s+\delta)$ of (1). An open interval that contains no point of $\Sigma$ contains no point of $\overline\Sigma$. So these intervals are disjoint, and there are countably many. If $s_1>s_2>\cdots$ is a sequence in $\overline\Sigma$, then by (2) each half-open interval $(s_{n+1},s_n]$ contains an element of $\Sigma$, and these elements form an infinite descent, which does not exist. An interval in which $\Sigma$ is dense
is contained in $\overline\Sigma$, which is countable. So every interval contains an open interval that is disjoint from $\overline\Sigma$.
\end{proof}

The proof gives no value for $\delta$, not even for $s=\frac12$.

\subsection{Order type}
A well-ordered set of real numbers is countable, and its order type is a countable ordinal. For example, an increasing sequence has type $\omega$, and if each of its terms is replaced by an increasing sequence that converges to the next term, we get a set of type $\omega^2$. For the volumes of complete hyperbolic $3$-manifolds of finite volume the type is $\omega^\omega$, by the theorem of J\o rgensen and Thurston. What is it for scl? It is larger. We can only give bounds, and they are far apart. Recall that $\omega^{\omega^\omega}$ is the limit of $\omega^\omega,\omega^{\omega^2},\omega^{\omega^3},\dots$, and $\omega^\omega$ that of $\omega,\omega^2,\omega^3,\dots$.

\begin{theorem}\label{theorem:ordertype}
Consider the values of scl on elements of $[F,F]$, or on integral chains, for a free group $F$ of rank at least two.
\begin{enumerate}
\item For each $n\ge2$ the values below $\frac n2$ have order type at most $\omega^{\omega^\omega\cdot(n-1)}$. In particular the values below $1$ have order type at most $\omega^{\omega^\omega}$. They have order type at least $\omega^\omega$.
\item The set of all values has order type at least $\omega^{\omega^2}$ and at most $\omega^{\omega^{\omega+1}}$.
\end{enumerate}
\end{theorem}

The lower bounds are Corollary~\ref{corollary:levels}. They are proved in \S~\ref{section:allorders} with explicit words; that section uses Theorem~\ref{main:wellordered}, but nothing else from Part~II. Before, a well-ordered set of values of type $\omega^\omega$ was found in \cite{Calegari_sails}, Theorem~4.7, for a free group of infinite rank, and in \cite{CW}, Corollary~3.19, for all nonabelian free groups; its elements are not bounded. The upper bounds are proved in Appendix~\ref{subsection:ordertype}. We go through the proof that rigid lists are well ordered, and measure the size of the set of descriptions by an ordinal.
\section{Uniform degree, and the chains of a given value}\label{section:degree}

What do the chains with a given value of scl look like? There are infinitely many of them, of any length. In this section we show that they are all images of {\em finitely many} pictures. The proof has two parts. One is the gap above each value, which we know from \S~\ref{section:shape}. The other is a bound for the degree of good surfaces. We write
$$c(S)=\frac{-\chi^-(S)}{2d}$$
for the {\em cost} of an admissible surface $S$ of degree $d$. All chains in this section are integral, are boundaries, and have at least one term.

\begin{theorem}[uniform degree]\label{theorem:degree}
For all $V>0$ and $\delta>0$ there is a number $d(V,\delta)$ with the following property. Every reduced chain $C$ in a free group with $\scl(C)\le V$ has an admissible surface of degree at most $d(V,\delta)$ and of cost at most $\scl(C)+\delta$.
\end{theorem}

The number $d(V,\delta)$ depends neither on the length of $C$ nor on the rank of the free group. One cannot take $\delta=0$: the degrees of the extremal surfaces are not bounded, even for chains with $\scl=\frac12$ (Proposition~\ref{proposition:unbounded}). The proof of the theorem begins in \S~\ref{subsection:degreeidea}. First we explain what it is good for.

\subsection{Templates}
\begin{definition}
A {\em template} $T$ consists of a compact oriented surface $S$, finitely many circles $c_1,\dots,c_b$ with $b\ge1$, a number $d\ge1$, and for each boundary circle of $S$ a covering map to one of the circles $c_j$ that preserves the orientation, such that the total degree over each $c_j$ is $d$. Each component of $S$ has a boundary, and none is a disc. The {\em value} of $T$ is $v(T)=-\chi(S)/2d$.

Glue $S$ to the circles by these coverings, and call the result $X_T$. Let $\psi$ be a homomorphism from $\pi_1(X_T)$ to a free group $F$. The chain $\psi(c_1)+\cdots+\psi(c_b)$ is called the {\em image of the circles of $T$} under $\psi$. (Its terms are defined up to conjugation. If $X_T$ is not connected, let $\psi$ be a homomorphism on the group of each component.)
\end{definition}

\begin{example}
Let $S$ be a torus with one hole, $b=1$ and $d=1$. Then $\pi_1(X_T)$ is free on two elements $x,y$, the circle is $[x,y]$, and $v(T)=\frac12$. The images are all the commutators.
\end{example}

If the terms of an image are nontrivial, then $\psi$ makes $S$ an admissible surface for it, of degree $d$. So
\begin{equation}\label{equation:template}
\scl\big(\psi(c_1)+\cdots+\psi(c_b)\big)\ \le\ v(T)\qquad\text{for every $\psi$ with all $\psi(c_j)\ne1$.}
\end{equation}

\begin{theorem}[templates]\label{theorem:templates}
For every $s\ge0$ there are finitely many templates $T_1,\dots,T_N$ such that for every reduced chain $C$ in every free group
$$\scl(C)\le s\quad\Longleftrightarrow\quad\text{$C$ is the image of the circles of some $T_i$ under some homomorphism.}$$
\end{theorem}
\begin{proof}
For $s=0$ no template is needed, since a reduced chain has $\scl\ge\frac12$ by Theorem~\ref{theorem:chainbound}. So let $s>0$. By Corollary~\ref{corollary:shape}, for chains, there is $\delta>0$ such that scl takes no value in $(s,s+\delta)$. Let $T_1,\dots,T_N$ be all templates with at most $B(s)$ circles, of degree at most $d(s,\frac\delta2)$ and of value less than $s+\delta$, where $B(s)$ is the number in Theorem~\ref{main:chains}. There are finitely many: the number of boundary circles of $S$ and the degrees of the coverings are bounded, and so is $-\chi(S)$. Each component of $S$ has a boundary, so there are
finitely many possibilities for $S$; and a covering of a circle is determined by its degree, up to homotopy.

Let $\scl(C)\le s$. Take an admissible surface for $C$ of degree at most $d(s,\frac\delta2)$ and of cost at most $s+\frac\delta2$, without closed components. It has no discs, since the terms of $C$ are nontrivial. Together with one circle for each term of $C$ it is one of our templates, and the map of the surface gives $\psi$.

Conversely, let $C$ be an image of the circles of $T_i$. By \eqref{equation:template} $\scl(C)\le v(T_i)<s+\delta$. But there is no value between $s$ and $s+\delta$. So $\scl(C)\le s$.
\end{proof}

The interesting part is the converse. The value of a template may be a little larger than $s$. Still none of its reduced images has a value above $s$.

{\em What this means.} The condition $\scl(C)\le s$ can be written with finitely many systems of equations. Let $C$ have the terms $w_1,\dots,w_b$. A component of $S$ of genus $p$, whose boundary circles run $n_1,\dots,n_q$ times around the circles with the numbers $j_1,\dots,j_q$, stands for the equation
$$[x_1,y_1]\cdots[x_p,y_p]\ =\ u_1w_{j_1}^{\,n_1}u_1\inv\cdots u_qw_{j_q}^{\,n_q}u_q\inv$$
in the unknowns $x_i,y_i,u_i$. A template is a system of such equations, and $\scl(C)\le s$ holds if and only if one of finitely many systems has a solution in $F$. The systems are the same for all free groups.

\subsection{An example}\label{subsection:degreeexample}
For $n\ge1$ let
$$U_n=b\,a^nb\inv a^{-(n+1)}\ +\ a .$$

\begin{proposition}\label{proposition:unbounded}
$\scl(U_n)=\frac12$. There is an extremal surface for $U_n$ of degree $n+1$, and the degree of every extremal surface for $U_n$ is divisible by $n+1$.
\end{proposition}
\begin{proof}
The first term is not conjugate to a power of $a$. So $U_n$ is reduced, and $\scl(U_n)\ge\frac12$ by Theorem~\ref{theorem:chainbound}.

{\em A surface} (Figure~\ref{figure:degree}, left). Take two annuli that map to the circle $a$. The first has the boundary circles $a^{n(n+1)}$ and $a^{-n(n+1)}$, the second has $a^{n+1}$ and $a^{-(n+1)}$. Divide the circle $a^{n(n+1)}$ into $n+1$ laps $a^n$. Divide the two negative circles into laps $a^{-(n+1)}$; there are $n$ of them on the first annulus and one on the second. So on both sides there are $n+1$ points between laps. Join them in pairs by $n+1$ rectangles over the letter $b$. The new boundary runs along a lap $a^n$, crosses with $b\inv$, runs along a lap $a^{-(n+1)}$, and comes back with $b$. So it reads positive powers of the first term of $U_n$, with $n+1$ laps in all.
The circle $a^{n+1}$ is left, and runs $n+1$ times over the second term. We have an admissible surface of degree $n+1$ with $-\chi=n+1$, so its cost is $\frac12$.

{\em All extremal surfaces.} Let $S$ be extremal, of degree $d$, without closed components, so $-\chi(S)=d$. The letters $b$ and $b\inv$ occur once each in $U_n$. So $S$ has exactly $d$ bands over $b$. Cut them. The result $S_0$ has $\chi(S_0)=-d+d=0$. As in the proof of Lemma~\ref{lemma:joinscl} its boundary circles are of three types,
$$a^{kn},\qquad a^{-k'(n+1)},\qquad a^{k''}\qquad\text{with }k,k',k''>0,$$
and for each type the numbers $k$, $k'$, $k''$ add up to $d$. None of these words is trivial, so no component of $S_0$ is a disc. Hence all components are annuli. The two circles of an annulus read opposite powers of $a$. So each circle $a^{kn}$ is on an annulus with some $a^{-k'(n+1)}$, and $kn=k'(n+1)$. Since $n$ and $n+1$ have no common factor, $n+1$ divides $k$. The sum of all these $k$ is $d$, so $n+1$ divides $d$.
\end{proof}

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round,
 surf/.style={fill=tealA!12,draw=black!65,line width=.6pt},
 rim/.style={draw=tealA,line width=1.1pt},
 band/.style={draw=black!60,double=goldC!45,double distance=4.2pt,line width=.5pt,line cap=butt},
 lab/.style={font=\small}]
\def\rx{.24}
\begin{scope}
\draw[band] (-.13,2.55) to[out=150,in=180] (.6,3.55) -- (2.2,3.55) to[out=0,in=30] (2.75,2.6);
\draw[band] (-.22,2.15) to[out=170,in=180] (.4,3.95) -- (2.4,3.95) to[out=0,in=10] (2.83,2.1);
\draw[band] (-.16,1.65) to[out=190,in=180] (.3,-.75) -- (2.3,-.75) to[out=0,in=-10] (2.8,.25);
\path[surf] (0,1.3) -- (2.6,1.3) arc[start angle=-90,end angle=90,x radius=\rx,y radius=.75] -- (0,2.8) arc[start angle=90,end angle=270,x radius=\rx,y radius=.75];
\draw[rim,fill=white] (0,2.05) ellipse[x radius=\rx,y radius=.75];
\draw[rim] (2.6,1.3) arc[start angle=-90,end angle=90,x radius=\rx,y radius=.75];
\path[surf] (0,-.25) -- (2.6,-.25) arc[start angle=-90,end angle=90,x radius=\rx,y radius=.5] -- (0,.75) arc[start angle=90,end angle=270,x radius=\rx,y radius=.5];
\draw[rim,fill=white] (0,.25) ellipse[x radius=\rx,y radius=.5];
\draw[rim] (2.6,-.25) arc[start angle=-90,end angle=90,x radius=\rx,y radius=.5];
\node[lab] at (.62,2.05) {$a^{6}$}; \node[lab] at (2.3,2.05) {$a^{-6}$};
\node[lab] at (.62,.25) {$a^{3}$}; \node[lab] at (2.3,.25) {$a^{-3}$};
\node[lab] at (1.4,3.2) {$b$};
\end{scope}
\begin{scope}[shift={(7,0)}]
\draw[band] (-.13,2.65) to[out=150,in=180] (.6,3.35) -- (2.4,3.35) to[out=0,in=30] (3.16,1.75);
\draw[band] (-.22,2.3) to[out=170,in=180] (.4,3.7) -- (2.6,3.7) to[out=0,in=20] (3.24,1.4);
\draw[band] (-.2,1.95) to[out=180,in=180] (.2,4.05) -- (2.8,4.05) to[out=0,in=0] (3.22,1.05);
\path[surf] (0,1.65) to[out=0,in=0,looseness=1.6] (0,.85) arc[start angle=90,end angle=270,x radius=\rx,y radius=.55] to[out=0,in=180] (3,.6) arc[start angle=-90,end angle=90,x radius=\rx,y radius=.8] to[out=180,in=0] (0,2.85) arc[start angle=90,end angle=270,x radius=\rx,y radius=.6];
\draw[rim,fill=white] (0,2.25) ellipse[x radius=\rx,y radius=.6];
\draw[rim,fill=white] (0,.3) ellipse[x radius=\rx,y radius=.55];
\draw[rim] (3,.6) arc[start angle=-90,end angle=90,x radius=\rx,y radius=.8];
\node[lab] at (.7,2.2) {$a^{nd}$}; \node[lab] at (.62,.32) {$a^{d}$}; \node[lab] at (2.35,1.4) {$a^{-(n+1)d}$};
\node[lab] at (1.5,3.02) {$b$};
\end{scope}
\end{tikzpicture}
\caption{Left: the extremal surface for $U_2=b\,a^2b\inv a^{-3}+a$, of degree $3$. It consists of two annuli and three rectangles over $b$ (yellow). Right: a surface of degree $d$ for $U_n$, here with $d=3$. It consists of a pair of pants and $d$ rectangles. The pattern is the same for all $n$; only the map to the rose depends on $n$.}
\label{figure:degree}
\end{figure}

{\em One template for all $n$.} If we allow a slightly larger cost, the degree need not grow. Fix $d\ge1$. A pair of pants can be mapped to the circle $a$ such that its boundary circles read $a^{nd}$, $a^d$ and $a^{-(n+1)d}$, since the exponents add up to $0$. Divide the first circle into $d$ laps $a^n$, and the last one into $d$ laps $a^{-(n+1)}$, and join them by $d$ rectangles over $b$ as before (Figure~\ref{figure:degree}, right). This is an admissible surface for $U_n$ of degree $d$, with $-\chi=1+d$, and its cost is
$$\frac{d+1}{2d}=\frac12+\frac1{2d} .$$
If we use the same pattern of rectangles for all $n$, this is a single template, and the $U_n$ are images of its circles under different homomorphisms. If scl takes no value in $(\frac12,\frac12+\delta)$ and $d>\frac1{2\delta}$, then we may include this template among those of Theorem~\ref{theorem:templates} for $s=\frac12$.

{\em So we cannot ask that the templates have the value $s$ themselves.} A template of value at most $\frac12$ that has $U_n$ as an image gives an extremal surface for $U_n$, so its degree is divisible by $n+1$. Finitely many of these templates do not give all the $U_n$.

There are such examples with a single term, too. The word $b\,a^nb\inv a^{-(n+1)}\cdot t\,a\,t\inv$ joins the two terms of $U_n$. By Lemma~\ref{lemma:joinscl} its scl is $1$, and by the proof of the lemma an extremal surface of degree $d$ for this word gives one of degree $d$ for $U_n$. So $d$ is divisible by $n+1$.

{\em Elements with $\scl=\frac12$.} A nontrivial commutator has an extremal surface of degree one. Here is an element with the same value of scl that needs degree four. In the free group on $a$ and $c$ put $b=c\,a\,c\inv$ and
$$w\ =\ a\inv b\inv\cdot a\,b\cdot a\inv b\cdot a^2b\inv\cdot a\inv b\cdot a\,b\cdot a^{-2}b\inv .$$
As a word in $a$ and $c$ it has length $30$.

\begin{proposition}\label{proposition:degreefour}
$\scl(w)=\frac12$. There is an extremal surface for $w$ of degree $4$, and the degree of every extremal surface for $w$ is divisible by $4$.
\end{proposition}
\begin{proof}
The word $w$ is $\prod_{i=1}^7a^{A_i}\,c\,a^{B_i}\,c\inv$ with
$$\begin{array}{c|ccccccc}
i&1&2&3&4&5&6&7\\ \hline
A_i&-1&1&-1&2&-1&1&-2\\
B_i&-1&1&1&-1&1&1&-1
\end{array}$$
It is reduced and not trivial, so $\scl(w)\ge\frac12$. The idea is to cut a surface along the letter $c$. There are then so few ways to use up the positive $A_i$ and the negative $B_i$ that everything is forced.

{\em The cut.} Let $S$ be an admissible surface of cost $\frac12$ and degree $d$, without closed components, so $S$ is extremal and $-\chi(S)=d$. It has $7d$ bands over $c$. Cut them. The result $S_0$ maps to the circle $a$ and has $\chi(S_0)=6d$. Let $p_{ij}$ be the number of bands that join the letter $c$ after $a^{A_i}$ to the letter $c\inv$ after $a^{B_j}$. On one side of such a band the boundary of $S_0$ runs from $A_i$ to $A_{j+1}$, and on the other side from $B_j$ to $B_i$ (indices modulo $7$). So each boundary circle of $S_0$ reads only $A$'s or only $B$'s. For fixed $i$ the sum of the $p_{ij}$ is $d$, and the same is true for fixed $j$.

The exponents on the boundary of a disc add up to $0$. So a disc uses a positive $A_i$ or a negative $B_i$. Three of the $A_i$ are positive and three of the $B_i$ are negative, so there are at most $6d$ discs. But $\chi(S_0)=6d$, and only discs have positive Euler characteristic. Hence there are exactly $6d$ discs, {\em each of them uses exactly one positive $A_i$ or exactly one negative $B_i$}, and all other components of $S_0$ are annuli, whose boundary circles read only negative $A$'s or only positive $B$'s. The discs with $B$'s have two sides, $-1$ and $1$. This gives
\begin{equation}\label{equation:degreefour}
p_{ij}=0\ \text{ if }B_i,B_j<0,\qquad p_{ij}=p_{ji}\ \text{ if }B_i<0<B_j .
\end{equation}
The discs with $A$'s have the sides $1,-1$ or $2,-2$ or $2,-1,-1$.

{\em The discs with $A$'s.} The partner of $A_2=1$ is $A_1$, $A_3$ or $A_5$. It is not $A_1$, since $p_{11}=0$. Let it be $A_3$ on $x$ discs, and $A_5$ on $d-x$ discs. Then
$$p_{22}=p_{31}=x,\qquad p_{24}=p_{51}=d-x,$$
and all other $p_{2j}$ are $0$. By \eqref{equation:degreefour} $p_{13}=x$, $p_{15}=d-x$ and $p_{42}=d-x$. So $A_4=2$ is followed $d-x$ times by $A_3$. These are the triangles. It is not followed by $A_1$ or $A_5$, since $p_{47}=p_{44}=0$. So on the other $x$ discs its partner is $A_7$.

After $A_3$ a triangle has $A_1$, $A_3$ or $A_5$. It is not $A_3$: we have $p_{22}+p_{42}=d$, so $p_{32}=0$. It is not $A_5$: $p_{34}=p_{43}$, and this is $0$, since $A_4$ is never followed by $A_4$. So each of the $d-x$ triangles is $A_4,A_3,A_1$. On the other hand $A_1$ is followed by $A_4$ exactly $p_{13}=x$ times. Hence $x=d-x$, and {\em $d$ is even and $x=\frac d2$}.

Now $A_3$ is used up. Since $p_{15}=\frac d2$, the partner of $A_6=1$ is $A_1$ on $\frac d2$ discs, and then $A_1$ is used up, too. So on the other $\frac d2$ discs it is $A_5$, which is also used up. Only $A_7$ is left, $\frac d2$ times. In particular $p_{55}=\frac d2$.

{\em The annuli.} So the circles with $A$'s that do not bound discs read powers of $a^{-2}$. Now look at the $B$'s. Since $p_{22}=\frac d2$, half of the $B_2$ are followed by $B_2$ again, so they are not on discs, and the same is true for $B_5$. The other halves of the $B_2$ and $B_5$, and all $B_3$ and $B_6$, are on discs, because the $3d$ discs with $B$'s use $3d$ positive $B$'s. Therefore each circle with $B$'s that does not bound a disc contains only $B_2$ or only $B_5$. The ones with $B_2$ read positive powers of $a$, whose exponents add up to $\frac d2$. Each of these circles is on an annulus, and the other boundary circle of the annulus reads a negative power, so a power of $a^{-2}$. So each of the exponents is even. Hence $\frac d2$ is even.

{\em The surface.} For $d=4$ take each of the discs that we found twice, that is, $12$ discs with $A$'s and $12$ with $B$'s, and two annuli with the boundary circles $a^{-2}$ and $a^2$; one of the circles $a^2$ reads $B_2$ twice, the other one $B_5$ twice. The discs with $B$'s are the pairs $(B_1,B_3)$, $(B_1,B_5)$, $(B_4,B_2)$, $(B_4,B_6)$, $(B_7,B_3)$ and $(B_7,B_6)$. The numbers $p_{ij}$ on the two sides agree. So the pieces can be joined by $28$ bands over $c$. The boundary reads positive powers of $w$, four times $w$ in all, and $-\chi=28-24=4$.
\end{proof}

The proposition disproves a conjecture of Heuer (\cite{Heuer_thesis}, Conjecture~6.3.1). He suggested that if $\scl(f)=\frac12$, then $f$ is a commutator, or $f\cdot tft\inv$ is a commutator for some $t$; and he verified this with Gardam for all words of length less than $20$ in two letters. In the first case $f$ has an extremal surface of degree $1$, in the second case one of degree $2$. So neither is true for $w$.

We do not know whether the degrees are bounded for single elements with $\scl=\frac12$.

\subsection{The idea of the proof of Theorem \ref{theorem:degree}}\label{subsection:degreeidea}
We may assume that $C$ is rigid, because this can be reached at a small cost. Then $C$ is given by a sequence of steps, as in \S\S~\ref{section:tiles}--\ref{section:compare}. There are two reasons why infinitely many such sequences exist: the number of steps is not bounded, and the exponents are not bounded. We remove both.
\begin{itemize}
\item {\em Pruning.} The steps are arranged in trees of bounded height. At a node with very many children we keep only the first $m$ and the last $m$.
\item {\em Small exponents.} After this the number of steps is bounded. Replace each step by one from a finite set, which satisfies the same equations with small coefficients.
\end{itemize}
Now only finitely many lists are left. Each has an extremal surface, so we need only finitely many surfaces, and their degrees are bounded. We take the surface of the small list and go back to $C$. Changing exponents does not change the degree at all, and putting back what was pruned multiplies it by a constant.

In \S~\ref{section:compare} we could compare two lists in one direction only: a long product in $y$ could be replaced by the one in $x$, but in general not the other way round, and this needed the small images of rigid lists. Here both directions are possible, by the same simple argument. The reason is that on the coarse side of each place where something was removed, $m$ similar pieces have been kept. Among them there is a cheap place to cut the surface.

\subsection{Surfaces that are not extremal}\label{subsection:normal}
On the way back from the small list to $C$ the surface does not stay extremal. So we have to see which results of \S\S~\ref{section:tiles}--\ref{section:cut} are true for other surfaces, too.
Let $C$ be a tame list. A {\em normal surface} for $C$ is an admissible surface $S$ without closed components which is a union of bands and polygons, as in \S~\ref{subsection:bands}, and has cost at most $V+1$. For instance, an extremal surface for a tame list is normal, if we drop closed components.

\begin{lemma}\label{lemma:normal}
Let $C$ be a tame list.
\begin{enumerate}
\item Every admissible surface for $C$ of cost at most $V+1$ can be changed into a normal surface, without changing the degree and without raising the cost.
\item Let $k\ge C_2$ and let $C^*$ be obtained from $C$ as in Lemma~\ref{lemma:exchange}. If $S$ is a normal surface for $C$ and $c(S)+C_2/k\le V+1$, then $C^*$ is tame and has a normal surface {\em of the same degree} and of cost at most $c(S)+C_2/k$.
\item Proposition~\ref{proposition:damage} is true for the damage measured on a normal surface.
\item Proposition~\ref{proposition:cut} is true for a normal surface $S$ of degree $d$ in place of an extremal one. There is an integer $\nu\ge1$, which depends only on $V$ and $g$, such that $C'$ has an admissible surface {\em of degree $\nu d$} and of cost at most $c(S)+\frac{C_6}d\sum_tD_t$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Drop closed components; no component is a disc, since the terms are nontrivial. If there is a circle that does not bound a disc in the surface but is trivial in $X$, cut along it and fill in two discs, as in (S2). Then $-\chi$ goes down. So this stops after finitely many steps, and then the argument of \S~\ref{subsection:bands} gives bands and polygons.

For the rest we go through \S\S~\ref{section:tiles}--\ref{section:cut} and look where it was used that $S$ is extremal. By \eqref{equation:strips} a normal surface has at most $6d\,c(S)\le C_0d$ strips. Lemma~\ref{lemma:lost} and the bound $E$ for the lost tiles of a tame list are statements about single strips, and about the rule. So \eqref{equation:Eloss} is true for normal surfaces. In \S~\ref{section:powers}, in \S~\ref{section:frontier}, in \S~\ref{subsection:states} and in the proof of Proposition~\ref{proposition:cut} nothing else is used about $S$: only the bands and polygons, the number of strips, \eqref{equation:Eloss}, and that $C$ is reduced. This gives (3). In the proof of Lemma~\ref{lemma:exchange} we
constructed a surface of the same degree $d$, for which $-\chi$ goes up by at most $2C_2d/k$. This and (1) give (2). In the proof of Proposition~\ref{proposition:cut} we took $\nu$ copies of $S$, where $\nu$ is the common denominator in \eqref{equation:rational}. It is the same for all records and all levels, and all levels $i_1,\dots,i_n$ are treated at the same time. This gives (4).
\end{proof}

In this section rigidity is used only once: by Proposition~\ref{proposition:R}, whose proof uses an extremal surface, a rigid list is tame.

\subsection{The choices}\label{subsection:choices}
Let $V$ and $\delta$ be given as in Theorem~\ref{theorem:degree}. We may assume $V\ge\frac12$ and $\delta\le1$. Put $g=\min(\frac14,\frac\delta{16V})$.

{\em It is enough to treat rigid lists.} Let $C$ be a reduced chain with $\scl(C)\le V$. As in the proof of the first part of Theorem~\ref{main:chains} in \S~\ref{section:rigid}, make it economical, and as long as there is a balanced marking of gain less than $g$, use it and make the new list economical again. After $j$ steps in which $r$ has gone up we have $1+j\le2V+2gj\le2V+\frac j2$, so $j\le4V-2$. If $r$ does not go up, scl does not change. So we reach an economical $g$-rigid list $C^\flat$ with
$$\scl(C^\flat)\le\scl(C)+4Vg\le\scl(C)+\tfrac\delta4 .$$
At each of these steps the old list is the image of the new one under a homomorphism, up to conjugation of the terms. So there is a homomorphism that takes $C^\flat$ to $C$, term by term, and it takes admissible surfaces for $C^\flat$ to admissible surfaces for $C$, of the same degree and the same cost. If $C^\flat$ has a surface of bounded degree and of cost at most $\scl(C^\flat)+\frac\delta2$, we are done.

{\em Constants.} From now on let $C$ be an economical $g$-rigid list with $\scl(C)\le V+\frac14$. We use the constants of \S\S~\ref{section:rigidorder}--\ref{section:compare} for this $g$ and with $V+1$ in place of $V$. In particular tame lists now have $\scl\le V+2$, and normal surfaces have cost at most $V+2$. The further choices are made in this order.
\begin{itemize}
\item In the definition of the full record in \S~\ref{subsection:enlarged} we let the letters act on $\{1,\dots,n_0\}$ with $n_0=L+1$. In this section we use it only to recognize short words.
\item Let $H_0$ be the bound for the height of the trees in Theorem~\ref{theorem:simon}, for the semigroup of these full records.
\item Choose $m\ge2$ such that $C_4/(m-1)\le c_1$ and $2H_0\,C_4C_6/(m-1)\le\frac\delta4$.
\item Put $B_0=(C_4/c_0+1)\,((3m)^{H_0}+1)$.
\item Choose $k\ge C_2$ such that $2B_0C_2/k\le\frac\delta4$.
\end{itemize}

\subsection{Pruning}\label{subsection:pruning}
Let $f_1,\dots,f_{N+1}$ be the steps of $C$. As in \S~\ref{subsection:trees} there are at most $C_4/c_0$ terminal steps, and each nonempty stretch of ordinary steps between them is arranged in a tree of height at most $H_0$. Now {\em prune} the trees: at each node with more than $3m$ children keep the first $m$ and the last $m$ children, together with what is below them, and omit the others; do the same at all nodes that are kept. Write
$$f'_1,\ f'_2,\ \dots,\ f'_{N'+1}$$
for the steps that are kept, in the old order. At each node that is pruned we omit a product $I$ of more than $m$ consecutive children. It is called the {\em omitted interval} of this node, and the point between the first $m$ and the last $m$ children is its {\em place}.

{\em The steps fit together.} All children of a pruned node have the same idempotent full record. So they all go from an alphabet to an alphabet of the same size, and we identify these alphabets by the numbering, as in \S~\ref{subsection:loops}.

{\em The full record of each node is the same as before.} By induction this is true for its children. At a pruned node all children have the same full record $\hat e=\hat e^2$, and the product of $2m$ of them is $\hat e$, too.

{\em There are at most $B_0$ steps left}, since a tree of height at most $H_0$ in which each node has at most $3m$ children has at most $(3m)^{H_0}$ leaves.

Let $C'$ be the chain which has the term $f'_1\cdots f'_i(a^l)$ for each power $a^l$ that is recorded in one of the terminal steps $f'_{i+1}$. We shall see that $C'$ is a list. First we show that the common rule finds the steps that we have kept.

\begin{lemma}\label{lemma:pruned}
The terms of $C'$, written letter by letter, are nonempty and cyclically reduced, no two of them are conjugate to powers of the same element, up to inversion, and their tiles, by the rule of \S~\ref{subsection:grouping}, are given by the steps $f'_1,\dots,f'_{N'+1}$.
\end{lemma}
\begin{proof}
Let $f$ be a step that is kept, from $F(A)$ to $F(A^-)$, and consider a term of $C$ that is present on the coarse side of $f$, in the alphabet $A$. There this term has the line $\cdots P(a)P(a)P(a)\cdots$, where $a$ is the symbol of its power, and $P$ is the product of all steps of $C$ which come after $f$ and before the terminal step at which the term stops. Let $P'$ be the product of those which are kept.

{\em $P$ and $P'$ have the same full record, or both are empty.} The product $P$ consists of the rest of the stretch of $f$, and then of terminal steps and complete stretches. (If $f$ is a terminal step, there is no rest of a stretch.) The complete stretches have the same full records after pruning. For the rest of the stretch of $f$, go up in the tree from the leaf $f$. At each node look at the children to the right of the one we come from. If the node is pruned and we come from one of its first $m$ children, then there are children to the right before and after pruning, and in both cases their product is $\hat e$. If we come from one of the last $m$ children, or if the node is not pruned, nothing is omitted to the right.

{\em So the lines have the same short words.} Let $u$ be a word of length at most $L$ in the symbols of $A$. We want to know whether $u$ occurs in a given text. We read the text symbol by symbol, and remember the length of the longest end of what we have read that is a beginning of $u$; once this length is $|u|$ we never change it. So the symbols of $A$ act on the set $\{0,1,\dots,|u|\}$, which has at most $n_0$ elements. Since $P$ and $P'$ have the same full record, the words $P(a)$ and $P'(a)$, read letter by letter, act in the same way. Hence $u$ occurs in $P(a)^q$ if and only if it occurs in $P'(a)^q$, for every $q$. We have shown:
\begin{equation}\label{equation:shortwords}
\begin{array}{l}\text{\em on the coarse side of each step that is kept, the line of each term}\\ \text{\em contains the same words of length at most $L$ before and after pruning.}\end{array}
\end{equation}

{\em The rule makes the same decisions.} Expand the new line by $f$, and look at one of its gaps, together with $\Lambda(R)$ runs on each side. Each letter of $A$ expands to at least two runs. So what we look at lies in the expansion of at most $\Lambda(R)+2<L$ consecutive letters. By \eqref{equation:shortwords} the same letters occur one after the other on the old line. There nothing cancels, the tiles meet at gaps between runs, and the rule cuts exactly between the tiles. All letters of $A^-$ still occur: use \eqref{equation:shortwords} for the kept step before $f$; if there is none, use that all letters of $A$ occur, and that the powers that stop have not changed. So the rule works with the same number of letters and the same numbering, and it does the same here. The tiles of the new list are named by $A$, and the step between the two levels is $f$. A term stops where it should: before that, its line has more than one run.

At the finest level we see that the terms of $C'$ are cyclically reduced. Two of them that are conjugate to powers of one element, up to inversion, have the same line. The rule treats them in the same way, so they stop at the same level as powers of the same letter. But the terms that stop at the same level are powers of different letters, in $C'$ as in $C$.
\end{proof}

\subsection{Omitting and restoring}
\begin{lemma}\label{lemma:restore}
\begin{enumerate}
\item Let $S$ be a normal surface for $C$ of degree $d$. Then $C'$ is a list, and it has an admissible surface of degree $\nu d$ and of cost at most $c(S)+H_0C_4C_6/(m-1)$.
\item Let $S'$ be a normal surface for $C'$ of degree $d'$, and suppose that $C'$ is tame. Then $C$ has an admissible surface of degree $\nu d'$ and of cost at most $c(S')+H_0C_4C_6/(m-1)$.
\end{enumerate}
\end{lemma}
The idea is this. The omitted interval $I$ of a node is followed by $m$ similar children, which are kept. Cut the surface in a cheap place among these. Then the outside knows the product of the steps up to the cut, and it does not notice if we put $I$ into this product, or take it out, because the record is the same.

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\def\w{.5}
\foreach \i in {0,...,21}{\filldraw[fill=white,draw=black!60,line width=.4pt] (\i*\w,0) rectangle (\i*\w+\w,.42);}
\foreach \i in {5,...,16}{\filldraw[fill=black!14,draw=black!60,line width=.4pt] (\i*\w,0) rectangle (\i*\w+\w,.42);}
\draw[line width=1.5pt] (5*\w,-.12) -- (5*\w,.56) (17*\w,-.12) -- (17*\w,.56);
\draw[decorate,decoration={brace,amplitude=4pt},black!70] (0,.62) -- node[above=4pt,font=\small,black] {first $m$} (5*\w,.62);
\draw[decorate,decoration={brace,amplitude=4pt},black!70] (5*\w,.62) -- node[above=4pt,font=\small,black] {$I$, more than $m$} (17*\w,.62);
\draw[decorate,decoration={brace,amplitude=4pt},black!70] (17*\w,.62) -- node[above=4pt,font=\small,black] {last $m$} (22*\w,.62);
\node[left,font=\small] at (-.1,.2) {$C$:};
\begin{scope}[shift={(3.0,-1.6)}]
\foreach \i in {0,...,9}{\filldraw[fill=white,draw=black!60,line width=.4pt] (\i*\w,0) rectangle (\i*\w+\w,.42);}
\filldraw[fill=rustB!35,draw=black!60,line width=.4pt] (8*\w,0) rectangle (9*\w,.42); \node[font=\scriptsize] at (8.5*\w,.21) {$1$};
\draw[line width=1.5pt] (5*\w,-.12) -- (5*\w,.56);
\draw[line width=1pt,densely dashed] (8*\w,-.14) -- (8*\w,.56);
\draw[decorate,decoration={brace,mirror,amplitude=4pt},black!70] (5*\w+.05,-.2) -- node[below=4pt,font=\small,black] {$R_\ast$} (8*\w,-.2);
\node[font=\small,left] at (5*\w,-.4) {place};
\node[font=\small,right] at (8*\w,-.4) {cut};
\node[left,font=\small] at (-.1,.2) {$C'$:};
\end{scope}
\draw[black!50,line width=.5pt] (0,-.1) -- (3,-1.1) (2.5,-.17) -- (5.5,-1.0) (8.5,-.17) -- (5.5,-1.0) (11,-.1) -- (8,-1.1);
\end{tikzpicture}
\caption{A node of $C$ with many children, and the same node of $C'$. The omitted interval $I$ is grey. To restore it, we cut the surface for $C'$ along the dashed line. The child $1$ after the cut is cheap. The outside reads $R_\ast$ before the cut, and the inside $IR_\ast$. (Nodes further down may have omitted intervals, too.) Both have the same idempotent record, so good circles do not notice the difference.}
\label{figure:prune}
\end{figure}

\begin{proof}
We begin with (2). We measure damage on $S'$. Consider a pruned node that is still there, with the record $e$. In $C'$ the place of its omitted interval is followed by $m$ children, all with the record $e$. Choose one of them, but not the first, which has the least damage. We cut just before it (Figure~\ref{figure:prune}). So
\begin{equation}\label{equation:keptpart}
\text{\em between the place and the cut there is a nonempty product $R_\ast$ of children of this node.}
\end{equation}
Do this for all these nodes. A cut is a boundary between two children of its node, and lies strictly inside the node. So the cuts of different nodes are at different levels. Let $i_1<i_2<\dots<i_n$ be these levels, let $I_t$ be the omitted interval that belongs to the $t$-th cut, $e_t$ its record, and $D_t$ the damage of the child after the cut. Then $D_t$ is at most the $(m-1)$-st part of the sum of the damages of the $m-1$ children among which we chose. For the nodes of the same depth in the trees these children have no step in common. There are at most $H_0$ depths. By Proposition~\ref{proposition:damage} for $S'$
$$\sum_{t=1}^nD_t\le\frac{H_0\,C_4d'}{m-1},\qquad\text{and each }D_t\le\frac{C_4d'}{m-1}\le c_1d'.$$

{\em The maps.} For each $t$ let $\phi'_t$ be the product $f'_1\cdots f'_{i_t}$ of the steps of $C'$ up to the $t$-th cut, in which $I_1,\dots,I_t$ have been put back at their places. Let $\phi_t$ be the same product with only $I_1,\dots,I_{t-1}$ put back. This makes sense, since the place of $I_s$ is on the fine side of its cut, hence of all later cuts. And
$$\phi_1=f'_1\cdots f'_{i_1},\qquad\phi_{t+1}=\phi'_t\,f'_{i_t+1}\cdots f'_{i_{t+1}}.$$

{\em They agree on the loop groups.} Let $q$ be the part of the product $\phi_t$ before the place of $I_t$, and $\widetilde R$ the part between this place and the cut. So
$$\phi_t=q\,\widetilde R,\qquad\phi'_t=q\,I_t\,\widetilde R .$$
Here $\widetilde R$ is the product $R_\ast$ of \eqref{equation:keptpart}, where perhaps some intervals have been put back at nodes below the children in $R_\ast$. This does not change the records of these children. So $\widetilde R$ has the record $e_t$, and so has $I_t\widetilde R$, since $e_t$ is idempotent. By Lemma~\ref{lemma:loops} both $\widetilde R$ and $I_t\widetilde R$ agree with the identity up to one conjugation on each loop group of $e_t$. Hence $\phi_t$ and $\phi'_t$ agree up to one conjugation on each loop group.

{\em The new list is $C$.} Now use Lemma~\ref{lemma:normal}~(4) for $C'$, $S'$ and these cuts. A term of $C'$ that stops at level $j$ is replaced by the product of the steps up to level $j$, applied to the same power, where all $I_t$ with $i_t\le j$ have been put back. The place and the cut of $I_t$ are in the same stretch, so there is no terminal step between them. So these are all the $I_t$ whose places are at or before level $j$. The result is the corresponding term of $C$. In particular it is not trivial.

(1) is proved in the same way, with the damage measured on $S$. At each pruned node the omitted interval is followed in $C$ by the last $m$ children. Choose one of these, but not the first, which has the least damage on $S$, and cut just before it. The cuts are at different levels $i_1<\dots<i_n$ of $C$, and none lies inside an omitted interval. The sum of the $D_t$ is estimated as before. Let $\phi_t$ be the product of the steps of $C$ up to the $t$-th cut, without $I_1,\dots,I_{t-1}$, and let $\phi'_t$ be the same product without $I_1,\dots,I_t$. Then $\phi_t=q\,I_t\widetilde R$ and $\phi'_t=q\,\widetilde R$, where $\widetilde R$ is not empty and has the record $e_t$, and so has $I_t\widetilde R$. So the two maps agree up to one conjugation on each loop group. The new chain is $C'$: a term of $C$ that stops at level $j$ loses all omitted intervals on the fine side of level $j$, since each of them lies in one stretch with its cut. Its terms are not trivial by Lemma~\ref{lemma:pruned}. So Lemma~\ref{lemma:normal}~(4) applies, $C'$ is a boundary, and by Lemma~\ref{lemma:pruned} it is a list.
\end{proof}

The cut of one interval may lie between the place and the cut of another one, if the nodes are one below the other. This does no harm. The intervals are put back in the order of their {\em cuts}, and one application of Proposition~\ref{proposition:cut} is enough for all of them.

\subsection{Proof of Theorem \ref{theorem:degree}}
Consider two steps $f,f^*$ between alphabets with at most $R$ letters as equivalent if $f\le_kf^*$ and $f^*\le_kf$, in the sense of \eqref{equation:leaf}, where the kind of a step is meant as in \S~\ref{section:powers}, without the full record. This means that they are of the same kind and that the same equations with $|v|,|c|\le k$ hold for $h(f)$ and $h(f^*)$. There are finitely many kinds and finitely many such equations, so there are finitely many classes. Choose one step in each class. Now consider all lists that are given by at most $B_0$ of the chosen steps. There are finitely many of them. Choose an extremal surface for each, and let $d_0$ be the largest degree of these surfaces. It depends only on $V$ and $\delta$.

Let $C$ be an economical $g$-rigid list with $\scl(C)\le V+\frac14$, and $C'$ the pruned list. Lemma~\ref{lemma:restore}~(1), for an extremal surface $S$, gives $\scl(C')\le\scl(C)+H_0C_4C_6/(m-1)$. Its alphabets have at most $R$ letters, so $C'$ is tame. Replace each of its steps $f'_i$ by the chosen step in its class, {\em one at a time}. By Lemma~\ref{lemma:exchange} each change gives a list again, whose tiles are given by the new steps, and scl goes up by at most $C_2/k$. After at most $B_0$ changes we have one of our finitely many lists, $C''$, and
$$\scl(C'')\le\scl(C')+\frac{B_0C_2}k\le\scl(C)+\frac{H_0C_4C_6}{m-1}+\frac{B_0C_2}k .$$
Take the surface that we have chosen for $C''$, of degree at most $d_0$, and go back.
\begin{enumerate}
\item[(i)] Replace the chosen steps by the old steps $f'_i$ again, one at a time. By Lemma~\ref{lemma:normal}~(2) we get normal surfaces of the same degree, and at the end one for $C'$. The cost goes up by at most $B_0C_2/k$.
\item[(ii)] Put back the omitted intervals by Lemma~\ref{lemma:restore}~(2). This multiplies the degree by $\nu$. The cost goes up by at most $H_0C_4C_6/(m-1)$.
\end{enumerate}
The result is an admissible surface for $C$ of degree at most $\nu d_0$ and of cost at most
$$\scl(C)+\frac{2B_0C_2}k+\frac{2H_0\,C_4C_6}{m-1}\ \le\ \scl(C)+\frac\delta2 .$$
On the way all values and costs are at most $V+\frac14+\frac12<V+2$. So all lists were tame, and all surfaces could be made normal. By \S~\ref{subsection:choices} the theorem is proved, with $d(V,\delta)=\nu d_0$.\qed

\medskip
{\em What this means.} Up to a small error, scl of a rigid list, and the degree that is needed, do not depend on how often a similar pattern of scales is repeated, if it is repeated often. Nor do they depend on the size of the exponents, but only on the simple equations between them.

\subsection{Missing numbers}\label{subsection:missing}
By Corollary~\ref{corollary:shape} every interval of positive length contains infinitely many rational numbers that are not values of scl. Can we name one? In principle, yes.

\begin{proposition}\label{proposition:nets}
\begin{enumerate}
\item There is an algorithm which, given rational numbers $V>0$ and $\varepsilon>0$, computes a finite set $A$ of values of scl on words such that every value $v\le V$ has distance at most $\varepsilon$ from $A$.
\item There is an algorithm which, given an interval of positive length with rational end points, finds an open subinterval that contains no value.
\item There is an algorithm which, given a program that computes a strictly decreasing sequence $q_1>q_2>\cdots$ of rational numbers, finds an $i$ such that $q_i$ is not a value. For example, one can take $q_i=\frac34+2^{-i}$.
\end{enumerate}
\end{proposition}
All these algorithms stop, but we do not know a useful bound for the time they need, and they are much too slow to be carried out. So we can define a missing number, but we cannot write it down.
\begin{proof}
(1) We may assume $V\ge\frac12$ and $\varepsilon\le1$. We go through the proof of Theorem~\ref{theorem:degree} for $V$ and $\delta=\varepsilon$. All constants there can be computed. Most of them are given by formulas. The constants $c_0$, $c_1$, $C_6$ and $\nu$ were found from the fact that there are finitely many linear maps $\Psi$, and finitely many graphs $\mathcal G_e$. These are given by maps between finite sets of states. So we can list them; it does no harm to include maps that do not come from a list. For each of them the constants are found by linear algebra over the integers. For the height of the trees in Theorem~\ref{theorem:simon} the bound $3|\mathcal T|$ is known \cite{Kuf}. Next, we can choose one step in each class: a class is given by a kind of step and by the set of those equations $v\cdot h=c$ with $|v|,|c|\le k$ that hold, and whether there is an integral vector $h$ of this kind that satisfies these equations and no others is a problem about linear equations and inequalities over the integers, which can be decided. So we can compute the finite list of the lists $C''$. Let $A$ consist of the values of those among them that have one term and scl at most $V+1$; scl of a given word can be computed \cite{rational}. If $C=w$ is a word with $\scl(w)\le V$, the proof gives a word $C''$ in the list (the number of terms never changes) with $\scl(w)-\frac\varepsilon2\le\scl(C'')\le\scl(w)+\varepsilon$. The words in the list may have more than two letters. This does not matter, by Proposition~\ref{proposition:ranktwo_spectrum}.

(2) Let $V$ be at least $\frac12$ and at least the right end point of the interval. For $\varepsilon=\frac12,\frac14,\dots$ compute $A$ and look for an open subinterval whose distance from $A$ is greater than $\varepsilon$. It contains no value. The search stops: the closure of the spectrum is countable, so there is an open subinterval of some length $\ell>0$ that contains no value, and its middle third has distance at least $\frac\ell3$ from every value.

(3) Let $V=\max(1,q_1+1)$, and let $\rho_i$ be a third of the smaller one of the distances from $q_i$ to its neighbours in the sequence (for $i=1$ there is only one neighbour), or $1$ if this is smaller. For $i=1,2,\dots$ compute $A$ for $\varepsilon=\rho_i$, and stop if no element of $A$ has distance at most $\rho_i$ from $q_i$. Then $q_i$ is not a value. If this never happened, there would be a value at distance at most $\rho_i$ from $q_i$ for every $i$. These values would decrease strictly, which is impossible.
\end{proof}
We do not know an algorithm that computes, for a given $s$, a number $\eta>0$ such that there is no value in $(s,s+\eta)$. The difficulty is to recognize, if $s$ is an accumulation point, that the limit of certain values is exactly $s$, and not a little larger. For words in $F_2$ with at most $N$ letters $b^{\pm1}$ there is such an algorithm, by the method of \S~\ref{subsection:cutting}. For a linear family of exponents one can compute a number $\sigma$ such that scl is at most $\sigma$, and close to $\sigma$ unless the exponents satisfy one more linear equation with small coefficients. So if $\sigma>s$, a value just above $s$ leads to a smaller family, and this can happen at most $N$ times.

\subsection{What is not known}
Theorem~\ref{theorem:templates} is about the condition $\scl\le s$. For the condition $\scl=s$ we have to say which images of a template have a smaller value. Suppose that $s$ is not a limit of smaller values, so that for some $s'<s$ there is no value in the interval $(s',s)$. Then $\scl(C)=s$ if and only if $C$ is an image of a template for $s$, but of no template for $s'$. If $s$ is a limit of smaller values, our argument describes the chains with $\scl<s$ only by infinitely many templates. In both cases we do not know a direct way to see from the homomorphism $\psi$ whether the value is $s$.

The proof does not give the templates explicitly, not even for $s=\frac12$. One reason is that we do not know the size of the gap above $s$.
\part*{Part III. Limits}
\section{Limits}\label{section:limits}

Where do accumulation points come from? Not from the families that one writes down first. If $X$ and $Y$ do not commute, then $\scl(w(X,Y))=\scl(w)$ for every $w\in[F_2,F_2]$, by Corollary~\ref{corollary:ranktwo}. So a family $w(X_n,Y_n)$, with a fixed word $w$, contributes only one value, however different its members look. In this section we describe the accumulation points that one gets from words with a bounded number of letters $b^{\pm1}$. In the next section we compute one of them.

It would be the same to bound the number of {\em syllables}, that is, of powers of $a$ and of $b$ in the reduced word, and to allow large exponents for both letters. A word with $N$ letters $b^{\pm1}$ has at most $2N$ syllables. Conversely, the homomorphism $F(a,c)\to F(a,b)$ with $a\mapsto a$ and $c\mapsto bab\inv$ preserves scl, by Corollary~\ref{corollary:ranktwo}, and it takes a word with $m$ powers of $c$ to a word with at most $2m$ letters $b^{\pm1}$. So every value on a word with a bounded number of syllables is also a value on a word with a bounded number of letters $b^{\pm1}$, and vice versa.

\subsection{Limit words}\label{subsection:limitwords}
Think of the exponents of a word as numbers, some of which grow. For example, take the words $a^{-k}\,b\,a^{k-1}\,b\inv a\,b\cdots$, in which the other exponents do not depend on $k$. Put $t$ for $a^k$, where $t$ is a new letter that commutes with $a$. The powers $a^{-k}$ and $a^{k-1}$ become $t\inv$ and $ta\inv$, and we get a single word in the group $\Z^2*\langle b\rangle$, of which all the words of the family are images. We call it the {\em limit word} of the family.

\begin{proposition}\label{proposition:limitwords}
Let $w_1,w_2,\dots$ be words in $[F_2,F_2]$ with at most $N$ letters $b^{\pm1}$ each, whose values of scl are pairwise distinct. Then there are a subsequence, a number $d\ge2$, an element $W_\infty$ of $\Z^d*\langle b\rangle$, and homomorphisms $\rho_n:\Z^d\to\langle a\rangle$ such that the words of the subsequence are, up to conjugation, the images of $W_\infty$ under $\rho_n*\textnormal{id}$, and
$$\scl(w_n)\ \longrightarrow\ \scl(W_\infty)\qquad\text{from below.}$$
\end{proposition}
What this means: if the number of letters $b^{\pm1}$ is bounded, then every accumulation point of the values is itself a value of scl, for an element of a free product $\Z^d*\Z$. For families in which the exponents are linear functions of one parameter, the convergence is the surgery theorem of \cite{Calegari_sails} (Theorem~4.13 and Remark~4.14 there), which first explained why the spectrum has so many accumulation points.
\begin{proof}
Conjugate each $w_n$ so that it is cyclically reduced. A word with $N'\le N$ letters $b^{\pm1}$ has the form $\prod_{i\in\Z/N'}a^{x_i}b^{\epsilon_i}$ with signs $\epsilon_i=\pm1$. We may assume that $N'$ and the signs are the same for all the words. There are countably many integer combinations of $N'$ numbers. So, by a diagonal argument, there is a subsequence such that each integer combination of the exponents either vanishes for all but finitely many of the words, or for only finitely many of them. The combinations of the first kind form a subgroup $L$ of $\Z^{N'}$. If a nonzero multiple of a combination lies in $L$, so does the combination. So $\Z^{N'}/L$ is free abelian, of some rank $d$. Let $g_i\in\Z^d$ be the images of the basis vectors, and let
$$W_\infty=\prod_ig_ib^{\epsilon_i}\ \in\ \Z^d*\langle b\rangle .$$
Since $L$ is finitely generated, all combinations in $L$ vanish from some point on. From there on the exponents of $w_n$ define a homomorphism $\rho_n$ from $\Z^d=\Z^{N'}/L$ to $\langle a\rangle$, and $w_n$ is the image of $W_\infty$. By the choice of $L$, every nonzero element of $\Z^d$ has a nonzero image under $\rho_n$ for all large $n$. The sum of all the exponents of $w_n$ is zero. So the combination with all coefficients equal to $1$ is in $L$, and therefore $W_\infty$ is a boundary. Now Lemma~\ref{lemma:generic}, with $P=\Z^d$ and $Q=\langle b\rangle$, says that $\scl(w_n)$ converges to $\scl(W_\infty)$. By (S1) no value is greater than the limit, and since the values are distinct at most one is equal to it.

If $d=0$ all the exponents vanish, and if $d=1$ the words are images of a single word in $\Z*\langle b\rangle$ under injective homomorphisms $\Z*\langle b\rangle\to F_2$. These are isometric by Corollary~\ref{corollary:ranktwo}, so the values would be constant. Hence $d\ge2$.
\end{proof}

By Corollary~\ref{corollary:F} limit words behave like words in one more respect. Let $P$ and $Q$ be abelian subgroups of $\Z^d*\langle b\rangle$ which do not commute, and let a limit word be written in terms of $P$ and $Q$. If it is a boundary in the free product $P*Q$, then it has the same scl there. This condition is necessary: it is not enough that the word is a boundary in $\Z^d*\langle b\rangle$. For example, let $d=2$, $P=\langle a,t\rangle$ and $Q=\langle bab\inv\rangle$. Then $t\cdot ba\inv b\inv\cdot a^2t\inv\cdot ba\inv b\inv$ is a boundary in $\Z^2*\langle b\rangle$, but in $P*Q$ its homology class is $2[a]-2[bab\inv]\ne0$.

What this does not say: the number of letters $b^{\pm1}$ has to be bounded. An accumulation point might also come from words that are complicated in every basis of $F_2$. And even for a given bound $N$ the proposition does not tell us which numbers are values of limit words. So it does not settle Conjecture~\ref{conjecture:first}.
\section{Some explicit families}\label{section:seventenths}

How far down do the values of scl accumulate? In this section we compute scl for two explicit families of words. The values of the first family increase to $\frac7{10}$. This is the smallest limit of values that we know. The second family has two parameters. If one of them goes to infinity we get a limit, and these limits increase to $\frac78$. This is the smallest limit of limits that we know. In particular the values below $\frac78$ have order type at least $\omega^2$.

We begin with the method (\S~\ref{subsection:cutting}), which we shall need again in the next section. Then we treat the two families (\S\S~\ref{subsection:seventenths} and \ref{subsection:limitoflimits}). In \S~\ref{section:allorders} we shall find limits of every finite order, but only close to $1$. Apart from one remark, this section uses only \S~\ref{section:background}.

\subsection{Cutting at the letter $b$}\label{subsection:cutting}
How can one compute the scl of a given word in $a$ and $b$? We cut a surface along the preimage of a point on the loop $b$. The pieces map to the circle $a$, and there only one thing matters: how many of them are discs. So we have to count discs, and this is a combinatorial problem.

Let $w$ be a cyclically reduced word in $[F_2,F_2]$, where $F_2=F(a,b)$, and suppose that it contains $b$. Number its letters $b^{\pm1}$ cyclically $0,\dots,N-1$, and call {\em slot} $i$ the power $a^{r_i}$ that precedes the letter $i$, together with that letter $b^{\epsilon_i}$. So $w=\prod_{i\in\Z/N}a^{r_i}b^{\epsilon_i}$ with $N$ slots, $N/2$ of each sign. The number $r_i$ may be $0$.

Picture the boundary of a surface that runs through the slot $i$ and then along the letter $b^{\epsilon_i}$. This letter is glued, along a band, to a letter $b^{\epsilon_j}$ with $\epsilon_j=-\epsilon_i$. If we cut the band across, the boundary turns back there, and goes on with the slot after $j$, that is, with $j+1$. So we call a pair
$i\to j+1$ with $\epsilon_j=-\epsilon_i$ an {\em arrow}. On the other side of the band we find the arrow $j\to i+1$, its {\em mate}. (These are a version of the edges and dual edges in the {\em turn graph} of Brady, Clay and Forester, \cite{BCF}, \S~4.) A {\em closed walk} is a cyclic sequence of arrows
$i_0\to i_1\to\cdots\to i_m=i_0$, and it {\em reads} the number $\sum_tr_{i_t}$, the sum over its {\em departures} $i_0,\dots,i_{m-1}$. A
{\em configuration of degree $n$} is a finite collection of closed walks in which every slot occurs $n$ times as a departure,
and every arrow occurs as often as its mate. A closed walk that reads zero is the boundary of a disc, and we shall simply call it a {\em disc}. (In this section and the next one $n$ is the degree of a surface.)

For example, let $w=[a,b]=a\,b\,a^{-1}\,b^{-1}$. There are two slots, $a\,b$ (slot $0$) and $a^{-1}b^{-1}$ (slot $1$). The only arrows are $0\to0$ and $1\to1$, and they are mates. A closed walk goes round and round at one slot, so it never reads zero, and there are no discs. The lemma below will give
$\scl([a,b])=\frac24-0=\frac12$. The walks $0\to0$ and $1\to1$ bound an annulus over the circle $a$, and the pair of mates is a band over $b$: this is a torus with one hole.

\begin{lemma}[cutting at the letter $b$]\label{lemma:bcut}
\begin{enumerate}
\item[(a)] If $S$ is an admissible surface of degree $n$ for $w$, there is a configuration of degree $n$, with $f$ closed
walks of reading zero, such that $-\chi(S)\ge\frac N2n-f$.
\item[(b)] Conversely, if there is a configuration of degree $n$ with $f$ closed walks of reading zero, then $\scl(w)\le\frac N4-\frac f{2n}$. If all its walks read zero, there is an admissible surface of
degree $n$ with $-\chi=\frac N2n-f$.
\end{enumerate}
So $\scl(w)=\frac N4-\frac12\delta(w)$, where $\delta(w)$ is the supremum, over all configurations, of the number of discs per unit of degree.
\end{lemma}
This is the method of \cite{Calegari_sails}, \S~3, in the special case that we need. There one computes scl of chains in a free product $A*B$ of free abelian groups by cutting a surface into its parts over $A$ and over $B$. Our discs are the {\em disk vectors} of that paper, the supremum $\delta(w)$ is a value of its {\em Klein function}, and the walks that do not read zero cost nothing in the limit for the same reason as there (Lemma~3.9). Here $A=\langle a\rangle$ and $B=\langle b\rangle$, and only the letters $b^{\pm1}$ occur. So over $B$ it is enough to use discs with two sides, one for $b$ and one for $b\inv$, and all that is left of them is the rule that an arrow occurs as often as its mate. We give the short proof.

\begin{proof}
Let $\star$ be the midpoint of the loop $b$ of the rose. (a) Make $S$
transverse to $\star$, compress the circles in the preimage of $\star$, and discard closed components, as in \S~\ref{subsection:bands}. The
boundary of $S$ crosses $\star$ once in each copy of each letter $b^{\pm1}$, so $Nn$ times. Each arc of the preimage
joins a crossing in a letter $b$ to a crossing in a letter $b^{-1}$, so there are $\frac N2n$ arcs. Cut along them. If an arc
joins the letters of the slots $i$ and $j$, then on one side the boundary that arrives along slot $i$ continues after the
letter $j$, with slot $j+1$. On the other side the boundary that arrives along slot $j$ continues with slot $i+1$. The
two sides give the mated arrows $i\to j+1$ and $j\to i+1$. So the boundary circles of the cut surface are the closed walks of a
configuration of degree $n$. The cut surface maps to the rose cut open at $\star$, which retracts to the circle $a$, so a disc
among its components has boundary of reading zero. And $\chi$ of the cut surface is at most the number of its discs, which
is at most the number $f$ of walks of reading zero.
Cutting raises $\chi$ by the number of arcs, so $-\chi(S)\ge\frac N2n-f$. (b) Suppose first that all the walks read zero. Glue a disc, mapped to the circle $a$, to
each of them, and then glue a band, mapped across the loop $b$, at each pair of mated arrows. Following the new boundary, slot $i$ is followed by the letter $i$ and then by slot $i+1$,
so every boundary circle reads a positive power of $w$. No component is a disc, since $w\ne1$. There are $f$ discs and
$\frac N2n$ bands, so $\chi=f-\frac N2n$.

In general the readings of all the departures add up to $n\sum_ir_i=0$, since the exponent sum of $a$
in $w$ is zero. Hence the readings of the walks that do not read zero, say $\omega_1,\dots,\omega_q$, add up to zero, and if there are any, then $q\ge2$. For $M\ge1$ take $M$ copies of each disc, and one planar surface with $q$ boundary circles, mapped to the circle $a$, whose boundary goes $M$ times around each $\omega_i$.
Now glue bands as before. This gives an admissible surface of degree $Mn$ with $\chi=Mf+(2-q)-\frac N2Mn$. Divide by $2Mn$ and let $M\to\infty$; the planar piece costs nothing in the limit. The formula for scl follows from (a)
and (b).
\end{proof}

The lemma and its proof also hold for a limit word in $\Z^d*\langle b\rangle$: replace the circle $a$ by a torus of dimension $d$, and let the walks read elements of $\Z^d$.

{\bf Costs.} How does one show that a surface for $w$ cannot have more discs? One charges for them. Give each arrow a {\em cost}, such that all the arrows of a surface together are cheap, and every disc is expensive. Then there is no room for many discs.

\begin{lemma}[costs]\label{lemma:costs}
Give each arrow a real number, its cost, and each slot $i$ with $\epsilon_i=1$ a number $R_i$, and each slot $j$ with $\epsilon_j=-1$ a number $C_j$. Suppose that for all these $i$ and $j$ the arrow $i\to j+1$ and its mate $j\to i+1$ together cost at most $R_i+C_j$. Let $\Omega=\sum_iR_i+\sum_jC_j$.
\begin{enumerate}
\item[(a)] In a configuration of degree $n$ all the arrows together cost at most $\Omega n$.
\item[(b)] If each disc costs at least $D>0$, and no closed walk has a negative cost, then $\scl(w)\ge\frac N4-\frac\Omega{2D}$.
\end{enumerate}
\end{lemma}
\begin{proof}
The arrows of a configuration fall into mated pairs $i\to j+1$, $j\to i+1$. Each slot is the departure of $n$ arrows, so it occurs in $n$ of these pairs. This gives (a). So in (b) there are at most $\frac\Omega Dn$ discs. Now use Lemma~\ref{lemma:bcut}.
\end{proof}
This way to prove lower bounds is due to Chen (\cite{Chen_gap}; \cite{Chen_gog}, \S~6.3) and to Chen and Heuer (\cite{CH_graphs}, \S~3.2). The best surface is the solution of a linear program, and the best costs are a solution of the dual program. In the first example below both were found with a computer. But once they are written down it does not matter where they came from.

\subsection{Seven tenths}\label{subsection:seventenths}
Now we prove Theorem~\ref{main:seventenths}, in the following form.

\begin{theorem}\label{theorem:seventenths}
For $k\ge2$ let
$$w_k=a^{-k}\,b^2ab^{-1}\,a^{k-1}\,b^{-1}a^{-1}b^{-2}aba^{-1}b^{-1}ab^{-1}a^{-1}b^2ab .$$
Then
$$\scl(w_k)=\frac{7k-10}{10k-14}=\frac7{10}-\frac1{50k-70}.$$
So these values increase strictly to $\frac7{10}$, and $\frac7{10}$ is an accumulation point of the spectrum.
\end{theorem}
For instance $\scl(w_2)=\frac23$, $\scl(w_3)=\frac{11}{16}$ and $\scl(w_{16})=\frac{51}{73}$; the program {\tt scallop} \cite{scallop}, which computes the scl of a given word in exact arithmetic, confirms the formula for $k=2,\dots,12,14,16$.

The word $w_k$ has $N=12$ slots, with $r_i=u_i+kv_i$ and
$$\begin{array}{c|rrrrrrrrrrrr}
 i & 0&1&2&3&4&5&6&7&8&9&10&11\\ \hline
 \epsilon_i &+&+&-&-&-&-&+&-&-&+&+&+\\
 u_i &0&0&1&-1&-1&0&1&-1&1&-1&0&1\\
 v_i &-1&0&0&1&0&0&0&0&0&0&0&0
\end{array}$$
By Lemma~\ref{lemma:bcut} $\scl(w_k)$ is $3$ minus half the largest number of discs per degree.

{\bf The upper bound.} The following closed walks are the discs of a surface for $w_k$,
written as cyclic sequences of departures, where $[i]^r$ means $r$ consecutive departures from $i$:
$$\renewcommand{\arraystretch}{1.25}
\begin{array}{cl}
\text{copies} & \text{closed walks}\\ \hline
1 & (0,8,[2]^{k-1}),\quad (0,[9]^{k-1},3,11,3),\quad (1,9,8),\quad (2,10,4)\\
3k-4 & (0,6,3),\quad (2,7),\quad (1,5),\quad (1,8,7)\\
7k-10 & (6,9),\quad (5,10),\quad (4,11)\\
2k-3 & (7,10,8),\quad (0,8,7,11,3)\\
3k-5 & (1,4,2),\quad (0,3,2)\\
k-2 & (8,10,9),\quad (0,8,1,3),\quad (0,9,8,11,3)
\end{array}$$
Each of them reads zero; for instance the first two read $-k+1+(k-1)$ and $-k-(k-1)+(k-1)+1+(k-1)$
(Figure~\ref{figure:longdiscs}), and all the others read zero for every $k$, since their sums of $u$ and of $v$ both vanish.
One checks that every arrow occurs as often as its mate, and that every slot occurs $n=10k-14$ times as a departure. (For
instance the $k-2$ arrows $2\to2$ in the first walk are mated with the $k-2$ arrows $1\to3$ in the walks $(0,8,1,3)$.) All
these counts are affine functions of $k$, so it is enough to check them at $k=2$ and $k=3$ (the file {\tt
seven\_tenths.py} also checks them, for every $k$). There are
$4+4(3k-4)+3(7k-10)+2(2k-3)+2(3k-5)+3(k-2)=46k-64$ walks, so by Lemma~\ref{lemma:bcut}(b)
$$\scl(w_k)\ \le\ \frac{6n-(46k-64)}{2n}=\frac{14k-20}{20k-28}=\frac{7k-10}{10k-14}.$$

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\def\r{1.2}
\begin{scope}[shift={(0,0)}]
  \fill[tealA!8] (0,0) circle (\r);
  \foreach \m/\s/\e/\col in {0/0/{-5}/rustB,1/8/{1}/tealA,2/2/{1}/tealA,3/2/{1}/tealA,4/2/{1}/tealA,5/2/{1}/tealA}{
    \pgfmathsetmacro{\a}{90-60*\m}
    \pgfmathsetmacro{\b}{90-60*(\m+1)}
    \pgfmathsetmacro{\c}{90-60*(\m+0.5)}
    \draw[\col,line width=1.1pt,-{Stealth[length=2mm]}] (\a-5:\r) arc[start angle=\a-5,end angle=\b+5,radius=\r];
    \node[font=\scriptsize,text=\col!80!black] at (\c:0.82) {$a^{\e}$};
    \node[font=\scriptsize,black] at (\c:1.52) {$\s$};
    \fill (\a:\r) circle (1.3pt);
  }
  \node[font=\small] at (0,-1.95) {$(0,8,2,2,2,2)$};
\end{scope}
\begin{scope}[shift={(5,0)}]
  \fill[tealA!8] (0,0) circle (\r);
  \foreach \m/\s/\e/\col in {0/0/{-5}/rustB,1/9/{-1}/tealA,2/9/{-1}/tealA,3/9/{-1}/tealA,4/9/{-1}/tealA,5/3/{4}/rustB,6/11/{1}/tealA,7/3/{4}/rustB}{
    \pgfmathsetmacro{\a}{90-45*\m}
    \pgfmathsetmacro{\b}{90-45*(\m+1)}
    \pgfmathsetmacro{\c}{90-45*(\m+0.5)}
    \draw[\col,line width=1.1pt,-{Stealth[length=2mm]}] (\a-4:\r) arc[start angle=\a-4,end angle=\b+4,radius=\r];
    \node[font=\scriptsize,text=\col!80!black] at (\c:0.82) {$a^{\e}$};
    \node[font=\scriptsize,black] at (\c:1.52) {$\s$};
    \fill (\a:\r) circle (1.3pt);
  }
  \node[font=\small] at (0,-1.95) {$(0,9,9,9,9,3,11,3)$};
\end{scope}
\end{tikzpicture}
\caption{The two long discs of the surface for $w_k$, drawn for $k=5$. Each disc is bounded by a closed walk: its arcs are
the powers $a^{r_i}$ of the departures (exponent inside, slot outside), and the dots are where the bands are attached. The
first reads $-5+1+1+1+1+1=0$ and the second $-5-1-1-1-1+4+1+4=0$. In the first, the power $a^{-k}$ of the slot $0$ is
cancelled by the $k-1$ repetitions of the slot $2$ together with the slot $8$; in the second, one of the two powers $a^{k-1}$
of the slot $3$ is cancelled by the $k-1$ repetitions of the slot $9$. These are the only two walks of the surface whose readings vanish only because of the particular value of $k$.}
\label{figure:longdiscs}
\end{figure}

{\bf The lower bound.} By Lemma~\ref{lemma:costs}~(b), with $\Omega=46k-64$ and $D=10k-14$, we have to find costs with two properties: all arrows together cost at most $(46k-64)\,n$ in degree $n$, and every disc costs at least $10k-14$. Then
$$\scl(w_k)\ \ge\ 3-\frac{46k-64}{2(10k-14)}=\frac{7k-10}{10k-14}.$$
Such costs exist, for every $k\ge2$. They are linear functions of $k$, given by two tables of small integers. The first property can be read off from the tables. The second one follows, for all $k$ at once, from finitely many inequalities, and a short program checks them. The tables and the program are in the file {\tt seven\_tenths.py}, in the folder {\tt anc} that accompanies this paper. In Appendix~\ref{section:certificate} we say exactly what is checked, and prove that this is enough. This completes the proof of Theorem~\ref{theorem:seventenths}.\qed

\begin{remark}[the limit word]
In the language of \S~\ref{subsection:limitwords} the number $\frac7{10}$ is the scl of a limit word. Let $G=\langle a,t\mid[a,t]\rangle*\langle b\rangle\cong\Z^2*\Z$, and let $W_\infty$ be the word $w_k$ with $a^{-k}$ replaced by
$t^{-1}$ and $a^{k-1}$ by $ta^{-1}$. Then $w_k$ is the image of $W_\infty$ under the homomorphism $G\to F_2$ that sends $t$ to
$a^k$. So $\scl_G(W_\infty)\ge\scl(w_k)$ for every $k$, and hence $\scl_G(W_\infty)\ge\frac7{10}$. For the other inequality we use Lemma~\ref{lemma:bcut} in $G$. Now a walk is a disc only if its sums of $u$ and of $v$ both vanish, and this is true for all discs in the table above, except for the two long ones. Take each disc as often as the coefficient of $k$ in its number of copies says, and add the walks $2\to2$ and $9\to9$. This is a configuration of degree $10$ with $46$ discs. So $\scl_G(W_\infty)\le3-\frac{46}{20}=\frac7{10}$. For the words $w_k$ themselves the value is a little smaller, because of the two long discs.
\end{remark}

\subsection{Seven eighths}\label{subsection:limitoflimits}
Can limits accumulate, too, at a number less than $1$? With eight letters $b^{\pm1}$ they can. Here is a family with two parameters. If we let $k\to\infty$, we get a limit $S_t$ for each $t$, and these limits increase to $\frac78$. We know no smaller limit of limits. This time everything can be checked by hand.

\begin{proposition}\label{proposition:seveneighths}
For $t\ge3$ and $k\ge1$ let
$$w_{k,t}=a^{kt}\,b\,a^{2t}\,b\inv\,a\,b\,a^{-t}\,b\inv\,a^{-kt-1}\,b\,a^{-2t}\,b\inv\,a^{-t}\,b\,a^{2t}\,b\inv,\qquad
S_t=\frac{7t+3}{8t+4}=\frac78-\frac1{16t+8}.$$
Then
$$S_t-\frac2k\ \le\ \scl(w_{k,t})\ \le\ S_t-\frac1{4(2t+1)\big((2t+1)k+2t-1\big)}.$$
So $S_t$ is an accumulation point of the spectrum for each $t\ge3$, and $\frac78$ is a limit of accumulation points. In particular the values of scl below $\frac78$ have order type at least $\omega^2$.
\end{proposition}
\begin{proof}
There are $N=8$ slots, with the readings
$$\begin{array}{c|cccccccc}
\text{slot}&0&1&2&3&4&5&6&7\\ \hline
\text{reading}&kt&2t&1&-t&-kt-1&-2t&-t&2t
\end{array}$$
The letters $b^{\pm1}$ alternate in sign. So an arrow goes from an even slot to an even slot, or from an odd slot to an odd slot, and its mate is of the other kind. By Lemma~\ref{lemma:bcut}, $\scl(w_{k,t})$ is $2$ minus half the largest number of discs per degree.

{\em The lower bound.} We give each arrow a cost. The entry in the row $i$ and the column $j$ of the table is the cost of the arrow $i\to j+1$, followed by the cost of its mate $j\to i+1$.
$$\renewcommand{\arraystretch}{1.15}
\begin{array}{c|cccc|c}
i\backslash j&1&3&5&7&R_i\\ \hline
0&3t+5,\ 0&2t,\ 0&0,\ 3t+1&0,\ 0&2\\
2&2,\ 3t+1&t-3,\ t+1&0,\ 2t&0,\ 0&0\\
4&2t+2,\ t+1&0,\ 0&0,\ 0&0,\ 0&0\\
6&2t+4,\ 2t+2&0,\ 3t+1&0,\ 4t+2&0,\ 0&t+3\\ \hline
C_j&3t+3&2t-2&3t-1&0&
\end{array}$$
In every entry the sum of the two costs is at most $R_i+C_j$. So by Lemma~\ref{lemma:costs}~(a) all the arrows of a configuration of degree $n$ together cost at most $(\sum R_i+\sum C_j)\,n=(9t+5)n$. Call a disc {\em formal} if it visits the slots $0$ and $4$ equally often, so that $k$ cancels in its reading. {\em Every formal disc costs at least $4t+2$.} We write $c_i$ for the number of its visits to the slot $i$.

First consider the even slots. Here $c_0=c_4$ and $c_2=c_4+tc_6$. Every arrow to the slot $2$ costs at least $2$, and at least $2t+2$ if it comes from another slot.
\begin{itemize}
\item If $c_6>0$ and $c_4>0$, there are at least $t+1$ arrows to $2$, one of them from another slot. They cost at least $2(t+1)+2t$. If $c_6>0$ and $c_4=0$, there are at least $t$ arrows to $2$, and one of them is $6\to2$. They cost at least $2t+(2t+2)$.
\item If $c_6=0$, the disc visits $0$, $2$ and $4$. If it uses $0\to2$, it also goes to $4$ from another slot, and pays at least $(3t+5)+(t-3)$. Otherwise it uses $0\to4$ and $4\to2$, and pays $2t+(2t+2)$.
\end{itemize}

Now consider the odd slots. Here $c_3=2(c_1-c_5+c_7)$. In particular $c_3$ is even.
\begin{itemize}
\item If $c_5,c_7>0$, the disc uses $5\to7$, which costs $4t+2$; or it leaves $5$ for another slot and comes to $7$ from another slot, and pays at least $2t+(2t+2)$.
\item If $c_5>0$ and $c_7=0$, then $c_1>0$. Leaving $1$ for another slot costs at least $t+1$. If the disc uses $5\to1$, it pays at least $(3t+1)+(t+1)$. If not, it uses $5\to3$, which costs $2t$, and there is a second arrow to $3$, because $c_3$ is even. If this is $1\to3$, it costs $3t+1$. If not, it costs at least $t+1$, and we add $t+1$ for leaving $1$. In both cases the sum is at least $4t+2$.
\item If $c_5=0$, then $c_3=2h$ with $h=c_1+c_7>0$. At most $h$ arrows come to $3$ from other slots, so there are at least $h$ arrows $3\to3$, which cost $t+1$ each. If $c_1,c_7>0$, then $h\ge2$, and coming to $7$ from another slot costs at least $2t+2$ more. If only one of $c_1,c_7$ is positive, the disc uses $1\to3$ or $3\to7$, which costs $3t+1$ more.
\end{itemize}

So there are at most $\frac{9t+5}{4t+2}n$ formal discs. For any other disc $kt(c_4-c_0)=c_2-c_4-tc_6$ is not zero, so $kt\le c_2+c_4+tc_6$, and the disc has at least $k$ departures. All of them are from even slots, and there are $4n$ such departures. So there are at most $\frac{4n}k$ of these discs, and
$$\scl(w_{k,t})\ \ge\ 2-\frac12\Big(\frac{9t+5}{4t+2}+\frac4k\Big)=S_t-\frac2k.$$

{\em The upper bound.} Take the following closed walks.
$$\renewcommand{\arraystretch}{1.2}
\begin{array}{cl@{\qquad}cl}
\text{copies}&\text{discs, even slots}&\text{copies}&\text{discs, odd slots}\\ \hline
(2t+1)k+2t-2&(0,2,4)&(t+1)k+t&(1,5)\\
tk+t&(0,4,2)&tk+t-1&(1,3,3)\\
k&(0,6,4,[2]^{t+1})&(t+1)k+t-1&(3,3,7)\\
1&([2]^t,6)&(3t+1)k+3t-3&(5,7)\\
1&(0,[6]^k)&1&(1,7,3,5,3)\\[4pt]
\text{copies}&\text{other walks, even slots}&\text{copies}&\text{other walks, odd slots}\\ \hline
tk+t-1&(0,6,4)&(2t+1)k+2t-2&(1)\\
3tk+3t-2&(6)&1&(7)\\
1&(4)&&
\end{array}$$
The discs read zero. All but one of them are formal; the disc $(0,[6]^k)$ is what makes $\scl(w_{k,t})$ smaller than $S_t$. Every arrow occurs as often as its mate: the numbers of the arrows $i\to j+1$, and also of their mates $j\to i+1$, are
$$\renewcommand{\arraystretch}{1.15}
\begin{array}{c|cccc}
i\backslash j&1&3&5&7\\ \hline
0&(2t+1)k+2t-2&tk+t&(t+1)k+t&0\\
2&tk+t-1&(2t+1)k+2t-2&1&(t+1)k+t\\
4&(t+1)k+t&1&0&(3t+1)k+3t-3\\
6&1&(t+1)k+t-1&(3t+1)k+3t-3&1
\end{array}$$
Each row and each column has the sum $n=(4t+2)k+4t-2$. So this is a configuration of degree $n$. It has $f=(9t+5)k+9t-4$ discs. Since $(9t-4)(4t+2)-(9t+5)(4t-2)=2$, we have $\frac fn=\frac{9t+5}{4t+2}+\frac2{(4t+2)n}$, and Lemma~\ref{lemma:bcut}(b) gives $\scl(w_{k,t})\le2-\frac f{2n}=S_t-\frac1{(4t+2)n}$, which is the upper bound.

{\em The order type.} For fixed $t$ the values $\scl(w_{k,t})$ are less than $S_t$ and converge to $S_t$. So for each $t\ge4$ there is an increasing sequence of values between $S_{t-1}$ and $S_t$ with limit $S_t$. The union of these sequences has type $\omega^2$, and all its elements are less than $\frac78$.
\end{proof}
\section{Limits of every order}\label{section:allorders}

The number $\frac7{10}$ is a limit of values, and $\frac78$ is a limit of limits. How often can one pass to a limit in this way and stay below $1$? As often as one likes. In this section we construct words that show this. For each further limit they need some more letters $b^{\pm1}$, but no definite amount of scl.

We use the method of \S~\ref{subsection:cutting}. Recall that a word is divided into slots, that a surface is cut into closed walks from slot to slot, and that a walk that reads zero is called a disc. The better surface has more discs. (In \S~\ref{section:seventenths} the letter $k$ was a parameter that goes to infinity. In this section it has a fixed value, $k=8h$.)

\begin{definition}
A real number is a {\em limit of order $1$} if it is the limit of a strictly increasing sequence of values of scl, and a {\em limit of order $j+1$} if it is the limit of a strictly increasing sequence of limits of order $j$.
\end{definition}
So $\frac7{10}$ is a limit of order $1$, and $\frac78$ is a limit of order $2$ (Proposition~\ref{proposition:seveneighths}).

\begin{theorem}\label{theorem:levels}
Let $h\ge2$ and $c\ge5h$ be integers, and let $k=8h$. Then $1-\frac1{k(c+1)}$ is a limit of order $h$ of values of scl on words with $2k+2$ letters $b^{\pm1}$. So $1$ is a limit of every finite order.
\end{theorem}

\begin{corollary}\label{corollary:levels}
\begin{enumerate}
\item For every $\varepsilon>0$ the values of scl between $1-\varepsilon$ and $1$ have order type at least $\omega^\omega$.
\item The set of all values has order type at least $\omega^{\omega^2}$. In particular it is larger than $\omega^\omega$.
\end{enumerate}
\end{corollary}

For the volumes of hyperbolic $3$-manifolds no number is a limit of every finite order, because below a given bound there are limits of only finitely many orders (see the discussion after Theorem~\ref{main:levels}).

{\bf Plan.} We define words that depend on numbers $c,p_0,p_1,\dots,p_{h-1}$ (\S~\ref{subsection:levelwords}), and write down surfaces for them (\S~\ref{subsection:levelsurfaces}). The surfaces are easy to understand: in each step a loop that was left over in the step before is used up, and a new loop is left over. What has to be proved is that the surfaces are the best ones. As in Lemma~\ref{lemma:costs} we charge for the discs; this is the duality method of \cite{Chen_gog,CH_graphs}. First we say what the charges must satisfy, and why this is enough (\S~\ref{subsection:levelprices}). Then we write them down (\S~\ref{subsection:levelcosts}). Our words still contain independent variables. We show that one can replace them by integers without changing the scl (\S~\ref{subsection:exactlevels}). The last step, from values to order types, is short (\S~\ref{subsection:levelorders}). Everything is done by hand.

\subsection{The words}\label{subsection:levelwords}
Fix $h\ge2$ and put $k=8h$. Consider the word
\begin{equation}\label{equation:levelword}
W=a^{-c}b\ \cdot\ a^{u_1}b\ a^{u_2}b\cdots a^{u_{k-1}}b\ \cdot\ a^{c}b\ \cdot\ a^{-1}b\inv\ \cdot\ a\,b\inv\ \cdot\ a^{-u_{k-1}}b\inv\cdots a^{-u_2}b\inv\ a^{-u_1}b\inv .
\end{equation}
Here $c$ and the $u_i$ are integers, or independent variables; in the second case $W$ is a word in $\Z^d*\langle b\rangle$ for some $d$, and a walk is a disc only if its reading vanishes identically. The word has $2k+2$ slots. We give them names that show their role.
$$\begin{array}{c|cccccc}
\text{slot}&L&X_i\ (1\le i<k)&X_k&T&Y_k&Y_i\ (1\le i<k)\\ \hline
\text{reading}&-c&u_i&c&-1&1&-u_i
\end{array}$$
The cyclic order is $L,X_1,\dots,X_k,T,Y_k,\dots,Y_1$. The first $k+1$ slots end with $b$, the others with $b\inv$. It is convenient to have two names for the slots at the ends:
$$X_0=Y_0=L,\qquad X_{k+1}=Y_{k+1}=T .$$
Then the arrows and their mates are
\begin{equation}\label{equation:levelbands}
Y_i\to X_j\quad\text{with the mate}\quad X_{j-1}\to Y_{i-1}\qquad(1\le i,j\le k+1).
\end{equation}
So a walk alternates between the $X_i$ and the $Y_i$ with $1\le i\le k$, except that it may stop for a while at $T$ on the way from $Y$ to $X$, and at $L$ on the way from $X$ to $Y$. We write a closed walk as the list of its slots; so $(L)$ is the walk that consists of the arrow $L\to L$ only.

Figure~\ref{figure:ladder} shows the surface that one sees at once: the word is folded together, so that $X_i$ lies opposite to $Y_i$. This gives $k-1$ discs $(X_i,Y_i)$ per degree. If the exponents $c,u_1,\dots,u_{k-1}$ are independent variables, there are no better surfaces, as we shall see, and $\scl(W)=\frac{2k+2}4-\frac{k-1}2=1$. Three loops are left over: $(L)$, $(T)$ and $(Y_k,X_k)$. They read $-c$, $-1$ and $c+1$.

Two closed walks that have a slot in common can be joined there to one closed walk with the same arrows; we say that one is {\em inserted} into the other. If there is no common slot, one needs a few new arrows; the table in \S~\ref{subsection:levelsurfaces} shows how.

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\def\a{.95}\def\b{.75}\def\H{1.5}
\tikzset{arr/.style={line width=1.1pt,tealA,-{Stealth[length=1.9mm,width=1.6mm]}},lab/.style={font=\small},ex/.style={font=\scriptsize,tealA!80!black}}
\foreach \i in {0,...,5}{
 \pgfmathsetmacro{\x}{\i*(\a+\b)}
 \fill[black!10] (\x,0) rectangle (\x+\b,\H);
 \draw[line width=1.1pt,rustB,-{Stealth[length=1.9mm,width=1.6mm]}] (\x,\H) -- (\x+\b,\H);
 \draw[line width=1.1pt,rustB,-{Stealth[length=1.9mm,width=1.6mm]}] (\x+\b,0) -- (\x,0);
 \node[font=\scriptsize,rustB!80!black] at (\x+.5*\b,\H+.2) {$b$}; \node[font=\scriptsize,rustB!80!black] at (\x+.5*\b,-.2) {$b\inv$};}
\foreach \i/\u/\v in {1/{u_1}/{-u_1},2/{u_2}/{-u_2},3/{u_3}/{-u_3},4/{u_4}/{-u_4},5/{c}/{1}}{
 \pgfmathsetmacro{\x}{(\i-1)*(\a+\b)+\b}
 \ifnum\i<5 \fill[tealA!14] (\x,0) rectangle (\x+\a,\H);\else \fill[tealA!5] (\x,0) rectangle (\x+\a,\H); \draw[black!55,fill=white,line width=.6pt] (\x+.5*\a,.5*\H) circle (.2);\fi
 \draw[arr] (\x,\H) -- (\x+\a,\H); \draw[arr] (\x+\a,0) -- (\x,0);
 \node[ex] at (\x+.5*\a,\H+.22) {$a^{\u}$}; \node[ex] at (\x+.5*\a,-.24) {$a^{\v}$};
 \node[lab] at (\x+.5*\a,\H+.62) {$X_{\i}$}; \node[lab] at (\x+.5*\a,-.66) {$Y_{\i}$};
 \draw[black!45,line width=.5pt] (\x,0) -- (\x,\H) (\x+\a,0) -- (\x+\a,\H);}
\fill[tealA!5] (0,\H) arc[start angle=90,end angle=270,radius=.5*\H] -- cycle;
\draw[arr] (0,0) arc[start angle=270,end angle=90,radius=.5*\H];
\draw[black!45,line width=.5pt] (0,0) -- (0,\H);
\draw[black!55,fill=white,line width=.6pt] (-.35,.5*\H) circle (.2);
\pgfmathsetmacro{\e}{5*(\a+\b)+\b}
\fill[tealA!5] (\e,\H) arc[start angle=90,end angle=-90,radius=.5*\H] -- cycle;
\draw[arr] (\e,\H) arc[start angle=90,end angle=-90,radius=.5*\H];
\draw[black!45,line width=.5pt] (\e,0) -- (\e,\H);
\draw[black!55,fill=white,line width=.6pt] (\e+.35,.5*\H) circle (.2);
\node[lab] at (-1.1,.5*\H+.22) {$L$}; \node[ex] at (-1.12,.5*\H-.2) {$a^{-c}$};
\node[lab] at (\e+1.1,.5*\H+.22) {$T$}; \node[ex] at (\e+1.12,.5*\H-.2) {$a^{-1}$};
\end{tikzpicture}
\caption{The word $W$, folded together, for $k=5$. The boundary runs along the top from left to right and back along the bottom. The bands (grey) join the letters $b$ on the top to the letters $b\inv$ on the bottom. Between the bands are the discs $(X_i,Y_i)$ for $1\le i<k$. The three loops at the ends do not read zero; they bound holes.}
\label{figure:ladder}
\end{figure}

Now we give up the independence of the exponents, step by step.

{\em The number $c$.} Let $c$ be an integer. Then $c$ loops $(Y_k,X_k)$ together with $c+1$ loops $(L)$ read zero, and so do one loop $(Y_k,X_k)$ and $c+1$ loops $(T)$. We shall see that the value becomes
\begin{equation}\label{equation:levelV}
V_c=1-\frac1{k(c+1)} .
\end{equation}
In the best surfaces all visits to $T$ are used, and many loops $(Y_k,X_k)$ and $(L)$ are left over.

{\em The number $p_0$.} By a {\em place} we mean a number $i$ with $1\le i<k$. Choose places $j_0,\dots,j_{4h}$, and let the exponents there be in arithmetic progression:
$$u_{j_s}=U+s\,\Delta\quad(0\le s\le4h),\qquad \Delta=p_0(c+1)-1 .$$
Here $U$, and the $u_i$ for all other $i$, are still independent. Consider a walk $(X_{j_s},Y_k,X_k,Y_{j_{s+1}},T)$. It reads $c-\Delta$. If we insert $p_0-1$ loops $(Y_k,X_k)$ that were left over, it reads $p_0(c+1)-1-\Delta=0$. So we get new discs, for $s=0,\dots,4h-1$. For $s=4h$ there is no successor, and we go back to $j_0$. The walk
$$(X_{j_{4h}},Y_k,X_k,Y_{j_0},T)\qquad\text{reads}\qquad R_0=c+4h\Delta .$$
This is the loop that is left over now.

{\em The numbers $p_1,p_2,\dots$} Suppose that after some steps the loop $(X_i,Y_k,X_k,Y_{j_0},T)$ is left over, and that it reads $R$. Take a new place $i'$ and a new integer $p$, and let
\begin{equation}\label{equation:levelstep}
u_{i'}=u_i+c+p\,R .
\end{equation}
Then the walk $(X_i,Y_k,X_k,Y_{i'},T)$ reads $c+u_i-u_{i'}=-pR$. So together with $p$ copies of the old loop it is a disc. Again the way back is missing: the loop $(X_{i'},Y_k,X_k,Y_{j_0},T)$ is left over. It reads $c+u_{i'}-u_{j_0}=R+c+pR$. {\em So each step uses up the loop that the step before has left over, and leaves a new one, with a larger reading} (Figure~\ref{figure:handing}).

\begin{figure}[htpb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\tikzset{flow/.style={-{Stealth[length=2.1mm]},black!60,line width=.7pt},loopc/.style={line width=1.1pt,tealA},rd/.style={font=\scriptsize}}
\def\r{.86}
\def\stepdisc#1#2#3#4{
 \fill[tealA!10] (#1,0) circle (\r);
 \draw[line width=1.2pt,rustB,-{Stealth[length=1.9mm]}] (#1,0) +(214:\r) arc[start angle=214,end angle=324,radius=\r];
 \foreach \m in {0,...,4}{\pgfmathsetmacro{\s}{-32+50*\m}
  \draw[loopc,-{Stealth[length=1.6mm]}] (#1,0) +(\s:\r) arc[start angle=\s,end angle=\s+44,radius=\r];
  \fill (#1,0) +(\s-3:\r) circle (1.1pt);}
 \fill (#1,0) +(215:\r) circle (1.1pt);
 \node[rd,tealA!75!black] at (#1,1.12) {#2}; \node[rd,rustB!85!black] at (#1,-1.14) {#3}; \node[font=\small] at (#1,0) {#4};}
\def\loopdot#1#2{\draw[loopc,fill=white] (#1,0) circle (.24); \node[rd] at (#1,-.5) {#2};}
\loopdot{0}{$c+1$}
\draw[flow] (.38,0) -- node[above,rd,black] {$p_0\times$} (1.32,0);
\stepdisc{2.35}{$c+1$ each}{$-p_0(c+1)$}{step $0$}
\draw[flow] (3.35,0) -- (3.92,0);
\loopdot{4.3}{$R_0$}
\draw[flow] (4.68,0) -- node[above,rd,black] {$p_1\times$} (5.62,0);
\stepdisc{6.65}{$R_0$ each}{$-p_1R_0$}{step $1$}
\draw[flow] (7.65,0) -- (8.22,0);
\loopdot{8.6}{$R_1$}
\draw[flow] (8.98,0) -- node[above,rd,black] {$p_2\times$} (9.92,0);
\stepdisc{10.95}{$R_1$ each}{$-p_2R_1$}{step $2$}
\draw[flow] (11.95,0) -- (12.52,0);
\loopdot{12.9}{$R_2$}
\node at (13.55,0) {$\cdots$};
\end{tikzpicture}
\caption{How the steps follow each other. Small circles are loops that are left over, with their readings. In step $a$, copies of the last loop are inserted into a new walk (bottom arc), and the result is a disc. A new loop is left over. (For step $0$ the bottom arc is the walk $(X_{j_s},Y_{j_{s+1}},T)$, which reads $-\Delta-1=-p_0(c+1)$. Drawn with $p_0=p_1=p_2=5$.)}
\label{figure:handing}
\end{figure}

{\em The places.} It matters where the special places are. Here they are, first the $4h+1$ {\em primary} places, then the {\em later} ones.
\begin{equation}\label{equation:levelplaces}
\underbrace{2h+1,\,2h,\dots,1,\ \ 6h-1,\,6h-2,\dots,4h}_{j_0,\,\dots,\,j_{4h}},\qquad
\underbrace{2h+2,\,2h+4,\dots,4h-2}_{j_{4h+1},\,\dots,\,j_{5h-1}} .
\end{equation}
So $j_{4h+a}=2h+2a$ for $1\le a\le h-1$. For $0\le l\le h-1$ let $W_l$ be the word \eqref{equation:levelword} in which the steps up to $p_l$ have been made. That is,
\begin{equation}\label{equation:levelR}
\begin{array}{l}
u_{j_s}=U+s\Delta\ \ (0\le s\le4h),\qquad u_{j_{4h+a}}=U+R_a-c\ \ (1\le a\le l),\\[3pt]
R_0=c+4h\Delta,\qquad R_a=c+(p_a+1)R_{a-1}\ \ (1\le a\le l),
\end{array}
\end{equation}
and $U$ and all other $u_i$ are independent variables. Lemma~\ref{lemma:bcut} can be used for such a word too, as we saw after its proof. At the end, in \S~\ref{subsection:exactlevels}, we replace $U$ and the other variables by integers.

{\em Example.} For $h=2$ we have $k=16$, and the words have $34$ letters $b^{\pm1}$. The places are
$$5,4,3,2,1,\ 11,10,9,8;\qquad 6 .$$
Take $c=10$, $p_0=101$ and $p_1=42$. Then $\Delta=1110$, so $u_5=U$, $u_4=U+1110$, \dots, $u_8=U+8880$. The loop left over reads $R_0=8890$, and $u_6=U+R_1-10$ with $R_1=10+43\cdot8890=382280$.

\begin{proposition}\label{proposition:stages}
Let $h\ge2$, $k=8h$ and $0\le l\le h-1$, and let $c,p_0,\dots,p_l$ be integers with
\begin{equation}\label{equation:levelsizes}
c\ge5h,\qquad p_0\ge1+\tfrac{c^2}h,\quad p_0\equiv1\bmod c,\qquad p_a\ge42\quad(1\le a\le l).
\end{equation}
Put
\begin{equation}\label{equation:levellambda}
\eta_l=\sum_{a=1}^l\frac1{(p_1+1)\cdots(p_a+1)},\qquad
\lambda_l=\frac{2c(1+\eta_l)-k}{c(k+c)(4h+1+\eta_l)+4hk(c+1)(p_0-1)}
\end{equation}
and
\begin{equation}\label{equation:levelvalue}
s_l=1-\frac1{k(c+1)}-\frac{c(k-1)}{2k(c+1)}\,\lambda_l .
\end{equation}
Then $\scl(W_l)=s_l$. Moreover, $s_l$ is the scl of an element of $[F_2,F_2]$ with $2k+2$ letters $b^{\pm1}$.
\end{proposition}
In the example $s_0=\frac{28465}{28628}$ and $s_1=\frac{136005}{136784}$. The first step below $V_c=\frac{175}{176}$ is small, about $1.2\cdot10^{-5}$, and the next one is about nine times smaller. The proof of the proposition takes the next four subsections. Its last sentence is proved in \S~\ref{subsection:exactlevels}.

{\em The proposition implies Theorem~\ref{theorem:levels}.} The number $\lambda_l$ is an increasing function of $\eta_l$, since
\begin{equation}\label{equation:levelderivative}
2c\cdot\big(c(k+c)(4h+1)+4hk(c+1)(p_0-1)\big)>(2c-k)\cdot c(k+c).
\end{equation}
It is positive, because $2c>k$. If $p_l\to\infty$ and the other numbers are fixed, then $\eta_l$ decreases to $\eta_{l-1}$; and if $p_0\to\infty$ through numbers congruent to $1$ modulo $c$, then $\lambda_0\to0$. So
\begin{equation}\label{equation:levelchain}
s_l<s_{l-1},\quad\lim_{p_l\to\infty}s_l=s_{l-1}\quad(1\le l\le h-1),\qquad s_0<V_c,\quad\lim_{p_0\to\infty}s_0=V_c .
\end{equation}

The numbers $s_{h-1}$ are values. Fix $c,p_0,\dots,p_{h-2}$ and let $p_{h-1}\to\infty$: by \eqref{equation:levelchain} $s_{h-2}$ is a limit of order $1$. In the same way $s_{h-3}$ is a limit of order $2$, and so on. So $s_0$ is a limit of order $h-1$, and $V_c$ is a limit of order $h$. Finally $V_c$ increases to $1$ for $c\to\infty$. So $1$ is a limit of order $h+1$, for every $h\ge2$.\qed

\medskip
This also proves what we said in \S~\ref{subsection:levelwords} about the values before the first step: if only $c$ is an integer, and if all exponents are independent. Let $c\ge5h$. By the first four rows of the table in \S~\ref{subsection:levelsurfaces} (with $m_i=0$, $n=k(c+1)$ and $Z=1$), together with $(k-1)c$ loops $(Y_k,X_k)$ and $n-c-1$ loops $(L)$, $V_c$ is an upper bound as soon as $c$ is an integer. It is also a lower bound, because the values $s_0$ belong to images of this word and tend to $V_c$. For $c\to\infty$ we get the value $1$ if all exponents are independent.

\subsection{The surfaces}\label{subsection:levelsurfaces}
We write $e_0=1$ and $e_a=\frac1{(p_1+1)\cdots(p_a+1)}$, so that $e_{a-1}=(p_a+1)\,e_a$ and $\eta_l=e_1+\cdots+e_l$. Let
$$Z=\frac{c\,(4h+1+\eta_l)+4h(p_0-1)}{(k-1)\,c},\qquad n=(k+c)Z+4h(p_0-1).$$
We have $Z\ge1$, because $4h(p_0-1)\ge4c^2\ge(k-1)c$. As before, the numbers of copies in the table are rational, and have to be multiplied by a common denominator; an exponent means that a slot, or a block of slots, is repeated.
$$\renewcommand{\arraystretch}{1.3}
\begin{array}{c@{\quad}l@{\quad}l}
\text{copies}&\text{discs}&\\ \hline
n-Z&(X_i,Y_i)&\text{for each place }i\\
Z&([L]^{c+1},[Y_k,X_k]^c)&\\
Z&(X_k,Y_k,[T]^{c+1})&\\
Z-m_i&(X_i,Y_k,X_k,Y_i,[T]^{c+1})&\text{for each place }i\\
1&(X_{j_s},[Y_k,X_k]^{p_0},Y_{j_{s+1}},T)&\text{for }0\le s\le4h-1\\
e_a&(X_i,Y_k,X_k,Y_{i'},T,\,[X_i,Y_k,X_k,Y_{j_0},T]^{p_a})&\text{for }1\le a\le l\\[3pt]
\text{copies}&\text{other walks}&\\ \hline
e_l&(X_{j_{4h+l}},Y_k,X_k,Y_{j_0},T)&\\
n-(c+1)Z&(L)&
\end{array}$$
In the last row of discs $i=j_{4h+a-1}$ and $i'=j_{4h+a}$. In the fourth row $m_i=1$ if $i$ is a primary place, $m_i=e_a$ for $i=j_{4h+a}$ with $1\le a\le l$, and $m_i=0$ for all other $i$. By \S~\ref{subsection:levelwords} the discs read zero.

{\em Every arrow occurs as often as its mate.} For $1\le i\le k$ we find
$$\begin{array}{ll}
Y_i\to X_i\ \text{ and }\ X_{i-1}\to Y_{i-1}:&n-Z\text{ times each,}\\
Y_i\to T\ \text{ and }\ X_k\to Y_{i-1};\quad T\to X_i\ \text{ and }\ X_{i-1}\to Y_k:&Z\text{ times each,}\\
T\to T\ \text{ and }\ X_k\to Y_k:&n-kZ\text{ times each,}
\end{array}$$
and no other arrows. For instance, $T\to T$ occurs $c$ times in each of the $Z$ discs in the third row and in each disc in the fourth row. There are $\sum_i(Z-m_i)=(k-1)Z-(4h+1)-\eta_l$ of the latter. So it occurs $ckZ-c(4h+1+\eta_l)$ times. The arrow $X_k\to Y_k$ occurs $(c-1)Z+Z+4h(p_0-1)$ times. By the choice of $Z$ and $n$ both numbers are equal to $n-kZ$. The arrow $Y_k\to X_k$ occurs $cZ+(k-1)Z+4h(p_0-1)=n-Z$ times. In the other counts the steps only exchange partners: the $m_i$ discs that are missing in the fourth row are made up for by the last two rows and the loop that is left over. For instance $Y_{j_0}\to T$ occurs $(Z-1)+\sum_ap_ae_a+e_l=Z$ times, since $p_ae_a=e_{a-1}-e_a$. It follows that every slot occurs $n$ times. So this is a configuration of degree $n$.

{\em The number of discs} is $(k-1)(n-Z)+2Z+(k-1)Z-(4h+1)-\eta_l+4h+\eta_l=(k-1)n+2Z-1$. So by Lemma~\ref{lemma:bcut}(b)
\begin{equation}\label{equation:levelupper}
\scl(W_l)\ \le\ \frac{k+1}2-\frac12\Big(k-1+\frac{2Z-1}n\Big)=1-\frac{2Z-1}{2n} .
\end{equation}

{\em The number on the right is $s_l$.} We define two numbers $\lambda$ and $t$ by
\begin{equation}\label{equation:levellt}
(k+c)\lambda+k(c+1)\,t=2,\qquad c(4h+1+\eta_l)\,t-4h(p_0-1)\lambda=1 .
\end{equation}
Solving for $\lambda$ we get $\lambda=\lambda_l$ as in \eqref{equation:levellambda}. We have $n=(k+c)Z+4h(p_0-1)$, and also $n=k(c+1)Z-c(4h+1+\eta_l)$. Take $\lambda$ times the first expression plus $t$ times the second one. By \eqref{equation:levellt} the result is $(\lambda+t)\,n=2Z-1$. And by the first equation in \eqref{equation:levellt},
$$\lambda+t=\frac2{k(c+1)}+\frac{c(k-1)}{k(c+1)}\lambda .$$
So the right side of \eqref{equation:levelupper} is $1-\frac{\lambda+t}2=s_l$. This proves the upper bounds in Proposition~\ref{proposition:stages}.

\subsection{What the costs must satisfy}\label{subsection:levelprices}
We use three words. A {\em cost} belongs to an arrow. A {\em price} is what a walk pays in total for a visit to a slot, or for a loop. A {\em charge} is an amount that we set apart for a visit or for an arrow in a proof. (In this section $\delta$ is a number, not the function of Lemma~\ref{lemma:bcut}.)

By Lemma~\ref{lemma:bcut} we have to show that no configuration for $W_l$ has more than $k-1+\lambda+t$ discs per degree. We look for costs of the arrows with three properties: all arrows together cost at most $(k-1+\lambda+t)\,n$ in degree $n$, every disc pays at least $1$, and no other closed walk pays a negative amount.

{\em What the prices must be.} If there are such costs, then each disc in the table above pays exactly $1$, and the walks left over pay nothing. This tells us almost everything. Think of $t$ as the price of a visit to $T$, and of $\lambda$ as the price of a visit to the pair $X_k,Y_k$. Put
$$\theta=\lambda+(c+1)t,\qquad A=1-\theta,\qquad\delta=A+\lambda+t=1-ct,\qquad\mu=c\lambda .$$
The disc $(X_k,Y_k,[T]^{c+1})$ visits the pair once, and $c+1$ times the slot $T$. So it pays $\theta$ for the visits, and must pay $A$ more. This will be the price for going from $T$ to the pair $X_k,Y_k$ and back. The first equation in \eqref{equation:levellt} says $k\theta+\mu=2$. A loop $(X_i,Y_k,X_k,Y_{i'},T)$ pays $\delta$. Let $\pi_a$ be the price of the loop that is left over after step $a$. These loops come from different places, so we also need a charge for the places: a number $q_i$ is added for each visit to $X_i$ and subtracted for each visit to $Y_i$. (The later places that are not used in $W_l$ get no such charge. They are treated like the places that are not in the list \eqref{equation:levelplaces}.) The step discs pay $1$ if
\begin{equation}\label{equation:levelpi}
\pi_l=0,\qquad(p_a+1)\,\pi_{a-1}=\pi_a+ct\quad(1\le a\le l)
\end{equation}
and
\begin{equation}\label{equation:levelq}
q_{j_s}=-s\,g\ \ (0\le s\le4h),\qquad q_{j_{4h+a}}=\pi_a-\delta\ \ (1\le a\le l),\qquad g=\frac{\delta-\pi_0}{4h},
\end{equation}
with $q_i=0$ for all other $i$. In fact, the $p_a+1$ loops in a step disc pay $p_a\pi_{a-1}+\delta+(\pi_{a-1}-\delta)-(\pi_a-\delta)=1$. By \eqref{equation:levelpi} we have $\pi_0=ct\,\eta_l$, and then the second equation in \eqref{equation:levellt} becomes
\begin{equation}\label{equation:levelg}
g=ct-(p_0-1)\lambda,\qquad\text{hence}\qquad p_0\lambda+t+g=\theta .
\end{equation}
So the disc $(X_{j_s},[Y_k,X_k]^{p_0},Y_{j_{s+1}},T)$ pays $A+p_0\lambda+t+g=1$.

{\em How large are these numbers?} All of $\lambda,\mu,t,\pi_a$ are small. We shall need the following consequences of \eqref{equation:levelsizes}.
\begin{lemma}\label{lemma:levelsizes}
\begin{enumerate}
\item $0<\lambda\le\mu\le t\le\frac1{3k}$, and $0\le\pi_a\le\frac1{21k}$ for $0\le a\le l$. So $\delta>\frac78$.
\item $(c+1)\,g\ge1$; $\ (c+1)\,\pi_0\le\lambda R_0$; $\ 4h\,t\Delta\ge4h+1$; $\ tR_0\ge1$.
\end{enumerate}
\end{lemma}
\begin{proof}
The numerator of $\lambda$ is $2c(1+\eta_l)-k$. Since $k\le\frac85c$ and $\eta_l\le\frac1{42}$, it is between $\frac25c$ and $4c$. The denominator is at least $4hk(c+1)(p_0-1)\ge4kc^2(c+1)$. So $\lambda\le\frac1{kc(c+1)}$ and $\mu\le\frac1{k(c+1)}$. By \eqref{equation:levellt} $k(c+1)t=2-(k+c)\lambda$, and $(k+c)\lambda\le\frac1{c+1}\big(\frac1c+\frac1k\big)\le\frac1{50}$. So
$$\frac{1.98}{k(c+1)}\le t\le\frac2{k(c+1)} .$$
As $c\ge10$, we get $\mu\le t\le\frac1{3k}$. Next, $ct<\frac2k$. By \eqref{equation:levelpi}, going down from $\pi_l=0$, we get $0\le\pi_a\le\frac{ct}{42}<\frac1{21k}$. And $\delta=1-ct>1-\frac2k\ge\frac78$.

For (2), $(c+1)g\ge\frac{5h+1}{4h}\big(\frac78-\frac1{336}\big)>1$. We have $\Delta=p_0(c+1)-1\ge\frac{c^2}h(c+1)$. So $t\Delta\ge\frac{1.98\,c^2}{8h^2}\ge6$, which gives the last two inequalities, since $R_0>4h\Delta$. It remains to compare $(c+1)\pi_0$ with $\lambda R_0$. The first number is at most $\frac{c+1}{21k}\le\frac{11c}{1680h}$. For the second one we have
$$R_0>4hp_0c,\qquad\lambda\ \ge\ \frac{\frac25c}{13hc^2+32h^2(c+1)(p_0-1)}\ \ge\ \frac1{100\,h^2p_0},$$
because $4h+1+\eta_l\le5h$, $k+c\le\frac{13}5c$, $13hc^2\le2h^2(c+1)p_0$ and $\frac c{c+1}\ge\frac{10}{11}$. So $\lambda R_0\ge\frac c{25h}$, which is larger.
\end{proof}

{\em Notation for walks.} For a closed walk let $n_T$ be the number of visits to $T$, and $K$ half the number of visits to $X_k$ and $Y_k$. For each place $i$ let $z_i$ be the number of visits to $X_i$ minus the number of visits to $Y_i$. We write $q\cdot z=\sum_iq_iz_i$. The primary place $j_s$ has the {\em rank} $\nu_{j_s}=\frac s{4h}$, between $0$ and $1$. Put
$$b_0=\sum_{s=0}^{4h}\frac s{4h}\,z_{j_s},\qquad b_a=z_{j_{4h+a}}\quad(1\le a\le l).$$

{\em Discs.} When does a closed walk read zero? The independent variables must cancel. So $z_i=0$ if $u_i$ is independent; and the sum of all $z_i$ is $0$, because of the variable $U$. A walk visits the slots $X_1,\dots,X_k$ as often as $Y_1,\dots,Y_k$, since it alternates. So it visits $X_k$ as often as $Y_k$, namely $K$ times, and $K$ is an integer. What remains of the reading are the integers. If $n_L$ is the number of visits to $L$, we get
\begin{equation}\label{equation:levelreading}
c\,n_L+n_T=(c+1)K+\sum_{a=0}^l(R_a-c)\,b_a,\qquad q\cdot z=\sum_{a=0}^l(\pi_a-\delta)\,b_a .
\end{equation}
All the numbers $(R_0-c)b_0=\Delta\sum_ssz_{j_s}$ and $R_a-c=(p_a+1)R_{a-1}$ are divisible by $c$, because $\Delta\equiv p_0-1\equiv0$. So $K\equiv n_T\bmod c$. This is the only place where $p_0\equiv1\bmod c$ is used.

{\em The conditions.} Let $p$ be the total cost of the arrows of a closed walk. We want costs with the following properties.
\begin{enumerate}
\item[(C1)] In every configuration of degree $n$ all the arrows together cost $(k-1+\lambda+t)\,n$.
\item[(C2)] For every closed walk, the number $p+q\cdot z+\frac\delta2\sum z_i$ is at least $\lambda(K-n_T)+(1-\mu)E$, and at least $(\lambda-\mu)(K-n_T)+E$. Here $E$ is the number of times that the walk leaves $L$ for another slot, and the sum is over the places $i=j_0,\dots,j_{4h+l}$. (From now on we call only these places {\em special}.)
\item[(C3)] For a closed walk that does not visit $L$ we have $p\ge\lambda K+t\,n_T$; and $p\ge A+\lambda K+t\,n_T$ if it visits $T$ and one of $X_k,Y_k$.
\item[(C4)] Let $0\le(c+1)\rho\le\lambda$, let $\upsilon$ be $1$ or $\frac34$, and let each of $\chi_1,\dots,\chi_l$ be $0$ or $1$. Then every disc that does not visit $L$ satisfies
$$p\ \ge\ \rho\,\big((c+1)K-n_T\big)+(\delta-c\rho)\Big(\upsilon\,b_0+\sum_{a\ge1}\chi_a\,b_a\Big).$$
\item[(C5)] If a disc visits only slots $X_i,Y_i$ with $1\le i<k$, and all $b_a$ are $0$, then $p\ge1$.
\end{enumerate}
In (C4) one can choose which of the places are charged. We shall choose according to the signs of the $b_a$.

\begin{lemma}\label{lemma:levelcriterion}
If there are costs with these properties, then $\scl(W_l)=s_l$.
\end{lemma}
\begin{proof}
Since the numbers $\lambda>0$ and $\lambda-\mu<0$ have different signs, some convex combination of the two bounds in (C2) does not contain $K-n_T$. So $p+q\cdot z+\frac\delta2\sum z_i\ge0$ for every closed walk. In a configuration every slot occurs $n$ times, and the sum of each $z_i$ over all its walks is $0$. So the additional terms do not change the total cost. On a disc the last sum vanishes. So it is enough to show that {\em every disc satisfies $p+q\cdot z\ge1$}. Then there are at most $(k-1+\lambda+t)\,n$ discs, and Lemma~\ref{lemma:bcut} gives $\scl(W_l)\ge\frac{k+1}2-\frac{k-1+\lambda+t}2=s_l$.

{\em Discs that visit $L$.} They also visit other slots, so $E\ge1$. We know that $K-n_T$ is divisible by $c$. If it is positive, the first bound in (C2) is at least $\lambda c+(1-\mu)=1$. If it is not, the second one is at least $E\ge1$.

From now on the disc does not visit $L$. {\em We assume that $p+q\cdot z<1$, and derive a contradiction.}

{\em The $b_a$ are not very negative.} Use (C4) with $\rho=0$. Take $\chi_a=1$ if $b_a>0$, and $\chi_a=0$ if not; take $\upsilon=1$ if $b_0\ge0$, and $\upsilon=\frac34$ if not. With \eqref{equation:levelreading} we get
$$p+q\cdot z\ \ge\ \sum_{b_a>0}\pi_a\,b_a\ +\sum_{a\ge1,\,b_a<0}(\delta-\pi_a)\,|b_a|\ +\ \big(\tfrac\delta4-\pi_0\big)|b_0|\,[b_0<0] .$$
(The bracket is $1$ if $b_0<0$ and $0$ if not.) Since $\delta-\pi_a>\frac12$ and $\frac\delta4-\pi_0>\frac15$, at most one of the $b_a$ with $a\ge1$ is negative, it is $-1$, and $b_0>-5$.

{\em Visits to $T$ are not for free.} By (C3) and \eqref{equation:levelreading}, with $n_L=0$,
$$p+q\cdot z\ \ge\ t\,n_T+q\cdot z\ \ge\ \sum_a\big(t(R_a-c)-(\delta-\pi_a)\big)\,b_a .$$
(We have dropped the terms $\lambda K$ and $t(c+1)K$, which are not negative.)
By Lemma~\ref{lemma:levelsizes} $t(R_a-c)\ge4h+1$ for all $a$, so all the coefficients are positive. Let $j\ge1$ be the largest index with $b_j\ne0$, if there is one, and suppose first that $b_j>0$. The term with $j$ is at least $t(p_j+1)R_{j-1}-1$. The negative terms are at least $-tR_{j-1}$ (if $b_a=-1$ for some $a<j$) and $-5tR_{j-1}$ (if $b_0<0$). So the sum is at least $(p_j-5)\,tR_{j-1}-1\ge37-1$, a contradiction. If $b_a=0$ for all $a\ge1$ and $b_0>0$, then $b_0\ge\frac1{4h}$, and the sum is at least $\frac{4h\,t\Delta-1}{4h}\ge1$, again a contradiction. So there are two cases left.

{\em Case 1: $b_a=-1$ for one $a\ge1$, and all $b_j$ with $j>a$ are $0$; for $1\le j<a$ we have $b_j\ge0$.} Take $\rho=\pi_{a-1}/R_{a-1}$. By \eqref{equation:levelpi} and \eqref{equation:levelR} $\pi_{j}\le(p_j+1)\pi_{j-1}$ and $R_{j}\ge(p_j+1)R_{j-1}$, so the numbers $\pi_j/R_j$ do not increase with $j$. Hence $(c+1)\rho\le(c+1)\pi_0/R_0\le\lambda$. Take (C4) with this $\rho$, with $\chi_j$ and $\upsilon$ chosen as before. By \eqref{equation:levelreading} $(c+1)K-n_T=-\sum_j(R_j-c)b_j$. So
$$p+q\cdot z\ \ge\ -\rho\sum_j(R_j-c)\,b_j+(\delta-c\rho)\Big(\upsilon b_0+\sum_{1\le j<a}b_j\Big)+\sum_j(\pi_j-\delta)\,b_j .$$
The terms with $b_a=-1$ add up to $\rho(R_a-c)+\delta-\pi_a=(p_a+1)\pi_{a-1}-\pi_a+\delta=ct+\delta=1$. For $1\le j<a$ the terms with $b_j$ add up to $(\pi_j-\rho R_j)\,b_j\ge0$. The same is true for $j=0$ if $b_0\ge0$. If $b_0<0$, then $\upsilon=\frac34$ and we get $\big(\rho(R_0-\frac c4)+\frac\delta4-\pi_0\big)|b_0|\ge0$. So $p+q\cdot z\ge1$.

{\em Case 2: $b_a=0$ for all $a\ge1$, and $b_0\le0$.} Put $b_0=-\frac v{4h}$. Then $v\ge0$ is an integer, $q\cdot z=gv$, and $n_T=(c+1)K-\Delta v=(c+1)(K-p_0v)+v$.

If $v\ge c+1$, then $gv\ge1$, and $p\ge0$ by (C3). If $1\le v\le c$, then $K\ge p_0v$, because $n_T\ge0$. So $n_T\ge v$, and the disc visits $T$ and $X_k$. By (C3) and \eqref{equation:levelg}, $p+q\cdot z\ge A+\lambda p_0v+tv+gv=A+\theta v\ge1$.

Finally let $v=0$. Then all $b_a$ are $0$, and $n_T=(c+1)K$. If $K\ge1$, then (C3) gives $p\ge A+\theta K\ge1$. If $K=0$, the disc visits neither $T$ nor $X_k,Y_k$, and $p\ge1$ by (C5).
\end{proof}

\subsection{The costs}\label{subsection:levelcosts}
It remains to find costs with the properties (C1)--(C5). For $0\le i\le k$ let
$$B_i=\frac{i\theta+\mu-\lambda}2,\qquad\text{so}\quad B_0=\frac{\mu-\lambda}2,\quad B_k=1-\frac\lambda2,\qquad\text{and let}\quad\sigma=\frac12-B_0 .$$
Roughly $B_i$ is $\frac ik$. For any two different numbers $i,j$ between $1$ and $k$ let $C_{ij}$ be a number that we choose later. The costs of an arrow and its mate \eqref{equation:levelbands} are
\begin{equation}\label{equation:levelcosts}
\renewcommand{\arraystretch}{1.25}
\begin{array}{l|c|c}
&Y_i\to X_j&X_{j-1}\to Y_{i-1}\\ \hline
i\ne j,\text{ both at most }k&A+C_{ij}&-C_{ij}\\
i=j\le k&2-2B_i&2B_{i-1}-1\\
\text{one of }i,j\text{ is }k+1&\frac\delta2&0\\
i=j=k+1&t&\lambda
\end{array}
\end{equation}
with two corrections: in the first column we subtract $\frac\lambda2$ if $i=k$, and again if $j=k$; in the second column we add $\sigma$ if $i=1$, and again if $j=1$. For instance the arrow $L\to L$ costs $2B_0-1+2\sigma=0$, and $Y_k\to X_k$ costs $2-2B_k-\lambda=0$. Some costs are negative; this does no harm.

{\em The total cost.} In all cases the cost of an arrow and its mate together is $\frac12(V_i+V_j)$, where
$$V_1=A+2\sigma,\qquad V_i=A\ \ (1<i<k),\qquad V_k=A-\lambda,\qquad V_{k+1}=\lambda+t .$$
(If $i=j$, note that $B_i-B_{i-1}=\frac\theta2$ and $1-\theta=A$. If one of them is $k+1$, note that $\delta=A+\lambda+t$.) In a configuration of degree $n$ each slot is the beginning of $n$ arrows, and the end of $n$ arrows. So all arrows together cost $n\sum V_i$, and
$$\sum_iV_i=kA+(1-\mu+\lambda)-\lambda+\lambda+t=k-k\theta+1-\mu+\lambda+t=k-1+\lambda+t,$$
since $k\theta=2-\mu$. This is (C1), for any choice of the $C_{ij}$.

{\em How to prove a lower bound for all closed walks.} Give each slot a number, its {\em height}. Suppose that each arrow costs at least a certain charge plus the difference of the heights of its end and its beginning. Then the cost of a closed walk is at least the sum of the charges, because the differences add up to $0$. We use this with several choices of heights and charges. Each choice gives, for each pair $i\ne j$, a lower bound for $C_{ij}$, from the arrow $Y_i\to X_j$, and an upper bound, from the mate $X_{j-1}\to Y_{i-1}$. At the end we have to see that no lower bound exceeds an upper bound.

{\em Budgets.} The properties (C2) and (C4) are of the same kind. Let $\alpha\le\lambda$ and $\beta\le t$, and put $M=\delta-\alpha-\beta$. For each place $i$ let a number $\xi_i$ between $0$ and $M$ be given, the {\em budget} of the place. We divide $\xi_i$ and $M-\xi_i$ into two nonnegative parts,
$$\xi_i=\ell_i+Q_i,\qquad M-\xi_i=r_i+P_i,\qquad\text{and we put}\quad P_0=Q_0=0,\quad\ell_k=r_k=\tfrac12(\delta-\lambda-\beta).$$
The last number is at least $\frac A2$, since $\beta\le t$. So it is positive.

\begin{lemma}\label{lemma:budget}
Suppose that $1-2B_i\le\alpha+P_i+Q_i\le2-2B_i$ for all places $i$, and that
\begin{equation}\label{equation:budget}
\lambda+t-\beta-\ell_i-r_j\ \le\ C_{ij}\ \le\ \alpha+Q_{i-1}+P_{j-1}
\end{equation}
for all $i\ne j$ between $1$ and $k$; if $i=1$ or $j=1$, the upper bound is not required. Then
\begin{equation}\label{equation:budgetresult}
p\ \ge\ \alpha K+\beta\,n_T+\sum_{1\le i<k}\Big(\xi_i-\frac M2\Big)z_i
\end{equation}
for every closed walk that does not visit $L$. If the upper bound holds for $i=1$ and for $j=1$ too, then $p$ is at least the right side of \eqref{equation:budgetresult} plus $(1-\mu+\lambda-\alpha)E$, for all closed walks.
\end{lemma}
\begin{proof}
Charge $\frac\alpha2$ for each end at $X_k$ or $Y_k$ of an arrow from an $X$ to a $Y$, and $\frac\beta2$ for each end at $T$ of an arrow from a $Y$ to an $X$. (Here $L$ counts as $X_0$ or $Y_0$, and $T$ as $X_{k+1}$ or $Y_{k+1}$.) Charge $\xi_i-\frac M2$ for an arrow $Y_j\to X_i$, and $-(\xi_i-\frac M2)$ for an arrow $Y_i\to X_j$, for each place $i$. Finally charge $\sigma-\frac\alpha2$ for each arrow that leaves $L$ for another slot, or comes to $L$ from another slot. On a closed walk these charges add up to the bound in the lemma. The heights are $0$ at $L,T,X_k,Y_k$, and
$$\frac\alpha2+P_i\ \text{ at }X_i,\qquad-\frac\alpha2-Q_i\ \text{ at }Y_i\qquad(1\le i<k).$$
Subtract the charge and the difference of the heights from the cost. There are sixteen kinds of arrows. The following must not be negative.
$$\renewcommand{\arraystretch}{1.15}
\begin{array}{ll@{\qquad}ll}
X_i\to Y_k:&P_i&X_k\to Y_i:&Q_i\\
Y_i\to T:&\ell_i&T\to X_i:&r_i\\
Y_i\to X_i:&2-2B_i-(\alpha+P_i+Q_i)&X_i\to Y_i:&\alpha+P_i+Q_i-(1-2B_i)\\
Y_i\to X_j:&C_{ij}-(\lambda+t-\beta-\ell_i-r_j)&X_{j-1}\to Y_{i-1}:&\alpha+Q_{i-1}+P_{j-1}-C_{ij}\\
X_k\to Y_k:&\lambda-\alpha&T\to T:&t-\beta\\
Y_k\to T:&\ell_k&T\to X_k:&r_k
\end{array}$$
For the arrows $Y_k\to X_k$, $L\to L$, $L\to Y_k$ and $X_k\to L$ the result is $0$. In the fourth row $i\ne j$, and $i$ or $j$ may be $k$; in the first three rows $i$ is a place. All of this follows by substitution. For instance the arrow $Y_i\to X_j$ with $i,j<k$ gives
$$A+C_{ij}-(\xi_j-\xi_i)-(\alpha+P_j+Q_i)=A+C_{ij}-\alpha-M+\ell_i+r_j ,$$
and $\alpha+M-A=\delta-\beta-A=\lambda+t-\beta$.
\end{proof}

{\em The property} (C2). Take $(\alpha,\beta)=(\lambda,-\lambda)$, and a second time $(\alpha,\beta)=(\lambda-\mu,\mu-\lambda)$. In both cases $M=\delta$. The budgets are
\begin{equation}\label{equation:budgetL}
\xi_i=(\delta-\pi_0)\,\nu_i\ \text{ on primary places},\ \ \,\xi_{j_{4h+a}}=\delta-\pi_a\ (1\le a\le l),\ \ \,\xi_i=\tfrac M2\,\text{ otherwise.}
\end{equation}
By \eqref{equation:levelq} this means $\xi_i-\frac M2=-q_i-\frac\delta2$ on the special places, and $0$ on the others. Also $1-\mu+\lambda-\alpha$ is $1-\mu$ in the first case and $1$ in the second. So \eqref{equation:budgetresult} is (C2). We call these the two {\em $L$-rules}. They need \eqref{equation:budget} also for $i=1$ and $j=1$.

{\em The property} (C4). Take $(\alpha,\beta)=((c+1)\rho,-\rho)$. Then $M=\delta-c\rho$. The budgets are
\begin{equation}\label{equation:budgetT}
\xi_i=\upsilon M\,\nu_i\ \text{ on primary places},\quad\xi_{j_{4h+a}}=\chi_aM\ \,(1\le a\le l),\quad\xi_i=\tfrac M2\ \text{ otherwise.}
\end{equation}
On a disc $\sum z_i=0$, and $z_i=0$ at the places that are not special. So \eqref{equation:budgetresult} is (C4). We call these the {\em $T$-rules}.

\begin{lemma}\label{lemma:passage}
Let $f_1,\dots,f_k$ be numbers with $f_k=\lambda$, and with $\lambda\le f_i\le A+\lambda$ and $1-2B_i\le f_i\le2-2B_i$ for all places $i$. Suppose that
\begin{equation}\label{equation:passage}
\max(f_i,f_j)-A\ \le\ C_{ij}\ \le\ \min(f_{i-1},f_{j-1})
\end{equation}
for $i\ne j$, where the upper bound is required only for $i,j\ge2$. Then {\rm (C3)} holds.
\end{lemma}
\begin{proof}
Charge $\frac\lambda2$ for each end at $X_k,Y_k$ of an arrow from an $X$ to a $Y$, and $\frac t2$ for each end at $T$ of an arrow from a $Y$ to an $X$. The first choice of heights is $0$ at $T$, $\frac A2$ at $X_k$ and $Y_k$, $\frac A2+\frac\lambda2$ at $X_i$, and $\frac A2+\frac\lambda2-f_i$ at $Y_i$. Again we subtract the charge and the difference of heights from the cost:
$$\renewcommand{\arraystretch}{1.15}
\begin{array}{ll@{\qquad}ll}
X_k\to Y_i:&f_i-\lambda&Y_i\to T:&A+\lambda-f_i\\
Y_i\to X_i:&2-2B_i-f_i&X_i\to Y_i:&f_i-(1-2B_i)\\
Y_i\to X_j:&C_{ij}-(f_i-A)&X_{j-1}\to Y_{i-1}:&f_{i-1}-C_{ij}\\
Y_k\to T:&A&\multicolumn{2}{l}{0\text{ for the other arrows.}}
\end{array}$$
So every closed walk without $L$ costs at least $\lambda K+t\,n_T$, and a part of a walk that leads from $T$ to $X_k$ or $Y_k$ costs at least its charge plus $\frac A2$. The second choice is $0$ at $T$, $-\frac A2$ at $X_k$ and $Y_k$, $-\frac A2-\frac\lambda2+f_i$ at $X_i$ and $-\frac A2-\frac\lambda2$ at $Y_i$. Here $X$ and $Y$ exchange their roles, and we get the bounds with $f_j$ and $f_{j-1}$. So a part of a walk that leads from $X_k$ or $Y_k$ to $T$ also costs at least its charge plus $\frac A2$. A closed walk that visits $T$ and one of $X_k,Y_k$ consists of a part of each kind. (The charges belong to the arrows, so nothing is counted twice.)
\end{proof}

\begin{lemma}\label{lemma:interior}
Let $x_1,\dots,x_{k-1}$ and $y_1,\dots,y_{k-1}$ be numbers with $x_i+y_i=0$ on the primary places. Suppose that for $i\ne j$
\begin{equation}\label{equation:interior}
\tfrac12-B_{i-1}-B_{j-1}+x_i-x_j\ \le\ C_{ij}\ \le\ 1-B_{i-1}-B_{j-1}+y_{j-1}-y_{i-1},
\end{equation}
where the lower bound is required only for $i,j<k$, and the upper bound only for $i,j\ge2$. Then {\rm (C5)} holds.
\end{lemma}
\begin{proof}
If the disc has only one arrow from a $Y$ to an $X$, it is $(X_i,Y_j)$ for some $i,j<k$. All $b_a$ are $0$, and $z_i=0$ if $i$ is not special. So $i=j$, because different primary places have different ranks. The disc $(X_i,Y_i)$ costs $(2-2B_i)+(2B_i-1)=1$.

If there are at least two such arrows, note that by \eqref{equation:interior} for all $i,j<k$, also for $i=j$,
$$\begin{array}{l}
Y_i\to X_j\ \text{ costs at least }\ \tfrac12+(\tfrac12-B_i+x_i)+(\tfrac12-B_j-x_j),\\[2pt]
X_i\to Y_j\ \text{ costs at least }\ (B_i-\tfrac12-y_i)+(B_j-\tfrac12+y_j).
\end{array}$$
Add up. A visit to $Y_i$ contributes $x_i+y_i$, and a visit to $X_i$ contributes $-(x_i+y_i)$. So the disc costs at least $2\cdot\frac12-\sum_i(x_i+y_i)z_i=1$, because $x_i+y_i=0$ on the primary places, and $z_i=0$ elsewhere.
\end{proof}

\subsection*{The formulas}
We now choose the numbers in the three lemmas. The $4h+1$ primary places have the ranks
$$\nu_i=\frac12-\frac{2(i-1)}k\ \ (1\le i\le2h+1),\qquad\nu_i=2-\frac{2i}k\ \ (4h\le i\le6h-1).$$
Let $\mathcal S=\{2h+2,\,2h+4,\,\dots,\,2h+2l\}\cup\{4h\}$. These are the $l$ later places that are used, and $4h$. We call them {\em sensitive}: here some rule leaves nothing for $P_i$ and $r_i$.
\begin{itemize}
\item Let $x_1=0$, and
$$x_{i+1}=(\delta-\pi_0)\,\nu_i+\tfrac{i\theta}2-\tfrac12\ \ (1\le i\le2h+1),\qquad x_{i+1}=\tfrac12-\tfrac{i\theta}2\ \ (i\in\mathcal S),$$
and let all other $x_i$ be $0$. (In the two formulas $x_{i+1}$ is chosen such that one of the two conditions (P1) below is an equality, up to very small terms.) Let $y_i=-x_i$ on the primary places, and $y_i=0$ otherwise; also $y_0=0$.
\item Let $f_1=1-2B_1$, $f_i=\max(1-2B_i+\mu,\,t+2\lambda)$ for $1<i<k$, and $f_k=\lambda$.
\item For the $L$-rules and the $T$-rules let
\begin{equation}\label{equation:levelJ}
J=t+\mu-\beta,\qquad b'_i=\tfrac{(i-1)\theta}2+\tfrac J2=B_{i-1}+\tfrac12(\lambda+t-\beta),
\end{equation}
and for $1\le i<k$
\begin{equation}\label{equation:levellr}
\begin{array}{l}
\ell_i=\max\big(0,\ b'_i-\tfrac12+y_{i-1}\big),\\[2pt]
r_i=\max\big(0,\ b'_i-\tfrac12-y_{i-1}\big)\ \text{ if }i\in\mathcal S,\qquad
r_i=\max\big(J,\ b'_i-\tfrac12-y_{i-1}\big)\ \text{ if }i\notin\mathcal S .
\end{array}
\end{equation}
\end{itemize}
In words: $J$ is a toll that has to be paid for each arrow $Y_i\to X_j$ with $i\ne j$. As a rule the place $j$ pays. A sensitive place may have nothing to give, and then the place $j-1$ pays; this is possible because no two sensitive places are neighbours.

\begin{proposition}\label{proposition:levelcosts}
With these choices, every lower bound for $C_{ij}$ in \eqref{equation:budget}, for the two $L$-rules and all $T$-rules, in \eqref{equation:passage} and in \eqref{equation:interior}, is at most every upper bound for $C_{ij}$ in these formulas. The other assumptions of the three lemmas hold too.
\end{proposition}
So we can take for $C_{ij}$ the largest lower bound. (For the $T$-rules the lower bound depends only on $\rho$, and continuously, so there is a largest one.) Then (C1)--(C5) hold, and by Lemma~\ref{lemma:levelcriterion} $\scl(W_l)=s_l$. This proves the first statement of Proposition~\ref{proposition:stages}. The second one follows in \S~\ref{subsection:exactlevels}.

{\em Example.} Let $h=2$, $k=16$ and $l=1$, and let all the small numbers $\lambda,\mu,t,\pi_a$ be $0$. (This is the limit for $c\to\infty$ and $p_1\to\infty$.) Then $\theta=\frac18$, $A=\delta=\frac78$ and $J=0$. The table gives everything in units of $\frac1{64}$, for the $L$-rules. The last two columns contain the numbers $\frac12-B_i\pm x_{i+1}$; we shall see that $Q_i$ and $P_i$ must not be less, for $i\le k-2$.
$$\small\renewcommand{\arraystretch}{1.05}
\begin{array}{r|l|rrrr|rrrr|rr}
i&\text{place}&B_i&x_{i+1}&y_i&f_i&\xi_i&\ell_i=r_i&Q_i&P_i&Q_i\ge&P_i\ge\\ \hline
1&\text{primary, rank }4/8&4&0&0&56&28&0&28&28&28&28\\
2&\text{primary, rank }3/8&8&-3&0&48&21&0&21&35&21&27\\
3&\text{primary, rank }2/8&12&-6&3&40&14&0&14&42&14&26\\
4&\text{primary, rank }1/8&16&-9&6&32&7&0&7&49&7&25\\
5&\text{primary, rank }0&20&-12&9&24&0&0&0&56&0&24\\
6&\text{later}&24&8&0&16&56&0&56&0&16&0\\
7&\text{free}&28&0&0&8&28&0&28&28&4&4\\
8&\text{primary, rank }1&32&0&0&0&56&0&56&0&0&0\\
9&\text{primary, rank }7/8&36&0&0&0&49&0&49&7&-4&-4\\
10&\text{primary, rank }6/8&40&0&0&0&42&4&38&10&-8&-8\\
11&\text{primary, rank }5/8&44&0&0&0&35&8&27&13&-12&-12\\
12&\text{free}&48&0&0&0&28&12&16&16&-16&-16\\
13&\text{free}&52&0&0&0&28&16&12&12&-20&-20\\
14&\text{free}&56&0&0&0&28&20&8&8&-24&-24\\
15&\text{free}&60&&0&0&28&24&4&4&&
\end{array}$$
In the first five rows the condition for $Q_i$ is an equality; this is how $x_{i+1}$ was found. In the rows $6$ and $8$ the condition for $P_i$ is an equality. The $T$-rules have the same budgets, or $\frac34$ of them on the primary places, except that the place $6$ can also have the budget $0$.

\subsection*{Proof of Proposition~\ref{proposition:levelcosts}}
{\em Sizes.} We use only the following. By Lemma~\ref{lemma:levelsizes} $\lambda,\mu,t$ are at most $\frac1{3k}$, and $\pi_a\le\frac1k$. Since $\theta=\frac{2-\mu}k$, we have $\frac{i}{k}-\frac\mu2\le\frac{i\theta}2\le\frac ik$ for $i\le k$. The number $\theta$ is between $\frac{3}{2k}$ and $\frac2k$. Further $\delta\geq A\ge\frac78$ and $\delta-\pi_0\ge\frac{13}{16}$. For all rules $M\ge A$, because $\alpha+\beta\le\lambda+t$. For all rules $\beta\ge-\lambda$ and $\lambda-\mu\le\alpha\le\lambda$, and therefore
\begin{equation}\label{equation:levelJbound}
0<J\le\lambda+\mu+t\le\frac1k<\theta .
\end{equation}

{\em The numbers $x_i$.} For $1\le i\le2h+1$ they form an arithmetic progression:
\begin{equation}\label{equation:levelx}
x_{i+1}=\frac{\lambda+t-\pi_0}2-\frac{(i-1)\gamma}k,\qquad\gamma=2(\delta-\pi_0)-1+\frac\mu2\in(0,1].
\end{equation}
In fact, $\gamma\le1$ because $\delta=1-ct$ and $\mu\le t$. For $i\in\mathcal S$ we have $\frac12\le i\theta\le1$, so $0\le x_{i+1}\le\frac14$. We need four estimates.
\begin{enumerate}
\item[(E1)] $|x_{i+1}|\le\frac{i\theta}2\le B_i$ for $1\le i\le k-2$. For $i\in\mathcal S$ this is clear. For $i\le2h+1$ we have $|x_{i+1}|\le\frac{i-1/2}k$ by \eqref{equation:levelx}, and $\frac{i\theta}2\ge\frac ik-\frac\mu2$.
\item[(E2)] $|x_i+y_{i-1}|\le\frac14$ for $2\le i<k$. For $3\le i\le2h+2$ the sum is $x_i-x_{i-1}=-\frac\gamma k$. For the other $i$ one of the two numbers is $0$, and the other one is at most $\frac14$ in size.
\item[(E3)] $\frac12-B_i+|x_{i+1}|\le f_i$ for $1\le i\le k-2$. If $x_{i+1}=0$, the left side is half of $1-2B_i$, and $f_i$ is at least $1-2B_i$ and positive. For $i=2h+1$ and for $i\in\mathcal S$ it is $1-B_i-\frac{i\theta}2=1-2B_i+\frac{\mu-\lambda}2$. For $i\le2h$ and $x_{i+1}<0$ it is $1-2B_i+\frac{\mu-\lambda}2-(\delta-\pi_0)\nu_i$, and $(\delta-\pi_0)\nu_i\ge\frac{13}{16}\cdot\frac2k$ is larger than $\frac\mu2$. For $i\le2h$ and $x_{i+1}>0$ we have $x_{i+1}\le\frac1{3k}\le\frac12-B_i$.
\item[(E4)] $f_i+|y_{i-1}|\le1+\frac\lambda2-B_i$ for $2\le i\le k$. For $i=k$ this is an equality, with $y_{k-1}=0$. If $f_i=1-2B_i+\mu$, use $|y_{i-1}|\le B_{i-2}=B_i-\theta$ for $i\ge3$, by (E1), and $y_1=0$. If $f_i=t+2\lambda$ and $y_{i-1}=0$, use $B_i\le B_{k-1}=1-\frac{\lambda+\theta}2$ and $t+\lambda\le\frac\theta2$. If $f_i=t+2\lambda$ and $y_{i-1}\ne0$, then $i\le4h+2$, so $B_i\le\frac12+\frac{13}{6k}$ and $|y_{i-1}|\le\frac14$; and $\frac14-\frac{13}{6k}>\frac1k\ge t+2\lambda$.
\end{enumerate}
{\em The assumptions of Lemma~\ref{lemma:passage}.} We have $1-2B_i=A+\lambda-\mu-(i-1)\theta$. So
\begin{equation}\label{equation:levelf}
t+2\lambda\le f_i\le A+\lambda-\mu\quad(i<k),\qquad f_k=\lambda\le A+\lambda-\mu .
\end{equation}
And $1-2B_i\le f_i\le2-2B_i$, because $\mu\le1$ and $2-2B_i\ge2-2B_{k-1}=\lambda+\theta\ge t+2\lambda$.

{\em The assumption of Lemma~\ref{lemma:budget} about $P_i+Q_i$.} We have $\alpha+P_i+Q_i-(1-2B_i)=2b'_i-\ell_i-r_i$. This is at most $1$, since $\ell_i+r_i\ge2b'_i-1$. For $i=1$ it is $J-0-J=0$. For $i\ge2$ both $\ell_i$ and $r_i$ are at most $b'_i$, since $|y_{i-1}|\le\frac12$ and $J\le\theta$. So it is not negative.

{\em What the places can pay.} We claim that $P_i$ and $Q_i$ are never negative, and that
\begin{enumerate}
\item[(P1)] for the $L$-rules, with $\epsilon=\alpha+\mu-\lambda\ge0$, and for $1\le i\le k-2$:
$$Q_i\ge\tfrac12-\tfrac{i\theta}2+x_{i+1}-\epsilon,\qquad P_i\ge\tfrac12-\tfrac{i\theta}2-x_{i+1}-\epsilon;$$
\item[(P2)] for the $T$-rules, with $\epsilon'=\frac{\mu+\pi_0}2$, and for $1\le i\le k-2$:
$$Q_i\ge x_{i+1}-B_i+\epsilon'-\tfrac\alpha2,\qquad P_i\ge\tfrac12-x_{i+1}-B_i-\epsilon'-\tfrac\alpha2;$$
\item[(P3)] for all rules, $P_{j-1}\ge\frac38$ if $j\in\mathcal S$.
\end{enumerate}
First, for $i\le4h$ we have $\ell_i=0$, and $r_i=0$ or $r_i=J$, according to whether $i\in\mathcal S$ or not. If $y_{i-1}=0$ this is true because $b'_i\le b'_{4h}=\frac12-\frac\mu4-\frac\theta2+\frac J2\le\frac12$. If $y_{i-1}=-x_{i-1}>0$, then $i-2\le2h$ and
$$b'_i-\tfrac12+y_{i-1}=\tfrac\theta2+\tfrac J2-(\delta-\pi_0)\,\nu_{i-2}\le\tfrac3{2k}-\tfrac{13}{8k}<0 .$$
If $y_{i-1}<0$, then $|y_{i-1}|\le\frac1{3k}$, $i\le2h+2$ and $b'_i\le\frac14+\frac3{2k}$, so $b'_i-\frac12-y_{i-1}<0$. Now we go through the places.

{\em $1\le i\le2h+1$.} Here $Q_i=\xi_i$ and $P_i=M-\xi_i-J$. Since $\xi_i\le\frac M2$, we have $P_i\ge\frac7{16}-\frac1k\ge\frac38$. For the $L$-rules the two sides of (P1) differ by exactly $\epsilon$ and $(i-1)\theta$. For the second one use $\delta-J=A+\lambda+t-J$ and $J=t+\mu+\alpha$. For the $T$-rules the bound for $Q_i$ in (P2) is at most $\frac12(t+2\lambda-i\theta)\le0$, by \eqref{equation:levelx}. The two sides of the inequality for $P_i$ differ by
$$(1-\upsilon)M\nu_i+(i-1)\theta+\tfrac{\lambda-\alpha}2+(\alpha+\beta)\nu_i+\pi_0\big(\tfrac12-\nu_i\big)\ \ge\ 0 .$$

{\em $i\in\mathcal S$.} Here $Q_i=\xi_i$ and $P_i=M-\xi_i$, and $x_{i+1}=\frac12-\frac{i\theta}2$. For the $L$-rules $P_i$ is one of the numbers $\pi_a$, and its bound in (P1) is $-\epsilon\le0$; and $Q_i=\delta-\pi_a\ge\frac12\ge1-i\theta$. For the $T$-rules the bound for $P_i$ is $-\frac{\mu-\lambda}2-\epsilon'-\frac\alpha2\le0$, and the bound for $Q_i$ is $\frac12-i\theta+\frac{\lambda+\pi_0-\alpha}2\le0$, since $i\theta\ge\frac12+\frac3k$.

{\em The other places between $2h+2$ and $4h$.} These places are free. So $Q_i=\frac M2$ and $P_i=\frac M2-J\ge\frac38$. Since $x_{i+1}=0$, all bounds are at most $\frac12-\frac{i\theta}2+\epsilon'\le\frac38$.

{\em $4h+1\le i\le k-1$.} Here $x_{i+1}=0$ for $i\le k-2$, and all bounds in (P1) and (P2) are negative. So we only have to show that $\ell_i\le\xi_i$ and $r_i\le M-\xi_i$. For $i\le6h-1$ put $\tau=\frac ik-\frac12$, so $\frac1k\le\tau<\frac14$ and $\nu_i=1-2\tau$. By \eqref{equation:levelJbound}, and because $|y_{i-1}|\le\frac\mu4$, both $\ell_i$ and $r_i$ are at most $\tau$: we have $b'_i-\frac12\le\frac{i-1}k+\frac1{2k}-\frac12=\tau-\frac1{2k}$. And $\xi_i\ge\frac34\cdot\frac78(1-2\tau)>\frac14>\tau$, while $M-\xi_i\ge2\tau M>\tau$. For $i\ge6h$ we have $\xi_i=\frac M2$ and $y_{i-1}=0$, and
$$b'_i-\tfrac12\le b'_{k-1}-\tfrac12=\tfrac12(\delta-\lambda-\beta-\theta)\le\tfrac12(\delta-\alpha-\beta)=\tfrac M2 ,\qquad J\le\tfrac1k<\tfrac M2 .$$

This proves (P1) and (P2). The places $j-1$ in (P3) are odd numbers between $2h+1$ and $4h-1$, and we have seen that there $P_{j-1}\ge\frac38$.

{\em Comparison of the bounds for $C_{ij}$.} We compare each kind of lower bound with each kind of upper bound.
\begin{itemize}
\item {\em Lower bound \eqref{equation:interior}.} It is below the upper bound \eqref{equation:interior} because $(x_i+y_{i-1})-(x_j+y_{j-1})\le\frac12$ by (E2). It is below $f_{i-1}$ because $\frac12-B_{i-1}+x_i\le f_{i-1}$ by (E3) and $-B_{j-1}-x_j\le0$ by (E1); in the same way it is below $f_{j-1}$. For the $T$-rules it is below $\alpha+Q_{i-1}+P_{j-1}$: add the two inequalities of (P2), for the places $i-1$ and $j-1$. For the $L$-rules and $i,j\ge2$ add the two inequalities of (P1); the sum is even better, by $\frac12-\epsilon$. For the $L$-rules and $i=1$ or $j=1$ it is the second or the first inequality of (P1).
\item {\em Lower bound \eqref{equation:passage}.} By \eqref{equation:levelf} it is at most $\lambda-\mu$. This is less than all $f_i$, and at most $\alpha$ for every rule. For the upper bound \eqref{equation:interior} put $\varphi_i=\frac12-B_{i-1}-|y_{i-1}|$. By (E4) $f_i\le\frac{A+\lambda}2+\varphi_i$. Since $f_j\ge\lambda$, also $\varphi_j\ge\frac{\lambda-A}2$. So $\varphi_i+\varphi_j\ge f_i-A$, and in the same way it is at least $f_j-A$.
\item {\em Lower bound \eqref{equation:budget}, for any rule.} It is at most $\lambda+t-\beta\le t+2\lambda\le f_i$ for all $i<k$. It is below the upper bound \eqref{equation:interior} by the definition of $\ell_i$ and $r_j$, since $b'_i+b'_j=B_{i-1}+B_{j-1}+\lambda+t-\beta$. This is true also if $i$ or $j$ is $k$, because $\ell_k=r_k=b'_k-\frac12$ and $y_{k-1}=0$. Finally let $\alpha',P_i',Q'_i$ belong to any rule, the same or another one. Then $\lambda+t-\beta=J+\lambda-\mu\le J+\alpha'$. So it is enough that $r_j+P'_{j-1}\ge J$. If $j\in\mathcal S$ this follows from (P3), because $J\le\frac1k$ for all rules. If $j\notin\mathcal S$ we have $r_j\ge J$; for $j=k$ this holds since $r_k=\frac12(A+t-\beta)\ge\frac7{16}$.
\end{itemize}
This proves Proposition~\ref{proposition:levelcosts}.\qed

\begin{remark}
The places \eqref{equation:levelplaces} are not the only possible ones, but they are not arbitrary. If one takes the primary places in the natural order $1,2,\dots,4h+1$, and $4h+2$ as the first later place, then a lower and an upper bound for $C_{1,4h+2}$ contradict each other if all $p_a\ge c$, however we divide the budgets.
\end{remark}

\subsection{The limits are values}\label{subsection:exactlevels}
The word $W_l$ contains independent variables, so it lies in $\Z^d*\langle b\rangle$ for some $d$. If we replace the variables by integers, we get words in $F_2$, and by Lemma~\ref{lemma:generic} their values converge to $s_l$ if the integers are chosen more and more generically. In fact no limit is needed.

\begin{proposition}\label{proposition:exactlevels}
The number $s_l$ of Proposition~\ref{proposition:stages} is the scl of an element of $[F_2,F_2]$ with $2k+2$ letters $b^{\pm1}$.
\end{proposition}

{\em The idea.} When we replace the variables by integers, there are new discs: walks that read zero only because of the special values of these integers. They must pay at least $1$ too. If the integers are large, a new disc is long, and one may hope that it pays a lot. But some walks pay nothing, for instance $(L)$ and the loop that is left over after step $l$, and a long walk can consist mainly of these. What helps is that {\em in a walk that pays nothing all variables cancel}; what it reads is an ordinary integer. So a walk that pays less than $1$ may read a huge integer, but it contains only small multiples of the variables. Now we choose the integers as in a number system. The variables become the lower digits. The letter $a$ itself, whose multiple we cannot control, becomes the highest digit.

Let $v_1,\dots,v_{d-1}$ be the variables, that is, $U$ and the $u_i$ for the places $i$ that are not special. Then a closed walk reads $r_0+r_1v_1+\cdots+r_{d-1}v_{d-1}$ with integers $r_i$. Let
$$p^*=p+q\cdot z+\tfrac\delta2\sum z_i$$
be the number in (C2). It is a sum of contributions of the arrows, if we count a visit to a slot with the arrow that leaves it. In the proof of Lemma~\ref{lemma:levelcriterion} we have seen that $p^*\ge0$ for every closed walk, that $p^*\ge1$ for every disc of $W_l$, and that the sum of the $p^*$ over a configuration of degree $n$ is $(k-1+\lambda+t)\,n$.

\begin{lemma}\label{lemma:zerocost}
If $p^*=0$ for a closed walk, then $r_1=\cdots=r_{d-1}=0$.
\end{lemma}

\begin{proof}[Proof of Proposition~\ref{proposition:exactlevels}, assuming the lemma]
We can divide the arrows of a closed walk into closed walks that visit no slot twice. We call these {\em simple}. There are only finitely many simple closed walks. Let $\varepsilon$ be the least positive value of $p^*$ on them, and let $G$ be the largest value of $|r_1|,\dots,|r_{d-1}|$ on them. Now consider any closed walk with $p^*<1$. It has fewer than $\frac1\varepsilon$ simple parts with $p^*>0$. The other parts contribute nothing to $r_1,\dots,r_{d-1}$, by the lemma. So $|r_i|\le\frac G\varepsilon$ for $1\le i\le d-1$. There is no such bound for $r_0$.

Let $N>\frac G\varepsilon$ be an integer. Replace $v_i$ by $a^{N^{i-1}}$ for $1\le i\le d-1$, and $a$ by $a^{N^{d-1}}$. This is a homomorphism $\Z^d*\langle b\rangle\to F_2$. Let $w$ be the image of $W_l$. {\em Every disc of $w$ satisfies $p^*\ge1$.} Suppose that $p^*<1$ for a closed walk that reads zero in $w$, so
$$r_1+r_2N+\cdots+r_{d-1}N^{d-2}+r_0N^{d-1}=0 .$$
Then $N$ divides $r_1$. Since $|r_1|<N$, we get $r_1=0$. Divide by $N$ and go on. At last $r_{d-1}=0$, and then $r_0=0$. So the walk is a disc of $W_l$ already, and $p^*\ge1$, a contradiction.

So a configuration of degree $n$ for $w$ has at most $(k-1+\lambda+t)\,n$ discs, and $\scl(w)\ge s_l$ as in Lemma~\ref{lemma:levelcriterion}. Since $w$ is an image of $W_l$, also $\scl(w)\le s_l$. The exponents of $a$ at the two changes of sign are $-cN^{d-1}$ and $-N^{d-1}$. So $w$ is cyclically reduced, and it has $2k+2$ letters $b^{\pm1}$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lemma:zerocost}]
We go once more through the proof that $p^*\ge0$, and ask when there is equality. Take the two $L$-rules. For each of them $p^*$ is equal to the bound in (C2) plus the {\em remainders} of all the arrows of the walk; these are the numbers in the table in the proof of Lemma~\ref{lemma:budget}, and they are not negative. Let $p^*=0$. A combination of the two bounds with positive coefficients does not contain $K-n_T$, but it contains $E$ with a positive coefficient. So $E=0$, and all remainders are $0$, for both rules. Now the first bound says that $K=n_T$. If the walk visits $L$, it never leaves $L$, and there is nothing to prove. So let it not visit $L$. Let $m=j_{4h+l}$ be the last special place. We claim:
\begin{enumerate}
\item[(a)] From the slots $X_i$ the walk uses no other arrows than $X_1\to Y_1$, $\ X_m\to Y_k$ and $X_k\to Y_{j_0}$.
\item[(b)] It uses none of the arrows $Y_k\to T$, $\ T\to T$, $\ Y_1\to X_1$, $\ Y_k\to X_1$, and none of the arrows $T\to X_i$ with $i\notin\mathcal S$.
\end{enumerate}

{\em The claims imply the lemma.} By (a) the walk visits only the slots $X_i$ with $i=1,m,k$, the slots $Y_i$ with $i=1,k,j_0$, and $T$. By (b) each visit to $T$ is followed by $X_m$, and then by $Y_k$. It is preceded by $Y_{j_0}$, or by $Y_1$. In the second case the slot before $Y_1$ is $X_1$, and the slot before $X_1$ is $Y_{j_0}$, by (b). Hence $n_T$ is at most the number of visits to $Y_k$, and at most the number of visits to $Y_{j_0}$, which is the number of visits to $X_k$. But $n_T=K$ is the mean of the numbers of visits to $Y_k$ and to $X_k$. So all these numbers are equal, and $X_m$ is visited as often as $Y_{j_0}$. Also $X_1$ is visited as often as $Y_1$. Since $1$, $m$ and $j_0$ are special places, all variables cancel.

{\em Proof of} (a). If not stated otherwise, we use the first $L$-rule. Here $\alpha=\lambda$, $\beta=-\lambda$, $M=\delta$ and $J=t+\mu+\lambda$. For $X_i\to Y_j$ with two different places $i,j$ the remainder is $\alpha+P_i+Q_j-C_{j+1,i+1}$. We look again at the comparison of the bounds in the proof of Proposition~\ref{proposition:levelcosts}. The lower bound \eqref{equation:interior} is smaller than $\alpha+P_i+Q_j$, by at least $\frac12-\mu$. The lower bound \eqref{equation:passage} is at most $\lambda-\mu<\alpha$. The lower bound \eqref{equation:budget} of a rule with the numbers $J',r'_{i+1}$ is at most $\lambda-\mu+J'-r'_{i+1}$. If $i+1\notin\mathcal S$, this is at most $\lambda-\mu$. If $i+1\in\mathcal S$, then $P_i\ge\frac38>J'$ by (P3). So in all cases the remainder is at least $\mu$, and it is not $0$.

For $X_i\to Y_i$ with $2\le i<k$ the remainder is $2b'_i-\ell_i-r_i$. It is positive, because $\ell_i$ and $r_i$ are less than $b'_i$: we have $|y_{i-1}|<\frac12$ and $0<J<\theta$. For $X_k\to Y_k$ the remainder is $\lambda-\alpha=\mu>0$ in the second $L$-rule.

For $X_i\to Y_k$ and $X_k\to Y_i$ the remainders are $P_i$ and $Q_i$. We go through the places as in the proof of (P1)--(P3). For $i\le2h+1$ we have $P_i\ge\frac38$, and $Q_i=(\delta-\pi_0)\nu_i$ is $0$ only for $i=j_0$. For $i\in\mathcal S$ we have $Q_i\ge\frac12$, and $P_i=\pi_a$ if $i=j_{4h+a}$. By \eqref{equation:levelpi} $\pi_l=0$, and $\pi_a>0$ for $a<l$. So $P_i=0$ only for $i=m$. For the other places between $2h+2$ and $4h$ we have $Q_i=\frac\delta2$ and $P_i\ge\frac38$. For $i>4h$ all inequalities in that proof are strict, so $P_i$ and $Q_i$ are positive. (For $i\ge6h$ we have $\ell_i\le\frac12(\delta-\theta)$ and $r_i\le\max\big(\frac1k,\frac12(\delta-\theta)\big)$, and both are less than $\frac\delta2=\xi_i$.)

{\em Proof of} (b). The remainders for $Y_k\to T$ and $T\to T$ are $\ell_k=\frac\delta2$ and $t-\beta=t+\lambda$. For $T\to X_i$ the remainder is $r_i$; it is at least $J>0$ if $i<k$ is not in $\mathcal S$, and $\frac\delta2$ for $i=k$. The remainders for $Y_1\to X_1$ and $X_1\to Y_1$ add up to $1$, and the second one is $2b'_1-\ell_1-r_1=J-0-J=0$. For $Y_k\to X_1$ the remainder is $C_{k1}-(2\lambda+t-\ell_k-r_1)=C_{k1}-(\lambda-\mu)+\frac\delta2$, and $C_{k1}\ge f_1-A=\lambda-\mu$ by \eqref{equation:passage}. So it is positive.
\end{proof}
In the example in \S~\ref{subsection:levelwords}, $\frac{136005}{136784}$ is the scl of a word in $F_2$ with $34$ letters $b^{\pm1}$. The numbers $V_c$ are values too, even of words with four letters $b^{\pm1}$; this is Lemma~\ref{lemma:fourletters} with $\delta=\frac1{4h(c+1)}$. So all limits that we have met in this section are values. The same is true for \S~\ref{section:seventenths}: the limits $\frac7{10}$, $S_t$ and $\frac78$ belong to $\delta=\frac12+\frac1{10}$, $\ \frac14+\frac1{8t+4}$ and $\frac14$ in Lemma~\ref{lemma:fourletters}.

\subsection{From values to order types}\label{subsection:levelorders}
We prove Corollary~\ref{corollary:levels}. By Theorem~\ref{main:wellordered} all the sets of values that occur are well ordered, so they have order types.

{\em If $v$ is a limit of order $j$, then for every $\varepsilon>0$ the values in $(v-\varepsilon,v)$ have order type at least $\omega^j$.} This is clear for $j=1$. For $j\ge2$ let $v_1<v_2<\cdots$ be limits of order $j-1$ with $v_1>v-\varepsilon$, that converge to $v$. By induction the values between $v_{i-1}$ and $v_i$ have order type at least $\omega^{j-1}$, for each $i\ge2$. Together this gives $\omega^{j-1}\cdot\omega=\omega^j$.

By Theorem~\ref{theorem:levels} the values between $1-\varepsilon$ and $1$ have type at least $\omega^j$ for every $j$, hence at least $\omega^\omega$. This is (1).

For (2) we combine several words into one, as in \cite{Calegari_sails}. The sum of two values of scl on elements is the value of a chain with two terms. We do not know whether it is always the value of an element, too. If we join the two terms to one word, we have to pay $\frac12$. Precisely, let $w_1,\dots,w_m$ be words with the values $v_1,\dots,v_m$, in different free factors of a large free group. By (S3) and Lemma~\ref{lemma:joinscl} the word $w_1\cdot t_2w_2t_2\inv\cdots t_mw_mt_m\inv$, with new letters $t_j$, has the value
\begin{equation}\label{equation:joinedvalue}
v_1+\cdots+v_m+\frac{m-1}2 ,
\end{equation}
and by Proposition~\ref{proposition:ranktwo_spectrum} this number is in $\Sigma$. For a fixed $m$ the additional term is a constant, so it does not change the order type. Therefore it is enough to study the sums $v_1+\cdots+v_m$.

Let $\Sigma_1$ be the set of values less than $1$. We claim: {\em for every $m\ge1$ and $\varepsilon>0$ the sums $v_1+\cdots+v_m$ of $m$ elements of $\Sigma_1$ that are greater than $m-\varepsilon$ have order type at least $\omega^{\omega m}$.} For $m=1$ this is (1). Let $m\ge2$. Take for $v_1$ an element of $\Sigma_1$ greater than $1-\frac\varepsilon2$ which has an immediate predecessor $v_1'>1-\frac{\varepsilon}{2}$ in $\Sigma_1$. (The set $\Sigma_1$ has no greatest element, so each of its elements has a successor.) By (1) these $v_1$ form a set of type at least $\omega^\omega$, because the map that sends each element to its successor is injective and preserves the order. For each $v_1$ take the sums $v_2+\cdots+v_m$ that are greater than $m-1-\min(\frac\varepsilon2,v_1-v_1')$. By induction they have type at least $\omega^{\omega(m-1)}$. Adding $v_1$ we get numbers in the interval between $v_1'+m-1$ and $v_1+m-1$. For different $v_1$ these intervals are disjoint, and they are in the right order. So the type of all these sums is at least $\omega^{\omega(m-1)}\cdot\omega^\omega=\omega^{\omega m}$.

By \eqref{equation:joinedvalue} the set $\Sigma$ contains these sums, moved up by $\frac{m-1}2$. So the order type of $\Sigma$ is at least $\omega^{\omega m}$ for every $m$, hence at least $\omega^{\omega\cdot\omega}=\omega^{\omega^2}$.\qed

\medskip
{\em What this does not say.} The upper bounds of Theorem~\ref{theorem:ordertype} are $\omega^{\omega^\omega}$ for the values below $1$, and $\omega^{\omega^{\omega+1}}$ for all values. So there is still a gap. Our words with limits of high order have many letters $b^{\pm1}$, and their values are close to $1$. We do not know a number less than $1$ that is a limit of every finite order. If there is one, the values below $1$ have an order type larger than $\omega^\omega$. If there is none, then for each $V<1$ the values below $V$ have an order type less than $\omega^\omega$, and those below $1$ have type exactly $\omega^\omega$. In fact, suppose that the values below some $V<1$ have type at least $\omega^\omega$. Take the initial segment of type $\omega^\omega$, and let $v\le V$ be its supremum. For every $\varepsilon>0$ the values of this segment in $(v-\varepsilon,v)$ still have type $\omega^\omega$, so for each $j$ there are limits of order $j$ in this interval. Hence $v$ is a limit of every finite order.
\section{How dense does the spectrum look?}\label{section:density}

If one plots the values of scl on many words, one sees at first separate points, then clusters, and above $\frac34$ soon what looks like an interval. By Corollary~\ref{corollary:shape} this is an illusion: the closure of the spectrum $\Sigma$ is countable, and there is a gap above every number. Here are two theorems that explain the illusion, at least in part. The first one is about values close to $1$: at any fine resolution $\varepsilon$, a whole interval that ends at $1$ looks full. The second one is about large values: a rational number that is not too small {\em is} a value, unless its denominator is enormous.

\subsection{Near $1$}
\begin{theorem}\label{theorem:net}
There is a number $C>0$ such that for all sufficiently small $\varepsilon>0$ every closed interval of length $\varepsilon$ in
$$\Big(1-C\Big(\frac{\log\log(1/\varepsilon)}{\log(1/\varepsilon)}\Big)^2,\ 1\Big)$$
contains a value of scl on an element of $[F_2,F_2]$.
\end{theorem}
When $\varepsilon$ goes to $0$, the interval that looks full becomes shorter, but only very slowly. This is consistent with well-ordering: for a fixed interval below $1$ and small $\varepsilon$ the theorem says nothing.

Let us call a number $\delta\ge0$ a {\em deficit} if $1-\frac\delta2$ is the scl of a nontrivial element of $[F_2,F_2]$. We need many small deficits. In \S~\ref{section:allorders} we found some, one for each choice of the integers $h,c,p_0,\dots,p_l$. Let $k=8h$ and $p_0=1+mc$ with an integer $m$. If we solve \eqref{equation:levellt} for $\lambda$ and $t$ and add, we see that the deficit $\lambda+t=2(1-s_l)$ is equal to
\begin{equation}\label{equation:leveldeficit}
\delta(\eta)=\frac{2(mk+3+2\eta)}{mk^2(c+1)+(k+c)(k+2+2\eta)}\qquad\text{with }\eta=\eta_l .
\end{equation}
It is close to $\frac2{k(c+1)}$. We use $k$ and $c$ for the coarse adjustment, then $m$, and $\eta$ for the fine one. With $q_a=p_a+1$ we have
\begin{equation}\label{equation:engel}
\eta_l=\frac1{q_1}+\frac1{q_1q_2}+\cdots+\frac1{q_1q_2\cdots q_l}.
\end{equation}
{\em Every real number $\eta$ in $(0,1]$ can be approximated by such sums.} Let $x_0=\eta$. As long as $x_{a-1}\ne0$, let $q_a$ be the least integer with $q_ax_{a-1}\ge1$, and put $x_a=q_ax_{a-1}-1$. Then $0\le x_a<x_{a-1}$, so the $q_a$ do not decrease, and $x_{a-1}=\frac{1+x_a}{q_a}$. Hence
\begin{equation}\label{equation:engelrest}
\eta-\eta_l=\frac{x_l}{q_1\cdots q_l}.
\end{equation}
This well-known way to write $\eta$ is called the {\em Engel expansion} of $\eta$ \cite{Galambos}. For example $\frac37=\frac13+\frac1{3\cdot4}+\frac1{3\cdot4\cdot7}$. If $\eta$ is small, all $q_a$ are large, and the error goes to $0$ very fast. In our words up to $h-1$ terms are possible, and $h$ can be as large as we like, if we are close enough to $1$.

We prove a little more than Theorem~\ref{theorem:net}, with explicit constants. We shall need this in \S~\ref{subsection:denominators}.

\begin{lemma}\label{lemma:onestep}
Let $0<\varepsilon\le2^{-100}$ and $X=\log_2\frac1\varepsilon$, and let $x$ be a real number with
$$0\ \le\ x\ \le\ 10^{-13}\qquad\text{and}\qquad x\ \le\ \Big(\frac{\log_2X}{50\,X}\Big)^2 .$$
Then there is a deficit $\delta$ with $x-\varepsilon\le\delta\le x$. Its denominator is at most $\frac{32}\varepsilon$.
\end{lemma}
{\em The lemma implies Theorem~\ref{theorem:net}}, with $C=\frac1{5000}$. Let $[v,v+\varepsilon]$ be an interval as in the theorem, and take $x=2(1-v)$. If $\varepsilon$ is small, $x$ satisfies the two conditions, because $\frac{\log_2X}X\ge\frac{\log\log(1/\varepsilon)}{\log(1/\varepsilon)}$. And $1-\frac\delta2$ lies in $[v,v+\frac\varepsilon2]$.

\begin{proof}
{\em Two easy cases.} If $x\le\varepsilon$, take $\delta=0$, which is a deficit since $\scl([a,b]^2)=1$. If $\varepsilon<x\le\sqrt\varepsilon$, let $q$ be the least integer with $qx\ge1$, and take $\delta=\frac1q$. This is a deficit by Lemma~\ref{lemma:fourletters} below. We have $q<\frac{1+x}x$, so $x-\delta<x-\frac x{1+x}<x^2\le\varepsilon$, and $q<\frac2\varepsilon$.

{\em From now on let $x>\sqrt\varepsilon$.} Define $L>0$ by $2L^{-2}=x-\frac\varepsilon2$. We look for a deficit between $2L^{-2}-\frac\varepsilon2$ and $2L^{-2}$. We shall use that
\begin{equation}\label{equation:netL}
L\ge4\cdot10^6,\qquad L\log_2L\ge35X,\qquad L^4\le\frac{16}\varepsilon .
\end{equation}
The first inequality follows from $x\le10^{-13}$, and the last one from $x-\frac\varepsilon2\ge\frac12\sqrt\varepsilon$. For the second one we have $L\ge\sqrt{2/x}\ge70\,\frac X{\log_2X}$. This is at least $\sqrt X$, so $\log_2L\ge\frac12\log_2X$.

{\em Choice of $k$ and $c$.} Let $j$ be the integer with $1<j-2L\le2$. Let $k=8h$ be the largest multiple of $8$ with
$$k\ge L\qquad\text{and}\qquad\frac{L^2}k+k\ \le\ j-\frac{25}{\sqrt L},\qquad\text{and put}\quad c=j-k-1 .$$
We have $\frac{L^2}k+k=2L+\frac{(k-L)^2}k$. So the first multiple of $8$ after $L+\frac12\sqrt L$ satisfies the condition, and no number $k\ge L+2\sqrt L$ does. Hence $k-L$ lies between $\frac12\sqrt L$ and $2\sqrt L$, and
$L-2\sqrt L<c<L<k<L+2\sqrt L$. In particular $c\ge5h$. If we replace $k$ by $k+8$, the number $\frac{L^2}k+k$ grows by at most $8\cdot\frac{2(2\sqrt L+8)}L\le\frac{33}{\sqrt L}$. So
\begin{equation}\label{equation:netoffset}
\frac{25}{\sqrt L}\ \le\ \rho\ \le\ \frac{58}{\sqrt L}\qquad\text{for}\quad\rho=c+1-\frac{L^2}k .
\end{equation}

{\em Choice of $m$ and $\eta$.} We want to solve $\delta(\eta)=2L^{-2}$. Put $L^2=k(c+1)-k\rho$ into this equation, and multiply by the denominators. We get
\begin{equation}\label{equation:neteta}
k\rho\,(mk+3+2\eta)=(k-1)\big(2c(1+\eta)-k\big).
\end{equation}
Let $m$ be the least integer such that for $\eta=0$ the left side is at least as large as the right side. The right side is then between $0.99\,k^2$ and $k^2$, because $2c-k=k-2(k-c)$ and $k-c<4\sqrt L$. So $m$ differs from $\frac1\rho$ by little: \eqref{equation:netoffset} gives $30\le m\le\frac{\sqrt L}{25}+1\le\sqrt L$. Since $c<8h$, it follows that $p_0-1=mc\ge\frac{c^2}h$. Therefore \eqref{equation:levelsizes} holds if $p_a\ge42$ for $a\ge1$.

For $\eta=0$ the left side of \eqref{equation:neteta} minus the right side is at least $0$ and less than $k^2\rho$, since $m$ is minimal. If $\eta$ grows, the difference goes down with the slope $2c(k-1)-2k\rho$. So there is a solution $\eta$ with
$$0\ \le\ \eta\ \le\ \frac{k^2\rho}{2c(k-1)-2k\rho}\ \le\ 0.51\,\rho\ \le\ \frac{30}{\sqrt L} .$$

{\em Approximation.} Take the Engel expansion of $\eta$. (If $\eta=0$, take $l=0$ in what follows.) All $q_a$ are at least $\frac1\eta\ge\frac{\sqrt L}{30}\ge L^{1/4}>43$. We stop after $l\ge0$ terms, as soon as $x_l=0$, or $l=h-1$, or $q_1\cdots q_{l+1}>T$, where $T=\frac{16}{m\varepsilon L^3}$. By \eqref{equation:netL} $T\ge1$. So $q_1\cdots q_l\le T$ in all cases. By Proposition~\ref{proposition:exactlevels} $\delta(\eta_l)$ is a deficit.

{\em It is close enough.} Let $N(\eta)$ be the denominator in \eqref{equation:leveldeficit}. Then $\delta'(\eta)$ is equal to $4\big(N(\eta)-(k+c)(mk+3+2\eta)\big)/N(\eta)^2$, and the difference in brackets is $(k-1)(mkc+k+c)>0$. So $0<\delta'(\eta)<\frac4{N(\eta)}<\frac4{mL^3}$, because $k(c+1)>L^2$ and $k>L$. We claim that $0\le\delta(\eta)-\delta(\eta_l)\le\frac\varepsilon2$. If $x_l=0$ this is clear. If $l=h-1$, then $\eta-\eta_l\le L^{-(h-1)/4}\le L^{-L/33}$ by \eqref{equation:engelrest}, and this is less than $\varepsilon$, since $L\log_2L\ge35X$. In the third case
$$\eta-\eta_l=\frac{x_l}{q_1\cdots q_l}=\frac{1+x_{l+1}}{q_1\cdots q_{l+1}}<\frac2T=\frac{m\varepsilon L^3}8 .$$
Since $\delta(\eta)=x-\frac\varepsilon2$, we get $x-\varepsilon\le\delta(\eta_l)<x$.

{\em The denominator.} Let $q=q_1\cdots q_l$. Then $q\,\eta_l$ is an integer. Multiply the numerator and the denominator of $\delta(\eta_l)$ in \eqref{equation:leveldeficit} by $q$. We get integers, and the new denominator is $q\,N(\eta_l)$. Now $k^2(c+1)=k(L^2+k\rho)\le1.01\,L^3$, and $(k+c)(k+3)\le3L^2$. So $N(\eta_l)\le2mL^3$, and $q\,N(\eta_l)\le2mL^3\,T=\frac{32}\varepsilon$.
\end{proof}

{\em Box dimension.} For a bounded set $\mathcal A$ of real numbers let $\mathcal N(r)$ be the least number of intervals of length $r$ that cover it. If $\log\mathcal N(r)/\log\frac1r$ converges for $r\to0$, the limit is called the {\em box dimension} of $\mathcal A$. For an interval it is $1$, and no bounded set of real numbers has a larger one.
\begin{corollary}\label{corollary:box}
For every $\delta>0$ the set of values of scl between $1-\delta$ and $1$ has box dimension $1$.
\end{corollary}
\begin{proof}
For small $r$ the interval of Theorem~\ref{theorem:net} with $\varepsilon=r$ lies in $(1-\delta,1)$. Let $\Lambda$ be its length. It contains at least $\frac\Lambda{3r}-1$ closed intervals of length $r$ with distances greater than $r$. Each of them contains a value, and no interval of length $r$ meets two of them. So $\mathcal N(r)\ge\frac\Lambda{3r}-1$, and $\log\frac1\Lambda$ is small compared with $\log\frac1r$.
\end{proof}
It is not the order type that is responsible for this: every countable ordinal is the order type of a set of real numbers with box dimension $0$.

\subsection{Higher up: all rational numbers with moderate denominators}\label{subsection:denominators}
Let $A_0=2$ and $A_{i+1}=2^{A_i}$. For $q\ge2$ let $\log_2^*q$ be the least $n\ge0$ with $q\le A_n$. This is the {\em iterated logarithm}: it says how often one has to take $\log_2$ to get from $q$ to a number that is at most $2$. (Often one counts until the number is at most $1$. This gives one more.)
\begin{theorem}\label{theorem:denominators}
Let $p$ and $q\ge2$ be positive integers with
$$\frac pq\ \ge\ \frac32\log_2^*q+\frac12 .$$
Then $\frac pq$ is the scl of an element of $[F_2,F_2]$.
\end{theorem}
The fraction need not be in lowest terms. The bound grows extremely slowly:
$$\begin{array}{l|cccccc}
q\text{ at most}&2&4&16&65536&2^{65536}&2^{2^{65536}}\\ \hline
\text{all }\frac pq\text{ are values from}&\frac12&2&\frac72&5&\frac{13}2&8
\end{array}$$
The number $2^{65536}$ has $19\,729$ digits. So {\em every rational number $\ge\frac{13}2$ whose denominator has at most $19\,728$ digits is a value.} In my monograph I suggested that every rational number $\ge1$ is a value (\cite{scl}, \S~4.1.9). By Corollary~\ref{corollary:shape} this is false, but the theorem shows that one has to look at very large denominators to notice it.

{\em The idea.} Large values are made from values close to $1$. If $\delta_1,\dots,\delta_J$ are deficits, take words with the values $1-\frac{\delta_i}2$ in different free factors, and join them to one word, as in \S~\ref{subsection:levelorders}. This costs $\frac12$ for each term after the first. By \eqref{equation:joinedvalue}
\begin{equation}\label{equation:goodsum}
\sum_{i=1}^J\Big(1-\frac{\delta_i}2\Big)+\frac{J-1}2=\frac{3J-1-(\delta_1+\cdots+\delta_J)}2\quad\text{is a value.}
\end{equation}
So we have to write a fraction as a sum of {\em few} deficits. What is missing afterwards is a multiple of $\frac12$, and this can be added:

\begin{lemma}\label{lemma:halfunit}
If $v$ is in $\Sigma$, then $v+\frac12$ is in $\Sigma$.
\end{lemma}
\begin{proof}
Let $v=\scl(w)$, and let $z$ be a new letter. The word $w\inv\cdot z\,w^2z\inv$ joins the two terms of the chain $w\inv+w^2$. By Lemma~\ref{lemma:joinscl} its scl is $\scl(w\inv+w^2)+\frac12=\scl(w)+\frac12$. By Proposition~\ref{proposition:ranktwo_spectrum} this number is in $\Sigma$.
\end{proof}

\begin{lemma}\label{lemma:threshold}
Let $q\ge2$ and $J\ge1$. Suppose that every fraction $\frac Mq$ with $0\le M<q$ is a sum of at most $J$ deficits. Then every fraction $\frac pq\ge\frac{3J-2}2$ is a value.
\end{lemma}
\begin{proof}
Let $R=\frac pq$. If $2R$ is an integer, then $R=\scl([a,b]^{2R})$. If not, let $g$ be the least integer greater than $2R$. Then $g-2R$ is one of the fractions $\frac Mq$. So it is a sum of $J$ deficits; we can add zeros, since $0$ is a deficit. By \eqref{equation:goodsum} $\frac{3J-1-(g-2R)}2$ is a value. Now $R$ is larger than this number by $\frac{g-(3J-1)}2$. We have $2R\ge3J-2$, so $g\ge3J-1$. Hence $R$ is a value by Lemma~\ref{lemma:halfunit}.
\end{proof}
For example, let $R=\frac{25}7$. Then $g=8$ and $g-2R=\frac67=(\frac12+\frac13)+\frac1{42}$. We shall see that $\frac12+\frac13$ and $\frac1{42}$ are deficits. So $\frac12(5-\frac67)=\frac{29}{14}$ is a value, and $\frac{25}7=\frac{29}{14}+3\cdot\frac12$ is one, too.

It remains to write every $\frac Mq$ as a sum of at most $\log_2^*q+1$ deficits. We do this greedily. First we subtract unit fractions; each of them squares the rest, roughly. As soon as the rest is small enough, we use the deficits of Lemma~\ref{lemma:onestep}. They do much more: each of them brings a rest of size about $\frac1{A_i}$ down to about $\frac1{A_{i+1}}$. The last rest is so small, compared with its denominator, that it is itself a deficit.

For the first and the last stage very simple words are enough. Let us call the following numbers {\em good}:
\begin{equation}\label{equation:good}
0,\qquad\frac1m\ \ (m\ge1),\qquad\frac1m+\frac1{m'}\ \ (m,m'\ge2),\qquad\frac1m+\frac{m-\mu}{m\,\nu}\,,
\end{equation}
with integers $m,m',\mu,\nu$, and in the last case $1\le\mu\le\nu$, $\mu<m<\mu(\nu+1)$ and $\gcd(\mu,m)=1$. We show that the good numbers are deficits. The main cases of the next lemma were computed in \cite{Calegari_sails}, in another form.

\begin{lemma}\label{lemma:fourletters}
If $\delta$ is good, then $1-\frac\delta2$ is the scl of a word in $[F_2,F_2]$ with at most four letters $b^{\pm1}$.
\end{lemma}
\begin{proof}
For $\delta=1$ take $[a,b]$, and for $\delta=0$ take $[a,b]^2$. If $\delta=\frac1\nu$ with $\nu\ge2$, then $\delta$ is of the last form, with $\mu=\nu$ and $m=\nu+1$. For the other good numbers we use Proposition~4.5 of \cite{Calegari_sails}. It says the following. Let $1\le\alpha<m$ and $1\le\beta<m'$ be integers with $\gcd(\alpha,m)=\gcd(\beta,m')=1$, and put $\mu=m-\alpha$ and $\nu=m'-\beta$. Then in $F(a,c)$
$$\scl\big(a^m c^{m'}a^{-\alpha}c^{-\beta}+a^{-\mu}+c^{-\nu}\big)=1-\frac\delta2,\qquad
\delta=\begin{cases}\max\Big(\dfrac1m+\dfrac\alpha{m\nu},\ \dfrac1{m'}+\dfrac\beta{m'\mu}\Big)&\text{if }\dfrac\beta{m'}\le\dfrac\mu m,\\[9pt]
\dfrac1m+\dfrac1{m'}&\text{if not.}\end{cases}$$

{\em From this chain to a word.} The homomorphism $F(a,c)\to F(a,b)$ with $a\mapsto a^\nu$ and $c\mapsto ba^{-\mu}b\inv$ is injective, so it preserves scl (Corollary~\ref{corollary:ranktwo}). It takes the three terms of the chain to
$$w=a^{\nu m}\,b\,a^{-\mu m'}\,b\inv\,a^{-\nu\alpha}\,b\,a^{\mu\beta}\,b\inv,\qquad a^{-\mu\nu},\qquad b\,a^{\mu\nu}\,b\inv .$$
The last two cancel, since one is conjugate to the inverse of the other. So $\scl(w)=1-\frac\delta2$.

{\em The numbers $\frac1m+\frac1{m'}$.} Take $\alpha=m-1$ and $\beta=m'-1$, so $\mu=\nu=1$. If $m=m'=2$, both formulas give $\delta=1=\frac12+\frac12$. If not, then $\frac\beta{m'}=1-\frac1{m'}>\frac1m=\frac\mu m$, and the second formula applies.

{\em The last form.} Let $m,\mu,\nu$ be as in \eqref{equation:good}. Take $\alpha=m-\mu$, $m'=\nu+1$ and $\beta=1$. Then $\gcd(\alpha,m)=\gcd(\mu,m)=1$, and $\frac\beta{m'}=\frac1{\nu+1}<\frac\mu m$ because $m<\mu(\nu+1)$. So the first formula applies. In it the first number is $\frac1m+\frac{m-\mu}{m\nu}$. It is the larger one, since
$$\Big(\frac1m+\frac{m-\mu}{m\nu}\Big)-\Big(\frac1{\nu+1}+\frac1{(\nu+1)\mu}\Big)=\frac{\nu-\mu}{\mu\nu}\Big(\frac\mu m-\frac1{\nu+1}\Big)\ge0 .\qedhere$$
\end{proof}

\begin{lemma}\label{lemma:goodfraction}
Let $0<\frac uD<1$ with integers $u,D$. If $\frac{u^3}D\le\frac1{42}$, then $\frac uD$ is good.
\end{lemma}
\begin{proof}
For $u=1$ this is clear. Let $u\ge2$. We look for an integer $m$ that is prime to $D$, with $\frac Du<m\le\frac D{u-1}$. {\em Suppose first that there is one.} Put $e=um-D$. Then $0<e\le m$, and $e=m$ is impossible, since it would mean that $m>1$ divides $D$. Let $g=\gcd(e,D)$, $r=\frac eg$, $\nu=\frac Dg$ and $\mu=m-r$. Then
$$\frac uD=\frac1m\Big(1+\frac eD\Big)=\frac1m\Big(1+\frac r\nu\Big)=\frac1m+\frac{m-\mu}{m\nu} .$$
We check the conditions in \eqref{equation:good}. We have $1\le r<m$, so $1\le\mu<m$. A common divisor of $r$ and $m$ divides $e$ and $m$, hence $D$; so $\gcd(\mu,m)=\gcd(r,m)=1$. Next, $g=\gcd(um,D)=\gcd(u,D)\le u$ and $um=g(\nu+r)$, so $m\le\nu+r$ and $\mu\le\nu$. Finally $r<\nu$, since $e<m\le D$. So $m=\mu+r<\mu+\mu\nu$.

{\em Why there is such an $m$.} The interval for $m$ has length $\frac D{u(u-1)}>\frac D{u^2}$, so it contains at least $H$ consecutive integers, where $H$ is the integral part of $\frac D{u^2}$. Let $w$ be the number of primes that divide $D$. By inclusion and exclusion the number of integers prime to $D$ among them is greater than $H\prod_{p|D}(1-\frac1p)-2^w+\prod_{p|D}(1-\frac1p)$. (For a product $d>1$ of some of these primes the number of multiples of $d$ differs from $\frac Hd$ by less than $1$, and for $d=1$ there is no error. So the total error is at most $2^w-1$.) This bound is not negative if $H+1\ge\prod_{p|D}\frac{2p}{p-1}$. Now $\frac{2p}{p-1}\le p^{1/3}$ for $p\ge11$, and $\frac{2p}{p-1}>p^{1/3}$ for $p=2,3,5,7$. So
$$\prod_{p|D}\frac{2p}{p-1}\ \le\ D^{1/3}\prod_{p=2,3,5,7}\frac{2p^{2/3}}{p-1}=\frac{210^{2/3}}3\,D^{1/3}<12\,D^{1/3},$$
and $\frac D{u^2}=D^{1/3}\big(\frac D{u^3}\big)^{2/3}\ge42^{2/3}D^{1/3}>12\,D^{1/3}$. (The least number $N$ such that any $N$ consecutive integers contain one that is prime to $D$ is called Jacobsthal's function of $D$. Much better bounds are known \cite{Erdos_Jacobsthal}, but we do not need them.)
\end{proof}

\begin{proof}[Proof of Theorem~\ref{theorem:denominators}]
Let $n=\log_2^*q$. By Lemma~\ref{lemma:threshold} with $J=n+1$ it is enough to show that {\em every fraction $\frac Mq$ with $0\le M<q$ is a sum of at most $n+1$ deficits.}

{\em Unit fractions.} Let $x_0=\frac Mq$. As long as $x_i\ne0$, let $m$ be the least integer with $mx_i\ge1$, and $x_{i+1}=x_i-\frac1m$. If $x_i=\frac uD$, then $x_{i+1}=\frac{mu-D}{mD}$ and $0\le mu-D<u$. So if we do not cancel, the numerators go down; they are all less than $q$. And if $x_i<\frac1s$ for an integer $s\ge1$, then $m\ge s+1$ and $x_i<\frac1{m-1}$, so $x_{i+1}<\frac1{m-1}-\frac1m\le\frac1{s(s+1)}$. Starting with $x_0<1$, we get $x_i<\frac1{s_i}$ with
$$s_0=1,\ \ s_{i+1}=s_i(s_i+1),\quad\text{so}\ \ s_1=2,\ s_2=6,\ s_3=42,\ s_4=1806,\ s_5=3\,263\,442,\ s_6>10^{13}.$$
Always $m\ge2$. So two of the unit fractions together are one deficit.

{\em The case $n\le3$.} If $q=2$, then $\frac Mq$ is $0$ or $\frac12$, and one deficit is enough. If $q\le16$, one checks that the rest is $0$ after at most four steps. This gives two deficits, and $n+1\ge2$. If $n=3$, make six steps, or fewer if the rest becomes $0$. They give three deficits. If the last rest $\frac uD$ is not $0$, then $\frac{u^3}D<\frac{q^2}{s_6}\le65536^2\cdot10^{-13}<\frac1{42}$. By Lemma~\ref{lemma:goodfraction} it is the fourth deficit.

{\em The case $n\ge4$.} Subtract unit fractions until the rest is at most $\frac1{s_6}$. This takes at most six steps, so we use at most three deficits. The least integer $m$ with $mx\ge1$ is at most $s_6<2^{44}$ if $x>\frac1{s_6}$. So the rest has the denominator $qD_0$ for an integer $D_0<2^{6\cdot44}=2^{264}$.

Now use Lemma~\ref{lemma:onestep} for $i=3,4,\dots,n-1$, one after the other, with $\varepsilon=A_{i+1}^{-3}$, so $X=3A_i$. We subtract the deficit $\delta$ of the lemma from the rest $x$, and the new rest is between $0$ and $A_{i+1}^{-3}$. {\em The lemma applies.} In fact $x\le\frac1{s_6}<10^{-13}$. For $i=3$ we have $X=3\cdot65536$ and $\log_2X>17$, so the second bound for $x$ in the lemma is greater than $10^{-12}$. For $i\ge4$ we have $x\le A_i^{-3}$, and $\log_2X>65536$, so the second bound is greater than $A_i^{-2}$. This takes at most $n-3$ deficits.

{\em The last rest.} Let $x=\frac uD\ne0$ be the rest at the end. Then $x\le A_n^{-3}$. By Lemma~\ref{lemma:onestep} we can take
$$D\ \le\ 2^{264}\,q\prod_{i=4}^n32A_i^3\ \le\ A_n^4\cdot2^{269}\prod_{i=4}^{n-1}A_i^4\ \le\ A_n^{4+1/4} .$$
For $n=4$ the last inequality says that $2^{269}\le A_4^{1/4}=2^{16384}$. For $n\ge5$ we have $A_4\cdots A_{n-1}\le A_{n-1}^2$, because $A_{i-1}^2\le A_i$. So the factor after $A_n^4$ is at most $A_{n-1}^9$, and this is much smaller than $A_n^{1/4}=2^{A_{n-1}/4}$. Hence
$$\frac{u^3}D=D^2x^3\ \le\ A_n^{17/2-9}=A_n^{-1/2}<\frac1{42},$$
and $x$ is a deficit by Lemma~\ref{lemma:goodfraction}. Altogether we have used at most $3+(n-3)+1=n+1$ deficits.
\end{proof}

\begin{remark}
With good numbers alone one gets a weaker theorem, which is elementary and does not need \S~\ref{section:allorders}. Let $q>16$, let $l$ be the least integer with $l\ge\frac12\log_2\log_2q$, and subtract $2l+2$ unit fractions. Since $q\le2^{4^l}$ and $s_{i+1}>s_i^2$, we have $s_{2l+2}\ge1806^{4^{l-1}}>42\,q^2$. So the rest is good, and $\frac Mq$ is a sum of $l+2$ good numbers. By Lemma~\ref{lemma:threshold} all $\frac pq\ge\frac34\log_2\log_2q+\frac72$ are values. (Even $O(\log\log q)$ unit fractions are enough for $\frac Mq$, if $q$ is large. This was a conjecture of Erd\H os; it was proved in 2026 \cite{OpenAI_Egyptian}, see also \cite{Bloom_vanDoorn}.)
\end{remark}

\begin{corollary}\label{corollary:gaps}
\begin{enumerate}
\item Let $H\ge\frac12$, and let $n$ be the integral part of $\frac23(H-\frac12)$. Then every closed interval of length $1/A_n$ above $H$ contains a value of scl.
\item For $q\ge2$ let $\mathcal T(q)$ be the least multiple of $\frac1q$ such that it and all larger multiples of $\frac1q$ are values of scl. Then $\mathcal T(q)<\frac32\log_2^*q+\frac12+\frac1q$, and $\mathcal T(q)\to\infty$ for $q\to\infty$.
\end{enumerate}
\end{corollary}
\begin{proof}
(1) Take $q=A_n$. Then $\log_2^*q=n$ and $\frac32n+\frac12\le H$. So all multiples of $\frac1q$ from $H$ on are values. (2) The first statement follows from the theorem. If the second one were false, there would be a number $\mathcal T$ and infinitely many $q$ such that all multiples of $\frac1q$ greater than $\mathcal T$ are values. Then $\Sigma$ would be dense in $(\mathcal T,\infty)$, against Corollary~\ref{corollary:shape}.
\end{proof}
So $\log_2^*q$ cannot be replaced by a constant in Theorem~\ref{theorem:denominators}.

{\em What this explains, and what it does not.} In experiments one looks at fractions with small denominators, or at values near $1$ with a finite resolution. The two theorems say that then nothing is missing, from some height on, or close enough to $1$. For a fixed number $J$ of summands the numbers \eqref{equation:goodsum} form a well-ordered set. Only because $J$ grows with the height do we get all these fractions. We do not know how large the gaps are, for example, near $\frac45$.
\section{A wider framework}\label{section:framework}

In the introduction we compared the spectrum with the volumes of hyperbolic $3$-manifolds. Here we take the comparison more seriously. We begin with a comparison of the theorems. Then we prove a theorem in degree three about free groups: certain Gromov norms are, up to a constant factor, finite sums of volumes of fibered $3$-manifolds. With the theorem of J\o rgensen and Thurston it follows that they are well ordered. The last part, on higher degrees, is speculative.

\subsection{Volumes of hyperbolic manifolds}
Manifolds in this subsection are complete, orientable and hyperbolic, of dimension three and of finite volume. J\o rgensen and Thurston proved the following \cite{Gromov_JT}. The set of volumes is well ordered, of order type $\omega^\omega$. The volume goes down strictly under Dehn filling, and if the filling slopes tend to infinity, the volumes converge to the volume of the manifold that is filled. And there is a finiteness theorem: {\em for each $V$ there are finitely many manifolds, such that every manifold of volume at most $V$ is obtained from one of them by Dehn filling.} Each of these statements has a counterpart for scl in free groups.
\begin{center}
\small
\begin{tabular}{@{}p{7.2cm}p{7.2cm}@{}}
\toprule
volume & scl in free groups\\
\midrule
the set of volumes is well ordered & Theorems~\ref{main:wellordered} and \ref{main:chains}\\
all manifolds of volume at most $V$ are Dehn fillings of finitely many & all reduced chains with $\scl\le s$ are images of finitely many templates (Theorem~\ref{main:templates})\\
volume goes down under Dehn filling & scl does not go up under homomorphisms\\
volumes of fillings converge to the volume of the cusped manifold & the surgery theorem of \cite{Calegari_sails}; Proposition~\ref{proposition:limitwords}\\
order type $\omega^\omega$ & order type at least $\omega^{\omega^2}$ (Theorem~\ref{theorem:ordertype})\\
\bottomrule
\end{tabular}
\end{center}
Two differences should be mentioned. Dehn filling makes the volume strictly smaller, but a homomorphism may keep scl the same. And the last line shows a real difference. Below a given volume one can pass to a limit only finitely often, because each cusp needs a definite amount of volume (\cite{Thurston_notes}, \S~6.6). For scl there are limits of every finite order below $1$ (Theorem~\ref{theorem:levels}).

\subsection{Gromov norms in degree two and three}
Both volume and scl are Gromov norms. Is there a common statement? Let $C$ be a reduced integral chain in $F$ that is a boundary. Let $X$ be a graph with $\pi_1(X)=F$, and map one circle to $X$ for each term of $C$. There is exactly one class $[C]$ in $H_2$ of $X$ relative to these circles whose boundary is $C$, since $H_2(X)=0$. It is integral, and its Gromov norm is $4\scl(C)$ \cite{scl}. So Theorem~\ref{main:chains} says that {\em the norms of the integral classes $[C]$ of degree two are well ordered.}

In degree three this construction gives nothing, because $H_3(X)=H_2(X)=0$ and tori in $X$ factor through circles. A $3$-manifold that fibers over a circle has one more ingredient, the monodromy. Let $\varphi$ be an automorphism of $F$ which preserves $C$, i.e.\ which permutes the terms of $C$ up to conjugation. Let $T_\varphi$ be the mapping torus of a map $X\to X$ that induces $\varphi$. Its fundamental group is $F\rtimes_\varphi\Z$, and the circles give rise to tori in it. Since $\varphi$ preserves $[C]$, there is exactly one class
$$[\varphi,C]\ \in\ H_3(T_\varphi,\text{tori};\Z)$$
that restricts to $[C]$ on $X$. (Use the exact sequence of a mapping torus, and that $H_3$ of $X$ relative to the circles is $0$. The tori depend on the choice of conjugating elements, and on the permutation if some terms are conjugate. We shall see that the norm does not.)

We propose to regard the classes $[\varphi,C]$ as integral classes of degree three over the free group $F$. {\em This proposal is tentative.} It is suggested by the example that follows, and it leads to a theorem. But we do not know whether these are all the classes that one should consider, or whether there is a more natural definition, from which the classes $[C]$ in degree two and $[\varphi,C]$ in degree three both come.

\begin{example}
Let $S$ be a compact oriented surface with boundary, $F=\pi_1(S)$, and let $C$ be the sum of its boundary components. Let $\varphi$ be induced by a homeomorphism of $S$ that preserves the orientation. Then $[\varphi,C]$ is the fundamental class of the mapping torus $M$, relative to its boundary. Its Gromov norm is the sum of the volumes of the hyperbolic pieces of $M$, divided by the volume $v_3$ of the regular ideal simplex.
\end{example}

The norm of $[\varphi,C]$ belongs to the free group, in the following sense. Because $\Z$ is amenable, the restriction $H^3_b(F\rtimes\Z;\R)\to H^3_b(F;\R)$ is injective and preserves the norm \cite{Gromov}. So the norm of $[\varphi,C]$ is measured by those classes in $H^3_b(F;\R)$ that extend to $F\rtimes\Z$. They are invariant under $\varphi$. There is also a description which resembles the definition of scl. If $z$ is a fundamental cycle of a closed oriented manifold and $\varphi$ is a homeomorphism that preserves the orientation, then the Gromov norm of the mapping torus is the limit of $\frac1n\|\varphi^n_*z-z\|$ for $n\to\infty$, where $\|\cdot\|$ is the least norm of a chain with the given boundary. This is a theorem of Bertolotti and Frigerio \cite{BF_filling}.

\begin{theorem}[degree three]\label{theorem:degreethree}
Let $\varphi$ be an automorphism of a free group $F$ of finite rank, and let $C$ be an integral chain with nontrivial terms that is a boundary and is preserved by $\varphi$. Then there are finitely many compact oriented surfaces $S_i$ with boundary, homeomorphisms $f_i$ of $S_i$ that preserve the orientation, and positive integers $m_i$, such that
\begin{equation}\label{equation:degreethree}
\|[\varphi,C]\|=\sum_i m_i\,\|M_i,\bd M_i\| ,\qquad M_i\text{ the mapping torus of }f_i .
\end{equation}
So $v_3\,\|[\varphi,C]\|$ is a finite sum of volumes of hyperbolic $3$-manifolds, and $\|[\varphi,C]\|$ is the Gromov norm of a closed oriented $3$-manifold. In particular the norms of all the classes $[\varphi,C]$, for all $F$, $\varphi$ and $C$, form a well-ordered set.
\end{theorem}

In words: only the parts of $F$ that look like surfaces contribute, and each contributes a $3$-manifold. The integers $m_i$ say how often the part of $C$ that belongs to the surface runs around its boundary; the precise meaning is in the proof.

\begin{example}
Let $F=F_1*F_2*F_3$, where $F_i$ is the fundamental group of a surface $S_i$ with one boundary component, and let $C=\bd S_1+\bd S_2+\bd S_3$. Let $\varphi$ be an automorphism of $F$ that is given on each $F_i$ by a homeomorphism $f_i$ of $S_i$ that preserves the orientation, followed by conjugation with an element $g_i\in F$. There are many of them: for instance, compose automorphisms that conjugate one of the factors by an element of another one, and fix the other two. Then the norm is $\sum_i\|M_i,\bd M_i\|$, whatever the $g_i$ are. This is not obvious, because in general $\varphi$ preserves no splitting of $F$ as a free product of conjugates of the $F_i$, not even up to an inner automorphism. (Let all $f_i$ be the identity. If there were such a splitting, conjugacy classes in $F$ would grow at most linearly under the powers of $\varphi$. But every pure braid with three strands defines such a $\varphi$, with $\bd S_i$ in place of the $i$-th generator, and if the braid is pseudo-Anosov then some conjugacy classes grow exponentially.)

If $F=F_1*F_2$ and $C=\bd S_1+\bd S_2$, and $\varphi$ exchanges $F_1$ and $F_2$, and if $\varphi^2$ is given on $F_1$ by a homeomorphism $f$, there is only one summand, the norm of the mapping torus of $f$. For $F=F_1$ and the chain $\bd S_1+\bd S_1+\bd S_1$, or for the single term $(\bd S_1)^3$, we have $m_1=3$.
\end{example}

The proof uses two theorems about bounded cohomology, and the canonical decomposition of a free group relative to a chain. All bounded cohomology is with real coefficients.

\subsubsection*{Two tools}
Let $A$ be a countable group and $\mathcal L$ a finite family of amenable subgroups, for us cyclic groups or copies of $\Z^2$. We write $H_*(A,\mathcal L)$ for the homology of a classifying space of $A$ relative to classifying spaces of the members of $\mathcal L$ (use a mapping cylinder). A homomorphism $A\to A'$ that takes each member of $\mathcal L$ into a conjugate of a member of $\mathcal L'$ induces a map $H_*(A,\mathcal L)\to H_*(A',\mathcal L')$. We choose the conjugating elements; for the classes that we use the choice will not matter. By \cite[Theorem~1.2]{BBFIPP}, bounded cohomology of $A$ relative to $\mathcal L$ is the same as that of $A$, with the same norm, in all degrees $n\ge2$. So by the theorem of Hahn and Banach \cite[Lemma~5.2]{BBFIPP}
\begin{equation}\label{equation:duality}
\|\alpha\|=\max\{\beta(\alpha)\;:\;\beta\in H^n_b(A),\ \|\beta\|\le1\}\qquad\text{for }\alpha\in H_n(A,\mathcal L).
\end{equation}
The right side does not see $\mathcal L$. So {\em the norm of $\alpha$ does not change if we replace the members of $\mathcal L$ by larger amenable subgroups.}

\begin{lemma}[simultaneous extension]\label{lemma:simultaneous}
Let $F$ be a countable group that is the fundamental group of a finite graph of groups with vertex groups $F_v$ and amenable edge groups, and let $G=F\rtimes\Z$. For each $v$ let $s_v\in G$ be an element that maps to $1\in\Z$ and normalizes $F_v$, and let $G_v=\langle F_v,s_v\rangle$. Let $n\ge2$ and $\beta_v\in H^n_b(G_v)$ with $\|\beta_v\|\le1$. Then there is one class $\beta\in H^n_b(G)$ with $\|\beta\|\le1$ that restricts to $\beta_v$ on every $G_v$.
\end{lemma}
We do not assume that $G$ acts on the tree of the graph of groups. The elements $s_v$ for different $v$ may have nothing to do with each other.
\begin{proof}
First we restrict $\beta_v$ to $F_v$. By \cite[Theorem~1.1]{BBFIPP} there is a class in $H^n_b(F)$ of norm at most $1$ that restricts to $\beta_v|_{F_v}$ for all $v$. Now we go from $F$ to $G$ by taking a mean. The bounded cohomology of $F$, with its norm, can be computed from the bounded functions on $G^{n+1}$ that are invariant under $F$: restriction to $F^{n+1}$ is an isometric isomorphism in cohomology, because there is an $F$-equivariant map $G\to F$ which is the identity on $F$. Let $b$ be such a function. For $x\in G^{n+1}$ and $k\in\Z$ the number $b(gx)$ is the same for all $g\in G$ that map to $k$. Call it $b_k(x)$, and let $(\tau b)(x)$ be the mean of the bounded function $k\mapsto b_k(x)$, for an invariant mean on $\Z$. Then $\tau b$ is invariant under $G$, $\tau$ commutes with the coboundary, and $\|\tau b\|\le\|b\|$. Do the same for $F_v\subset G_v$, and call the result $\tau_v$. To compute $b_k(x)$ for $x\in G_v^{n+1}$ we may use $g=s_v^k\in G_v$. Hence $(\tau b)|_{G_v}=\tau_v(b|_{G_v})$. If $b$ represents the class that we found on $F$, then on $G_v$ it differs from a $G_v$-invariant cocycle $c_v$ for $\beta_v$ by the coboundary of a bounded $F_v$-invariant function. Since $\tau_vc_v=c_v$, the class $\beta$ of $\tau b$ restricts to $\beta_v$.
\end{proof}

\begin{corollary}\label{corollary:addnorm}
In the situation of the lemma let $\alpha_v\in H_n(G_v,\mathcal L_v)$, and let $\alpha\in H_n(G,\mathcal L)$ be the sum of the images of the $\alpha_v$, where $\mathcal L$ and all $\mathcal L_v$ are finite families of amenable groups, and each member of $\mathcal L_v$ is contained in a conjugate of a member of $\mathcal L$. Then $\|\alpha\|=\sum_v\|\alpha_v\|$.
\end{corollary}
\begin{proof}
The inequality $\le$ is clear. For the other one choose $\beta_v$ with $\|\beta_v\|\le1$ and $\beta_v(\alpha_v)=\|\alpha_v\|$ by (\ref{equation:duality}), and evaluate the class $\beta$ of the lemma on $\alpha$.
\end{proof}

\subsubsection*{Proof of Theorem~\ref{theorem:degreethree}}
{\em Powers.} Let $N\ge1$. The mapping torus of $\varphi^N$ is a cover of $T_\varphi$ of degree $N$. The transfer of $[\varphi,C]$ to this cover restricts to $[C]$ on the fiber, so it is $[\varphi^N,C]$. The norm is multiplied by $N$ in a cover of degree $N$, so
\begin{equation}\label{equation:powers}
\|[\varphi^N,C]\|=N\,\|[\varphi,C]\| .
\end{equation}

{\em The decomposition.} Let $F=F_1*\cdots*F_p*L$ be the Grushko decomposition of $F$ relative to the terms of $C$: each term is conjugate into one $F_j$, each $F_j$ contains a conjugate of a term, $L$ is free, and $F_j$ is not a free product of two nontrivial groups such that each term in $F_j$ is conjugate into one of them. The $F_j$ are unique up to conjugation and order, so $\varphi$ permutes their conjugacy classes \cite[\S2.2]{GL_McCool}. The terms in $F_j$ form a boundary in $F_j$, since $H_1(F)$ is the direct sum of the groups $H_1$ of the factors. If $F_j$ is not cyclic, it has a canonical decomposition along infinite cyclic groups relative to its terms, the JSJ decomposition \cite[\S3.3]{GL_splittings}. It is a finite graph of groups. Because it is canonical, $\varphi$ takes the one of $F_j$ to the one of $\varphi(F_j)$. There are three kinds of vertex groups $F_v$:
\begin{itemize}
\item maximal cyclic subgroups of $F_j$;
\item {\em rigid} groups;
\item {\em surface} groups $F_v=\pi_1(S_v)$, where $S_v$ is a compact surface with boundary. The edge groups at $v$, and the intersections of $F_v$ with the conjugates of the groups generated by the terms, are contained in the fundamental groups of boundary components.
\end{itemize}
Each edge joins a cyclic vertex to a vertex of another kind. If $F_j$ is cyclic, we take it as a cyclic vertex group. Connect the graphs of all $F_j$ by edges with trivial group, and add loops with trivial group for $L$. So $F$ is the fundamental group of a finite graph of groups with cyclic edge groups, as in Lemma~\ref{lemma:simultaneous}.

Some power $\psi=\varphi^N$ takes each $F_v$ to a conjugate and each term of $C$ to a conjugate. Let $G=F\rtimes_\psi\Z$. For each $v$ there is an element $s_v\in G$ that maps to $1\in\Z$ and normalizes $F_v$. Let $\psi_v$ be the automorphism of $F_v$ given by conjugation with $s_v$. (If $F_v$ is not cyclic, it is its own normalizer in $F$, so $\psi_v$ is unique up to inner automorphisms of $F_v$.) If $v$ is rigid, the automorphisms $\psi_v$ that arise from the powers of $\varphi$ are finitely many up to inner ones \cite[Proposition~4.7]{GL_splittings}. So for a suitable $N$ we can choose the $s_v$ so that $\psi_v$ is the identity if $v$ is rigid or cyclic. Let $v$ be a surface vertex. Every boundary group contains an edge group or a conjugate of a term, since $F_j$ is not a free product relative to its terms. So $\psi_v$ permutes the conjugacy classes of the boundary groups. By the theorem of Dehn, Nielsen and Baer for surfaces with boundary it is induced by a homeomorphism of $S_v$, and for a suitable $N$ this takes every boundary component to itself and preserves its orientation.

{\em The chains at the vertices.} We assign each term of $C$ to a vertex whose group contains a conjugate of it. If there is a choice, the term fixes an edge of the tree, and we take the cyclic vertex of this edge. It is unique: a nontrivial element lies in only one maximal cyclic subgroup, and different cyclic vertices of the tree have different groups. For each edge $e$ with infinite cyclic group choose a generator $c_e$. We look for integers $n_e$ such that at each vertex $v$ the terms assigned to $v$, together with $n_ec_e$ for the edges that begin at $v$ and $-n_ec_e$ for those that end at $v$, form a chain $C_v$ that is a boundary in $F_v$. By the exact sequence
$$0=H_2(F_j)\to\bigoplus_eH_1(\langle c_e\rangle)\to\bigoplus_vH_1(F_v)\to H_1(F_j)$$
there is exactly one solution, and it is integral. (For a cyclic factor $F_j$, $C_v$ consists of the terms in $F_j$.)

All elements in $C_v$ are preserved by $\psi_v$ up to conjugation in $F_v$. So we have the class $[\psi_v,C_v]$ in $H_3$ of $G_v=\langle F_v,s_v\rangle$. We claim that $[\psi,C]$ is the sum of the images of these classes in $H_3(G,\mathcal L)$, for a suitable family $\mathcal L$. Let $\mathcal R$ represent the conjugacy classes of the maximal cyclic subgroups of $F$ that contain terms of $C$ or edge groups. The centralizer in $G$ of $R\in\mathcal R$ is a group $\Z^2$, generated by $R$ and an element that maps to $1\in\Z$. Let $\mathcal L$ consist of these centralizers. The tori of $[\psi,C]$ and of all $[\psi_v,C_v]$ go into them. As in the definition of $[\varphi,C]$, a class in $H_3(G,\mathcal L)$ is determined by its restriction to the fiber, which lies in $H_2(F,\mathcal R)$; and this in turn is determined by its boundary in $\bigoplus_RH_1(R)$. The restrictions of the classes $[\psi_v,C_v]$ are the classes $[C_v]$. If we add their boundaries, the contributions of the two ends of each edge cancel, because they are conjugate in $F$, and what is left is the boundary of $[C]$. This proves the claim. By (\ref{equation:duality}) and Corollary~\ref{corollary:addnorm},
\begin{equation}\label{equation:sumvertices}
\|[\psi,C]\|=\sum_v\|[\psi_v,C_v]\| .
\end{equation}

{\em The contribution of a vertex.} Let $v$ be rigid or cyclic. Then $G_v=F_v\times\Z$. The endomorphism that is the identity on $F_v$ and multiplication by $2$ on $\Z$ takes the class $[\psi_v,C_v]$ to $2[\psi_v,C_v]$, and it does not increase the norm. So the norm is $0$.

Let $v$ be a surface vertex. All terms of $C_v$ are powers of boundary components, so the boundary of $[C_v]$ is a class in $H_1(\bd S_v;\Z)$ that vanishes in $H_1(S_v;\Z)$. If $S_v$ is orientable, then such a class is an integral multiple $m_v[\bd S_v]$. If $S_v$ is not orientable, it is $0$, since $H_2(S_v,\bd S_v;\Z)=0$; we put $m_v=0$. Hence $[C_v]=m_v[S_v,\bd S_v]$, relative to the boundary groups. Classes are determined by their restriction to the fiber. So $[\psi_v,C_v]$ becomes $m_v$ times the fundamental class of the mapping torus of $\psi_v$, and its norm is $|m_v|$ times the norm of this manifold.

{\em Dividing by $N$.} We must show that dividing by $N$ leaves no denominators. The automorphism $\varphi$ permutes the surface vertices. Let $v$ be one of them, with $m_v\ne0$, and let $r$ be the length of its orbit. The numbers $n_e$ are unique, and the assignment of the terms is canonical, so $|m_v|$ is constant on the orbit. Let $f$ be the homeomorphism of $S_v$ given by $\varphi^r$, the {\em first return}. It preserves the class $m_v[\bd S_v]\ne0$, so it preserves the orientation. Let $M$ be its mapping torus. For each of the $r$ vertices in the orbit, the homeomorphism given by $\psi=\varphi^N$ is conjugate to $f^{N/r}$. Its mapping torus is a cover of $M$ of degree $N/r$. So together the $r$ vertices contribute
$$r\cdot|m_v|\cdot\frac Nr\,\|M,\bd M\|=N\,|m_v|\,\|M,\bd M\| .$$
With (\ref{equation:powers}) and (\ref{equation:sumvertices}) this proves (\ref{equation:degreethree}).

{\em Volumes.} The norm of $M_i$ is the sum of the volumes of its hyperbolic pieces, divided by $v_3$ \cite{Soma}. By J\o rgensen and Thurston the set of volumes is well ordered. So is the set of finite sums of volumes, as in \cite[Corollary~6.6.3]{Thurston_notes}: volumes are bounded below by a positive number, so in a descending sequence of sums the number of summands is bounded; after passing to a subsequence it is constant, and the first summands, the second summands, and so on do not decrease. To get a closed manifold, glue to each boundary torus of $M_i$ a copy of $P\times S^1$, where $P$ is a torus with one hole. All these tori are $\pi_1$-injective on both sides and $\|P\times S^1,\bd P\times S^1\|=0$, so the norm does not change \cite[Theorem~1.3]{BBFIPP}. Take $m_i$ copies of each of these manifolds, and form the connected sum of all of them. The norms add up, by the same theorem. If there are no summands take $S^3$. \qed

\begin{proposition}\label{proposition:orderdegreethree}
The set of the norms in Theorem~\ref{theorem:degreethree} has order type exactly $\omega^\omega$, even if we allow only the free group $F$ on $a,b$ and the single term $C=[a,b]$.
\end{proposition}
\begin{proof}
Let $S$ be a torus with one hole, $\pi_1(S)=F$ and $\bd S=[a,b]$. Drill the curves $a,b,a,b,\dots,a,b$ out of $2r$ different fibers of $S\times S^1$, in this order. The result $N_r$ is hyperbolic: it is an $r$-fold cyclic cover of $N_1$, which is a $3$-torus without three circles in the coordinate directions, i.e.\ the complement of the Borromean rings (\cite[\S3.4]{Thurston_notes}, \cite[p.~1279]{GF}). At a drilled curve let $\mu$ be the old meridian and $\lambda$ the longitude in the fiber. Filling along $\mu+k\lambda$ changes the monodromy by the $k$-th power of a Dehn twist, up to the sign of $k$. So if we fill all $2r$ cusps like this, we get the mapping torus of a homeomorphism of $S$, and its volume is $v_3\,\|[\varphi,C]\|$ for some $\varphi$. Call a filling of $N_r$ {\em special} if all its slopes are of the form $\mu+k\lambda$. Let $M$ be hyperbolic, and obtained from $N_r$ by a special filling of all but $l\ge1$ of the $2r$ cusps. {\em Just below $\textnormal{vol}(M)$, in any interval that ends there, the volumes of the hyperbolic special fillings of these $l$ cusps contain a set of type $\omega^l$.} For fill one more cusp, along $\mu+k\lambda$. For large $|k|$ the result is hyperbolic, and if $k\to\infty$, the volumes converge to $\textnormal{vol}(M)$ and are smaller (Thurston; see \cite[(1)]{NZ}), so some subsequence is strictly increasing. This proves the claim for $l=1$. For $l>1$ there is, by induction, a set of type $\omega^{l-1}$ between any two consecutive volumes of the subsequence. Take $M=N_r$ for all $r$: the type is at least $\omega^\omega$.

The upper bound is contained in \cite[Corollary~6.6.3]{Thurston_notes}; here is an argument. Let $A$ consist of $0$ and all volumes at most $V$. This is a compact set of type less than $\omega^k$ for some $k$ \cite{Gromov_JT}. The numbers $v_3\,\|[\varphi,C]\|\le V$ are sums of $n$ elements of $A$, for a fixed $n$, since volumes are bounded below. For a compact well-ordered set $K$, a subset of type $\omega^m$ exists if and only if the $m$-th derived set $K^{(m)}$ is not empty. (Use induction and suprema.) So $A^{(k)}$ is empty. Since $(K+L)'\subset(K'+L)\cup(K+L')$ for compact sets, the $nk$-th derived set of $A+\cdots+A$ ($n$ terms) is empty too. So the norms up to $V/v_3$ have a type less than $\omega^{nk}$, for every $V$.
\end{proof}

\medskip
In Theorem~\ref{theorem:degreethree} it is important that the manifolds {\em are} fibered, with a free fiber group. Every closed hyperbolic $3$-manifold has a finite cover that fibers \cite{Agol}, although there the fiber is a closed surface. But in a cover of degree $k$ the volume is multiplied by $k$, and if we divide volumes by arbitrary integers, the result is not well ordered.

\subsection{Higher degrees}
What happens in degree $d\ge4$? Two facts show that one has to be careful. First, Heuer and L\"oh proved that the Gromov norms of closed oriented manifolds of dimension $d$ are dense in the positive real numbers, for each $d\ge4$ \cite{HL_spectrum}. So one has to use that the group is free, or made of free groups; already in degree two, the theorems of this paper are false for finitely presented groups in general \cite{HL_spectrum}. Second, the bounded cohomology of a nonabelian free group is infinite-dimensional in every degree $n\ge2$, and that of every quotient of $F$ embeds in it isometrically; this was proved recently by Monod and Zhou \cite{MZ}. So the bounded cohomology of free groups sees the Gromov norms of all closed manifolds, including those of Heuer and L\"oh. If there is a theorem, the reason must be some form of integrality.

Here is an example where things go well.

\begin{proposition}\label{proposition:fourmanifolds}
For every $1\ne w\in[F,F]$, where $F$ is a free group of finite rank, there is a closed oriented $4$-manifold $M_w$ with Gromov norm $48\scl(w)$. The set of the Gromov norms of all these manifolds is well ordered.
\end{proposition}
\begin{proof}
The first statement is a theorem of Heuer and L\"oh, for all finitely presented groups with $H_2(\,\cdot\,;\R)=0$ (\cite{HL_spectrum}; they glue two copies of the group along $w$, take the product with a surface of genus two, and represent the resulting class by a manifold). The second one follows from Theorem~\ref{main:wellordered}.
\end{proof}

\begin{question}\label{question:degrees}
Is there a natural notion of an integral class of degree $d$ over a free group, for all $d\ge2$ at the same time, which gives the classes $[C]$ in degree two, and includes the classes $[\varphi,C]$ in degree three and the examples above in degree four, such that the Gromov norms of these classes are well ordered for every $d$?
\end{question}
\section{Questions}\label{section:questions}

\begin{question}[Conjecture~\ref{conjecture:first}]
Is $\frac7{10}$ the smallest accumulation point of the spectrum?
\end{question}
By Corollary~\ref{corollary:constant}, the images of an element of a free group with $\scl<1$ in free groups have only one value different from $0$. So a sequence of values that increases strictly to a number less than $\frac7{10}$ cannot consist of values of images of one fixed element of this kind. One has to look at elements of other groups; for instance $\frac7{10}$ itself comes from an element of $\Z^2*\Z$. There is also some experimental evidence. We took all words of length at most $20$ in $F(a,b)$ with $\frac12<\scl<\frac7{10}$ and replaced two exponents $x,x'$ of the same letter by $x+k$ and $x'-k$, for $k\to\infty$. Among all these families the only one whose values accumulate at or below $\frac7{10}$ is, up to obvious symmetries, the family $w_k$ of \S~\ref{section:seventenths}.

\begin{question}[the bottom of the spectrum]
Is $\frac7{12}$ the smallest value of scl greater than $\frac12$ on elements of a free group?
\end{question}
Integral chains take smaller values: $\scl(a^{-2}b^{-2}ab+a\inv babab\inv)=\frac47$.

\begin{question}[a missing number]
Write down a rational number in $[\frac34,1]$, or anywhere above $\frac34$, that is not the scl of an element of a free group. (By Proposition~\ref{proposition:nets} there is an algorithm that finds one, but it cannot be carried out in practice.)
\end{question}

\begin{question}[order type]
What is the order type of the spectrum, below $\frac34$, below $1$, and altogether?
\end{question}
Below $1$ it is at least $\omega^\omega$ and at most $\omega^{\omega^\omega}$, and altogether it is at least $\omega^{\omega^2}$ and at most $\omega^{\omega^{\omega+1}}$ (Theorem~\ref{theorem:ordertype}). We do not know whether there is a limit of limits below $\frac78$. Theorem~\ref{theorem:levels} with $h=3$ and $c=15$ gives a limit of order $3$ at $\frac{383}{384}$, which is probably not the smallest one.

\begin{question}[limits of every order]
Is there a number less than $1$ that is a limit of every finite order?
\end{question}
If not, the values below $1$ have order type exactly $\omega^\omega$ (see the end of \S~\ref{subsection:levelorders}). For the growth rates of a free group Fujiwara and Sela showed that the order type is exactly $\omega^\omega$ \cite{FS_growth}. In their proof, limits of limits correspond to sequences of proper quotients of limit groups, and the length of these is bounded, by a theorem of Louder \cite{Louder_Krull}. For scl there is no such bound for all values less than $1$. In other words the question is whether there is one for the values less than $V$, for each $V<1$.

\begin{question}[density]
What is the upper box dimension of the set of values less than $V$, for $\frac7{10}\le V<1$? And how fast does the function $\mathcal T(q)$ of Corollary~\ref{corollary:gaps} grow? Is the iterated logarithm the right order?
\end{question}
(For the {\em upper} box dimension one takes the upper limit in the definition in \S~\ref{section:density}.) For $V=\frac7{10}$ it is at least $\frac12$, because of the values $\frac7{10}-\frac1{50k-70}$ (Theorem~\ref{theorem:seventenths}). For $V=1$ it is $1$, by Corollary~\ref{corollary:box}.

\begin{question}[other subgroups]
By Theorem~\ref{main:isometry} compressed subgroups are isometrically embedded. Which other finitely generated subgroups of free groups are?
\end{question}
\appendix
\section{The exact values for $\frac7{10}$}\label{section:certificate}

In \S~\ref{subsection:seventenths} we found good surfaces for the words $w_k$. Here we show that they are the best ones, that is,
$$\scl(w_k)\ge\frac{7k-10}{10k-14}\qquad\text{for all }k\ge2 .$$
We describe a certificate for this inequality. It consists of two tables of integers with three properties, (A), (B) and (C). First we show that these properties imply the inequality, for all $k$. Then we say how a computer checks them. This is the only proof in the paper that needs a computer.

Recall the notation. The word $w_k$ has twelve slots, and the slot $i$ reads $r_i=u_i+kv_i$, with $u_i,v_i\in\{-1,0,1\}$. An arrow leads from a slot to a slot. A closed walk is a disc for $w_k$ if the numbers $r_i$ of its departures add up to $0$.

\subsection{The certificate}
A {\em table} assigns to each of the $72$ arrows an integer that is not negative, and to each slot one more integer, called $R_i$ if $\epsilon_i=1$ and $C_i$ if $\epsilon_i=-1$. The certificate consists of two tables $P$ and $Q$. For a closed walk $\gamma$ let $P(\gamma)$ and $Q(\gamma)$ be the sums of the numbers of its arrows. The three arrows
$$2\to2,\qquad6\to6,\qquad9\to9$$
are called {\em cheap loops}. They read $1$, $1$ and $-1$, since $u_2=u_6=1$, $u_9=-1$ and $v_2=v_6=v_9=0$. These are the three properties.
\begin{enumerate}
\item[(A)] In each of the tables the numbers of an arrow $i\to j+1$ and of its mate $j\to i+1$, where $\epsilon_i=1$ and $\epsilon_j=-1$, together are at most $R_i+C_j$. The sum $\sum_iR_i+\sum_jC_j$ is $28$ for $P$ and $46$ for $Q$.
\item[(B)] A cheap loop has the number $2$ in $P$ and $0$ in $Q$. All other arrows have numbers at least $1$ in both tables.
\item[(C)] Let $\gamma$ be a closed walk with at least one and at most nine arrows, none of them a cheap loop. Let $x$ and $y$ be the sums of the numbers $u_i$ and $v_i$ over its departures. We say that $\gamma$ is {\em completable} for $k$, i.e.\ to a disc by adding cheap loops, if $x+ky=0$, or if $x+ky<0$ and $\gamma$ visits $2$ or $6$, or if $x+ky>0$ and $\gamma$ visits $9$. If $\gamma$ is completable for a number $k$ with $2\le k\le10$, then
\begin{equation}\label{equation:certificate}
P(\gamma)+(k-2)\,Q(\gamma)+2\,|x+ky|\ \ge\ 10k-14 .
\end{equation}
If $\gamma$ is completable for $k=10$, then also $Q(\gamma)+2|y|\ge10$.
\end{enumerate}

\begin{proposition}\label{proposition:certificate}
If there are tables $P$ and $Q$ with the properties {\rm(A)}, {\rm(B)} and {\rm(C)}, then $\scl(w_k)\ge\frac{7k-10}{10k-14}$ for all $k\ge2$.
\end{proposition}
\begin{proof}
Fix $k\ge2$, and let the cost of each arrow be its number in $P$ plus $k-2$ times its number in $Q$. No cost is negative. By (A) this cost satisfies the hypothesis of Lemma~\ref{lemma:costs}, with
$$\Omega=28+46(k-2)=46k-64 .$$
We claim that {\em every disc for $w_k$ costs at least $D=10k-14$.} Then Lemma~\ref{lemma:costs}~(b) gives
$$\scl(w_k)\ \ge\ 3-\frac{46k-64}{2(10k-14)}=\frac{7k-10}{10k-14} .$$

By (B) a cheap loop costs $2$, and every other arrow costs at least $1+(k-2)=k-1$. So if a disc has ten or more arrows that are not cheap loops, it costs at least $10(k-1)$, which is more than $10k-14$.

Now consider a disc with at most nine such arrows. Delete its cheap loops. What is left is a closed walk $\gamma$. It has at least one arrow, because a walk that stays at one of the slots $2,6,9$ does not read $0$. It reads $x+ky$, with $x,y$ as in (C). The disc reads $0$, so the cheap loops that we deleted read $-(x+ky)$ together. Each of them reads $\pm1$, so there are at least $|x+ky|$ of them. If $x+ky<0$, one of them is at $2$ or $6$, and if $x+ky>0$, one of them is at $9$. In both cases $\gamma$ visits this slot. So $\gamma$ is completable for $k$, and the disc costs at least the left side of \eqref{equation:certificate}. For $k\le10$ we are done, by (C).

Let $k\ge10$. {\em Finitely many inequalities are enough for all these $k$, since the sign of $x+ky$ does not depend on $k$.} In fact, $|x|\le9$, because $\gamma$ has at most nine departures. So for $y\ne0$ the numbers $x+ky$ and $y$ have the same sign, and for $y=0$ we have $x+ky=x$. Hence $\gamma$ is completable for $k=10$ too, and as a function of $k\ge10$ the left side of \eqref{equation:certificate} is linear, with the slope $Q(\gamma)+2|y|$. By (C) the inequality \eqref{equation:certificate} is true for $k=10$, and the slope is at least $10$, which is the slope of the right side. So \eqref{equation:certificate} is true for all $k\ge10$.
\end{proof}

\subsection{What the computer checks}
Tables $P$ and $Q$ with these properties are in the file {\tt seven\_tenths.py}, in the folder {\tt anc}. All their entries are at most $11$. The program checks (A), (B) and (C). It uses only integers, and takes about a second.

For (A) and (B) it goes through all arrows. For (C) it lists the walks step by step, each one from its smallest slot. If a walk has reached the sums $P\ge6$ and $Q\ge10$, then for every $k\ge2$ the left side of \eqref{equation:certificate} is at least $6+10(k-2)=10k-14$, however the walk goes on, and the slope is at least $10$. So the program does not follow such a walk any further. This leaves only $704$ cases, and for these it checks the inequalities in (C) one by one.

The program also checks the surface of \S~\ref{subsection:seventenths} which gives the upper bound, and the surface for the limit word. These two checks are not needed for the proof.
\section{The order type of the spectrum}\label{subsection:ordertype}

We prove the upper bounds in Theorem~\ref{theorem:ordertype}. The lower bounds are Corollary~\ref{corollary:levels}. The idea is to go through the proof that rigid lists are well ordered, and to measure the size of the set of descriptions that is used there by an ordinal.

\subsection*{Presentations}
We recall what we need from \S~\ref{section:compare}. Fix $V$ and $g$. An economical $g$-rigid list with $\scl\le V$ has a description $x$, and we write $\scl(x)$ for the scl of the list. For each $k\ge1$ there is a relation $x\le_ky$ between descriptions, and by Proposition~\ref{proposition:compare}
\begin{equation}\label{equation:compare}
\begin{array}{l}\text{\em for each $x$ there are $C_x$ and $k_x$ such that}\\ \text{\em $x\le_ky$ and $k\ge k_x$ imply $\scl(x)\le\scl(y)+C_x/k$.}\end{array}
\end{equation}
The descriptions are built from three kinds of sets.
\begin{itemize}
\item {\em Leaf sets.} The points are the rational points of a rational affine space, and $x\le_ky$ means that each equation $v\cdot h=c$, with integral $v$ and $c$ of size at most $k$, that holds for $h=y$ also holds for $h=x$.
\item {\em Finite products and finite disjoint unions.} In a product the factors are compared one by one. Points in different parts of a union are not comparable.
\item {\em Strings.} From a set $P$ we get the set $P^\sharp$ of nonempty finite strings of points of $P$. Here $x\le_ky$ means that $x$ and $y$ have the same length and each entry of $x$ is $\le_k$ the corresponding entry of $y$, or that $y$ has at least $k$ entries.
\end{itemize}
A set that is built in finitely many steps in this way is a {\em presentation}. {\em The descriptions form a subset of a presentation $P$.} In fact, a step is given by its kind, for which there are finitely many possibilities, and by the vector of its long lengths, which is a point of a leaf set. A tree of height $q+1$ is a tree of smaller height; or a small node, which is a product of at most $M$ trees of height at most $q$, together with finitely many further data; or a large node. In this case we have finite data, the last $M$ children, and the string of the other children. If $T$ is the presentation for the trees of height at most $q$, then by \S~\ref{subsection:relations} large nodes are compared as in a product of a finite set, the set $T^M$ and the set $T^\sharp$. The height is bounded, and a description is a sequence of a bounded number of steps and trees. It does no harm that the presentation has points which do not come from lists.

Now we attach to each presentation an ordinal, its {\em size}. Recall that each ordinal is a finite sum $\omega^{\alpha_1}+\cdots+\omega^{\alpha_m}$ with $\alpha_1\ge\cdots\ge\alpha_m$, and that the {\em natural sum} of two ordinals is obtained by putting the terms of both together, in decreasing order. It is strictly increasing in each argument, and the ordinals less than a given $\omega^\gamma$ are closed under it. We define exponents first. A leaf set of dimension $d$ has the {\em exponent} $d$. The exponent of a product of leaf sets and sets of strings is the natural sum of the exponents of the factors. Every presentation is a finite disjoint union of such products. (Multiply out products of unions, and omit empty products.) The set $P^\sharp$ has the exponent
$$\gamma(P)=\text{the least power }\omega^\delta\text{ that is greater than the exponents of all products in }P .$$
Now the {\em size} of a product with the exponent $\alpha$ is $\omega^\alpha$, and the size of a disjoint union of products is the natural sum of their sizes. The empty union has size $0$, and there are no strings over it. For instance, a point has size $1$, a line has size $\omega$, and a finite set of $m$ points has size $m$. The strings over a finite set have exponent $1$ and size $\omega$: only their length counts. The strings over a line have exponent $\omega$ and size $\omega^\omega$.

The next lemma says: {\em if we remove everything above a point, what is left is smaller.} This is the {\em method of residuals} for well-quasi-orders (\cite{DSS}, \S~2.3), which goes back to de Jongh and Parikh \cite{deJongh_Parikh}. We adapt it to a sequence of relations.

\begin{lemma}[residuals]\label{lemma:residual}
Let $P$ be a presentation, $x\in P$ and $k\ge1$. Then there are a presentation $P'$ whose size is less than that of $P$, and a map $P'\to P$ that preserves all the relations $\le_l$, such that the image contains all $y\in P$ for which $x\le_ky$ is false.
\end{lemma}
\begin{proof}
We use induction on the number of steps in which $P$ is built. In a union only the part that contains $x$ has to be changed. In a product, if $x\le_ky$ is false then it is false in some factor. So we take the union, over all factors, of the products in which this factor is replaced by its residual $P'$. If the old product has size $\omega^\alpha$, the new union has a smaller size if all its parts have size $\omega^\beta$ with $\beta<\alpha$. So it is enough to show the following for a single leaf set or set of strings, of exponent $\gamma$: {\em the residual is a finite union of products with exponents less than $\gamma$.}

{\em Leaf sets.} If $x\le_ky$ is false, then $y$ satisfies one of finitely many equations that $x$ does not satisfy. Each of them defines an affine subspace that does not contain $x$. It is empty or has smaller dimension.

{\em Strings.} Let $x$ be a string over $P$. If $x\le_ky$ is false, then $y$ has less than $k$ entries. So $y$ is in the union of the finite products $P^j=P\times\cdots\times P$ with $1\le j<k$, and the obvious map $P^j\to P^\sharp$ preserves all relations. Multiply out. The exponents that occur in $P^j$ are natural sums of $j$ exponents that occur in $P$. They are less than $\gamma(P)$, since the ordinals less than a power of $\omega$ are closed under natural sums.
\end{proof}
Strings are harmless because they describe only the beginnings of large nodes. As in Corollary~\ref{corollary:onelimit}, once a beginning is long, nothing in it matters.

\begin{proposition}\label{proposition:size}
Let $X$ be a subset of a presentation $P$, and let $\varphi:X\to\R$ be a function that satisfies \eqref{equation:compare}, with $\varphi$ in place of $\scl$. Then $\varphi(X)$ is well ordered, and its order type is at most the size of $P$ plus one.
\end{proposition}
\begin{proof}
{\em It is well ordered.} Suppose that $\varphi(y_1)>\varphi(y_2)>\cdots$. Choose $k\geq k_{y_1}$ such that $C_{y_1}/k<\varphi(y_1)-\varphi(y_2)$. By \eqref{equation:compare} $y_1\le_ky_n$ is false for all $n\ge2$. So $y_2,y_3,\dots$ come from points of the residual $P'$ of $y_1$. For these points \eqref{equation:compare} is still true. Now do the same with $y_2$ in $P'$, and so on. We get an infinite decreasing sequence of ordinals, which does not exist.

{\em A special case.} Let $Y$ be a subset of a presentation $P$, and suppose that $\varphi(Y)$ is well ordered, and that for each $x\in Y$ there is $k(x)$ such that $x\le_{k(x)}y$ implies $\varphi(x)\le \varphi(y)$, for all $y\in Y$. {\em Then the order type of $\varphi(Y)$ is at most the size of $P$.} Use induction on the size. If $x\in Y$, then the $y\in Y$ with $\varphi(y)<\varphi(x)$ come from the residual of $x$ for $k(x)$. By induction their values have a type which is less than the size of $P$. So each proper initial segment of $\varphi(Y)$ has a type less than the size of $P$.

{\em The general case.} Let $W=\varphi(X)$, and let $W_0$ consist of the least element of $W$ and of those that have an immediate predecessor in $W$. For each $r\in W_0$ choose one $x\in X$ with $\varphi(x)=r$, and $k(x)\geq k_x$ so large that $C_x/k(x)$ is less than the distance from $r$ to its predecessor; for the least element any $k(x)$ will do. If $x\le_{k(x)}y$, then $\varphi(y)$ is greater than the predecessor of $r$, so $\varphi(y)\ge r$. By the special case the type of $W_0$ is at most the size of $P$. The map which sends each element of $W$, except for the largest one if there is one, to its successor is injective, preserves the order, and goes to $W_0$. So the type of $W$ is at most the size of $P$ plus one.
\end{proof}

How large are the exponents for descriptions? {\em In the presentation of the trees of height at most $q$ all exponents are less than $\omega^{q+1}$.} For $q=0$ the trees are steps, and the exponents are dimensions, which are finite. Suppose that this is true for $q$. Small nodes of height $q+1$, and the ends of large nodes, are finite products of trees of height at most $q$, so their exponents are less than $\omega^{q+1}$, too. The string of the other children of a large node has an exponent of at most $\omega^{q+1}$. The sum is less than $\omega^{q+2}$. A description is a sequence of a bounded number of steps and trees, and the height of the trees is bounded. So there is an integer $h$, which depends on $V$ and $g$, such that all exponents for descriptions are less than $\omega^h$. Hence the size is less than $\omega^{\omega^h}$, and so is the size plus one. By Proposition~\ref{proposition:size} we have proved: {\em for each $V$ and $g>0$ the values of scl up to $V$ on economical $g$-rigid lists have an order type less than}
\begin{equation}\label{equation:rigidtype}
\omega^{\omega^h}\text{\em\ \ for some integer }h=h(V,g).
\end{equation}
(The first part of the proof of Proposition~\ref{proposition:size} also gives another proof that these values are well ordered.)

\subsection*{From rigid lists to all lists}
Put $\Omega=\omega^{\omega^\omega}$. We shall use that $\omega\,\Omega^m=\Omega^m$ for $m\ge1$, which is true because $1+\omega^\omega=\omega^\omega$. Let $n\ge2$ and $U<\frac n2$. By \eqref{equation:rankbound} every list $C$ with $\scl(C)<\frac n2$ has $1\le r(C)\le n-1$. For $1\le r\le n$ let $\Sigma_r$ be the set of values less than $U$ on lists with $r(C)\ge r$. So $\Sigma_n$ is empty. We show, for $r=n-1,n-2,\dots,1$, that
\begin{equation}\label{equation:levels}
\text{\em the order type of $\Sigma_r$ is less than }\Omega^{n-r}.
\end{equation}
For $r=1$ this bounds the type of the set of all nonzero values of integral chains less than $U$ by $\Omega^{n-1}$. Since $U<\frac n2$ was arbitrary, this gives (1) for chains, and then also for words, whose values form a subset. (The value $0$ comes first and makes no difference.) The upper bound in (2) follows from (1), because each proper initial segment of the set of all values has a type less than $\Omega^\omega$.

First let $r=n-1$. No list with $r(C)>n-1$ has its value below $\frac n2$. So by Lemma~\ref{lemma:careful}, with $u=\frac n2$, all of $\Sigma_{n-1}$ comes from economical $g$-rigid lists with $g=\min(\frac12,\frac n2-U)$. Its type is less than $\Omega$.

Now let $r<n-1$, and let $\zeta<\Omega^{n-r-1}$ be the type of $\Sigma_{r+1}$. Divide the other elements of $\Sigma_r$ into blocks: two of them are in the same block if they have the same next element $u$ of $\Sigma_{r+1}$ above them, where we put $u=U$ if there is none. If $t$ is in the block of $u$, then $t$ is the value of a list with $r(C)=r$, and no list with $r(C)>r$ has its value in $[t,u)$. So by Lemma~\ref{lemma:careful}, for each $b<u$ the elements of the block up to $b$ come from economical $g$-rigid lists with $g=\min(\frac12,u-b)$, and their type is less than $\Omega$. Hence each block has type at most $\Omega$, and at most $\Omega+1$ together with $u$. There are at most $\zeta+1$ blocks, if we also count empty ones. So the type of $\Sigma_r$ is at most
$$(\Omega+1)(\zeta+1)\ <\ (\Omega+1)\,\Omega^{n-r-1}\ =\ \Omega^{n-r}.$$
For the last step note that $(\Omega+1)\,\omega=\Omega\,\omega$. So $(\Omega+1)\,\omega\lambda=\Omega\,\omega\lambda$ for each ordinal $\lambda$, and $\Omega^{n-r-1}=\omega\,\Omega^{n-r-1}$. This proves \eqref{equation:levels}. Finally $\Omega^{n-1}=\omega^{\omega^\omega\cdot(n-1)}$ and $\Omega^\omega=\omega^{\omega^\omega\cdot\omega}=\omega^{\omega^{\omega+1}}$. This proves the theorem.\qed

\medskip
For $n=2$ the proof says a little more. If $V<1$, then the values up to $V$ have order type less than $\omega^{\omega^h}$ for some integer $h=h(V)$. For volumes the corresponding exponent is finite: up to a given volume one can pass to a limit only finitely many times. For scl this is false for the values below $1$, by Theorem~\ref{theorem:levels}. We do not know whether it is true for the values up to $V$, if $V<1$.
\section{Constants and notation in \S\S~\ref{section:rigidorder}--\ref{section:compare}, \ref{section:degree} and \ref{section:allorders}}\label{subsection:table}
\raggedbottom
The first table contains the constants of \S\S~\ref{section:rigidorder}--\ref{section:compare} and \ref{section:degree}. They depend on $V$ and $g$ only. They are chosen in the order of the table, and each may depend on those above it. The numbers $C_x$ and $k_x$ depend on $x$ as well. In \S~\ref{section:degree} all constants are used with $V+1$ in place of $V$, and with a number $g$ that depends on $V$ and $\delta$; $m$ and $B_0$ depend on $\delta$ also directly.

\begin{center}
\small
\begin{tabular}{@{}llp{9.2cm}@{}}
\toprule
constant & where & meaning\\
\midrule
$C_0=6(V+1)$ & \eqref{equation:strips} & there are at most $C_0d$ strips, if $\scl\le V+1$; also $|A_0|\le C_0$\\
$E$, $R$ & Prop.~\ref{proposition:R} & lost tiles for each bank and level; number of letters of the alphabets $A_i$\\
$L=\Lambda(R)+3$ & \S~\ref{section:powers} & runs of length less than $L$ are short; their lengths are never changed\\
$C_1$; $C_2$ & \S~\ref{section:powers} & bookkeeping for clusters; price $C_2/k$ for changing one step, if $k\ge C_2$\\
$\Theta=100E$, $Q=10\Theta$ & \S~\ref{section:frontier} & diameter of a long piece; length for a mature or passive joint\\
$C_3$; $C_4$ & Props.~\ref{proposition:weight}, \ref{proposition:damage} & total weight of all levels; total damage of disjoint groups of steps\\
$C_5$ & Lemma~\ref{lemma:good} & what is not good is at most $C_5$ times the damage\\
$c_0$ & Prop.~\ref{proposition:stops} & a terminal step has damage at least $c_0d$; so $B_1(V,g)=RC_4/c_0$\\
$C_6$, $c_1$ & Prop.~\ref{proposition:cut} & price of changing the map; it needs damage at most $c_1d$\\
$C_7$, $c_2$ & Prop.~\ref{proposition:core} & size of core graphs, if the damage is at most $c_2d$\\
$n_0=C_7+2$ & \S~\ref{subsection:enlarged} & number of points on which the letters act, for the full record\\
$M$ & \S~\ref{subsection:trees} & number of children in the end of a large node\\
$C_x$, $k_x$ & Prop.~\ref{proposition:compare} & price $C_x/k$ of the comparison $x\le_ky$, for $k\ge k_x$\\
$\nu$ & Lemma~\ref{lemma:normal} & changing the map multiplies the degree by $\nu$\\
$H_0$ & \S~\ref{subsection:choices} & height of the trees, for the full record with $n_0=L+1$\\
$m$; $B_0$ & \S~\ref{subsection:choices} & pruning keeps the first and the last $m$ children; number of steps after pruning\\
\bottomrule
\end{tabular}

\bigskip

\begin{tabular}{@{}llp{9.2cm}@{}}
\toprule
notation & where & meaning\\
\midrule
list, $r(C)$, economical & \S~\ref{section:rigid} & reduced integral chain that is a boundary; its rank; it has at most $3r(C)$ letters\\
string & \S~\ref{subsection:grouping} & any finite sequence, for instance of runs or of children\\
side, bank & \S\S~\ref{subsection:conventions}, \ref{subsection:strips} & boundary component of $S$; one of the two long edges of a strip\\
$A_i$, $N$ & \S~\ref{subsection:grouping} & alphabet of level $i$; last level at which a term stops\\
$f_i$; terminal, ordinary & \S~\ref{subsection:grouping} & step, from $F(A_i)$ to $F(A_{i-1})$; some term stops at level $i-1$, or none\\
run; parent, child & \S~\ref{subsection:grouping} & maximal power $a^l$; tiles of levels $i+1$ and $i$\\
$\Lambda(r)$ & \S~\ref{subsection:grouping} & sight of the rule for the cuts\\
$X_i$; lost & \S~\ref{subsection:matched} & matched interval in a strip; tiles on a bank outside $X_i$\\
tame & \S~\ref{section:tiles} & $\scl\le V+1$ and all $|A_i|\le R$\\
$h(f)$, $\hat h$; $\beta$, $H$, $v(H)$ & \S~\ref{section:powers} & long lengths, all lengths; block, cluster, blocks of $H$ of each length with signs\\
$S_i$, frontier, $[W_i]$ & \S~\ref{subsection:frontier} & collar and rectangles of level $i$; their boundary inside $S$; class of the terms at level $i$\\
$\xi$, $o_\xi$, $\xi^+$ & \S~\ref{section:frontier} & joint (end of a rectangle); word on which the two sides agree beyond it; parting point\\
path, unbroken circle & \S~\ref{section:frontier} & part of a frontier circle between active joints; circle without active joints\\
$\mu_i$; $D(i,j)$; good & \S~\ref{section:frontier} & weight of level $i$; damage of the steps $f_{i+1},\dots,f_j$; path that is clean from $i$ to $j$\\
$(\sigma,z,\tau)$, $\omega_\sigma$ & \S~\ref{subsection:states} & state of a path; move of the parting point\\
$e$, $\hat e$ & \S\S~\ref{subsection:loops}, \ref{subsection:enlarged} & idempotent record; idempotent full record\\
$\mathcal G_e$, $\Pi_\sigma$, $\mathcal H$ & \S~\ref{section:cut} & graph of the fixed states; loop groups; span of the loops in homology\\
$\phi_t,\phi'_t$ & Prop.~\ref{proposition:cut} & maps used outside and inside the $t$-th frontier\\
$K$, $\Delta$, $\rho$ & \S~\ref{section:cut} & image of a product of steps; its based core graph; map that undoes a product on $K$\\
$x\le_ky$, $\scl(x)$ & \S~\ref{subsection:relations} & comparison of descriptions; scl of the list of $x$\\
$J_t$; $I_t=I_t'I_t''$; $\mathsf x_t$ & \S~\ref{section:compare} & beginnings of the $t$-th node that is not compared child by child, in $x$ and in $y$, with the cut; child of $x$ that follows $J_t$\\
$c(S)$; normal surface & \S~\ref{section:degree} & cost $-\chi^-(S)/2d$; bands and polygons, cost at most $V+1$\\
template, $v(T)$ & \S~\ref{section:degree} & surface with a pattern of coverings of circles; its value\\
omitted interval, place & \S~\ref{subsection:pruning} & what pruning removes at a node; where it was\\
\bottomrule
\end{tabular}

\bigskip

{\em Notation of \S~\ref{section:allorders}.} Here $k=8h$, and $c,p_0,p_1,\dots$ are the integers in the words.

\nopagebreak\smallskip\nopagebreak
\begin{tabular}{@{}llp{8.6cm}@{}}
\toprule
notation & where & meaning\\
\midrule
$L$, $X_i$, $T$, $Y_i$ & \S~\ref{subsection:levelwords} & slots of the word \eqref{equation:levelword}\\
place; $j_s$; primary, later & \S~\ref{subsection:levelwords} & number $i$ with $1\le i<k$; the places in the list \eqref{equation:levelplaces}; $\nu_i$ is the rank of a primary place\\
$\Delta$, $R_a$, $W_l$ & \S~\ref{subsection:levelwords} & difference of the progression; reading of the loop left over after step $a$; word after step $l$\\
$\eta_l$, $\lambda_l$, $s_l$, $V_c$ & Prop.~\ref{proposition:stages} & $s_l$ is the value of $W_l$; $V_c=1-\frac1{k(c+1)}$\\
$Z$, $n$, $e_a$, $m_i$ & \S~\ref{subsection:levelsurfaces} & numbers of copies in the table of the surfaces\\
$\lambda$, $t$, $\pi_a$; $q_i$, $g$ & \S~\ref{subsection:levelprices} & $\lambda=\lambda_l$; prices of visits to $X_k,Y_k$ and to $T$, and of the loop left over; charges for the places\\
$\theta$, $A$, $\delta$, $\mu$ & \S~\ref{subsection:levelprices} & $\lambda+(c+1)t$, $1-\theta$, $1-ct$, $c\lambda$\\
$K$, $n_T$, $n_L$, $E$, $z_i$, $b_a$ & \S~\ref{subsection:levelprices} & how often a walk visits the slots\\
$B_i$, $C_{ij}$, $\sigma$ & \S~\ref{subsection:levelcosts} & numbers in the costs of the arrows\\
$\xi_i=\ell_i+Q_i$, $M-\xi_i=r_i+P_i$ & \S~\ref{subsection:levelcosts} & budget of a place, and how it is divided\\
$f_i$; $x_i,y_i$; $J$, $b_i'$ & \S~\ref{subsection:levelcosts} & numbers for (C3); for (C5); toll\\
$v_i$, $r_i$, $p^*$ & \S~\ref{subsection:exactlevels} & independent variables of $W_l$, their coefficients in a reading, and the cost with the terms of (C2)\\
\bottomrule
\end{tabular}
\end{center}

\end{document}